%% file: main.tex
\documentclass[11pt]{article}

\usepackage[numbers]{natbib}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{xcolor}
\usepackage{array}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{hyperref}
\usepackage{algorithm}
\usepackage{algpseudocode}
\usepackage{dsfont}
\usepackage{enumitem}\usepackage[margin=1in]{geometry}

\hypersetup{colorlinks=true,citecolor=blue,linkcolor=blue,hypertexnames=false}
\allowdisplaybreaks

\input{_0_vars}

\input{_1_maths}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{definition}

\begin{document}

\date{December 12, 2026}
\title{\paperTitle}
\author{\paperAuthor}
\maketitle
\begin{abstract}
\input{00_abstract}
\end{abstract}

\newpage

\input{_2_body}

\bibliographystyle{alpha}

\bibliography{ref}

\section*{AI Disclosure}
The authors began working on this problem with AI assistance at the end of September 2026 (around the time the authors solved the KLS conjecture \cite{sz26_kls}). The AI tools used in this paper were Codex 6.0 Astra and Claude Code Fable 5.1. The major ideas came from the authors. The authors mainly used AI tools to do some calculations and prove some lemmas suggested by the authors. The authors also used AI tools to improve the presentation of the paper, including its language and grammar. All proofs have been carefully rewritten by the authors. All of the proofs have been verified by the authors and different AI models. The authors take full responsibility for the correctness of the entire paper.

\end{document}

%% file: _0_vars.tex
\newcommand{\paperTitle}{Resolving the Modified Log-Sobolev Conjecture}
\newcommand{\paperAuthor}{Zhao Song\thanks{\texttt{magic.linuxkde@gmail.com}. Work done while visiting Microsoft Research and hosted by Victor Reis. The authors would like to thank Brayden Letwin, Victor Reis, Eleanor M. Song, Lichen Zhang and Ruizhe Zhang for very helpful discussions} \\ Independent Researcher \and Xinzhi Zhang\thanks{\texttt{xinzhizhang@microsoft.com}.}\\ Microsoft Research}

%% file: _1_maths.tex
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Var}{Var}
\renewcommand{\d}{\mathrm{d}}

%% file: 00_abstract.tex
For any $1<\alpha<2$, we define $q:=\alpha/(\alpha-1)$. Let $X$ be a random vector with a centered log-concave law $\mu$ whose support has affine dimension $n\ge1$. Suppose $\|\langle X,\theta\rangle\|_{\psi_\alpha}\le a$ for every unit vector $\theta$. We prove that every Euclidean $1$-Lipschitz function $F$ satisfies
\[
 \|F(X)-\E[F(X)]\|_{\psi_\alpha}\le C_\alpha a.
\]
We also prove the modified log-Sobolev inequality
\[
 \operatorname{Ent}_\mu(f^2)
 \le 3C_P(\mu)\int |\nabla f|^2\d\mu
 + C_\alpha a^q\int f^{2-q}|\nabla f|^q\d\mu
\]
for every positive locally Lipschitz function $f\in L^2(\mu)$ for which the right-hand side is finite. Here $C_P(\mu)$ is the Poincar\'e constant, $C_\alpha$ depends only on $\alpha$, and gradients are taken on the affine hull.
The corresponding endpoint results are the KLS conjecture at $\alpha=1$, proved by Song and Zhang~\cite{sz26_kls}, and the log-Sobolev inequality for subgaussian log-concave measures at $\alpha=2$, proved by OpenAI~\cite{o26}.

%% file: _2_body.tex
\input{01_intro} 
\input{10_preli}
\input{30_upper}

%% file: 01_intro.tex
\section{Introduction}

In 1995, Kannan, Lov\'asz, and Simonovits~\cite{kls95} conjectured that every convex body admits a hyperplane cut whose isoperimetric ratio is within a universal factor of the optimum. In its functional form, the KLS conjecture predicts that the Poincar\'e constant of a log-concave measure is at most a universal multiple of the largest variance of its one-dimensional marginals. The reverse bound follows by testing the Poincar\'e inequality on linear functions. Recently, Letwin~\cite{l26} proved that the KLS constant is $O(\log^{1/4} n)$. Song and Zhang~\cite{sz26_kls} proved a dimension-free bound. Thus the largest standard deviation of a one-dimensional marginal determines the scale of exponential concentration for all Euclidean $1$-Lipschitz functions. OpenAI~\cite{o26} settled the conjecture that the log-Sobolev constant of a centered log-concave measure is $O(a^2)$ whenever each of its one-dimensional marginals has $\psi_2$ norm at most $a$.

Log-concavity alone gives exponential tails for each linear functional at the scale of its standard deviation. Song and Zhang used related exponential moment estimates for affine functions to prove a linear bound on the affine Banach--Mazur diameter~\cite{sz26_bm}. For $1<\alpha<2$, do uniform tail bounds of the form $\exp(-t^\alpha)$ for one-dimensional marginals extend to all centered $1$-Lipschitz functions with constants depending only on $\alpha$?

The study of product measures suggests which functional inequality to seek. Bobkov and Ledoux~\cite{bl97} used a modified log-Sobolev inequality to prove Talagrand's concentration inequality for the exponential distribution. Gentil, Guillin, and Miclo~\cite{ggm05} extended this approach to densities proportional to $e^{-|x|^\alpha}$ for $1<\alpha<2$. These laws have finite $\psi_\alpha$ norm but infinite $\psi_2$ norm. Their modified log-Sobolev inequalities have a cost that is quadratic near zero and grows as the $q$th power at infinity, where $q=\alpha/(\alpha-1)$. Tensorization gives dimension-free bounds for products of such laws.

\begin{center}
\emph{For $1<\alpha<2$, do directional $\psi_\alpha$ bounds imply a dimension-free\\
modified log-Sobolev inequality for every log-concave measure?}
\end{center}

For a centered log-concave measure with directional $\psi_\alpha$ norms at most $a$, the \emph{modified log-Sobolev conjecture} considered here predicts a quadratic coefficient of order $a^2$ and a $q$th-power coefficient of order $a^q$, with constants depending only on $\alpha$. We prove this conjecture.

\subsection{Our Results}\label{sec:our_results}

For a centered log-concave random vector $X\sim\mu$ and $1\le\alpha\le2$, write
\[
 a_\alpha(\mu):=\sup_{\|\theta\|_2=1}\|\langle X,\theta\rangle\|_{\psi_\alpha},
 \qquad
 L_\alpha(\mu):=\sup_{\operatorname{Lip}(F)\le1}\|F(X)-\E[F(X)]\|_{\psi_\alpha},
\]
where $\|Y\|_{\psi_\alpha}:=\inf\{s>0:\E[\exp(|Y|^\alpha/s^\alpha)]\le2\}$. We use the Euclidean metric on the affine hull of $\mu$. Linear functions give $a_\alpha(\mu)\le L_\alpha(\mu)$. We prove the reverse bound up to a factor depending only on $\alpha$.

\begin{theorem}[Lipschitz concentration for $1<\alpha<2$, informal version of Theorem~\ref{thm:dimension_free_modified_log_sobolev}]\label{thm:intro_lipschitz_concentration}
Let $X\sim\mu$, where $\mu$ is a centered log-concave probability measure whose affine hull has dimension $n\ge1$. For $1<\alpha<2$, assume that $a:=a_\alpha(\mu)<\infty$. There is a constant $C_\alpha$ depending only on $\alpha$ such that every Euclidean $1$-Lipschitz function $F$ satisfies
\[
 \|F(X)-\E[F(X)]\|_{\psi_\alpha}\le C_\alpha a.
\]
\end{theorem}

The KLS bound~\cite{sz26_kls} gives $C_P(\mu)\le C_\alpha a^2$, so both coefficients below have the conjectured scale.

\begin{theorem}[Modified log-Sobolev inequality, informal version of Theorem~\ref{thm:dimension_free_modified_log_sobolev}]\label{thm:intro_modified_log_sobolev}
Let $1<\alpha<2$, $q:=\alpha/(\alpha-1)$, and let $\mu$ and $a$ be as in Theorem~\ref{thm:intro_lipschitz_concentration}. Every positive locally Lipschitz function $f\in L^2(\mu)$ for which the right-hand side is finite satisfies
\[
 \operatorname{Ent}_\mu(f^2)
 \le 3C_P(\mu)\int |\nabla f|^2\d\mu
 + C_\alpha a^q\int f^{2-q}|\nabla f|^q\d\mu,
\]
where $C_\alpha$ depends only on $\alpha$, $C_P(\mu)$ is the Poincar\'e constant and gradients are taken on the affine hull of $\mu$.
\end{theorem}

\paragraph{Comparison with previous bounds.}
For $1<\alpha<2$, combining the moment inequality of Adamczak et al.~\cite{allopt12} with the KLS bound~\cite{sz26_kls} gives $L_\alpha(\mu)\le C_\alpha n^{(\alpha-1)/(2\alpha)}a_\alpha(\mu)$. For $\alpha=3/2$, Milman's comparison~\cite{m10b} converts this estimate into the $O(a^3\sqrt n)$ bound in Table~\ref{tab:cubic_coefficient_bounds}.

\begin{table}[htbp]
\centering
\begin{tabular}{|l|l|l|l|}
\hline
Year & Authors & Reference & Cubic coefficient \\
\hline
2026 & Adamczak et al.\ and Song--Zhang & \cite{allopt12,sz26_kls} & $O(a^3\sqrt n)$ \\
\hline
2026 & This work & Theorem~\ref{thm:intro_modified_log_sobolev} & $O(a^3)$ \\
\hline
\end{tabular}
\caption{Upper bounds on the coefficient of $\int (|\nabla f|^3/f)\,\d\mu$ for $\alpha=3/2$ and $a=a_{3/2}(\mu)$.}
\label{tab:cubic_coefficient_bounds}
\end{table}

Our results for $1<\alpha<2$ bridge the gap between the KLS inequality at $\alpha=1$~\cite{sz26_kls} and the log-Sobolev inequality at $\alpha=2$~\cite{o26}.
This is analogous to extending $\ell_1$ and $\ell_2$ sparsification to $\ell_p$ sparsification for every $1<p<2$~\cite{sz26_lp_sparsifier}.
The endpoint techniques include Lewis weight sampling and Cauchy sketching for $\ell_1$, and BSS sparsification and Gaussian sketching for $\ell_2$.

\paragraph{Organization of the paper.}
Section~\ref{sec:preliminaries} introduces the notation and collects the preliminary results. Section~\ref{sec:isoperimetric_profiles} relates the entropy inequality to the isoperimetric profile. Sections~\ref{sec:gaussian_observations} and~\ref{sec:successive_projections} study Gaussian observations and successive projections, respectively. Section~\ref{sec:dimension_free_directional_tails} proves the main theorem.

%% file: 10_preli.tex
\section{Preliminaries}\label{sec:preliminaries}

\subsection{Basic notation}

\begin{definition}[Probability and expectation]\label{def:probability_and_expectation}
We write $X\sim\nu$ when the random variable $X$ has law $\nu$. For an integrable function $g$, its expectation under $\nu$ is
\[
 \E_\nu[g(X)]:=\int g(x)\d\nu(x).
\]
We also write $\E_\nu[g]$ for this integral. The indicator $\mathds{1}[A]$ equals $1$ when the event $A$ occurs and $0$ otherwise. Its expectation gives the probability $\Pr_\nu[A]:=\E_\nu[\mathds{1}[A]]$. In particular, $\Pr_\nu[X\in B]=\nu(B)$ for every measurable set $B$. We omit the subscript when the law is clear. For $\Pr[A]>0$, we write $\Pr[B\mid A]:=\Pr[A\cap B]/\Pr[A]$ and $\E[Y\mid A]:=\E[Y\mathds{1}[A]]/\Pr[A]$ for integrable $Y$.
\end{definition}

\begin{definition}[$L^p$ norm, variance and entropy]\label{def:norm_variance_entropy}
For $1\le p<\infty$, write $\|g\|_{L^p(\nu)}:=(\E_\nu[|g|^p])^{1/p}$. For a square-integrable real function $g$ and a nonnegative integrable function $f$, define the variance and entropy by
\[
 \Var_\nu[g]:=\E_\nu[(g-\E_\nu[g])^2],\qquad
 \operatorname{Ent}_\nu(f):=\E_\nu[f\log f]-\E_\nu[f]\log\E_\nu[f],
\]
with $0\log 0:=0$. The quantities $a_\alpha$ and $L_\alpha$ are defined in Section~\ref{sec:our_results}.
\end{definition}

\begin{definition}[Euclidean and matrix notation]\label{def:euclidean_and_matrix_notation}
We use $\langle x,y\rangle$ for the Euclidean inner product and $|x|:=\langle x,x\rangle^{1/2}$ for the Euclidean norm. All Lipschitz constants and gradients use this metric. For a matrix $M$, write $M^\top$ for its transpose and $\|M\|_{\mathrm{op}}:=\sup_{|v|=1}|Mv|$ for its operator norm. For square $M$, let $\tr[M]:=\sum_i M_{ii}$. The Hilbert--Schmidt norm is $\|M\|_{\mathrm{HS}}:=(\tr[M^\top M])^{1/2}$. For self-adjoint matrices, $A\preceq B$ means that $B-A$ is positive semidefinite, and $\mathds{1}[a\le M\le b]$ denotes the orthogonal projector onto the eigenspaces of $M$ with eigenvalues in $[a,b]$, with the analogous convention for strict inequalities.
\end{definition}

\begin{definition}[Mean, covariance and isotropy]\label{def:mean_covariance_isotropy}
For a random vector $X\sim\nu$ in $\R^d$ with finite second moment, write $m_\nu:=\E_\nu[X]$ for its mean and $\operatorname{Cov}(\nu):=\E_\nu[(X-m_\nu)(X-m_\nu)^\top]$ for its covariance matrix. The law is centered if $m_\nu=0$ and isotropic if it is centered and $\operatorname{Cov}(\nu)=I_d$, where $I_d$ denotes the $d$-dimensional identity matrix.
\end{definition}

\subsection{Functional inequalities and the third-moment parameter}\label{sec:functional_inequalities_and_third_moments}

\begin{lemma}[Poincar\'e inequality of Song and Zhang {\cite[Theorem 1.1]{sz26_kls}}]\label{lem:kls_poincare}
There is a universal constant $C_{\rm K}>0$ such that, for every $n\geq1$ and every isotropic log-concave probability measure $\nu$ on $\R^n$, every locally Lipschitz function $f$ with finite Dirichlet energy belongs to $L^2(\nu)$ and satisfies
\[
 \Var_\nu[f]\leq C_{\rm K}\int|\nabla f|^2\d\nu.
\]
For a restriction to a convex set of positive measure, the inequality applies after centering and whitening on the affine hull.
\end{lemma}

\begin{lemma}[Log-Sobolev inequality of OpenAI {\cite[Theorem 1.1]{o26}}]\label{lem:subgaussian_log_sobolev}
Let $n\geq1$, let $\nu$ be a log-concave probability measure on $\R^n$, and let $X\sim\nu$. Assume that $\nu$ is linearly subgaussian: for some $0<b<\infty$,
\[
 a_2(\nu):=\sup_{|\theta|=1}\|\langle X-\E_\nu[X],\theta\rangle\|_{\psi_2}\leq b,
\]
where $\|Y\|_{\psi_2}:=\inf\{s>0:\E[\exp(|Y|^2/s^2)]\leq2\}$. Then there is a universal constant $C_{\rm SG}>0$ such that every locally Lipschitz function $f\in L^2(\nu)$ with finite Dirichlet energy satisfies
\[
 \operatorname{Ent}_\nu(f^2)\leq C_{\rm SG}b^2\int|\nabla f|^2\d\nu.
\]
Herbst's argument gives Gaussian concentration for Lipschitz functions under $\nu$. The same conclusions hold for a restriction to a convex set of positive measure with $b$ chosen for the restricted law.
\end{lemma}

\begin{definition}[Third-moment parameter]\label{def:third_moment_parameter}
For every integer $d\ge1$, we define the third-moment as follows
\[
 \kappa_d:=\sup_{Y,u}\|\E[YY^\top\langle Y,u\rangle]\|_{\mathrm{HS}},
\]
where the supremum is over all isotropic log-concave random vectors $Y\in\R^d$
and all unit vectors $u\in\R^d$. Here $\|\cdot\|_{\mathrm{HS}}$ denotes the Hilbert--Schmidt norm.
\end{definition}

\begin{lemma}[KLS bounds the third-moment parameter]\label{lem:third_moment_parameter}
For every integer $d\geq1$, the parameter $\kappa_d$ defined in Definition~\ref{def:third_moment_parameter} satisfies $\kappa_d\leq 2\sqrt{C_{\rm K}}$.
\end{lemma}
\begin{proof}
For symmetric $B$ with $\|B\|_{\mathrm{HS}}=1$, we have
\[
 \Var[Y^{\top}BY]
 \leq 4C_{\rm K}\E[|BY|^2]
 =4C_{\rm K}\tr[B^2]=4C_{\rm K},
\]
where the first step follows from Lemma~\ref{lem:kls_poincare} and $\nabla(Y^{\top}BY)=2BY$, the second step follows from isotropy, and the third step follows from symmetry of $B$ and $\|B\|_{\mathrm{HS}}=1$.

For every unit vector $u$, we also have
\[
 |\E[(Y^{\top}BY)\langle Y,u\rangle]|
 \leq \sqrt{\Var[Y^{\top}BY]}\leq 2\sqrt{C_{\rm K}},
\]
where the first step follows from Cauchy--Schwarz, $\E[\langle Y,u\rangle]=0$, and $\Var[\langle Y,u\rangle]=1$, and the second step follows from the preceding variance bound.

Taking the Hilbert--Schmidt dual supremum proves the result. The quadratic test is justified by clipping it to $[-R,R]$, then using its finite fourth moments and dominated convergence of the gradient energy.
\end{proof}

\subsection{From Lipschitz concentration to entropy}\label{sec:concentration_to_entropy}

\begin{definition}[Modified log-Sobolev cost]\label{def:modified_log_sobolev_cost}
Let $1\le s\le2$. Set $q:=s/(s-1)$ for $s>1$ and $q:=\infty$ for $s=1$.
Let $H_q(u):=u^2/2$ for $0\le u\le1$. For $u>1$ set
\[
 H_q(u):=u^q/q+1/2-1/q\quad (2\le q<\infty),\qquad H_\infty(u):=+\infty.
\]
\end{definition}

\begin{lemma}[Lipschitz concentration implies a modified log-Sobolev inequality]\label{lem:lipschitz_concentration_to_entropy}
Suppose $1\le s\le2$ and every $1$-Lipschitz $F$ satisfies
$\|F-\E_\mu[F]\|_{\psi_s}\le b$ for a log-concave law $\mu$ and some $b>0$.
Let $q$ and $H_q$ be as in Definition~\ref{def:modified_log_sobolev_cost}.
There is a universal constant $K>0$ such that every positive function $f$ for which $\log f$ is bounded and Lipschitz satisfies
\[
 \operatorname{Ent}_\mu(f^2)
 \le \int f^2 H_q(Kb|\nabla\log f|)\d\mu .
\]
\end{lemma}
\begin{proof}
We use Milman's concentration-to-isoperimetry theorem and his modified log-Sobolev implication.
For a set of mass at least $1/2$, its distance function $D$ has median
zero. The assumed tail bound at $2b$ gives $\E[D]\le2b$. Applying the bound
again gives $\Pr[D>2b+b(p+\log 2)^{1/s}]\le e^{-p}$ for $p\ge\log 2$.
In affine dimension at least two, Lemma~\ref{lem:milman_concentration_isoperimetry} bounds the symmetric isoperimetric
profile below by $c b^{-1}v(\log(1/v))^{1-1/s}$ for $0<v\le1/2$.
Here the inverse concentration radius is at most $Cb p^{1/s}$, and the
constant-profile term is at least $c/b$ at $p=\log 4$.
The entropy implication with the above cost holds for the whole range
$1\le s\le2$ by \cite[Theorem~2.4 and Eqs.~(2.4), (2.5), (2.14)]{m10b}.

The approximation formulation of the same theorem covers nonsmooth
log-concave densities on the affine support. In affine dimension one,
adjoin an independent random variable $U$ uniformly distributed on $[-b,b]$. For a $1$-Lipschitz
$G(x,u)$, the function $x\mapsto\E_U[G(x,U)]$ is $1$-Lipschitz and
$|G(x,u)-\E_U[G(x,U)]|\le2b$. The triangle inequality for the $\psi_s$
norm gives the product the same concentration scale up to a universal
factor. Apply the dimension-two implication to tests independent of $u$.
\end{proof}

\subsection{Tools from previous work}

\begin{lemma}[Concentration implies isoperimetry under log-concavity {\cite[Theorem~2.4]{m10b}}]
\label{lem:milman_concentration_isoperimetry}
Let $\mu$ be a log-concave probability measure of affine dimension at least two, and let $X\sim\mu$. Equip its affine hull with the Euclidean distance.
Let $R:[\log 2,\infty)\to(0,\infty)$ be continuous, strictly increasing and unbounded.
Suppose that for every Borel set $E$ with $\mu(E)\ge1/2$ and every $p\ge\log 2$,
\[
 \Pr_\mu[\operatorname{dist}(X,E)>R(p)]\le e^{-p}.
\]
Write $\mathcal I_\mu(s)$ for the infimum of the $\mu$-perimeters of sets of $\mu$-mass $s$.
There is a universal constant $c>0$ such that for every $0<s<1$, with $b:=\min\{s,1-s\}$,
\[
 \mathcal I_\mu(s)\ge c\min\{\frac{b\log(1/b)}{R(\log(1/b))},\frac{\log 4}{4R(\log 4)}\}.
\]
\end{lemma}

\begin{lemma}[Euclidean moments of a log-concave vector {\cite[Theorem~2]{allopt12}}]
\label{lem:euclidean_moment_comparison}
For every log-concave random vector $Y$ and every $p\ge1$,
\[
 \E[|Y|^p]^{1/p}\le C(\E[|Y|]+
 \sup_{|e|=1}\E[|\langle e,Y\rangle|^p]^{1/p}),
\]
where $C$ is universal.
\end{lemma}

\begin{lemma}[Boundary geometry of minimizers {\cite[Sections~2.2--2.4 and Eq.~(3.1)]{m10a}}]
\label{lem:milman_minimizing_boundary}
Let $\mu$ be a probability measure with smooth positive density $e^{-V}$ on a Euclidean space of dimension $d\ge2$, where $V$ is convex. For every $0<q<1$, there exists a set of mass $q$ minimizing $\mu$-perimeter. Let $E$ be the support of $\mu$ restricted to any such minimizer. Write $S$ for the regular part of $\partial E$ and $\nu$ for its outward unit normal.
\begin{itemize}
\item[(a)] $S$ is a $C^2$ hypersurface with $\int_S e^{-V(x)}\d\mathcal H^{d-1}(x)=\mathcal I_\mu(q)$. For every $y\notin E$, each nearest point $x$ in $E$ belongs to $S$ and satisfies $y=x+\operatorname{dist}(y,E)\nu(x)$.
\item[(b)] Let $\kappa_1(x),\ldots,\kappa_{d-1}(x)$ be the eigenvalues of the tangential derivative of $\nu$ at $x\in S$. The outward weighted curvature
\[
 H_\mu(E):=\sum_{i=1}^{d-1}\kappa_i(x)-\langle\nabla V(x),\nu(x)\rangle
\]
 is constant on $S$ and satisfies $H_\mu(E)\le\mathcal I_\mu(q)/q$.
\end{itemize}
\end{lemma}

\begin{lemma}[Log-Sobolev inequality under strong log-concavity]
\label{lem:strong_log_sobolev}
Let $\mu$ be a probability measure on its Euclidean affine hull $E$.
After choosing an origin in $E$, suppose its density is proportional to
$e^{-|x|^2/(2t)-U(x)}$, where $t>0$ and $U$ is convex and may take the
value $+\infty$. Write $\mu_h:=\mu*N(0,hI)$ on $E$ for $h>0$ and
$\mu_0:=\mu$. For every $h\ge0$ and every smooth compactly supported $f$,
\[
 \operatorname{Ent}_{\mu_h}(f^2)\le 2(t+h)\int |\nabla f|^2\d\mu_h.
\]
For $h>0$ the potential $V_h:=-\log(\d\mu_h/\d x)$ satisfies
$\nabla^2 V_h\succeq I/(t+h)$.
\end{lemma}
\begin{proof}
The assertion is immediate for a point mass. For $h>0$, completing
the square gives
\[
 e^{-V_h(y)}=C_h e^{-|y|^2/(2(t+h))}
 \int_E \exp(-U(x)-\frac{t+h}{2th}|x-\frac{t}{t+h}y|^2)\d x .
\]
The integrand is jointly log-concave in $(x,y)$, so its integral is
log-concave in $y$ by Pr\'ekopa's theorem. This proves the Hessian bound.
For $L:=\Delta-\langle\nabla V_h,\nabla\rangle$ we have
\[
 \tfrac12 L|\nabla f|^2-\langle\nabla f,\nabla Lf\rangle
 =\|\nabla^2 f\|_{\mathrm{HS}}^2+
 \langle\nabla f,\nabla^2 V_h\nabla f\rangle
 \ge |\nabla f|^2/(t+h).
\]
The criterion of Bakry and \'Emery~\cite[Corollary~2]{be85} gives the
stated log-Sobolev inequality. Letting $h$ decrease to zero proves it
for $\mu$ by bounded continuity of the integrands.
\end{proof}

\begin{lemma}[Quadratic transport under strong log-concavity]
\label{lem:strong_quadratic_transport}
Let $\mu$ and $t$ be as in Lemma~\ref{lem:strong_log_sobolev}.
Let $\nu$ be a probability measure on $E$ with finite second moment and finite relative entropy
$D(\nu\Vert\mu):=\int\log(\d\nu/\d\mu)\d\nu$.
For the quadratic Wasserstein distance $W_2$ we have
\[
 W_2(\nu,\mu)^2\le 2tD(\nu\Vert\mu).
\]
If $E=\R$ and $\mu$ has a positive $C^2$ density, let $T$ be the
increasing transport from $\nu$ to $\mu$. For $0\le s\le1$ put
$\eta_s:=((1-s)\mathrm{Id}+sT)_\#\nu$. Then
\[
 D(\nu\Vert\mu)-D(\eta_s\Vert\mu)
 \ge \frac{s(2-s)}{2t}W_2(\nu,\mu)^2.
\]
\end{lemma}
\begin{proof}
We may assume $\dim E\ge1$, since finite relative entropy forces
$\nu=\mu$ when $\mu$ is a point mass. For $h>0$ put $\nu_h:=\nu*N(0,hI)$.
The log-Sobolev inequality in
Lemma~\ref{lem:strong_log_sobolev} extends to the energy domain of
$\mu_h$ by cutoff and smooth approximation. The theorem of Otto and
Villani~\cite[Theorem~1]{ov00} and data processing under common Gaussian
convolution give
\[
 W_2(\nu_h,\mu_h)^2\le 2(t+h)D(\nu_h\Vert\mu_h)
 \le 2(t+h)D(\nu\Vert\mu).
\]
Adding the Gaussian increment couples each law to its convolution at
squared cost $h\dim E$. Let $h$ decrease to zero.

On the line write $p:=\d\nu/\d x$, $V:=-\log(\d\mu/\d x)$ and
$T_s:=(1-s)\mathrm{Id}+sT$. The quantile formula
$T=F_\mu^{-1}\circ F_\nu$ for the distribution functions gives
$T'(x)=p(x)e^{V(T(x))}$ almost everywhere on $0<F_\nu<1$.
On this interval $T$ is locally absolutely continuous. For $0<s<1$,
change of variables, concavity of the logarithm and convexity of
$V(x)-x^2/(2t)$ give, $\nu$-almost everywhere,
\begin{align*}
 \log\frac{\d\eta_s}{\d\mu}(T_s(x))
 &=\log p(x)-\log(1-s+sT'(x))+V(T_s(x))\\
 &\le (1-s)\log\frac{\d\nu}{\d\mu}(x)
       -\frac{s(1-s)}{2t}|T(x)-x|^2 .
\end{align*}
Integrating and using optimality of the increasing transport gives a
lower bound of $sD(\nu\Vert\mu)+s(1-s)W_2(\nu,\mu)^2/(2t)$ for the
entropy difference. The first assertion proves the claim, including
$s=1$. At $s=0$ both sides vanish.
\end{proof}

\begin{lemma}[Covariance under strong log-concavity]
\label{lem:strong_covariance}
For $\mu$ and $t$ as in Lemma~\ref{lem:strong_log_sobolev},
$\operatorname{Cov}(\mu)\preceq tI$ on the direction space of $E$.
\end{lemma}
\begin{proof}
The point mass case is immediate. For $h>0$ use the smoothed law and potential in
Lemma~\ref{lem:strong_log_sobolev}. Apply the Brascamp--Lieb variance
inequality~\cite[Eq.~(1.3)]{ccl13} to $x\mapsto u^\top x$. We obtain
\[
 u^\top\operatorname{Cov}(\mu)u+h|u|^2
 =u^\top\operatorname{Cov}(\mu_h)u
 \le \int u^\top(\nabla^2 V_h)^{-1}u\d\mu_h
 \le (t+h)|u|^2.
\]
Subtract $h|u|^2$ and use that $u$ is arbitrary.
\end{proof}

%% file: 30_upper.tex
\section{Isoperimetric profiles and functional inequalities}\label{sec:isoperimetric_profiles}

\subsection{Main result}

For a law $\mu$ on its Euclidean affine hull, put $\mathcal I_\mu(u):=\inf\{\operatorname{Per}_\mu(E):\Pr_\mu[E]=u\}$, where $\operatorname{Per}_\mu$ is the relaxed weighted perimeter. For $p\ge\log 2$ define
\[
 h_\mu(p):=e^p\mathcal I_\mu(e^{-p}),\qquad K_\mu(p):=\frac{p}{h_\mu(p)^3}.
\]
Thus $p$ is the depth of a set of mass $e^{-p}$, and $h_\mu(p)$ is the least perimeter per unit mass at that depth. Write $\gamma_t:=\mathcal N(0,tI)$ and $\mu_t:=\mu*\gamma_t$. All gradients and convolutions use the affine hull.

\begin{theorem}[The higher-power coefficient at the Poincar\'e scale]
\label{thm:higher_power_coefficient_poincare_scale}
Let $1<\alpha<2$, $q:=\alpha/(\alpha-1)$ and $0<a_\alpha(\mu)<\infty$ for a centered log-concave law $\mu$ on its positive-dimensional affine hull. Put $P:=C_P(\mu)$ and $I_j(f):=\int f^{2-j}|\nabla f|^j\d\mu$. Write
\[
 h(p):=e^p\mathcal I_\mu(e^{-p}).
\]
For $A\ge0$ define
\[
 B(A):=\sup_{p\ge2}\frac{(p-A(h(p)/2)^2)_+}{(h(p)/2)^q}.
\]
Let $f$ range over positive locally Lipschitz functions in $L^2(\mu)$ with $I_2(f),I_q(f)<\infty$.
For $0<\epsilon\le1$, put $c_q(\epsilon):=2$ if $2<q\le3$ and $c_q(\epsilon):=2+\epsilon$ if $q>3$. Then
\[
 \operatorname{Ent}_\mu(f^2)\le \max\{c_q(\epsilon)P,A\} I_2(f)
 +(B(A)+C_q\epsilon^{-(q-3)_+}P^{q/2})I_q(f).
\]
\end{theorem}
\begin{proof}
We may assume $B(A)<\infty$, treating constant tests directly. By homogeneity, normalize $\E_\mu[f^2]=1$. We first derive a truncation estimate valid for every $q>2$.
Put $w:=f^2$, $z:=w^{1/q}$, $M:=e^2$ and $g:=\min\{f,e\}$. Since $\E_\mu[z]\le1$ and $|\nabla z|^q=(2/q)^q f^{2-q}|\nabla f|^q$, the $L^q$ Poincar\'e estimate in Lemma~\ref{lem:poincare_normalization}(b) gives
\[
 \E_\mu[(z-1)_+^q]\le J,\qquad J:=C_q P^{q/2}I_q(f).
\]
Write $D:=\int_{w>M}w\d\mu$ and $u:=(g-1)_+$. On $w>M$ we have $z>M^{1/q}>1$, so $w=z^q\le C_q(z-1)_+^q$. Also $u\le C_q(z-1)_+$ since $g\le e$. Thus $D\le\min\{1,C_qJ\}$ and $\E_\mu[u^q]\le C_qJ$.

First consider the large values of $w$. Put $\Phi(x):=Ax^2+B(A)x^q$. At $y>0$ let $s(y):=\Phi^{-1}(y)$ and $G(y):=s(y)\Phi'(s(y))$. We have $G(y)\le qy$ and $G'(y)=1+s(y)\Phi''(s(y))/\Phi'(s(y))\le q$. For $t>M$ put $v:=\Pr_\mu[w>t]$. Whenever $v>0$, $-\log v\ge\log t$ and $\Phi(h(-\log v)/2)\ge-\log v$. Consequently
\[
 vG(\log t)\le \mathcal I_\mu(v)\Phi'(s(\log t))/2 .
\]
Integrate in $t$ from $M$ to infinity. Integration by parts on the left and coarea on the right give
\[
 \int_{w>M}wG(\log w)\d\mu-C_qD
 \le \int_{w>M}w|\nabla\log f|\Phi'(s(\log w))\d\mu .
\]
For $x:=|\nabla\log f|$, convexity gives
\[
 x\Phi'(s(y))\le \Phi(x)+G(y)-y .
\]
The terms with $G$ cancel, giving
\[
 \int_{w>M}w\log w\d\mu\le \int_{w>M}w\Phi(|\nabla\log f|)\d\mu+C_qD .
\]

For $0\le t\le M$, the function $\Psi(t):=t\log t-t+1$ satisfies
\[
 \Psi(t)\le 2(\sqrt t-1)^2+C(\sqrt t-1)_+^3.
\]
Indeed, the difference after subtracting the quadratic term vanishes at one and has nonnegative derivative $\log t-2+2/\sqrt t$. Taylor's formula gives the cubic remainder on $[1,M]$.
Set $v:=\Var_\mu[g]$. Since $0\le1-\E_\mu[g^2]\le D$ and $0\le\E_\mu[g]\le1$, we have $1-\E_\mu[g]\le1-(\E_\mu[g])^2\le D+v$. In particular,
\[
 \E_\mu[(g-1)^2]=v+(1-\E_\mu[g])^2\le v+2D+2v^2.
\]
On $w\le M$ we have $w=g^2$, and on $w>M$ we have $\Psi(w)\le w\log w$. Adding the two integrals gives the truncation estimate
\[
 \operatorname{Ent}_\mu(f^2)\le \int_{f>e}w\Phi(|\nabla\log f|)\d\mu+2v+C_q(D+v^2+\E_\mu[u^3]).
\]
Poincar\'e gives $v\le P I_2(g)$ and $v\le\E_\mu[g^2]\le1$. By H\"older and the normalization, $I_2(g)\le I_2(f)\le I_q(f)^{2/q}$, so $v^{q/2}\le P^{q/2}I_q(f)$.

Now assume $2<q\le3$. Since $0\le u\le e-1$, we have $u^3\le(e-1)^{3-q}u^q$. Also $v^2\le v^{q/2}$ because $v\le1$. Hence all three error terms in the truncation estimate are bounded by $C_qJ$. The term $2v$ contributes at most $2P I_2(g)$ on $f\le e$, while the integral on $f>e$ has quadratic coefficient $A$ and higher-power coefficient $B(A)$. Combining the two regions gives
\[
 \operatorname{Ent}_\mu(f^2)\le \max\{2P,A\}I_2(f)+(B(A)+C_qP^{q/2})I_q(f).
\]
For $q>3$, use the same moment argument with exponent three. More explicitly, $\E_\mu[g^{2/3}]\le1$ and $u\le C(g^{2/3}-1)_+$, so Lemma~\ref{lem:poincare_normalization}(b) gives $\E_\mu[u^3]\le C P^{3/2}I_3(g)$. Also $v^2\le v^{3/2}\le P^{3/2}I_3(g)$ by H\"older since $\E_\mu[g^2]\le1$. Thus the error in addition to $C_qJ$ is at most $C_qP^{3/2}I_3(g)$. For $x:=\sqrt P|\nabla\log g|$, split at $x=\epsilon/C_q$ to get
\[
 C_qx^3\le\epsilon x^2+C'_q\epsilon^{3-q}x^q .
\]
Integrate against $g^2\d\mu$. The resulting quadratic term $\epsilon P I_2(g)$ is supported on $f\le e$, and $I_q(g)\le I_q(f)$. Combining the two regions and using $\epsilon^{3-q}\ge1$ proves the claim.

The integrations may first be performed for bounded $f$. Truncating $f$ above, normalizing and passing to the limit by Fatou's lemma and convergence of the energies gives the stated class of tests.
\end{proof}

\begin{lemma}[Lower bounds for the two coefficients]\label{lem:sharp_mixed_coefficients}
Let $1<\alpha<2$ and $q:=\alpha/(\alpha-1)$. Use the notation and the class of laws and tests in Theorem~\ref{thm:higher_power_coefficient_poincare_scale}. Any finite nonnegative coefficients $A,B$ for which
\[
 \operatorname{Ent}_\mu(f^2)\le A I_2(f)+B I_q(f)
\]
holds for all such $f$ satisfy $A\ge2P$. For the law on the line with density proportional to $e^{-|x|^\alpha}$ one has $B\ge (2/\alpha)^q$ for every finite $A$. In particular the order $a_\alpha(\mu)^q$ is necessary under dilation.

For $q>3$ there is a centered log-concave law on a bounded interval for which $A=2P$ is impossible. For this law, $A\le(2+\epsilon)P$ implies
\[
 B\ge c_q\epsilon^{3-q}P^{q/2}
\]
for all sufficiently small $\epsilon>0$.
\end{lemma}
\begin{proof}
For a bounded Lipschitz $g$ with $\E_\mu[g]=0$, put $f_t:=1+tg$. For small $t>0$,
\[
 \operatorname{Ent}_\mu(f_t^2)=2t^2\E_\mu[g^2]+\frac23t^3\E_\mu[g^3]+O_g(t^4),\qquad
 I_q(f_t)=O_{g,q}(t^q),
\]
where the first estimate follows by Taylor expansion at one and the second follows from $f_t\ge1/2$. Since $I_2(f_t)=t^2\E_\mu[|\nabla g|^2]$, division by $t^2$ and passage to the limit give $A\ge2P$. Bounded Lipschitz tests suffice by truncation and spatial cutoff.

For the density proportional to $e^{-|x|^\alpha}$, put $L(t):=\log\E_\mu[e^{tX}]$. Testing with $f(x):=e^{tx/2}$ and dividing by $\E_\mu[f^2]$ gives
\[
 tL'(t)-L(t)\le At^2/4+Bt^q/2^q .
\]
Divide by $t^2$ and integrate the derivative of $L(t)/t$ from zero, using $L(0)=L'(0)=0$. Thus $L(t)\le At^2/4+Bt^q/(2^q(q-1))$. Set $x_t:=(t/\alpha)^{1/(\alpha-1)}$. Restricting the defining integral to $[x_t,x_t+1]$ gives
\[
 L(t)\ge t x_t-(x_t+1)^\alpha-O_\alpha(1)=(\alpha-1)\alpha^{-q}t^q+o(t^q)
\]
as $t\to\infty$. Comparison proves the bound on $B$. Dilation by $r>0$ multiplies the required bound by $r^q$ and the directional norm by $r$.

For the last assertion take the law with density proportional to $e^{-2x}$ on $[0,\pi]$ and translate it to have mean zero. We work before translation and extend tests constantly beyond the endpoints. We claim that $P=1/2$. For a mean zero Lipschitz function $v$ put $F(x):=\int_0^x v(y)e^{-2y}\d y$ and $H(x):=e^x F(x)$. Both functions vanish at the two endpoints. All integrals below are over $[0,\pi]$. We have
\[
 \int v^2e^{-2x}\d x=\int (H'-H)^2\d x=\int ((H')^2+H^2)\d x\ge2\int H^2\d x,
\]
where the first step follows from the definition of $H$, the second from the endpoint values and the third from $\int ((H')^2-H^2)\d x=\int (H'-H\cot x)^2\d x\ge0$ by integration by parts. Also
\[
 \int v^2e^{-2x}\d x=-\int v'F\d x\le (\int (v')^2e^{-2x}\d x)^{1/2}(\int H^2\d x)^{1/2},
\]
where the first step follows by integration by parts and the second by Cauchy--Schwarz. This gives $P\le1/2$.

Take $g(x):=e^x(\sin x-\cos x)$. Then $g'(0)=g'(\pi)=0$ and $g''-2g'=-2g$. Integrating this equation against $1$ and $g$ with the given weight yields $\E_\mu[g]=0$ and $\E_\mu[(g')^2]=2\E_\mu[g^2]$. Thus $P=1/2$. Moreover,
\[
 \int g^3e^{-2x}\d x=\int e^x(\sin x-\cos x)^3\d x=\frac85(e^\pi+1)>0,
\]
where the first step follows by substitution and the second by expanding the cube into frequencies one and three. Put $m_j:=\E_\mu[g^j]$. The expansion at one gives
\[
 B I_q(f_t)\ge \frac23m_3t^3-\epsilon m_2t^2-O(t^4)
\]
when $A\le(2+\epsilon)P$. For $\epsilon=0$ this contradicts $q>3$ as $t\downarrow0$. For small $\epsilon>0$ take $t:=3\epsilon m_2/m_3$. The right hand side is at least $m_3t^3/4$, which proves the assertion.
\end{proof}

\subsection{Poincar\'e normalization and moments}

\begin{lemma}[Poincare normalization and moments]\label{lem:poincare_normalization}
Let $\mu$ be centered and log-concave on its $d$-dimensional affine
support, with $d\ge1$, $S:=\E_\mu[|X|^2]$, and
$0<a:=a_\alpha(\mu)<\infty$ for $1\le\alpha\le2$.
There is a valid Poincare coefficient $P\le C a^2$ with a universal $C$.
The moment and median estimates hold for any valid $P$.
\begin{itemize}
\item[(a)] $\Var_\mu[g]\le P\E_\mu[|\nabla g|^2]$,
and the indicated choice of $P$ satisfies $S\le dP\le C da^2$.
\item[(b)] For every locally Lipschitz $g$ with finite $v$th gradient
moment and $v\ge2$,
$\|g-\E_\mu[g]\|_v\le\sqrt2 v\sqrt P \||\nabla g|\|_v$.
In particular, every $1$-Lipschitz $F$ satisfies
$\Pr[|F-\E_\mu[F]|>C\sqrt P p]\le2e^{-p}$ for $p\ge1$.
\item[(c)] If $m_F$ is any median of a $1$-Lipschitz $F$, then
$|\E_\mu[F]-m_F|^2\le2P$.
\end{itemize}
\end{lemma}
\begin{proof}
\textbf{Proof of Part (a).}
For every unit $\theta$, the original directional assumption gives
\[
 \Pr[|\langle\theta,X\rangle|>t]\le2\exp(-(t/a)^\alpha).
\]
For $t\ge a$ this is at most $2e^{-t/a}$ throughout $1\le\alpha\le2$.
Integrating $2t\Pr[|\langle\theta,X\rangle|>t]$ on $(0,a)$ and $(a,\infty)$
gives $\E[\langle\theta,X\rangle^2]\le(1+8/e)a^2$. Thus
$\|\operatorname{Cov}(\mu)\|_{\rm op}\le4a^2$.
On the affine support, the covariance matrix $\Sigma$ is positive
definite. Lemma~\ref{lem:kls_poincare} states that every isotropic
log-concave law has Poincare coefficient at most a universal $C_{\rm K}$,
including nonsmooth laws.
Apply this theorem to $\Sigma^{-1/2}X$ and the test
$y\mapsto g(\Sigma^{1/2}y)$.
We obtain
\[
 \Var_\mu[g]\le
 C_{\rm K}\|\Sigma\|_{\rm op}\E_\mu[|\nabla g|^2],
\]
where the inequality follows from the chain rule and the operator norm bound.
Take $P:=C_{\rm K}\|\Sigma\|_{\rm op}>0$.
Applying Poincare to each coordinate gives $S\le dP$.

\textbf{Proof of Part (b).}
Let $m$ be a median of $g$ and put $h:=(g-m)_+$.
For bounded $h$, its support has measure at most $1/2$, and
\[
 \tfrac12\E[h^v]\le\Var[h^{v/2}]
 \le\tfrac{Pv^2}{4}\E[h^{v-2}|\nabla h|^2]
 \le\tfrac{Pv^2}{4}(\E[h^v])^{(v-2)/v}
                    (\E[|\nabla h|^v])^{2/v}.
\]
The first step follows from Cauchy--Schwarz on the support of $h$,
the second from Poincare and the chain rule, and the third from Holder.
Division gives
$\|h\|_v\le v\sqrt{P/2} \||\nabla h|\|_v$.
Apply the same reasoning to $(m-g)_+$ and add the $v$th powers;
their gradients have disjoint supports.
Truncating each positive part first and then using monotone convergence
proves the bound without a prior moment assumption on $g$.
Changing the center from $m$ to $\E[g]$ costs at most a factor two,
which gives the asserted estimate.
For a $1$-Lipschitz $F$, Markov's inequality with
$v:=\max\{2,p\}$ and threshold $e\sqrt2 v\sqrt P$ gives the tail bound
after enlarging an absolute constant.

\textbf{Proof of Part (c).}
If $\E[F]\ge m_F$, the event $\{F\le m_F\}$ has probability at least
one half, so $\Var[F]\ge(\E[F]-m_F)^2/2$.
The opposite median event treats the other case.
Part (a) and $|\nabla F|\le1$ finish the proof.
\end{proof}

\subsection{Langevin reweighting and concentration}

\begin{lemma}[Finite soft convexification]\label{lem:finite_soft_convexification}
Let $\mu$ be a probability law on $\R^d$. For $1\le i\le N$, let
$\phi_i:\R^d\to[0,\infty)$ be finite, continuous, and convex. Suppose $0\le w\le1$, $m:=\E_\mu[w]>0$, and
$\E_\mu[w\phi_i]\le2m$ for every $i$.
There are nonnegative finite numbers $\lambda_1,\ldots,\lambda_N$ such that,
with $\Phi:=\sum_i\lambda_i\phi_i$, $Z:=\E_\mu[e^{-\Phi}]$, and
$\d\nu:=Z^{-1}e^{-\Phi}\d\mu$, the following statements hold.
\begin{itemize}
\item[(a)] $Z\ge m^2$ and $\sum_i\lambda_i\le-\frac12\log m$.
\item[(b)] $\E_\nu[\phi_i]\le4$ for every $i$.
\item[(c)] $\|\nu-\mu\|_{\rm TV}\le1-m^2\le2(1-m)$.
\item[(d)] The density relative to $\mu$ is strictly positive everywhere.
If $\mu$ is log-concave, so is $\nu$, with the same support.
\end{itemize}
\end{lemma}
\begin{proof}
\textbf{Proof of Part (a).}
For $\lambda\in[0,\infty)^N$, define
$Z(\lambda):=\E_\mu[\exp(-\sum_i\lambda_i\phi_i)]$ and
$J(\lambda):=\log Z(\lambda)+4\sum_i\lambda_i$.
The costs are finite, so $0<Z(\lambda)\le1$. Dominated convergence gives
continuity. Holder's inequality gives convexity of $\log Z$ and hence of $J$.
Writing $\sigma:=w\mu/m$, we have
\[
 Z(\lambda)\ge m\E_\sigma[e^{-\sum_i\lambda_i\phi_i}]
 \ge m e^{-\sum_i\lambda_i\E_\sigma[\phi_i]}
 \ge m e^{-2\sum_i\lambda_i}.
\]
The first step uses $w\le1$, the second is Jensen's inequality, and the
third uses the feasible moment bounds.
Thus $J(\lambda)\ge\log m+2\sum_i\lambda_i$, so $J$ is coercive on
the closed nonnegative orthant and attains a minimum $\lambda^*$.
Since $J(\lambda^*)\le J(0)=0$, the sum bound follows.
The same lower bound on $Z$ then gives
$\log Z(\lambda^*)\ge\log m-2\sum_i\lambda_i^*\ge2\log m$.

\textbf{Proof of Part (b).}
Fix $i$. Minimality in the positive coordinate direction gives
\[
 0\le\lim_{t\downarrow0}
 \frac{J(\lambda^*+te_i)-J(\lambda^*)}{t}
 =4-\E_\nu[\phi_i].
\]
For completeness, the derivative is valid in the extended sense even
before integrability is known: the quotient for the normalizer involves
$\E_\nu[(1-e^{-t\phi_i})/t]$, which increases to
$\E_\nu[\phi_i]$ as $t\downarrow0$. The normalizer ratio tends to one.
An infinite expectation would give derivative $-\infty$, contradicting
minimality. This proves the finite bound.

\textbf{Proof of Parts (c) and (d).}
Put $v:=e^{-\Phi}$; then $0<v\le1$ and $Z\le1$.
The overlap formula gives
$\|\nu-\mu\|_{\rm TV}
=1-\E_\mu[\min\{1,v/Z\}]\le1-Z\le1-m^2$.
Here the first inequality uses $\min\{1,v/Z\}\ge v$.
Since $\Phi$ is finite and convex, $e^{-\Phi}$ is strictly positive
and log-concave. This proves Part (d).
\end{proof}

\begin{lemma}[Directional consequence]\label{lem:directional_subgaussian_reweighting}
Let $\mu$ be log-concave on $\R^d$. Suppose a common weight $0\le w\le1$
has mass $m>0$ and satisfies
$\E_\mu[w\exp(\langle\theta,X\rangle^2/b^2)]\le2m$
for every unit $\theta$. There is a log-concave probability measure
$\nu=Z^{-1}e^{-\Phi}\mu$, with $\Phi$ finite and convex, such that
\[
 \|\nu-\mu\|_{\rm TV}\le2(1-m),
 \qquad a_2(\nu)\le4\sqrt2 b.
\]
Consequently, the subgaussian theorem gives a log-Sobolev constant of at most $Cb^2$
for $\nu$. The constants are independent of $d$.
\end{lemma}
\begin{proof}
Choose a finite Euclidean $1/2$-net $\Theta$ of the unit sphere and
adjoin an orthonormal basis. Apply Lemma~\ref{lem:finite_soft_convexification}
to $\phi_\theta(x):=\exp(\langle\theta,x\rangle^2/b^2)$ for
$\theta\in\Theta$. These are finite continuous convex functions.
Under the resulting law,
$\E_\nu[\exp(\langle\theta,X\rangle^2/(2b^2))]\le2$ by
Cauchy--Schwarz, so
$\|\langle\theta,X\rangle\|_{\psi_2(\nu)}\le\sqrt2 b$ on $\Theta$.

The Luxemburg functional for $\exp(t^2)-1$ is a norm.
The basis bounds first show that
$M:=\sup_{|v|=1}\|\langle v,X\rangle\|_{\psi_2(\nu)}<\infty$,
since $M\le\sqrt{2d}b$.
For any unit $v$, choose $\theta\in\Theta$ with $|v-\theta|\le1/2$.
The triangle inequality and homogeneity give
$\|\langle v,X\rangle\|_{\psi_2(\nu)}
\le\sqrt2 b+M/2$.
Taking a supremum yields $M\le2\sqrt2 b$.
Jensen's inequality bounds the norm of the constant
$\E_\nu[\langle v,X\rangle]$ by the uncentered norm.
Centering therefore costs at most another factor two.
The total-variation and support assertions come from Lemma~\ref{lem:finite_soft_convexification}.
The stated LSI input applies after translating to the barycenter.
\end{proof}

\begin{lemma}[Transfer from a close subgaussian reweighting]\label{lem:subgaussian_reweighting_transfer}
Suppose $\|\nu-\mu\|_{\rm TV}\le e^{-p}/16$ with $p\ge1$ and
$\operatorname{Ent}_\nu(g^2)\le C_{\rm SG}b^2\E_\nu[|\nabla g|^2]$.
Then every $1$-Lipschitz function $F$, with any $\mu$-median $m$, satisfies
$\Pr_\mu[|F-m|>C b\sqrt p]\le2e^{-p}$,
where $C$ depends only on $C_{\rm SG}$.
If $\mu$ has Poincare coefficient $P\le C_0a^2$ and $b\ge a$, the same
statement holds with $\E_\mu[F]$ instead of $m$, after changing $C$.
\end{lemma}
\begin{proof}
Herbst's argument gives
$\Pr_\nu[F-\E_\nu[F]>s]\le\exp(-s^2/(C_{\rm SG}b^2))$ and the
same bound for the lower tail; enlargement of $C_{\rm SG}$ absorbs
any convention-dependent absolute factor.
Both $\Pr_\nu[F\le m]$ and $\Pr_\nu[F\ge m]$ are at least
$1/2-e^{-p}/16\ge7/16$.
If $\E_\nu[F]>m$, apply the lower-tail bound at
$s:=\E_\nu[F]-m$ to obtain
$\E_\nu[F]-m\le b\sqrt{C_{\rm SG}\log(16/7)}$.
The upper-tail argument gives the reverse bound when the mean is
below the median. Consequently $|\E_\nu[F]-m|\le Cb$.
Gaussian concentration at distance $Cb+b\sqrt{C_{\rm SG}(p+\log8)}$
then has two-sided probability at most $e^{-p}/4$ under $\nu$.
Total variation adds at most $e^{-p}/16$, proving the claimed weaker
bound under $\mu$.

Finally $|\E_\mu[F]-m|^2\le2\Var_\mu[F]\le2P$.
The first inequality uses the median event on the opposite side of the
mean, of probability at least one half; the second uses Poincare and
$|\nabla F|\le1$. Since $b\sqrt p\ge a$, this change of center is
absorbed into the threshold.
\end{proof}

\begin{lemma}[Source Langevin decomposition]\label{lem:source_langevin_decomposition}
Let $\mu$ be centered and log-concave, with Poincare coefficient $P>0$
and $S:=\E_\mu[|X|^2]$. For each fixed $T>0$, we can choose a coupling
$(Y,X)$ with both marginals $\mu$ and a deterministic $1$-Lipschitz
map $u:\R^d\to\R^d$ with the following properties.
\begin{itemize}
\item[(a)] $\E_\mu[u]=0$ and $\E_\mu[|u|^2]\le S e^{-2T/P}$.
\item[(b)] For $M:=X-u(Y)$,
$\E[\exp(\lambda\langle\theta,M\rangle)]
\le\exp(T\lambda^2|\theta|^2)$ for every $\theta\in\R^d$ and
$\lambda\in\R$.
\end{itemize}
No independence between $M$ and $u(Y)$ is asserted.
\end{lemma}
\begin{proof}
First suppose $\d\mu=e^{-V}\d x$ with $V$ smooth and
$0\preceq D^2V\preceq KI$.
Run the stationary diffusion
$\d Z_t=\sqrt2 \d B_t-\nabla V(Z_t)\d t$ with $Z_0\sim\mu$, independently
of the Brownian motion, and write $\mathsf P_t$ for its semigroup.
Let $u_t:=\mathsf P_t\operatorname{id}$.
For its derivative flow $J_t$,
$\d|J_tv|^2/\d t=-2\langle J_tv,D^2V(Z_t)J_tv\rangle\le0$.
Thus $\|Du_t\|_{\rm op}\le1$.

\textbf{Proof of Part (a) for the smooth source.}
Stationarity gives $\E_\mu[u_t]=0$, and
\[
 \frac{\d}{\d t}\E_\mu[|u_t|^2]
 =-2\E_\mu[\|Du_t\|_{\rm HS}^2]
 \le-\frac2P\E_\mu[|u_t|^2].
\]
The equality is the semigroup energy identity, applied to each coordinate;
the inequality is Poincare. The coordinate functions have finite
$L^2$ norm and finite Dirichlet energy, so approximation in the
Dirichlet form justifies the identity for these unbounded functions.
Integration yields Part (a).

\textbf{Proof of Part (b) for the smooth source.}
Set $Y:=Z_0$, $X:=Z_T$, and $u:=u_T$.
The vector martingale
$\mathcal M_t:=u_{T-t}(Z_t)-u_T(Z_0)$ starts at zero and satisfies
$\d\mathcal M_t=\sqrt2 Du_{T-t}(Z_t)\d B_t$.
For every fixed $\theta$, its scalar quadratic variation satisfies
\[
 [\langle\theta,\mathcal M\rangle]_T
 =2\int_0^T|Du_{T-t}(Z_t)^{\top}\theta|^2\d t
 \le2T|\theta|^2.
\]
The equality follows from Ito's formula and the martingale integral;
the inequality uses the derivative contraction.
The exponential-martingale bound gives Part (b).
Bounded integrands make the exponential martingales true martingales.

\textbf{Passage to a general source.}
Set $\mu_\epsilon:=\mu*N(0,\epsilon I)$.
Its potential $V_\epsilon$ is smooth and satisfies
$0\preceq D^2V_\epsilon\preceq\epsilon^{-1}I$.
The lower bound follows from log-concavity of convolution, and the
upper bound follows by differentiating the Gaussian convolution:
$D^2V_\epsilon(y)=\epsilon^{-1}I-\epsilon^{-2}
\operatorname{Cov}(X\mid X+\sqrt\epsilon G=y)$.
Conditional variance, source Poincare, Gaussian Poincare, and Jensen give
Poincare coefficient at most $P+\epsilon$ for $\mu_\epsilon$.
Its covariance satisfies $\tr[\operatorname{Cov}(\mu_\epsilon)]=S+d\epsilon$.

Apply the smooth argument at the same fixed $T$.
The resulting maps $u_\epsilon$ are $1$-Lipschitz and
$|u_\epsilon(0)|\le\E_{\mu_\epsilon}[|X|]$, by centering.
Ascoli's theorem therefore yields a subsequence converging locally
uniformly to a $1$-Lipschitz map $u$.
The endpoint couplings are tight; a further subsequence converges weakly
to a coupling with both marginals $\mu$.
On the separate canonical coupling $X_\epsilon:=X+\sqrt\epsilon G$,
$u_\epsilon(X_\epsilon)\to u(X)$ almost surely, and these norms are
dominated by $C+|X|+|G|$ for $\epsilon\le1$.
Dominated convergence in $L^2$ passes centering and the second-moment
bound to the limit, giving Part (a).

For each fixed $\lambda,\theta$ and finite $R$, the functions
$\min\{R,\exp(\lambda\langle\theta,x-u_\epsilon(y)\rangle)\}$
converge locally uniformly.
Tightness and weak convergence then imply convergence of the integrals.
Letting $R$ increase proves Part (b) by monotone convergence.
The subsequence was fixed before choosing $\lambda,\theta$.
No tail parameter of the smoothed sources is used.
\end{proof}

\begin{lemma}[A common feasible weight from the coupling]\label{lem:common_weight_from_coupling}
Let $1<\alpha\le2$, $a:=a_\alpha(\mu)\in(0,\infty)$, and take the
coupling of Lemma~\ref{lem:source_langevin_decomposition}. For $H>0$, let
$A:=\{|u(Y)|\le H\}$ and suppose $m:=\Pr[A]\ge1/2$.
Define $w(x):=\Pr[A\mid X=x]$.
If
$b^2\ge a^2+256T+32a^\alpha(2H)^{2-\alpha}$,
then $\E_\mu[w]=m$ and
$\E_\mu[w\exp(\langle\theta,X\rangle^2/b^2)]\le2m$
for every unit $\theta$.
\end{lemma}
\begin{proof}
Fix a unit $\theta$ and write $z:=\langle\theta,X\rangle$.
On $|z|\le2H$, the chosen scale gives
$z^2/b^2\le |z|^\alpha/(32a^\alpha)$.
Consequently,
\[
 \E[\mathds{1}[|z|\le2H](e^{z^2/b^2}-1)]
 \le \E[e^{|z|^\alpha/(32a^\alpha)}]-1
 \le2^{1/32}-1<1/32.
\]
The first step uses the pointwise comparison; the second uses Jensen
for the concave power $t^{1/32}$ and the original tail definition.

On $A\cap\{|z|>2H\}$ we have
$|\langle\theta,M\rangle|\ge |z|-H>|z|/2$.
For a scalar random variable $W$ with
$\E[e^{\lambda W}]\le e^{T\lambda^2}$, integration against an independent
standard Gaussian and Tonelli's theorem give
$\E[e^{cW^2}]\le(1-4Tc)^{-1/2}$ when $4Tc<1$.
Indeed $e^{cW^2}=\E_G[e^{\sqrt{2c}GW}]$, and the remaining
Gaussian integral is explicit.
With $W:=\langle\theta,M\rangle$ and $c:=4/b^2$, this shows
\[
 \E[\mathds{1}[A,\ |z|>2H](e^{z^2/b^2}-1)]
 \le \E[e^{4\langle\theta,M\rangle^2/b^2}]-1
 \le(1-1/16)^{-1/2}-1<1/16.
\]
The first step uses the preceding pointwise estimate and drops the
indicator from a nonnegative quantity; the second uses $b^2\ge256T$.

Since $\E_\mu[w(e^{z^2/b^2}-1)]
=\E[\mathds{1}[A](e^{z^2/b^2}-1)]$, the two estimates bound the excess
by $3/32\le m$.
Adding the mass $m$ proves the claim.
The argument does not require an exponential-moment estimate
conditional on $A$.
\end{proof}

\begin{lemma}[Concentration at a fixed Langevin time]
\label{lem:fixed_time_langevin_concentration}
Let $1<\alpha\le2$ and let $\mu$ be centered and log-concave, with $a:=a_\alpha(\mu)\in(0,\infty)$ and $S:=\E_\mu[|X|^2]$. Suppose $P>0$ is a valid Poincar\'e coefficient and $P\le C_0a^2$. For $T\ge0$, put $M_T:=\sqrt S e^{-T/P}$ and $V_T:=a^2+T+a^\alpha M_T^{2-\alpha}$. There is a constant $C$ depending only on $C_0$ such that every Euclidean $1$-Lipschitz function $F$ satisfies
\begin{equation}\label{eqn:fixed_time_langevin_concentration}
 \Pr[|F-\E_\mu[F]|>
 C\min\{\sqrt P p,\sqrt{V_Tp}+ap^{1/\alpha}\}]
 \le2e^{-p},\qquad p\ge1.
\end{equation}
\end{lemma}
\begin{proof}
For $T>0$, use Lemma~\ref{lem:source_langevin_decomposition}, and write
$F_0:=|u|$. Thus $F_0$ is $1$-Lipschitz and $\E[F_0]\le M_T$.
At $T=0$ use the trivial coupling $X=Y$, $u(x):=x$, and $M:=0$;
the same conclusions and the common-weight lemma remain valid.
In the latter lemma its large-projection event is then empty. For all $1<\alpha\le2$ the small-projection bound follows from $|z|^2\le (2H)^{2-\alpha}|z|^\alpha$ for $|z|\le2H$ and $H>0$. Thus the same feasible weight and the same transfer lemma apply when $\alpha=2$.

Put $\beta:=(2-\alpha)/2$. For $1/\alpha\le\gamma\le1$, put
$h_\gamma(p):=\sqrt{V_Tp}+ap^\gamma$.
Lemma~\ref{lem:poincare_normalization}(b) and $P\le C_0a^2$ initialize
\begin{equation}\label{eqn:langevin_tail_induction}
 \Pr[F_0>M_T+K h_1(p)]\le2e^{-p},\qquad p\ge1,
\end{equation}
with $K$ depending only on $C_0$.
Suppose the same assertion holds with $h_\gamma$ and $K\ge1$.
Fix $p\ge1$, set $s:=p+\log64$, and take
$H:=M_T+K h_\gamma(s)$.
The event $\{|u|\le H\}$ has missing mass at most $e^{-p}/32$.
Lemmas~\ref{lem:common_weight_from_coupling}, \ref{lem:directional_subgaussian_reweighting}, and
\ref{lem:subgaussian_reweighting_transfer}, with
\[
 b^2:=a^2+256T+32a^\alpha(2H)^{2-\alpha},
\]
give for every $1$-Lipschitz $F$ a two-sided tail of at most
$2e^{-p}$ at threshold $Cb\sqrt p$ about its source mean.
Here $b\ge a$ permits that change of center.
All scales are positive. Since $0\le\beta\le1/2$, the bound $(x+y)^\beta\le x^\beta+y^\beta$ for $x,y>0$ gives
\[
 b\sqrt p\le C(\sqrt{V_Tp}
       +K^\beta a^{\alpha/2}\sqrt p h_\gamma(p)^\beta).
\]
Here $s/p\le1+\log64$ and $1/2\le\gamma\le1$, so
$h_\gamma(s)\le(1+\log64)h_\gamma(p)$ uniformly in $\alpha$.
For $\gamma':=1/2+\beta\gamma$, the identities
$\alpha/2=1-\beta$ and $\gamma'\ge1/\alpha$ yield
\[
 a^{\alpha/2}\sqrt p h_\gamma(p)^\beta \le (\sqrt{V_Tp})^\beta (ap^{1/\alpha})^{1-\beta}+ap^{\gamma'} \le\beta\sqrt{V_Tp}+(1-\beta)ap^{1/\alpha} +ap^{\gamma'} \le2h_{\gamma'}(p).
\]
Apply the resulting estimate to $F=F_0$ and use
$\E[F_0]\le M_T$. This proves the next induction step with
$K':=C(1+K^\beta)$ and the same additive $M_T$.
All constants in this step depend only on $C_0$. Choose $K_*\ge1$
to dominate the initial constant and $4\max\{C,1\}^2$.
Then $C(1+K_*^\beta)\le2C\sqrt{K_*}\le K_*$ for $0\le\beta\le1/2$. The exponent satisfies
\[
 \gamma'-1/\alpha=\beta(\gamma-1/\alpha).
\]
Starting at $\gamma_0:=1$, the gap after $j\ge1$ steps is $\beta^j(1-1/\alpha)$, with $K_*$ fixed. At $\alpha=2$ this gap vanishes in the first step. In the whole range the thresholds decrease to $h_{1/\alpha}$, and continuity from below of the strict-tail events yields the bound at that exponent. One further application of the common-weight
argument proves the second branch of
Eq.~\eqref{eqn:fixed_time_langevin_concentration} for arbitrary $F$.
The first branch follows from Poincare concentration. For each $p$
use the smaller of these two deterministic thresholds.
\end{proof}

\begin{lemma}[An optimized concentration scale]
\label{lem:optimized_dimension_factor}
For $1\le\alpha\le2$ and $n\ge1$, put
\[
 \widehat L_{\alpha,n}
 :=\inf_{s\ge0}(s+n^{(2-\alpha)/2}e^{-(2-\alpha)s}).
\]
Let $\mu$ be centered and log-concave on $\mathbb R^n$, with finite
$a:=a_\alpha(\mu)$. There is a universal $C$ such that every Euclidean
$1$-Lipschitz function $F$ and $p\ge1$ satisfy
\[
 \Pr[|F-\E_\mu[F]|>Ca\min\{p,
       \sqrt{\widehat L_{\alpha,n}p}+p^{1/\alpha}\}]
 \le2e^{-p}.
\]
Consequently,
\[
 L_\alpha(\mu)\le Ca\widehat L_{\alpha,n}^{(\alpha-1)/\alpha}.
\]
Writing $\epsilon:=2-\alpha$, the factor has the explicit form
\[
 \widehat L_{\alpha,n}=n^{\epsilon/2}\quad (\epsilon n^{\epsilon/2}\le1),\qquad \widehat L_{\alpha,n}=\frac{1+\log(\epsilon n^{\epsilon/2})}{\epsilon}\quad (\epsilon n^{\epsilon/2}>1).
\]
In particular,
$1\le\widehat L_{\alpha,n}\le
\min\{\log(en),n^{(2-\alpha)/2}\}$ and $\widehat L_{2,n}=1$.
\end{lemma}
\begin{proof}
The point-mass case is immediate. Otherwise Lemma~\ref{lem:poincare_normalization}
allows a universal $C_0\ge1$ such that $P_0:=C_0a^2$ is a valid
Poincare coefficient and $S:=\E_\mu[|X|^2]\le nP_0$, uniformly for
$1\le\alpha\le2$. Let $s_*$ minimize the displayed expression and
take $T:=P_0s_*$. For $1<\alpha\le2$ put $\beta:=(2-\alpha)/2$.
Since $a^\alpha P_0^\beta\le P_0$, the quantity in
Lemma~\ref{lem:fixed_time_langevin_concentration} satisfies
\[
 V_T=a^2+T+a^\alpha S^\beta e^{-2\beta T/P_0}
 \le a^2+P_0(s_*+n^\beta e^{-2\beta s_*})
 \le2P_0\widehat L_{\alpha,n}.
\]
The constant in Eq.~\eqref{eqn:fixed_time_langevin_concentration} is uniform
in $\alpha$, giving the asserted profile. At $\alpha=1$ its minimum
is $p$, so Lemma~\ref{lem:poincare_normalization}(b) gives the same conclusion.

For $L:=\widehat L_{\alpha,n}$ one has $L\ge1$, since $s+n^{(2-\alpha)/2}e^{-(2-\alpha)s}\ge s+1-(2-\alpha)s\ge1$. For $p\le L$ use $p\le L^{1-1/\alpha}p^{1/\alpha}$, and for $p\ge L$ use $\sqrt{Lp}\le L^{1-1/\alpha}p^{1/\alpha}$. Integration of the resulting tail gives the asserted Orlicz norm with a universal constant. For $\epsilon>0$ the minimizing $s$ is $\max\{0,\epsilon^{-1}\log(\epsilon n^{\epsilon/2})\}$ by differentiation, and for $\epsilon=0$ it is zero. Substitution gives the explicit formula. Taking $s=0$ and $s=(\log n)/2$ gives the two upper bounds.
\end{proof}

\begin{lemma}[The isoperimetric profile from the concentration bound]\label{lem:concentration_to_isoperimetric_profile}
Let $1<\alpha<2$ and let $\mu$ be centered and log-concave on its affine hull of dimension $n\ge1$, with $0<a:=a_\alpha(\mu)<\infty$. Put $L:=\log(en)$ and $h(p):=\min\{p,\sqrt{Lp}+p^{1/\alpha}\}$. For $0<s<1$ and $b:=\min\{s,1-s\}$,
\begin{equation}\label{eqn:isoperimetric_profile_lower_bound}
 a\mathcal I_\mu(s)\ge c_\alpha\frac{b\log(1/b)}{h(\log(1/b))}.
\end{equation}
\end{lemma}
\begin{proof}
By dilation assume $a=1$. Lemma~\ref{lem:optimized_dimension_factor} and $\widehat L_{\alpha,n}\le L$ give a deviation at most $C_\alpha h(p)$ with exceptional probability $2e^{-p}$. For a set $E$ of mass at least one half, $D(x):=\operatorname{dist}(x,E)$
is $1$-Lipschitz and has median zero. At $p=2$ the tail bound has
exceptional mass $2e^{-2}<1/2$, so $\E[D]\le C_{\alpha}h(2)$.
Applying it again at $p+\log 2$ bounds the distance with exceptional
mass $e^{-p}$ by $C_{\alpha}h(p)$ for all $p\ge\log 2$.
Here $h$ is given by the same formula down to $\log 2$, and fixed shifts
of its argument change it by at most a fixed factor on that range.
In affine dimension at least two, apply Lemma~\ref{lem:milman_concentration_isoperimetry} with
$R(p):=C_{\alpha}h(p)$ to obtain Eq.~\eqref{eqn:isoperimetric_profile_lower_bound}.
Here $h(\log 4)\le\log 4$, so the constant term in the minimum is bounded below by a positive constant depending only on $\alpha$. Since $h(p)\ge c\sqrt p$ for $p\ge\log 2$, the other term is at most $C_{\alpha}b\sqrt{\log(1/b)}$, which is uniformly bounded.
The same profile, up to a fixed constant, holds in affine dimension
one by adjoining an independent uniform coordinate on $[-1,1]$
and applying the resulting isoperimetric bound to cylinder sets. Its
oscillation is bounded by two and its Poincare coefficient is bounded.
Dilation restores $a$.
\end{proof}

\subsection{Minimizing sets and entropy at a fixed depth}

\begin{lemma}[Reverse heat contraction]\label{lem:reverse_heat_contraction}
Let $\mu$ be log-concave on its Euclidean affine hull and let $\mu_t:=\mu*\gamma_t$, where $\gamma_t$ is centered Gaussian with covariance $tI$ on that hull. For every $t>0$ there is a $1$-Lipschitz map carrying $\mu_t$ to $\mu$. In particular $\mathcal I_{\mu_t}(s)\le\mathcal I_\mu(s)$ for $0<s<1$.
\end{lemma}
\begin{proof}
Fix $0<\epsilon<\tau$. The flow with velocity $-\nabla\log\mu_t/2$ transports $\mu_\epsilon$ to $\mu_\tau$ and expands distances by log-concavity. On $[\epsilon,\tau]$ its velocity is globally Lipschitz since $0\preceq-D^2\log\mu_t\preceq I/t$. The inverse maps are contractions and have bounded values at the origin by the first moments of the two laws. A locally uniform subsequential limit as $\epsilon\downarrow0$ sends $\mu_\tau$ to $\mu$, giving the profile comparison by pulling back perimeter approximations.
\end{proof}

\begin{lemma}[A distance coordinate at a minimizing set]
\label{lem:minimizer_distance_coordinate}
Let $\mu$ be log-concave on its affine hull of positive dimension, let $p>\log 2$, put $q:=e^{-p}$, and write $h(s):=e^s\mathcal I_\mu(e^{-s})$ and $H:=h(p)$. There is a closed minimizing set $E$ of mass $q$ such that, with $d_E$ denoting distance to $E$,
\[
 B(r):=\Pr_\mu[d_E\le r],\qquad Z(x):=\log(B(d_E(x))/q)
\]
satisfy $\operatorname{Lip}(Z)\le H$. The law of $Z$ is $q\delta_0+q e^z\mathds{1}[0<z<p]\d z$. At almost every positive radius with $B(r)<1/2$,
\[
 h(-\log B(r))\le B'(r)/B(r)\le H.
\]
For a smooth positive log-concave source with bounded potential Hessian, one may take $E$ to be the support of $\mu$ restricted to any minimizing set of mass $q$.
\end{lemma}
\begin{proof}
First suppose that $\mu$ has a smooth positive density $e^{-V}$ with bounded potential Hessian. In affine dimension $d\ge2$, take $E$, $S$ and $\nu$ as in Lemma~\ref{lem:milman_minimizing_boundary}. For $x\in S$ and $r$ before the outward cut distance, the weighted normal Jacobian is
\[
 J_x(r):=e^{-V(x+r\nu(x))}\prod_{i=1}^{d-1}(1+r\kappa_i(x)).
\]
Its logarithm is concave and, by Lemma~\ref{lem:milman_minimizing_boundary}(b), its derivative at zero is $H_\mu(E)\le H$. Thus $e^{-Hr}J_x(r)$ is nonincreasing, also when $J_x$ is extended by zero at and beyond the cut distance. By Lemma~\ref{lem:milman_minimizing_boundary}(a), the outward normals from $S$ cover the exterior of $E$. Changing variables along these normals off the cut locus gives, for almost every $r>0$,
\[
 B'(r)=e^{Hr}j(r),\qquad j(r):=\int_S e^{-Hr}J_x(r)\d\mathcal H^{d-1}(x).
\]
In particular, $j$ is nonincreasing and $j(0)=\mathcal I_\mu(q)=Hq$.

In dimension one, a minimizing half-line exists. The closed representative of any minimizer has locally finitely many boundary points. Moving two endpoints while preserving mass shows that the ratios of the perimeter and mass derivatives, $-V'(x)\nu(x)$, have a common value $b$. If $b>0$, convexity gives $e^{-V(x-r\nu(x))}\le e^{-V(x)-br}$ for $r\ge0$. Integrating along the inward rays gives $q\le\mathcal I_\mu(q)/b$. Hence $b\le H$ in all cases, and the same formula for $B'$ holds with counting measure and the empty product.

Integrating the formula for $B'$ and using monotonicity of $j$ gives $HB(r)\ge Hq+j(r)(e^{Hr}-1)\ge B'(r)$ for almost every $r>0$. The distance has gradient of norm one almost everywhere outside $E$, so coarea gives $B'(r)\ge\mathcal I_\mu(B(r))$ for almost every $r>0$ with $B(r)<1$. The distribution of the distance is continuous on positive radii. The probability integral transform now gives $\Pr[Z\le b]=q e^b$ for $0\le b<p$.

For the general case set $\mu_i:=\mu*\gamma_{1/i}$ on the affine hull. Its hazard at $p$ is at most $H$ by Lemma~\ref{lem:reverse_heat_contraction}. Choose closed minimizing sets $E_i$ at mass $q$. The sets meet a common compact ball by tightness. A subsequence of their distance functions converges locally uniformly to $d_E$ for a nonempty closed $E$. Indeed limits of bounded sequences of closest points lie in the zero set of the limit, and the limit is $1$-Lipschitz. Since $\mu_i\to\mu$ in total variation, the positive-radius distribution functions converge at every continuity point. The smooth inequalities give $B(s)\le e^{H(s-r)}B(r)$ there for $s>r>0$, and $q\le B(r)\le qe^{Hr}$. Distance to a closed set has no positive atoms under an absolutely continuous law on its affine hull, by coarea. Sending $r$ to zero therefore gives $\Pr_\mu[E]=q$ and the same comparison at every pair of radii. In particular the outer Minkowski content of $E$ is at most $Hq$, so $E$ minimizes relative perimeter. Coarea and the same probability transform finish the proof.
\end{proof}

\begin{lemma}[Tensor amplification of a prescribed depth]
\label{lem:cubic_tensor_depth_amplification}
Let $\mu$ be centered and log-concave on its affine hull, with positive
affine dimension and $a:=a_{3/2}(\mu)<\infty$. Put
$K_\mu(p):=p/h_\mu(p)^3$ for $p\ge\log 2$. For each integer $m\ge1$
let $\pi:=\mu^{\otimes m}$ and put $q:=p$ if $m=1$ and $q:=mp/2$
if $m\ge2$. Then $a_{3/2}(\pi)\le Ca$ and
\[
 h_\pi(q)\le 24\sqrt m\,h_\mu(p),\qquad
 K_\mu(p)\le 2\cdot24^3\sqrt m\,K_\pi(q).
\]
For all sufficiently large $p$ and all $m\ge2$, the hazard bound improves to
\[
 h_\pi(mp/2)\le h_\mu(p)\sqrt{m/2}(1+C/\sqrt p+C/m).
\]
\end{lemma}
\begin{proof}
Suppose $p>\log 2$ and $m\ge2$. Put $H:=h_\mu(p)$ and $q:=mp/2$. Let $Z$ be the $H$-Lipschitz coordinate of Lemma~\ref{lem:minimizer_distance_coordinate}, whose law has mass $e^{-p}$ at zero and density $e^{-p}e^z$ on $(0,p)$. For $m/2<j\le m$ an integer, let $F_j$ be the distribution function of the sum of $j$ independent copies of $Z$. Its only atom has mass $e^{-jp}<e^{-q}$, so there is $z>0$ with $F_j(z)=e^{-q}$.

For $s>0$ and $0<\lambda<1$, dilate each positive coordinate of the sublevel set of the sum by $\lambda$. On a stratum with $i$ positive coordinates the Jacobian is $\lambda^i$, and the density ratio is at least $e^{-(1-\lambda)s}$. Given that the sum is at most $s$, each coordinate is positive with probability at most $1-e^{-p}$ because conditioning on the other coordinates only truncates its law from above. Thus the conditional mean number of positive coordinates is at most $j(1-e^{-p})$. Jensen's inequality gives
\[
 F_j(\lambda s)\ge e^{-(1-\lambda)s}\lambda^{j(1-e^{-p})} F_j(s).
\]
Taking $s\downarrow z$ with $\lambda=z/s$ bounds the upper right derivative at $z$ by $(1+j(1-e^{-p})/z)F_j(z)$. The sum is $H\sqrt j$-Lipschitz on the product. Applying Lipschitz cutoffs on $[z,z+\epsilon]$ and sending $\epsilon$ to zero therefore gives
\[
 h_\pi(q)\le H\sqrt j(1+j(1-e^{-p})/z).
\]
For $j=m$, take $b:=(1-e^{-p})/23$. The explicit law gives $\E[e^{-6Z}]\le(6/5)e^{-p}$, so $F_m(mb)\le\exp(m(6b+\log(6/5)-p))<e^{-q}$. Indeed $6(1-e^{-p})/23+\log(6/5)<p/2$ at $p=\log 2$ and its derivative is smaller than $1/2$ thereafter. Thus $z\ge mb$ and the hazard bound is $24H\sqrt m$. Cubing and using $q=mp/2$ gives the stated profile comparison. Continuity gives $p=\log 2$, and for $m=1$ the source and product coincide.

For sufficiently large $p$, take $j:=\lceil(1+p^{-1/2})m/2\rceil$ and $c:=\sqrt p/4$. Since $\E[e^{-(1+1/c)Z}]\le e^{-p}(1+c)$ and $p-q/j\ge\sqrt p/(1+p^{-1/2})$, we have $F_j(jc)\le\exp(j(-p+c+1+\log(1+c)))<e^{-q}$. Hence $z\ge jc$ and the same hazard estimate yields $H\sqrt{m/2}(1+C/\sqrt p+C/m)$.

For a unit direction of one copy, centering and the $\psi_{3/2}$
bound give a log moment generating function at most
$C((a z)^2+|az|^3)$. Indeed, Taylor's formula and the exponential
moment in the definition give the quadratic bound for $|az|\le1$,
and Young's inequality gives the cubic bound for $|az|>1$. For a unit
direction of the product the squared block lengths sum to one and
their cubes sum to at most one. Independence gives the same log
moment bound. Chernoff's inequality and integration of the resulting
tail give $a_{3/2}(\pi)\le Ca$, uniformly in $m$.
\end{proof}

\subsection{Separating the gradient integrals}

\begin{lemma}[Separate gradient costs above and below a level]\label{lem:power_split}
Use the law, exponent and profile notation of Theorem~\ref{thm:higher_power_coefficient_poincare_scale}. Let $f\in L^2(\mu)$ be positive and locally Lipschitz. Put $s:=\|f\|_{4/3}$, $k:=4/3$, $D:=\{f\le ks\}$ and $J:=\int_{D^c}f^{2-q}|\nabla f|^q\d\mu$. Then
\[
 \operatorname{Ent}_\mu(f^2)\le 2P\int_D(f/s)^{2/3}|\nabla f|^2\d\mu
 +C_q(B(0)+P^{q/2})J.
\]
It suffices that $B(0)$ and both gradient integrals be finite.
\end{lemma}
\begin{proof}
By homogeneity normalize $s=1$ and write $g:=\min\{f,k\}$ and $\Psi(t):=t\log t-t+1$. For $t>0$,
\[
 \Psi(t)\le \tfrac98(t^{2/3}-1)^2,
\]
with strict inequality away from one. Indeed the derivative of the difference of the right and left sides is $3(\sinh y-y)$ for $y:=(\log t)/3$. Choose fixed $\delta>0$ and $k<b<2$ such that
\[
 \Psi(b^2)+\delta\le\tfrac98(k^{4/3}-1)^2,\qquad
 \tfrac94(b^{4/3}-k^{4/3})^2\le\delta .
\]
This is possible by strictness at $k^2$ and continuity. Set $F:=\{k<f\le b\}$ and $T:=\int_{f>b} f^2(1+\log f^2)\d\mu$. Using $\Psi(\E[f^2])\ge0$ and the pointwise bound gives
\[
 \operatorname{Ent}_\mu(f^2)\le \E[\Psi(f^2)]
 \le\tfrac98\E[(g^{4/3}-1)^2]-\delta\Pr[F]+T.
\]
Since $\E[f^{4/3}]=1$, splitting the loss of this moment over $F$ and $\{f>b\}$ gives
\[
 (1-\E[g^{4/3}])^2\le 2(b^{4/3}-k^{4/3})^2\Pr[F]+2T.
\]
Here $\int_{f>b}f^{4/3}\d\mu$ is at most both one and $T$. After multiplication by $9/8$, the first term is at most $\delta\Pr[F]$. Consequently
\[
 \operatorname{Ent}_\mu(f^2)\le \tfrac98\Var[g^{4/3}]+C T\le 2P\int_D f^{2/3}|\nabla f|^2\d\mu+C T,
\]
where we used Poincar\'e and the chain rule.

Set $z:=(f^{2/q}-k^{2/q})_+$. Markov's inequality gives $\Pr[z>0]\le k^{-4/3}$, whence $\E[z]\le k^{-4(q-1)/(3q)}\|z\|_q$. Since $f^2\le C_q z^q$ on $\{f>b\}$, Lemma~\ref{lem:poincare_normalization}(b) gives
\[
 \int_{f>b}f^2\d\mu\le C_q\|z-\E[z]\|_q^q
 \le C_qP^{q/2}\E[|\nabla z|^q]\le C_q P^{q/2}J,
\]
where the last step uses $\E[|\nabla z|^q]=(2/q)^q J$ and absorbs the fixed factor.

It remains to control the logarithm at large values. Write $w:=f^2$, $M:=e^3$ and $B_*:=3B(0)/2$. For $t\ge M$ and $v:=\Pr[w>t]>0$, we have $p:=-\log v\ge(2/3)\log t\ge2$ since $\E[w^{2/3}]=1$. Thus $\log t\le B_*(h(p)/2)^q$ and
\[
 qv\log t\le \tfrac q2 B_*^{1/q}(\log t)^{1-1/q}\mathcal I_\mu(v).
\]
Integrate from $M$ to $R>M$ and use coarea. Put $w_R:=\min\{w,R\}$ and $L_R:=\int_{w>M}w_R\log w_R\d\mu$. Then
\begin{align*}
 q L_R-C_q\int_{w>M}w\d\mu
 &\le qB_*^{1/q}\int_{M<w<R}w|\nabla\log f|(\log w)^{1-1/q}\d\mu\\
 &\le B_*J+(q-1)L_R .
\end{align*}
Here $v=0$ contributes zero. The first step uses the primitive $t\log t-t$ and $|\nabla w|=2w|\nabla\log f|$. The second uses Young's inequality and $M>k^2$. Subtract $(q-1)L_R$ and send $R$ to infinity by monotone convergence. Together with the mass bound on $\{f>b\}$, this gives $T\le C_q(B(0)+P^{q/2})J$ as required.
\end{proof}

\section{Gaussian observations and posterior selection}\label{sec:gaussian_observations}

\subsection{Main result}

Let $X\sim\mu$ and let $(B_t)_{t\ge0}$ be an independent standard Brownian motion on the direction space of the affine hull. We observe $\Theta_t:=tX+B_t$ and write $\pi_{t,\theta}:=\mathcal L(X\mid\Theta_t=\theta)$. We select an observation that preserves the depth and relative perimeter of a minimizing set while controlling the directional scale of the posterior.

\begin{theorem}[A Gaussian posterior at a prescribed depth]
\label{thm:cubic_profile_posterior}
Let $\mu$ be centered and log-concave of affine dimension $n\ge1$,
with $a_{3/2}(\mu)\le1$. There are universal constants $p_0,C_0,C$
such that for all $p\ge p_0$ and
$S\ge C_0\max\{\log(en),p^{2/3}\}$ there is a centered law $\pi$
with $a_{3/2}(\pi)\le C$ and smooth positive density $e^{-V}$
satisfying
\[
 S^{-1} I\preceq D^2V\preceq C I .
\]
Under $\pi$ there is a set of depth in $[p/2,2p]$ with perimeter
divided by mass at most $C h_\mu(p)$.
\end{theorem}

\begin{proof}
Convolve $\mu$ with a standard Gaussian on the affine hull. By the
reverse heat contraction in Lemma~\ref{lem:reverse_heat_contraction}, convolution
can only decrease the isoperimetric profile. The convolved law has
potential Hessian between $0$ and $I$, and its directional
$\psi_{3/2}$ scale is bounded by a universal constant. A fixed
dilation therefore gives a law $\eta$ with
$a_{3/2}(\eta)\le1$, potential Hessian at most $C I$, and
$h_\eta(p)\le C h_\mu(p)$.

Let $A$ minimize perimeter under $\eta$ at mass $e^{-p}$. Observe
$Y:=X+G$, where $G\sim N(0,SI)$ is independent of $X$. Denote the
output laws under inputs $\eta$ and $\eta(\cdot\mid A)$ by $Q$
and $Q_A$, respectively, and put $g:=dQ_A/dQ$. For
$\pi_y:=\operatorname{Law}_\eta(X\mid Y=y)$, Bayes' rule gives
$\Pr_{\pi_y}[A]=e^{-p}g(y)$. By
Lemma~\ref{lem:spectral_early_renyi} at order one,
\[
 D:=D(Q_A\Vert Q)\le Cp^{4/3}/S .
\]
In particular $D\le p/100$ and $D\le CS/C_0^2$ when $C_0$ is
sufficiently large. Under $Q_A$ the mean of $(\log g)_+$ is at most
$D+1/e$, since $u\log(1/u)\le 1/e$ for $0<u\le1$.
Also $\Pr_{Q_A}[g<e^{-p}]\le e^{-p}$. By Markov's inequality,
$-\log\Pr_{\pi_Y}[A]\in[p/2,2p]$ outside a set of $Q_A$-probability
at most $2(D+1/e)/p+e^{-p}$.

Integrating the posterior density on the reduced boundary of $A$
gives $\int\operatorname{Per}_{\pi_y}(A)\,dQ(y)
=\operatorname{Per}_\eta(A)$. Thus the $Q_A$-mean of
$\operatorname{Per}_{\pi_y}(A)/\Pr_{\pi_y}[A]$ is $h_\eta(p)$.
For $p\ge p_0$ the event $E$ that the depth is in $[p/2,2p]$ and
this ratio is at most $8h_\eta(p)$ has $\Pr_{Q_A}[E]\ge1/2$.
Applying the data-processing inequality to $\mathds{1}[E]$ gives
$\Pr_Q[E]\ge \exp(-2D-2\log2)$. By
Lemma~\ref{lem:spectral_early_scale} at precision $1/S$,
the centered posterior has directional scale at most $C$ outside
a set of $Q$-probability $Ce^{-cS}$. Choosing $C_0$ large makes
this smaller than $\Pr_Q[E]$. For any $y$ in the intersection of the
two good events, the Gaussian likelihood adds $I/S$ to the
potential Hessian of $\eta$. Translating $\pi_y$ and $A$ by the
negative posterior mean proves the theorem.
\end{proof}

\subsection{Curvature and covariance of a Gaussian posterior}

\begin{lemma}[Low eigenvalues after Gaussian convolution]\label{lem:smoothed_low_eigenvalue_count}
Let $1<\alpha<2$ and let $\mu$ be centered and log-concave on $\mathbb R^n$, with $a_\alpha(\mu)\le1$. Write $\nu:=\mu*\gamma_1$, where $\gamma_1$ is standard Gaussian, and let $N_\nu(\Lambda)$ count the eigenvalues, with multiplicity, of the nonnegative Langevin generator in $L^2(\nu)$ up to $\Lambda$. Put $L:=\log(en)$ and $q:=\alpha/(\alpha-1)$. For every $\Lambda\ge0$,
\[
 \log(2+N_\nu(\Lambda))
 \le C_\alpha((1+\Lambda)L+(1+\Lambda)^{q/2}).
\]
In particular, the right-hand side is at most $C_\alpha(1+\Lambda)L$ throughout $0\le\Lambda\le L^{2/(q-2)}$.
\end{lemma}
\begin{proof}
Write $\d\nu=e^{-V}\d x$, $H:=D^2V$, $\mathcal L:=\Delta-\nabla V\cdot\nabla$ and $P_t:=e^{t\mathcal L}$. Gaussian convolution gives $0\le H\le I$. The directional scale and the Poincar\'e coefficient of $\nu$ are bounded by $C_\alpha$, by the triangle inequality and Lemma~\ref{lem:poincare_normalization}. Integration by parts gives
\[
 \E_\nu[H]=\E_\nu[\nabla V\otimes\nabla V]\ge\operatorname{Cov}(\nu)^{-1}
 \ge c_\alpha I.
\]
Indeed $\E_\nu[Y\otimes\nabla V(Y)]=I$, and one may use spatial cutoffs since the score has at most linear growth.

The spectrum is discrete. For $r:=|y|\ge1$, split the Gaussian density formula according as $\langle X,y/r\rangle\ge r/2$ or not. It gives $e^{-V(y)}\le (2\pi)^{-n/2}C_\alpha e^{-c_\alpha r^\alpha}$. At zero Jensen's inequality gives $e^{-V(0)}\ge(2\pi)^{-n/2}e^{-C_\alpha n}$. Convexity therefore yields $|\nabla V(y)|\ge c_\alpha r^{\alpha-1}-C_\alpha(n+1)/r$. The potential $|\nabla V|^2/4-\Delta V/2$ of the unitarily equivalent Schr\"odinger operator tends to infinity, since $\Delta V\le n$. Compactness on balls and the potential bound outside them give compact resolvent.

Let $\Phi_t(x)$ solve $\d Y_t=-\nabla V(Y_t)\d t+\sqrt{2}\d B_t$ from $x$. Its derivative $J_t$ in the initial condition solves $\dot J_t=-H(Y_t)J_t$. On matrix fields with the Hilbert--Schmidt inner product put $\mathcal A:=-\mathcal L+\mathcal W$, $\mathcal W U:=HU+UH$. This operator has a uniform spectral lower bound $c_\alpha>0$. In fact, for $\|U\|_2=1$ write $M:=\E_\nu[U]$. If $\|U-M\|_2\ge\epsilon$, Poincar\'e bounds the derivative energy from below by $\epsilon^2/C_\alpha$. Otherwise
\[
 \|\mathcal W^{1/2}U\|_2
 \ge \sqrt{2c_\alpha}|M|_{\rm HS}-\sqrt{2}\,\epsilon
\]
by the bound on $\E_\nu[H]$ and $0\le\mathcal W\le2I$. Fixing $\epsilon$ small gives the claim. The semigroup of $\mathcal A$ acts by
\[
 e^{-t\mathcal A}U(x)=\E[J_t(x)^\top U(\Phi_t(x))J_t(x)].
\]
Indeed the flow composition proves the semigroup property, and It\^o's formula gives the generator on compactly supported smooth fields. Equivalently this is the matrix Feynman--Kac formula with bounded potential. Taking its inner product against the constant identity field with $U=I$ gives
\[
 \E_{\nu,B}[\|J_t\|_{\rm HS}^2]\le n e^{-c_\alpha t}.
\]
Let $X,X'$ be independent with law $\nu$ and use the same Brownian path for both starting points. Conditional on the path, Poincar\'e applied to each component of $\Phi_t$ gives
\[
 \E[|\Phi_t(X)-\Phi_t(X')|^2]\le C_\alpha n e^{-c_\alpha t}.
\]
Choose $t_0:=C_\alpha L$ so that the mean of $D:=|\Phi_{t_0}(X)-\Phi_{t_0}(X')|$ is at most one.

For each Brownian path the map $\Phi_{t_0}$ is $1$-Lipschitz by convexity of $V$. Thus $D$ is $\sqrt 2$-Lipschitz as a function of $(X,X')$. The log-concave product $\nu\otimes\nu$ has directional scale at most $C_\alpha$ by the triangle inequality. Lemma~\ref{lem:optimized_dimension_factor} applied conditionally bounds $D-\E[D\mid B]$ by $C_\alpha(\sqrt{Lp}+p^{1/\alpha})$ except on an event of probability at most $2e^{-p}$. Here $\log(2en)\le2L$. Adding a Cameron--Martin path $h$ to the Brownian input changes each terminal point by at most $\sqrt{2}\int_0^{t_0}|h'(v)|\d v$, by differentiating the distance of the two solutions and using monotonicity of $\nabla V$. Hence the Wiener functional $\E[D\mid B]$ is $2\sqrt{2t_0}$-Lipschitz in Cameron--Martin norm. Gaussian concentration gives
\[
 \Pr[D>1+C_\alpha(\sqrt{Lp}+p^{1/\alpha})]\le 3e^{-p},
 \qquad p\ge1.
\]

Write $\lambda_0:=1+\Lambda$, set $u:=L+\lambda_0^{q/2-1}$ and $T:=t_0+u$, and put $p:=B_0\lambda_0 u$ for a fixed $B_0$ to be chosen. Since $u\ge L$ and $u\ge\lambda_0^{q/2-1}$, we have $Lp\le pu$ and $p^{2/\alpha-1}\le C_{\alpha,B_0}u$. Thus $R=C_{\alpha,B_0}\sqrt{pu}$ gives $\Pr[D>R]\le3e^{-p}$. Write $z:=\Phi_{t_0}(X)$, $z':=\Phi_{t_0}(X')$ and define the subkernel
\[
 Qf(x):=\E[\mathds{1}[D\le R]P_u f(z)\mid X=x].
\]
For the convex drift the power Harnack estimate reads
\[
 |P_u f(z)|^2\le e^{C|z-z'|^2/u} P_u(|f|^2)(z').
\]
For completeness, run both solutions with the same Brownian motion and add to the one starting from $z'$ a drift of size $|z-z'|/u$ towards the other until they meet. Monotonicity ensures meeting by time $u$, after which the paths agree. Girsanov's change of measure removes the added drift. Under the changed measure the squared $L^2$ norm of the inverse density is at most $\exp(C|z-z'|^2/u)$, by the exponential martingale formula and the deterministic energy bound. Cauchy--Schwarz gives the displayed inequality. Conditional on $X=x$, the reference point $z'$ has law $\nu$. It follows that
\[
 |Qf(x)|^2\le e^{CR^2/u}\|f\|_2^2,\qquad
 \|Q\|_{\rm HS}^2\le e^{CR^2/u}\le e^{C_{\alpha,B_0}\lambda_0 u}.
\]
The second inequality follows by integrating the squared $L^2(\nu)$ norm of each kernel row.

It remains to control the discarded transition on the low eigenfunctions. Every real normalized eigenfunction $-\mathcal L f=\lambda f$, $0\le\lambda\le\Lambda$, satisfies
\[
 \log\|f\|_4^2\le C_\alpha\lambda_0 u
\]
for every $\Lambda\ge0$. Indeed, \eqref{eqn:isoperimetric_profile_lower_bound} gives a perimeter-to-mass ratio at least $16\sqrt{\lambda_0}$ for all masses at most $\exp(-C_\alpha(\lambda_0 L+\lambda_0^{q/2}))$, where $q:=\alpha/(\alpha-1)$. This threshold follows from the bound $c_\alpha\min\{\sqrt{s/L},s^{1/q}\}$ at mass $e^{-s}$. Coarea applied to the square of a function supported at such a mass and Cauchy--Schwarz give Dirichlet energy at least $64\lambda_0$ times its squared norm. Set $E_j:=\int_{\{|f|>2^j\}}f^2\d\nu$ and take $j_0:=\lceil C_\alpha(\lambda_0 L+\lambda_0^{q/2})\rceil$. Markov's inequality bounds the mass above $2^j$ by $2^{-2j}$. Testing the eigen-equation with $\operatorname{sgn}(f)(|f|-2^j)_+$ gives
\[
 E_{j+1}\le4\|(|f|-2^j)_+\|_2^2\le E_j/16,\qquad j\ge j_0.
\]
Summing the dyadic shells gives $\int f^4\d\nu\le C4^{j_0}$. By the choice of $u$, one has $j_0\le C_\alpha\lambda_0 u$.

Let $Y$ have conditional law $P_u(z,\cdot)$ after the first pair of paths. Both $X$ and $Y$ have marginal $\nu$. Thus
\[
 |\langle f,(P_T-Q)f\rangle|
 \le \E[\mathds{1}[D>R]|f(X)f(Y)|]
 \le \Pr[D>R]^{1/2}\|f\|_4^2.
\]
Choose $B_0$ depending only on $\alpha$ sufficiently large. The last bound is then at most $e^{-\Lambda T}/2$. Hence $\langle f,Qf\rangle\ge e^{-\Lambda T}/2$. The sum of the squares of these diagonal entries over an orthonormal family is bounded by $\|Q\|_{\rm HS}^2$. We conclude that $N_\nu(\Lambda)\le4e^{2\Lambda T}\|Q\|_{\rm HS}^2$, as claimed.
\end{proof}

\begin{lemma}[A spectral filter for the posterior covariance]\label{lem:spectral_covariance_filter}
Let $X$ be log-concave on its Euclidean affine hull, $Y:=X+N$ for independent $N\sim N(0,sI)$ with $s>0$, and $A(y):=\operatorname{Cov}(X\mid Y=y)$. For $0<b<b_1$ put $D:=\log(b_1/b)$ and $F(x):=D^{-1}\int_b^{b_1} (x/(x+u))\d u/u$. Fix a smooth compactly supported $G:\mathbb R\to[0,1]$ equal to zero on $[0,1/4]$ and one on $[3/4,1]$. For sufficiently large $D$, $T:=G(F(A))$ vanishes on eigenvalues at most $b$ and is the identity on eigenvalues at least $b_1$. For every vector $v$,
\begin{equation}\label{eqn:spectral_covariance_filter_energy}
 \sum_l|(\partial_l T)v|^2\le C|v|^2/(sD^2),\qquad
 \sum_l\|\partial_l T\|_{\rm HS}^2\le C\#\{i:\lambda_i(A)>b\}/(sD^2).
\end{equation}
Moreover there is a cutoff $0\le\chi\le1$ equal to one when $\#\{i:\lambda_i(A)>b/2\}\le R$, with $\#\{i:\lambda_i(A)>b\}\le2R$ on $\{\chi>0\}$ and $|\nabla\chi|^2\le C/(sR)$ for $R\ge1$.
\end{lemma}
\begin{proof}
The identity $F(x)=(\log(1+x/b)-\log(1+x/b_1))/D$ gives the asserted spectral cutoffs.
At the given $y$ use an eigenbasis of $A$ and denote the eigenvalues by $x_i$. The whitened posterior has centered third moment tensor $B_{ijl}$. Its contraction in any one slot against $v$ has Hilbert--Schmidt norm at most $C|v|$. This is Lemma~\ref{lem:third_moment_parameter} applied on the affine hull of the posterior. Gaussian differentiation gives $(\partial_l A)_{ij}=s^{-1}\sqrt{x_i x_j x_l} B_{ijl}$, and $x_l\le s$. With $R_u:=(A+uI)^{-1}$, one has $\partial_l F(A)=D^{-1}\int_b^{b_1} R_u(\partial_l A)R_u\d u$. Consider the map $v\mapsto(\sum_j B_{ijl}v_j)_{i,l}$, which has operator norm at most $C$ by the contraction bound. Put $h_i(u):=\sqrt{x_i}/(x_i+u)$ on $[b,b_1]$. Its $L^2(\d u)$ norm is at most one. In the map from $v$ to the stacked vectors $(\partial_l F(A)v)_l$, the entry $B_{ijl}$ is multiplied by
\[
 \frac{\sqrt{x_l}}{sD}\langle h_i,h_j\rangle_{L^2([b,b_1])}.
\]
Entrywise multiplication by this inner product is a contraction on the operator norm of the rectangular map. Indeed, send the input basis vector $e_j$ to $e_j\otimes h_j$, apply the original map tensored with the identity, and then apply the adjoint of the map $e_{i,l}\mapsto e_{i,l}\otimes h_i$ on the output. Both auxiliary maps have norm at most one. Since $x_l\le s$, it follows that
\[
 \sum_l |(\partial_l F(A))v|^2\le C|v|^2/(sD^2).
\]
Fourier inversion for $G$ and the derivative formula for $e^{it F(A)}$ preserve this estimate with multiplier at most $C\int |t\widehat G(t)|\d t$. Indeed the exponential factors on either side of $\partial_lF(A)$ are unitary and the preceding vector bound applies to every input. The derivatives $\partial_l T$ are symmetric, and their block with both indices in $\{x_i\le b\}$ vanishes by the divided difference formula. Summing the vector estimate over inputs with $x_i>b$ therefore bounds the full Hilbert--Schmidt sum up to a factor two. This proves Eq.~\eqref{eqn:spectral_covariance_filter_energy}.

Choose a smooth $0\le\psi\le1$ zero on $[0,1/2]$ and one on $[1,\infty)$, with $x^2\psi'(x)^2\le C\psi(x)$, by squaring a smooth cutoff. Put $H:=\tr[\psi(A/b)]$. The same contraction bound, now applied by duality to a diagonal matrix, gives
\[
 |\nabla H|^2\le s^{-1}C\sum_i (x_i/b)^2\psi'(x_i/b)^2\le C H/s .
\]
For $R\ge1$ let $\chi$ be a Lipschitz cutoff equal to one for $H\le R$, zero for $H\ge2R$, and linear between. Then $|\nabla\chi|^2\le C/(sR)$ and $\#\{i:x_i>b\}\le2R$ on $\{\chi>0\}$.
\end{proof}

\begin{lemma}[Covariance under observations of bounded rank]\label{lem:spectral_adaptive_covariance_exit}
Let $X$ have a log-concave law with covariance $\Sigma$ and $M_0:=\|\Sigma\|_{\rm op}>0$. Observe $\d Y_t=B_tX\d t+\d W_t$, where $W_t$ is standard Brownian motion independent of $X$, and $B_t$ is predictable with respect to the observations. Suppose $\|B_t\|_{\rm op}\le1$ and $\|B_t\|_{\rm HS}^2\le d$ for some $d\ge1$. Write $A_t:=\operatorname{Cov}(X\mid Y_{[0,t]})$. For every $t>0$,
\[
 \Pr[\sup_{0\le u\le t}\|A_u\|_{\rm op}\ge2M_0]
 \le C\min\{d,\tr[\Sigma]/M_0\}\exp(-c/(M_0t)).
\]
\end{lemma}
\begin{proof}
By scaling space and observation time take $M_0:=1$. Stop at the first time $\tau$ when $\|A_t\|_{\rm op}=2$. Write $T_v$ for the posterior third central moment contracted with $v$ in one slot. The posterior is log-concave since its likelihood is proportional to
\[
 \exp(\langle X,\int_0^t B_u^\top\d Y_u\rangle-\tfrac12\int_0^t|B_uX|^2\d u).
\]
Differentiating the normalized posterior moments gives the covariance martingale coefficients $T_{B_t^\top e_i}$ in the innovation Brownian motion and drift $-A_tB_t^\top B_t A_t$. Let $M_t$ be the stopped martingale part, starting at zero, and $Q_t:=\mathds{1}[t<\tau]\sum_i T_{B_t^\top e_i}^2$ its quadratic variation density. The whitened third-moment bound in Lemma~\ref{lem:third_moment_parameter} gives $\|T_v\|_{\rm HS}\le C\|A_t\|_{\rm op}\sqrt{v^\top A_t v}$. Symmetry of the three slots gives $w^\top Q_t w\le\|T_w B_t^\top\|_{\rm HS}^2\le C|w|^2$ before the stop. Taking the trace directly gives
\[
 \tr[Q_t]\le C\mathds{1}[t<\tau]\tr[B_t A_t B_t^\top],
 \qquad \E[\tr[Q_t]]\le C d_*,\qquad d_*:=\min\{d,\tr[\Sigma]\}.
\]
Here $B_t^\top B_t\preceq I$, $A_t\preceq 2I$ before the stop and $\E[A_t]\preceq\Sigma$ by total covariance.

Put $F(x):=e^x-1-x$ and $U(t):=\E[\tr[F(\lambda M_t)]]$ for $\lambda>0$. For symmetric $D,H$ the Hessian of $D\mapsto\tr[e^D]$ in direction $H$ is at most $\tr[e^D H^2]$. Indeed in an eigenbasis of $D$ each divided difference of the exponential is the integral of the exponential along the interval between two eigenvalues, at most the average of its endpoint values by convexity. It\^o's formula applied to the trace, together with $Q_t\preceq CI$ and $e^x\le2F(x)+C$, gives
\[
 U'(t)\le C\lambda^2(U(t)+d_*),\qquad U(t)\le d_*(e^{C\lambda^2t}-1)
\]
after adjusting the constants. The stopped martingale is bounded on each finite interval by the stopped covariance equation. On $\{\tau\le t\}$ the negative covariance drift gives $\lambda_{\max}(M_t)\ge1$, so $\tr[F(\lambda M_t)]\ge F(\lambda)$. Take $\lambda:=c_0/t$ with $c_0$ sufficiently small. For small $t$, Markov's inequality gives $C d_*e^{-c/t}$. For the other times increase $C$, using $d_*\ge1$. Restoring the scale proves the claim.
\end{proof}

\begin{lemma}[Directional information under Gaussian convolution]\label{lem:directional_information_under_gaussian_convolution}
Let $\sigma:=\rho*\gamma_t$, where $\rho$ is a probability with smooth positive density on its affine hull and $t>0$. Let $\eta:=r\sigma$ be a probability with bounded locally Lipschitz $r$ and $\sqrt r\in W^{1,2}(\sigma)$, and let $U$ be a locally Lipschitz unit vector field on $\{r>0\}$ with $e:=\int\|DU\|_{\rm HS}^2\d\eta$ and $J:=4\int|\nabla\sqrt r|^2\d\sigma$. For independent $U,U'$ drawn under $\eta$, suppose that, for a sufficiently large integer $m$,
\[
 \Pr[|\langle U,U'\rangle|>c_0]\le e^{-2m},\qquad tJ\le c_0m,\qquad te\le c_0 .
\]
Here $c_0>0$ is a sufficiently small absolute constant. The spectral projection of the nonnegative Langevin generator of $\rho$ up to $C(J+me)$ has dimension at least $\exp(cm)$.
\end{lemma}
\begin{proof}
Tilt the joint law of $X\sim\rho$ and $Y:=X+\sqrt tG$ by $r(Y)$. Given $Y$, take independent signs $B_1,\ldots,B_m$ with respective means $\tfrac12\tanh(\langle g_i,U(Y)\rangle)$, for rows $g_i$ to be selected. Write $p_z(y):=\Pr[B=z\mid Y=y]$ for $z\in\{-1,1\}^m$ and use natural logarithms for entropy and mutual information.

First sample the rows independently from the standard Gaussian. The conditional entropy loss $m\log 2-H(B\mid Y)$ is a sum of independent bounded functions of the rows, each with the same strictly positive expectation since $|U|=1$. It exceeds $c_1m$ with probability tending to one for an absolute $c_1>0$. On the other hand, averaging the collision probability gives
\[
 \E_g[2^m\sum_z\Pr[B=z]^2]=\E[(1+K(\langle U,U'\rangle))^m],\qquad |K(v)|\le |v|/4.
\]
Here $K(v)$ is one quarter of the expected product of the hyperbolic tangents of two standard Gaussians of correlation $v$. It vanishes at zero and its derivative has modulus at most $1/4$ by Gaussian integration by parts. Splitting at $c_0$ bounds the right side by $e^{c_0m/4}+e^{-2m}(5/4)^m$. Since $m\log 2-H(B)\le\log(2^m\sum_z\Pr[B=z]^2)$, Markov's inequality makes this loss at most $c_1m/2$ with probability tending to one for small $c_0$.

The Fisher information of independent signs adds. Their probabilities lie between $1/4$ and $3/4$ and the derivative of $\tanh$ is at most one. Consequently
\[
 \E_g[\sum_z\int p_z|\nabla\log p_z|^2\d\eta]\le C me .
\]
Choose rows for which $I(Y;B)\ge c_1m/2$ and the last sum is at most $C' me$, by Markov's inequality. The cross terms in the information of $rp_z$ sum to zero because $\sum_z\nabla p_z=0$. The scalar Gaussian log-Sobolev inequality on each fiber $Y\mid X=x$ of the original law now gives, under the tilted joint law,
\[
 I(Y;B\mid X)\le \int\sum_z\operatorname{Ent}_{Z\sim\gamma_t}((rp_z)(x+Z))\d\rho(x)
 \le \tfrac t2(J+C'me).
\]
Subtracting the integral of the fiber entropy of $r$ gives equality in the first bound, by expanding the logarithms. The chain rule and conditional independence thus give $I(X;B)\ge c_2m$ on reducing $c_0$.

Set $F_z(x):=\sqrt{\E_G[(rp_z)(x+\sqrt tG)]}$. The joint law of $(X,B)$ has densities $F_z^2$ relative to $\rho$. Cauchy--Schwarz on each Gaussian fiber gives $\sum_z\int|\nabla F_z|^2\d\rho\le (J+C'me)/4$. These calculations extend to the stated Sobolev domain by the product rule for $\sqrt{rp_z}$ and the contraction of the Hilbert norm on each fiber. Project each $F_z$ onto the spectral subspace corresponding to the interval $[0,C_3(J+me)]$. For sufficiently large $C_3$, the sum of the squared projection errors is at most any fixed small $\epsilon^2$. Squaring and normalizing the projected functions changes the joint law in total variation by at most $C\epsilon$, by Cauchy--Schwarz. For finite $B$ this changes $I(X;B)$ by at most $2(C\epsilon m\log 2+h_2(C\epsilon))$, where $h_2$ is binary entropy. Indeed split both joint laws into their common part and residuals, and use the entropy of the splitting indicator to bound the errors in $H(B)$ and $H(B\mid X)$. Choose $\epsilon$ so the projected information is at least $c_2m/2$.

If the spectral subspace has finite dimension $N$ and orthonormal basis $\phi_1,\ldots,\phi_N$, Cauchy--Schwarz bounds every projected conditional density of $X$ given a label by $N$ times the probability density $N^{-1}\sum_j|\phi_j|^2$. Averaging relative entropies against this last probability gives an upper bound $\log N$ on the projected information. This gives the assertion for finite $N$, which suffices.
\end{proof}

\begin{lemma}[A test at a stopped observation time]\label{lem:spectral_stopped_observation_test}
Fix $1<\alpha<2$, $q:=\alpha/(\alpha-1)$ and constants $C,c>0$. Let $\mu$ be centered and log-concave with $a_\alpha(\mu)=1$ and a smooth positive density of bounded potential Hessian on its $n$-dimensional affine hull. Put $L:=\log(en)$. Let $S\ge C_0L$, where $C_0$ is sufficiently large depending only on $\alpha$, and $cL\le k\le C S^{q/(q-2)}$, with $k,S\to\infty$. In the ordinary observation $\Theta_t:=tX+B_t$, let $\tau$ be a stopping time in $[1/(2S),1/S]$, and $H\in\mathcal F_\tau$ have probability at least $e^{-Ck}$. On $H$ write $\pi:=\pi_{\tau,\Theta_\tau}$ and suppose that a measurably selected submeasure of $\pi$ of mass $e^{-Q}$ has, upon normalization, mean displacement $rU$ from $\E_\pi[X]$, where $|U|=1$ and
\[
 0<Q\le Ck,\qquad S(Q/r)^2\le Ck,\qquad r^2/Q\ge D_0.
\]
There are constants $D_0,C_*\ge1$, depending only on $\alpha,C,c$, such that along no such sequence can
\[
 \sup_{|e|=1}\|\langle e,U\rangle\|_{8C_*k}\longrightarrow0
\]
hold under the ordinary law conditioned on $H$.
\end{lemma}
\begin{proof}
Put $T:=2/S$ and $s:=1/T=S/2$. Given the stopped observation and $H$, the input law is $\pi$. Indeed the likelihood of each fixed input $x$ in the stopped observation filtration is $\exp(\langle x,\Theta_\tau\rangle-\tau|x|^2/2)$ relative to Brownian observation, by stopping its exponential martingale at the bounded time $\tau$. In the filtration also containing $X$ the future Brownian increments are independent of the stopped past. The potential of $\pi$ has Hessian at least $\tau I$.

Take $w$ uniform on $[0,1/2]$ independently, let $\Lambda(v):=\log\E_\pi[\exp(\langle v,X-\E_\pi[X]\rangle)]$ and $l_0:=\varepsilon r^2/Q$. Minimize $\Lambda(v)-wr\langle U,v\rangle+l_0|v|^2/2$. The entropy inequality on the normalized submeasure gives $\Lambda(v)\ge r\langle U,v\rangle-Q$, since its density is bounded by $e^Q$. The stationarity equation and convexity give $\langle U,v(w)\rangle\ge0$. Comparison to the value at zero now gives $|v(w)|^2\le2Q/l_0$ and $\langle U,v(1/2)\rangle\le2Q/r$. Differentiating stationarity gives $v'(w)=r(A_0(w)+l_0I)^{-1}U$ for the covariance $A_0(w)$ of $\pi_{\tau,\Theta_\tau+v(w)}$. Consequently $\E_w[l_0 U^\top(A_0(w)+l_0I)^{-1}U]\le4\varepsilon$. The same bound holds with any fixed $l\le\varepsilon D_0$ in place of $l_0$.

Starting at $(\tau,\Theta_\tau+v(w))$, sample the input from this shifted posterior and run fresh ordinary observations to the deterministic terminal precision $T$. Let $Y$ be the terminal statistic divided by $T$ and $A(Y)$ the genuine posterior covariance at this output and precision. Conditional on the stopped past and $w$, we have
\[
 \E[(A(Y)+lI)^{-1}\mid\mathcal F_\tau,w]\preceq C_1((A_0(w)+lI)^{-1}+TI).
\]
To see this, write $S_u:=(A_u+lI)^{-1}$ and let $T_i$ denote the central third-moment matrices at precision $u$. The covariance equation $\d A_u=\sum_i T_i\d W_i-A_u^2\d u$ and It\^o's formula give the drift
\[
 S_u A_u^2 S_u+S_u(\sum_i T_i S_u T_i)S_u\preceq I+C_2S_u/u .
\]
Here we used $A_u\preceq I/u$ and $\sum_i T_i A_u^{-1}T_i\preceq C\|A_u\|_{\rm op} A_u$, by the whitened tensor contraction of Lemma~\ref{lem:third_moment_parameter}. Integrating from $\tau$ to $T$ gives the bound since $T/\tau\le4$. Stopping and bounded convergence apply because $0\preceq S_u\preceq l^{-1}I$. As $lT\to0$, choose $\varepsilon$ sufficiently small to obtain $\E[U^\top\mathds{1}[0\le A(Y)<l]U]\le1/100$. The marginal of $U$ is still its ordinary stopped law conditioned on $H$.

For the likelihood calculation reserve a deterministic final Brownian increment of precision $h:=1/(2S)$. In the ordinary reference, conditioning on the stopped past, the remaining precision before this increment is $a:=T-h-\tau\ge1/(2S)$. Reweight the stopped history by $\mathds{1}[H]/\Pr[H]$, tilt $X$ by $v(w)$ in its conditional posterior, and shift the Gaussian of precision $a$ by $v(w)$ in the statistic. These changes realize the preceding shifted terminal experiment. The squared posterior likelihood integrates conditionally to at most $\exp(|v(w)|^2/\tau)$, by $D^2\Lambda\preceq I/\tau$; the squared shift likelihood integrates to $\exp(|v(w)|^2/a)$. Thus the squared joint likelihood before adding the reserved noise integrates to at most $e^{q_*}$, with $q_*:=C_3 k$. Here $C_3$ is independent of $S,k$ since $S|v(w)|^2\le2\varepsilon^{-1}S(Q/r)^2$. Under the full ordinary experiment the physical variable before the reserved noise is $X+B_{T-h}/T$, even for the stopping rule used above. Its law is $\mu*\gamma_{(T-h)/T^2}$ and the reserved Gaussian, of physical variance $h/T^2=S/8$, is independent. The ordinary terminal law is $\sigma:=\mu*\gamma_s$. In particular a fixed positive terminal probability in the shifted experiment yields ordinary probability at least $ce^{-q_*}$, by Cauchy--Schwarz. After adjoining the probe $g:=\sqrt R\,U+Z$ for independent standard Gaussian $Z$, the mean conditional relative entropy before the reserved noise is at most $q_*+R/2$, by the entropy chain rule against an independent standard Gaussian probe. Under common Gaussian convolution at variance $u$, denote the smoothed laws by $\eta_u,\rho_u$, with $\rho_u$ the reference. Put $g_u:=\nabla\log(\d\eta_u/\d\rho_u)$ and $J(u):=\int|g_u|^2\d\eta_u$. The two heat equations and integration by parts give
\[
 D'(u)=-J(u)/2,\qquad -J'(u)=\int(\|Dg_u\|_{\rm HS}^2-2g_u^\top D^2\log\rho_u\,g_u)\d\eta_u\ge0,
\]
where $D(u):=D(\eta_u\Vert\rho_u)$ and the inequality uses log-concavity. In particular $J(u)\le2D(0)/u$. For finite-entropy initial data this follows by approximating the initial likelihood by bounded compactly supported likelihoods, applying the identities on positive time intervals and using lower semicontinuity of relative Fisher information after smoothing. Applying this conditionally on $g$ at variance $S/8$ gives mean terminal Fisher information at most $C(q_*+R)/S$.

Put $K:=\lfloor C_* k\rfloor$ and $R:=K$, with $C_*$ chosen by the ordinary rank estimate below. Choose a fixed $b$ greater than eight times the uniform upper bound on the initial covariance norm. Use the filter of Eq.~\eqref{eqn:spectral_covariance_filter_energy} on $[b,l]$, where $D:=\log(l/b)$ is a large fixed constant and $D_0\ge l/\varepsilon$. Its scalar value is at most $\log(2)/D$ at $b$ and at least $1-\log(2)/D$ at $l$. Thus the cutoff thresholds and their derivative constants can be chosen independently of $D$. Suppose the shifted probability of more than $R$ eigenvalues above $b/2$ is below $1/4$, appending zero eigenvalues when $R>n$. Let $\chi$ be the rank cutoff of Lemma~\ref{lem:spectral_covariance_filter}. With probability at least $1/2$, $\chi=1$ and $U^\top T_fU\ge1/2$, where $T_f$ denotes the covariance filter: this follows from the assumed rank bound and $\E[U^\top\mathds{1}[A(Y)<l]U]\le1/100$. Given $U,Y$, project $T_f g/\sqrt R$ onto the closed unit ball and call the resulting vector $v$. On this event $U^\top T_f g/\sqrt R$ has mean at least $1/2$ and variance at most $1/R$, and $\E[|T_f g|^2/R\mid U,Y]\le 3$. Thus $\chi=1$ and $|\langle U,v\rangle|\ge c_1$ with probability at least $c_1>0$. Holding $g$ fixed in the derivative, the contraction of the projection and the two bounds in Eq.~\eqref{eqn:spectral_covariance_filter_energy} give
\[
 \E[\mathds{1}[\chi>0]\|D_yv\|_{\rm HS}^2]\le C/(sD^2).
\]
Indeed, averaging over the Gaussian probe gives the vector bound for $U$ plus $1/R$ times the Hilbert--Schmidt bound on the support of $\chi$.

Write $\eta_g:=r_g\sigma$ for the conditional observation law. We can choose $g$ retaining a fixed positive overlap and the two preceding derivative and Fisher bounds up to absolute factors, and with $\sup_{|e|=1}\|\langle U,e\rangle\|_{4K\mid g}=o(1)$. To see the last assertion, put $L_g(U):=\exp(\sqrt R\langle g,U\rangle-R/2)$ and $z_g:=\E[L_g(U)]$. Relative to standard Gaussian measure $\varphi$, the probe has density $z_g$. The event $z_g<e^{-R}$ has probability at most $e^{-R}$. On its complement the integral of $\E[L_g(U)^2]/z_g^2$ under the probe law is at most $e^R\int\E[L_g(U)^2]\d\varphi(g)=e^{2R}$. Except on a set of probability tending to zero the ratio is at most $e^{4R}$. Cauchy--Schwarz then bounds every conditional $4K$-norm by $e^{CR/K}$ times its unconditional $8K$-norm. Markov's inequality for the energies and the overlap of probability $c_1$ give the simultaneous choice. Clipping $r_g$ at a sufficiently large finite level, reweighting the conditional joint law by the same clipping ratio and normalizing preserves all these bounds up to absolute factors, by dominated convergence and the chain rule for $\sqrt{r_g}$.

Fix a small $u>0$. Whenever $\Pr[|\langle v,w\rangle|>2u]>u^{2K}$ for a unit $w$, replace the component in direction $w$ by the odd piecewise linear map equal to the identity on $[-u,u]$ and zero outside $[-2u,2u]$. Each map is a contraction. The expected squared norm decreases by at least $4u^{2K+2}$ per step, and pointwise the sum of the absolute component changes is at most $1/u$ since each squared norm loss is at least $u$ times its component change. Over the at most $u^{-2K-2}$ chosen directions, Markov's inequality and the conditional $4K$-norm bound imply $\max_w|\langle U,w\rangle|\le c_1u/4$ with probability tending to one (decrease $c_1$ first to account for clipping). Indeed the exceptional probability is at most $u^{-2K-2}(o(1)/(c_1u/4))^{4K}$. Thus the final field $\tilde v$ has norm at least $c_1/2$ on a fixed positive mass with $\chi=1$. By termination all its directional $2K$-norms are at most $3u$.

Weight the bounded density by $\chi^2$ and the square of a Lipschitz cutoff in $|\tilde v|$ equal to one above $c_1/2$ and zero below $c_1/4$, then normalize. The unit field $\tilde v/|\tilde v|$ on this support has directional $2K$-norm at most $Cu$ and squared derivative energy $e\le C/(sD^2)$ by contraction and the fixed lower bound on retained mass. The product rule for the square root of the density and $|\nabla\chi|^2\le C/(sR)$ give marginal Fisher information $J\le C(q_*+R)/s$. The constants are independent of $u,D$.

Apply Lemma~\ref{lem:directional_information_under_gaussian_convolution} with $\rho:=\mu*\gamma_1$, $t:=s-1$ and $m:=\lceil A_* k\rceil$. If $D^2\ge A_*$ then $C(J+me)\le C_4 k/s$ independently of $A_*$. Lemma~\ref{lem:smoothed_low_eigenvalue_count} bounds the logarithm of the dimension of this spectral subspace by $C_5 k$, since $L\le C k$, $L/s\le C$ and $(k/s)^{q/2}\le C'k$. Choose $A_*$ large enough that $c m>C_5 k$ and $tJ\le c_0m$, then fix $D$ so $te\le c_0$ and $D^2\ge A_*$. For independent samples of the normalized field the probability of absolute inner product exceeding $c_0$ is at most $(Cu/c_0)^{2K}$ by conditioning on either sample. Choosing $u$ small enough gives the remaining hypothesis of Lemma~\ref{lem:directional_information_under_gaussian_convolution}. Its lower bound contradicts the spectral count.

The rank event hence has ordinary probability at least $ce^{-q_*}$. For $R>n$ this is already impossible. Otherwise order the eigenvalues decreasingly and use the statistic $Z:=R^{-1}\sum_{i=1}^R\phi(\lambda_i(A)/b)$, where $\phi$ is smooth and nondecreasing, zero on $[0,1/4]$ and one on $[1/2,\infty)$. It equals one on the rank event. The posterior quadratic-form estimate used in Eq.~\eqref{eqn:spectral_covariance_filter_energy} gives $|\nabla Z|^2\le C/(sR)$ since $|x\phi'(x)|\le C$. At ties, maximize $\tr[\Pi\phi(A/b)]/R$ over rank-$R$ projections and diagonalize the perturbation on the tied eigenspace to obtain the same Lipschitz bound. Its centered $j$-norm under $\sigma$ is bounded by
\[
 C_\alpha(\sqrt{j/R}+j^{1/\alpha}/\sqrt{sR}),\qquad j\ge2,
\]
by conditioning on the input, the initial source moment estimate and $s\ge cL$. For $j:=\lceil4q_*\rceil$, $k\le CS^{q/(q-2)}$ bounds this by $C_{\alpha,C,C_3}/\sqrt{C_*}$. At the outset choose $C_*$ so the last bound is at most $1/32$. Its positive tail then forces mean at least $3/4$, and Markov gives probability tending to zero below $1/2$. Lemma~\ref{lem:spectral_adaptive_covariance_exit} applied with $B_t=I$ gives probability at least $3/4$ that the statistic vanishes, since $s=S/2\ge C_0L/2$ and $b/4$ exceeds twice the initial covariance norm. This completes the proof.
\end{proof}

\subsection{Information retained by the observation}

\begin{lemma}[The directional scale throughout the early observation]\label{lem:spectral_early_scale}
Fix $1<\alpha<2$, put $q:=\alpha/(\alpha-1)$, and let $\mu$ be a centered log-concave probability measure of affine dimension $n\ge1$ with $a_\alpha(\mu)\le1$. In the ordinary observation write $\pi_t:=\pi_{t,\Theta_t}$ and put
\[
 R_\pi(Q):=\sup_{0\le g\le e^Q,\,\E_\pi[g]=1}|\E_\pi[gX]-\E_\pi[X]| .
\]
There are $C,c>0$ depending only on $\alpha$ such that for $S\ge C\log(en)$ and every $v\ge1$,
\[
 \Pr[\text{there are }0\le t\le1/S,\ Q\ge v\text{ with }R_{\pi_t}(Q)>C Q^{1/\alpha}]
 \le C\exp(-c S v^{2/q}).
\]
In particular, except on an event of probability at most $Ce^{-cS}$, the centered directional $\psi_\alpha$ scale is bounded by $C$ at every such time.
\end{lemma}
\begin{proof}
First take a normalized smooth source on its affine hull. By scalar rearrangement, $R_\pi(Q)$ is the largest centered directional mean on an upper half-space of mass $e^{-Q}$. The uncentered upper conditional mean in direction $e$ is the infimum over real $a$ of $a+e^Q\E_\pi[(\langle e,X\rangle-a)_+]$, so $R_\pi(Q)$ is $(1+e^Q)$-Lipschitz for one-Wasserstein distance. Gaussian damping gives local continuity of the posterior in that distance for $t>0$. Thus the first time in $[1/(2S),1/S]$ with $R_{\pi_t}(Q)\ge M Q^{1/\alpha}$ is a stopping time, using the upper endpoint by default. On a hit choose measurably a half-space of mass $e^{-Q}$ with displacement $rU$, $r\ge r_0:=(M/2)Q^{1/\alpha}$, by testing a countable dense set of directions. Strong posterior curvature and entropy duality give $R_{\pi_t}(Q)\le2\sqrt{SQ}$. Hence $x:=S^\beta/Q\ge (M/2)^{2\beta}$ on any hit, where $\beta:=q/(q-2)$.

Suppose the ordinary hit probability is at least $e^{-k_0}$, $k_0:=S Q^{2/q}$. Set $S_0:=S$ and $Q_0:=Q$, and take the fixed threshold $D_0$ of Lemma~\ref{lem:spectral_stopped_observation_test}. Initially $k_0\ge L:=\log(en)$, $Q_0/k_0=x^{-1/\beta}\le1$ and $S(Q_0/r_0)^2\le k_0$. In the notation $w_i:=r_i^{\alpha-1}/\sqrt{k_i/S_i}$, $F_i:=r_i^\alpha/k_i$, we have
\[
 w_0=(M/2)^{\alpha-1},\quad F_0=(M/2)^\alpha x^{-1/\beta},\quad
 k_0/S_0^\beta=x^{-2/q},\quad r_0^2/Q_0=(M/2)^2 Q^{1/\beta}.
\]
\smallskip\noindent\textit{Passing to an earlier observation.}
At step $i$ a stopping time in $[1/(2S_i),1/S_i]$ has an event of probability at least $e^{-k_i}$ in its stopped filtration. On this event the posterior has a half-space of depth at most $Q_i$ with displacement $rU$, where $r\ge r_i$. We maintain $k_i\ge L$, $Q_i\le k_i$ and $S_i(Q_i/r_i)^2\le k_i$. Write
\[
 \lambda_i:=\sqrt{k_i/S_i},\qquad w_i:=r_i^{\alpha-1}/\lambda_i,\qquad F_i:=r_i^\alpha/k_i .
\]
When $k_i\le S_i^\beta$ and $r_i^2/Q_i\ge D_0$, use Lemma~\ref{lem:spectral_stopped_observation_test}. For fixed $\eta,c>0$ it gives a unit $v$ with $|\langle v,U\rangle|\ge\eta$ with conditional probability at least $e^{-ck_i}$, for $k_i,S_i$ sufficiently large. Indeed the stated moment has a positive lower bound by the sequential formulation of that lemma. Split its integral at half that bound and use $|\langle v,U\rangle|\le1$.

On this event at least one of the two posterior means has absolute projection on $v$ at least $\eta r_i/2$. Both the posterior and its half-space restriction are log-concave. For a scalar log-concave variable $Z$, the moment comparison $\E[|Z|^2]\le C\E[|Z|]^2$ and Paley--Zygmund give $\Pr[|Z|\ge|\E[Z]|/2]\ge c'$. Thus, choosing one of the two signs, a fixed half-space with signed threshold $\eta r_i/4$ has posterior mass at least $c'e^{-Q_i}/2$ with probability at least $e^{-C_2 k_i}$ under the ordinary law. The directional hypothesis bounds its input mass by $e^{-z_i}$ with $z_i:=c_2 r_i^\alpha$ for large $r_i$. Enlarge this half-space to one of input mass exactly $e^{-z_i}$, denoted by $D$. We use $Q_i+\log(2/c')\le z_i/4$, verified below.

In the ordinary observation let $M_t:=\Pr[X\in D\mid\mathcal F_t]$ and $d_t:=\E[X\mid D,\mathcal F_t]-\E[X\mid\mathcal F_t]$. The posterior likelihood gives, in the innovation Brownian motion $W$,
\[
 \d\log M_t=\langle d_t,\d W_t\rangle-|d_t|^2\d t/2,\qquad M_0=e^{-z_i}.
\]
Before time $1/S_i$, $M_t$ reaches $e^{-z_i/4}$ with probability at least $e^{-C_2 k_i}$. In particular Doob's inequality gives $3z_i/4\le C_2 k_i$.

Partition $(0,1/S_i]$ into intervals with endpoints $1/(2S')$ and $1/S'$, where $S':=2^jS_i$, $j\ge0$. On a crossing path take the last visit to $e^{-z_i}$ before the first hit of $e^{-z_i/4}$. The intervening part of the path stays between the two levels. On its intersection with some interval $j$, the increment of $\log M$ is at least $c z_i/(1+j)^2$. This follows by summing the increments and using continuity at zero. On that interval consider the stochastic integral with integrand $d_t$ restricted to $-2z_i\le\log M_t\le-z_i/4$ and $|d_t|\le R_j$, where
\[
 R_j:=\frac{c_3 z_i\sqrt{S'}}{(1+j)^2\sqrt{k_i+j+1}}.
\]
Its quadratic variation is at most $R_j^2/S'$. Unless the strip contains a point with $|d_t|\ge R_j$, the oscillation of this integral bounds the preceding positive increment since the drift is nonpositive. The exponential martingale inequality in both signs bounds the probability of that oscillation by $4\exp(-c(k_i+j+1)/c_3^2)$. Choose $c_3$ so the sum is at most $e^{-C_2k_i}/2$. Thus for some $j$ the strip is visited with $|d_t|\ge R_j$ with probability at least $c e^{-C_2k_i}/(1+j)^2$.

Take the first such time in that interval, using its right endpoint on paths with no hit. This is a stopping time by continuity, and the hit belongs to its stopped filtration. On the hit the half-space $D$ has depth at most $2z_i$ and displacement of length at least $R_j$. Using the ordinary probability of this hit alone gives the new selection. Take
\[
 S_{i+1}:=2^jS_i,\quad r_{i+1}:=R_j,\quad Q_{i+1}:=2z_i,\quad
 k_{i+1}:=C_3(k_i+j+1)(1+j)^4 .
\]
A fixed sufficiently large $C_3$ covers the selection cost, $Q_{i+1}$ by Doob's bound, and $S_{i+1}(Q_{i+1}/r_{i+1})^2$. All constants at this step are independent of $i,j$.

Using $r_{i+1}=c_4r_i^\alpha/\lambda_{i+1}$, $k_{i+1}/k_i\le C(1+j)^5$ and $\lambda_i/\lambda_{i+1}\ge c2^{j/2}/(1+j)^{5/2}$, we obtain
\[
 w_{i+1}\ge c_1 w_i^\alpha,\quad r_{i+1}/r_i\ge c_1w_i,\quad
 F_{i+1}\ge c_1 F_i w_i^\alpha,\quad
 k_{i+1}/S_{i+1}^\beta\le C_1 k_i/S_i^\beta .
\]
These constants do not depend on $M$. Initially $Q_0/r_0^\alpha=(2/M)^\alpha$. Subsequently $Q_{i+1}/r_{i+1}^\alpha\le C_2/w_i^\alpha$, so taking $M$ large once gives the required depth condition for every crossing. The bound $r_i\ge r_0$ also absorbs the fixed scalar tail prefactor. The new covariance-threshold check is uniform at every depth, since
\[
 \frac{r_{i+1}^2}{Q_{i+1}}\ge c F_i S_i\frac{2^j}{(1+j)^5}
 \ge c' S F_0=c'(M/2)^\alpha Q^{1/\beta} .
\]
Both this and the initial $r_0^2/Q_0$ exceed the fixed threshold on increasing $M$. Choose $N:=\lceil2\log(2+\log x)/\log\alpha\rceil$. Since $x\ge(M/2)^{2\beta}$ and $C_1^N x^{-2/q}\to0$ as $x\to\infty$, we have $k_i\le S_i^\beta$ through step $N$. Increasing $M$ also gives $w_i\ge c_3 2^{\alpha^i}$, and therefore $F_N\ge c_4 F_0\exp(c_5\alpha^N)$. This exceeds the fixed upper bound from Doob's inequality for the next scalar crossing for all $x\ge (M/2)^{2\beta}$, after a final increase in $M$. Thus the probability at fixed $Q$ and on this time block is at most $e^{-S Q^{2/q}}$. Apply it at the dyadic pairs $(2^jS,2^{l+1}v)$ for $j,l\ge0$ and use monotonicity in $Q$. The sum is at most $C\exp(-c S v^{2/q})$. At $t=0$ the original directional bound gives $R_\mu(Q)\le C(Q+1)^{1/\alpha}$ by scalar entropy duality or integration of quantiles.

The stopped test is uniform for $k,S$ sufficiently large with $k\ge c\log(en)$, also for bounded $n$, by its formulation for sequences. Taking the constant in $S\ge C\log(en)$ sufficiently large ensures these lower bounds. To pass to a nonsmooth source, approximate it by a small Gaussian convolution on its affine hull and rescale by $1+o(1)$. Under a common coupling the observations converge locally uniformly, and Gaussian damping gives locally uniform convergence of the posterior in one-Wasserstein distance for positive times. Pass the strict thresholds at each fixed dyadic pair to the limit, then sum. A point mass satisfies the assertion directly.

At general scale $a:=a_\alpha(\mu)>0$, apply the lemma to $X/a$. A time $t$ in the original observation corresponds to time $a^2t$ for the normalized source. Thus the time interval is $0\le t\le1/(a^2 S)$, with the displacement and covariance thresholds multiplied by $a$ and $a^2$, respectively.

For the directional conclusion, every unit projection of $X-\E_\pi[X]$ has its upper and lower quantiles at depth $Q$ bounded in magnitude by $R_\pi(Q)$ (using the appropriate signed one-sided tail). Integrating gives the claimed uniform Orlicz bound.
\end{proof}

\begin{lemma}[Information retained by an early Gaussian observation]
\label{lem:spectral_early_renyi}
Let $1<\alpha<2$, $q:=\alpha/(\alpha-1)$ and let $\mu$ be centered and log-concave on its affine hull of dimension $n\ge1$, with $a:=a_\alpha(\mu)\in(0,\infty)$. Let $\nu$ be any probability with $\d\nu/\d\mu\le e^p$, $p\ge1$. For $s\ge C_\alpha a^2\log(en)$ and every $j\ge1$,
\[
 D_j(\nu*\gamma_s\Vert\mu*\gamma_s)
 \le C_\alpha\min\{p,j a^2 p^{2/\alpha}/s\},
\]
where $D_1$ is relative entropy and $D_j$ is the R\'enyi divergence of order $j>1$.
\end{lemma}
\begin{proof}
Normalize $a=1$ and consider ordinary observations at precisions $0<u\le 1/s$. Write $w:=\d\nu/\d\mu$, $Z_u:=\E_\mu[w(X)\mid\mathcal F_u]$ and $d_u:=\E_\nu[X\mid\mathcal F_u]-\E_\mu[X\mid\mathcal F_u]$. Under the ordinary law $\d Z_u=Z_u\langle d_u,\d W_u\rangle$ in the innovation Brownian motion. Given the observation, the changed input density relative to the posterior is $w/Z_u$ and is bounded by $e^p/Z_u$.

For $R_\pi$ from Lemma~\ref{lem:spectral_early_scale}, put
\[
 K_u:=1+\sup_{Q\ge1}(R_{\pi_u}(Q)-C_\alpha Q^{1/\alpha})_+ .
\]
The supremum can be taken at rational depths by continuity. Applying that lemma at $v=b^\alpha$ and using monotonicity below $v$ gives
$\Pr[K_u>C'_\alpha b]\le C_\alpha\exp(-c_\alpha b^{2(\alpha-1)}/u)$ for $b\ge1$. Hence
\[
 |d_u|\le K_u+C_\alpha(p+(-\log Z_u)_+)^{1/\alpha}.
\]
For $j>1$ define the probability $\xi_u$ on the observed history by the density $Z_u^j/\E[Z_u^j]$. Its denominator is at least one and its density is at most $e^{jp}$. Integrating the tail of $K_u$ against this density yields
$\E_{\xi_u}[K_u^2]\le C_\alpha(1+(ujp)^{1/(\alpha-1)})$. Also $\Pr_{\xi_u}[Z_u<e^{-z}]\le e^{-jz}$ for $z\ge0$. Thus $\E_{\xi_u}[|d_u|^2]\le C_\alpha p^{2/\alpha}$ whenever $uj\le p^{1-2/\alpha}$.

If $j/s\le p^{1-2/\alpha}$, It\^o's formula gives
\[
 \log \E[Z_{1/s}^j]
 =\frac{j(j-1)}{2}\int_0^{1/s}\E_{\xi_u}[|d_u|^2]\d u
 \le C_\alpha j(j-1)p^{2/\alpha}/s.
\]
Indeed $Z_u>0$ at positive times by the Gaussian likelihood. Stop first at $Z_u\le\epsilon$, apply the formula to its $j$th power up to that stopping time, and pass to the limit by bounded convergence on the left and monotone convergence of the nonnegative drift integrals. At zero $Z_0=1$. In the other range $Z_{1/s}\le e^p$ gives $D_j\le p$ directly. Letting $j$ decrease to one gives the assertion for relative entropy. Rescaling restores $a$.
\end{proof}

\subsection{Transport between log-concave laws}

\begin{lemma}[Transport between two log-concave laws]\label{lem:two_log_concave_laws_transport}
Let $\alpha,\zeta$ be log-concave laws on a common Euclidean space. Write $M_\xi:=\int xx^\top\d\xi(x)$ and suppose $M_\alpha,M_\zeta\preceq R^2I$. Then
\begin{equation}\label{eqn:spectral_two_law_entropy_transport}
 W_2(\alpha,\zeta)\le C R\sqrt{D(\zeta\Vert\alpha)} .
\end{equation}
\end{lemma}
\begin{proof}
First suppose both laws have positive continuous densities, and put
$p:=D(\zeta\Vert\alpha)>0$, $q:=D(\alpha\Vert\zeta)<\infty$.
We prove the preliminary bound $C R\sqrt{p(1+\log(1+q/p))}$.
Restrict both laws to a common closed ball and renormalize, using $p,q$
for the restricted entropies. On sufficiently large balls both second
moments are bounded by $H^2 I/2$, where $H:=2R$.
Let $V:=-\log(\d\zeta/\d\alpha)$. For $0\le t\le1$ minimize
\[
 \log\int e^{-tV(x)-x^\top Sx}\d\alpha(x)+H^2\tr[S]
 \qquad (S\succeq0).
\]
Jensen's inequality bounds the objective below by
$-t\E_\alpha[V]+(H^2/2)\tr[S]$. Its Hessian in any
nonzero symmetric direction $T$ is the variance of $x^\top T x$
under the normalized tilt, which is positive on the ball.
Thus its minimizer $S_t$ is unique and depends continuously on $t$
by uniform coercivity. Denote the tilted law by $\lambda_t$, its
second moment by $M_t$ and $\E_{\lambda_t}[V]$ by $m_t$.
First variations in positive rank-one directions and along $S_t$ give
$M_t\preceq H^2 I$ and $\tr[S_t M_t]=H^2\tr[S_t]$.
At both endpoints the minimizer is zero by the moment bounds. The
minimum therefore vanishes at both endpoints and its derivative is
$-m_t$, by comparison at neighboring minimizers. Consequently
$\int_0^1 m_t\d t=0$, $m_0=q$ and $m_1=-p$.
For $s<t$, writing $D_{\rm sym}(\lambda,\lambda')$ for the sum of
the two relative entropies, direct subtraction of the log densities gives
\[
 D_{\rm sym}(\lambda_s,\lambda_t)
 =(t-s)(m_s-m_t)+\tr[(S_t-S_s)(M_s-M_t)]
 \le(t-s)(m_s-m_t).
\]
Indeed $\tr[S_t M_s]\le H^2\tr[S_t]
=\tr[S_t M_t]$, and likewise with $s,t$ exchanged.
It follows that $m_t$ decreases continuously and
$\int_0^1 t\d(-m_t)=p$.

For $X\sim\lambda_s$, put $b_s:=\E[X]$ and $\Sigma:=\operatorname{Cov}(\lambda_s)$.
Since $\lambda_s$ is log-concave with positive density on the ball,
$\Sigma^{-1/2}(X-b_s)$ is isotropic and log-concave.
Applying Lemma~\ref{lem:kls_poincare} to this vector and the function
$y\mapsto f(b_s+\Sigma^{1/2}y)$ gives by the chain rule
$C_P(\lambda_s)\le C_{\rm K}\|\Sigma\|_{\rm op}\le C_{\rm K}H^2$,
since $\Sigma\preceq M_s\preceq H^2I$.
For any probability density $r$ relative to $\lambda$ one has
$W_2(r\lambda,\lambda)\le2\sqrt{C_P(\lambda)}\|r-1\|_{L^2(\lambda)}$.
Indeed the weak equation $\int\langle\nabla u,\nabla v\rangle\d\lambda
=\int(r-1)v\d\lambda$ has a solution in the mean-zero energy space
by Poincar\'e and Riesz representation, with
$\|\nabla u\|_2\le\sqrt{C_P(\lambda)}\|r-1\|_2$.
The path $(1-h+hr)\lambda$ with flux $\lambda\nabla u$ then has
Wasserstein length at most $\|\nabla u\|_2\int_0^1(1-h)^{-1/2}\d h$.
For sufficiently close $s,t$, compactness of the ball and continuity
of $S_t$ give $1/2\le r:=\d\lambda_t/\d\lambda_s\le2$. Since
$(r-1)^2\le2(r-1)\log r$, we obtain
$W_2(\lambda_s,\lambda_t)\le C H\sqrt{(t-s)(m_s-m_t)}$.
Subdivision and Cauchy--Schwarz give this bound for every interval.
If $p=0$ the restricted laws agree. Otherwise the interval from $0$
to $\delta:=p/(p+q)$ costs at most $C H\sqrt p$. On the subsequent
intervals $[s,t]$ obtained by doubling $s$ until $1$, one has
$(t-s)(m_s-m_t)\le\int_s^t u\d(-m_u)$. Cauchy--Schwarz on these
at most $1+\log_2(1/\delta)$ intervals proves the preliminary bound.
On balls increasing to the whole space both entropies converge by
integrability of the log ratios under their respective laws. The
restricted laws converge in $W_2$ by second moment convergence.

For any log-concave $\alpha$ and any target $\xi$ of finite second
moment and finite $b:=D(\xi\Vert\alpha)$, let subscripts $t$ denote
convolution with $N(0,tI)$, $t>0$. We will also use
\begin{equation}\label{eqn:spectral_reverse_heat_fiber_transport}
 W_2(\alpha,\xi)\le W_2(\alpha_t,\xi_t)
  +\sqrt{2t(b-D(\xi_t\Vert\alpha_t))}.
\end{equation}
The source posterior $K_y(\d x)$ is proportional to
$e^{-|x-y|^2/(2t)}\alpha(\d x)$. On the affine hull of $\alpha$, subtracting
$|x|^2/(2t)$ from the potential of $K_y$ leaves a convex function, as in
Lemma~\ref{lem:strong_log_sobolev}. Lemma~\ref{lem:strong_quadratic_transport}
gives $W_2(\lambda,K_y)^2\le2tD(\lambda\Vert K_y)$, and
Lemma~\ref{lem:strong_covariance} gives $\operatorname{Cov}(K_y)\preceq tI$.
This is the Hessian bound for its log partition function in the
natural parameter $y/t$, so Taylor's formula gives
$D(K_y\Vert K_z)\le|y-z|^2/(2t)$. Thus $W_2(K_y,K_z)\le|y-z|$.
Mixing the kernels along an optimal coupling of $\alpha_t,\xi_t$
costs at most $W_2(\alpha_t,\xi_t)$. At a common output with law
$\xi_t$, coupling $K_y$ with the target posterior costs at most the
square root in Eq.~\eqref{eqn:spectral_reverse_heat_fiber_transport},
by the entropy chain rule. This proves that inequality.

Finally set $d_0:=W_2(\alpha,\zeta)$ and $t:=R^2$, omitting the trivial
cases $R=0$ and $p:=D(\zeta\Vert\alpha)=0$. The smoothed laws have
positive continuous log-concave densities and second moments at most
$2R^2I$. Their forward entropy $p_t$ is at most $p$ and their
reverse entropy $q_t$ is at most $d_0^2/(2t)$, by joint convexity
applied to Gaussian kernels along an optimal coupling. Apply the
preliminary bound to the smoothed laws and then apply
Eq.~\eqref{eqn:spectral_reverse_heat_fiber_transport}. Since
$u(1+\log(1+v/u))$ increases in $u>0$ for $v\ge0$ (with value
zero at $u=0$ by continuity), $x:=d_0/(R\sqrt p)$ satisfies
$x\le\sqrt2+C\sqrt{1+\log(1+x^2/2)}$. This bounds $x$ by an
absolute constant and proves Eq.~\eqref{eqn:spectral_two_law_entropy_transport}.
\end{proof}

\subsection{Changes in raw second moments}

\begin{lemma}[Positive logarithmic changes of raw second moments]
\label{lem:cholesky_pivot_entropy_bound}
Let $\alpha,\beta$ be full-dimensional log-concave probabilities on
$\mathbb R^m$, let $D:=D(\beta\Vert\alpha)$, and fix any ordered
orthonormal coordinate system. For $\xi=\alpha,\beta$ write
$S_\xi:=\E_\xi[XX^\top]=L_\xi L_\xi^\top$ with $L_\xi$
lower triangular and positive diagonal. Then
\[
 \sum_{i=1}^m
 (\log((L_\beta)_{ii}/(L_\alpha)_{ii}))_+^2\le CD .
\]
\end{lemma}
\begin{proof}
Assume $D<\infty$. Transform both laws by $L_\alpha^{-1}$, so that
the first raw second moment is $I$. Write $\sigma_i^2$ for the
eigenvalues of the second raw moment after this transformation.

First we show that, for $u\ge C_0$ with $C_0$ an absolute constant,
the number $k$ of $\sigma_i\ge u$ is at most $CD/u$.
For $v\ge6$ let $E$ be the span of the eigenvectors for which
$v\le\sigma_i<2v$. Write $j:=\dim E$ and suppose $j\ge1$.
Let $\mu,\nu$ be the projections of the two transformed laws onto $E$,
respectively. The projected laws are log-concave. By data processing,
$D(\nu\Vert\mu)\le D$. Take independent $X\sim\mu$ and $Y\sim\nu$. For $0<t\le1/2$
let $\eta_t$ be the law of $(1-t)X+tY$. We claim that
\[
 D(\eta_t\Vert\mu)\le 2tD+4tj.
\]
Indeed, let $f$ be a log-concave density of $\mu$. For every $y$ with
$f(y)>0$, log-concavity gives
\[
 \sqrt{f(y)}\int_E\sqrt{f(x)}\d x
 \le \int_E f((x+y)/2)\d x=2^j.
\]
Taking the supremum over $y$ gives $M:=\sup f<\infty$ and
$\E_\mu[e^{V/2}]\le 2^j$, where $V:=\log(M/f)\ge0$ on $\{f>0\}$. For $V_R:=\min\{V,R\}$, nonnegativity of
the relative entropy of $\nu$ with respect to the probability measure
proportional to $e^{V_R/2}\d\mu$ gives
$\E_\nu[V_R]\le 2D+2j\log 2$. Letting $R$ increase to infinity gives
the same bound for $\E_\nu[V]$.

For $f(y)>0$, the law $\eta_{t,y}$ of $(1-t)X+ty$ has a density
concentrated on the convex set $\{f>0\}$. A change of variables and
the convexity and nonnegativity of $V$ give
\begin{align*}
 D(\eta_{t,y}\Vert\mu)
 &=-j\log(1-t)+\E[V((1-t)X+ty)-V(X)]\\
 &\le -j\log(1-t)+tV(y).
\end{align*}
Since $\nu\ll\mu$, convexity of relative entropy in its first argument
gives $D(\eta_t\Vert\mu)\le\E[D(\eta_{t,Y}\Vert\mu)]$. Averaging the
bound for $\eta_{t,y}$ and using $-\log(1-t)\le2t$ proves the claim.

Now take $t:=3/v$ and put $Z:=(1-t)X+tY$. For every unit vector $e\in E$,
$\|\langle e,X\rangle\|_{L^2}=1$ and
$v\le\|\langle e,Y\rangle\|_{L^2}\le 2v$. The triangle inequality and
its reverse give
\[
 2\le tv-(1-t)\le\|\langle e,Z\rangle\|_{L^2}
 \le 2tv+(1-t)\le7.
\]
Thus in any coupling of $\mu$ and $\eta_t$ the mean squared displacement
in each unit direction is at least one. Summing over an orthonormal
basis gives $W_2(\mu,\eta_t)^2\ge j$. The law $\eta_t$ is log-concave
as a linear image of a product of log-concave laws, and both raw
second moments are bounded by $49I$. Eq.~\eqref{eqn:spectral_two_law_entropy_transport}
therefore gives
\[
 j\le W_2(\mu,\eta_t)^2\le C D(\eta_t\Vert\mu)\le C'(D+j)/v.
\]
Set $C_0:=\max\{6,2C'\}$. For $v\ge C_0$ we obtain $j\le 2C'D/v$.
For $u\ge C_0$, summing over $v=2^r u$ for integers $r\ge0$ gives
$k\le 4C'D/u$.

On the span where $1<\sigma_i\le C_0$, both marginal raw moments
are bounded by $C_0^2 I$. Eq.~\eqref{eqn:spectral_two_law_entropy_transport}
bounds squared transport by $CD$. The scalar $L^2$ triangle
inequality in an optimal coupling gives
$\sum_{1<\sigma_i\le C_0}(\sigma_i-1)^2\le CD$.
For $\sigma_i>C_0$, integrate the preceding count against
$2\log(u)/u$ from $C_0$ to infinity, adding the boundary term
$\log(C_0)^2\#\{i:\sigma_i>C_0\}$. Hence
$\sum_i(\log\sigma_i)_+^2\le CD$.

The singular values of $L_\alpha^{-1}L_\beta$ are precisely the
$\sigma_i$. Its eigenvalues are the ratios of the triangular
diagonals. The product of the $k$ largest eigenvalue moduli is at
most the operator norm of its $k$th exterior power, the product
of its $k$ largest singular values. Equality holds for $k=m$ by
the determinant identity. Thus the logarithms of the eigenvalue
moduli are majorized by the logarithms of the singular values.
Applying the convex function $z\mapsto(z_+)^2$ proves the claim.
\end{proof}

\section{Successive projections and the depth of a large cubic coefficient}\label{sec:successive_projections}

\subsection{Main result}

We apply projections and restrictions to a Gaussian posterior at a prescribed depth. The width estimates below keep track of the change in the test at each step and the accumulated cost of the change of measure.

\begin{theorem}[A depth bound for the cubic coefficient]
\label{thm:cubic_coefficient_depth_bound}
Let $\mu$ be centered and log-concave on its Euclidean affine hull of dimension $n\ge1$, with $a:=a_{3/2}(\mu)<\infty$. Put $L:=\log(en)$ and $Q:=L^{3/7}$. For every $z\ge\log 2$,
\[
 K_\mu(z):=\frac{z}{h_\mu(z)^3}\le Ca^3\max\{1,(Q/z)^{7/5}\}.
\]
\end{theorem}
\begin{proof}
Normalize $a\le1$. At a fixed dimension bound $n$ put
$G(z):=\max\{1,(Q/z)^{7/5}\}$ and take the supremum $M$ of
$K_\xi(z)/G(z)$ over every normalized centered source $\xi$ of
positive affine dimension at most $n$ and every $z\ge\log 2$.
Theorem~\ref{thm:cubic_profile_square_root_depth} makes $M$
finite. Suppose there is a sequence of dimensions with $M\to\infty$.
For each dimension choose $\xi,p_0$ with $k:=K_\xi(p_0)\ge
MG(p_0)/2$. The same theorem gives $p_0\le\sqrt L$ eventually,
since its bound is universal above that depth. Thus
\[
 k\ge M/2,\qquad
 kp_0^{7/5}\ge M Q^{7/5}/2,\qquad
 k\le C L^{2/5}p_0^{-4/5}.
\]
In particular $p_0\ge c M^{5/3} L^{1/3}$, $k\le C L^{2/15}$,
and $L\to\infty$. Use $t:=C_2h_\xi(p_0)$, $p:=kt^3=C_2^3p_0$,
$v:=\delta kt$, $R:=c_Rkt^2$, and $E:=\eta\sqrt{k}p$ as in
Theorem~\ref{thm:cubic_profile_square_root_depth}. The estimates
above give $t\ge cL^{1/15}$, $p/E\to0$, and
$E/p^2=\eta\sqrt{k}/p\to0$.

By Theorem~\ref{thm:cubic_profile_posterior} at observation variance
$C\max\{L,p_0^{2/3}\}$, there is, after the fixed dilation, a
normalized centered root $\pi$ of inverse curvature $O(L)$ with
marked depth comparable to $p_0$ and marked perimeter divided by
mass at most $C h_\xi(p_0)$. The initial distance test in
Theorem~\ref{thm:cubic_profile_square_root_depth} gives penalized
width $V_0\ge ckt^2$. We verify the moment bound on the whole
construction with this new $G$. At depth $z\ge\log2$ the definition
of $M$ gives
\[
 \frac{1}{h_\pi(z)}
 \le M^{1/3}(z^{-1/3}+Q^{7/15}z^{-4/5}).
\]
Integrating from $\log2$ bounds both deviations from the median of
every $1$-Lipschitz root test at probability $e^{-z}$.
Integrating its two tails to center at the mean gives the bound
\[
 H(z):= C M^{1/3}(z^{2/3}+Q^{7/15}z^{1/5})\qquad(z\ge1).
\]
Since $M\le2k$ and $M Q^{7/5}\le Ck p^{7/5}$, we have
\[
 \frac{tH(E)}{E}
 \le C((p/E)^{1/3}+(p/E)^{4/5})=o(1).
\]
At original order-two cost at most $C_D E$, Cauchy--Schwarz
therefore bounds the absolute deviation of a retained latent test
about its root mean by $H(C_D'(E+1)+2Y)$ in distribution, with
$Y$ a unit exponential. Since $H(z)/z$ decreases, $8t$ times this
bound is $o(1)(E+Y)$. Centering at the current mean and integrating
the exponential gives centered log moments $o(E)$ for
$|\lambda|\le 8t$. The independent physical Gaussian adds at
most $O(vt^2)=O(p)=o(E)$ to these log moments.

At each retained state with bounded raw operators, the local
quadratic moment bound follows from ordinary Poincar\'e and
conditional Gaussian concentration. At width $V\ge V_0/2$, the
temperature Hessian error from
Theorem~\ref{thm:cubic_profile_square_root_depth} is
$O(E/p^2+\delta/t+1/(kt^2))=o(1)$. Its band estimates thus give
interior temperatures $u\asymp t$, $w\asymp1/(kt)$, the separation
exceptions, the weak fourth likelihood moment, the positive
order-two cost $o(E)$, and $tV=o(E)$. In particular, if $d$ is
the norm of the difference of the two latent barycenters and $W$
is the calibrated mean length, then $W\ge V$. The upper score
estimate and the curvature lower bound $c/L$ give
$d^2\ge c V^3/(Lt)$. Consequently, throughout this band,
\[
 \frac{vd}{\sqrt{k}}
 \ge c(V/R)^{3/2}\frac{k^{5/6}p^{7/6}}{\sqrt L}
 \ge c(V/R)^{3/2} M^{5/6}.
\]
The last inequality uses $Q^{7/6}=\sqrt L$. This verifies the
diverging signal in Lemma~\ref{lem:joint_temperature_short_tilt},
uniformly on every tested prefix. It applies also to the whole ball
of provisional tilts around a main checkpoint. Indeed multiplying
the ordinary and comparison lifts by $e^{\xi^\top Z}$ and
$e^{2\xi^\top Z}$ changes each log partition function by
$O_D(1)$, by the bounded incoming raw operators and the scalar
log-concave exponential moment. For the new ordinary lift, its
order-two cost relative to the root is still bounded by the new
comparison log partition function minus twice the new ordinary log
partition function. Both virtual raw operators stay bounded since
their directional second moments are controlled by Cauchy--Schwarz,
the exponential moment, and the directional fourth moment before
the tilt. The curvature persists under every exponential tilt.
Hence the same root moment, band and barycenter estimates apply to
every virtual optimizer whose width is at least the incoming width.

Use Lemma~\ref{lem:joint_temperature_short_tilt} at the main checkpoints.
The passing auxiliary projections retain the squared-tilt credit of
Lemma~\ref{lem:cubic_superlinear_short_projections}, with log
debit at most $Cr(1+(t/k)^{2/3})/(kt)$ for auxiliary rank $r$.
At an auxiliary checkpoint first test the top positive raw axis.
If this test fails, start a primary restriction on that axis and end the current purge
sequence. Otherwise test the proposed auxiliary space as usual.
The passing top test gives the positive raw operator bound used
with the upper score bound in the auxiliary estimate. The lower estimate
on $d$ in the proof of that lemma concerns its main barycenter
move. Lemma~\ref{lem:adaptive_clipping_dimension} maintains the two
raw operators and the original order-two bound up to and including
the first completed crossing of squared short intensity $S_*=E$ or
ordinary restriction cost $B_*=E$. Its hard threshold and budget
$E:=\eta\sqrt{k}p$ are the ones used here. Increasing its fixed
hard-test exponent only adds $O(\log(ekt))=o(kt)$ to the primary
marked log cost.

If a preliminary short factor in a direction $e$ is followed
immediately by a primary restriction, include $e$ in the prescribed
space of that restriction. No subsequent short factor is selected
before the terminal projection, which erases $e$ as well. Charge the
factor once to the preceding short group and record its squared
intensity once in $S_*$. The incoming retained laws of the two
original lifts have bounded raw operators. A bounded small factor
on $e$ changes each raw operator by $O_D(|h|)$ and each group
normalizer by $O_D(1)$, as in the bounded-energy group estimate in
Lemma~\ref{lem:raw_ranks_for_positive_affine_updates}. One may use the fixed
slack in the raw cutoff during this incomplete group. At the end
of the primary both raw operators are reset to $D/8$. The prescribed primary space here is exactly the tested
line. All short directions in distinct erased spaces remain
orthogonal, including the one immediately before a primary.
The successive bin axes are also mutually orthogonal. The
bounded-energy group and original-divergence estimates require
these two orthogonality statements separately. The provisional tilt
can close the last energy group before a primary, or occupy a group
of its own, adding at most one group per primary. On this incomplete
group allow the incoming raw bound $2D+O_D(r_*)$ and the bounded
overshoot $S_*\le E+O(1)$ used in the restriction lemma.
A passing signed continuation on the same line is recorded as a
single exponential tilt of length at most $r_*+h_1$. Each failed
top-axis test at an auxiliary checkpoint has the same marked and
ordinary cost bounds as any other primary and ends at the same
reset bound. Thus the rank, prefix and partition estimates in
Lemma~\ref{lem:adaptive_clipping_dimension} apply with the same
orders of magnitude.

Choose $\eta$ sufficiently small, so all the auxiliary and
restriction debits on each prefix total at most $V_0/4$ in width
units. Write $Y_j$ for the current width $V_j$ plus these
cumulative debits. As long as each preceding state is in the band,
$Y_j$ is nondecreasing, and $V_j\ge3Y_j/4\ge3V_0/4$.
This maintains the band by induction. Each completed passing short
operation earns at least $c s_i/t$ in adjusted width for its squared
intensity $s_i$, by the main and auxiliary estimates above. Each
completed restriction of ordinary log cost $b_i$ earns at least
$cb_i/t$. When the restriction follows a preliminary main factor,
its initial width is at least the incoming width and its primary
cost $b_i\ge ckt$ also covers the bounded squared intensity of
that factor. Split its credit between these two accounts. Summing
over the completed operations yields
\[
 S_*+B_*\le Ct(Y_j-Y_0)\le CtY_j=o(E),
\]
since $tY_j\le4tV_j/3=o(E)$. This excludes either crossing.
Each main projection or primary
restriction erases a dimension, and an emergency with no erasure
follows a nonempty sequence of erasures. At dimension zero the
penalized width is nonpositive, contradicting $V_j\ge3V_0/4$.
This bounds $M$ by a universal constant. Dilation restores $a^3$.
\end{proof}

\subsection{Temperature variation and scalar erasure}

\begin{lemma}[Loss of Laplace width under an orthogonal projection]
\label{lem:recursive_projected_width}
Let $P$ be the joint law of independent $Z\sim\sigma$ and
$N\sim\gamma_v$, where $\gamma_v$ is centered Gaussian with covariance
$vI$ on a finite-dimensional Euclidean space. Put $X:=Z+N$. Let
$E$ be a subspace, $P_E$ the orthogonal projection onto $E$, and
$\Pi:=I-P_E$. Write $\rho':=\mathcal L_P(\Pi X)$.
Let $M_+,M_-$ be joint laws of $(Z,N)$ with finite second moments
and finite relative entropy with respect to $P$. Suppose that some
$1$-Lipschitz $f$, $a\in\mathbb R$ and $R>0$ satisfy
\[
 M_+(f(X)<a+R)+M_-(f(X)>a)\le\epsilon .
\]
For $u,w>0$ with $8v\max\{u,w\}\le R$, and any fixed $z_0$, one has
\begin{align*}
 &\sup_{\operatorname{Lip}(l)\le1}
 (\log\E_{\rho'}[e^{ul}]/u+\log\E_{\rho'}[e^{-wl}]/w)\\
 &\quad\ge \E_{M_+}[f(X)]-\E_{M_-}[f(X)]
 -\frac{D(M_+\Vert P)}u-\frac{D(M_-\Vert P)}w\\
 &\qquad -\frac4R\sum_{i\in\{+,-\}}\E_{M_i}[|P_E(Z-z_0)|^2]
          -R\epsilon .
\end{align*}
\end{lemma}
\begin{proof}
Let $M'_i:=\mathcal L_{M_i}(\Pi X)$ for $i\in\{+,-\}$.
Applying the entropy variational inequality to the two terms and
then Kantorovich duality gives the lower bound
\[
 W_1(M'_+,M'_-)-D(M'_+\Vert\rho')/u-D(M'_-\Vert\rho')/w .
\]
We compare the transport distance to the full expectation gap.
Take an optimal coupling of $M'_+,M'_-$ and at each endpoint lift
to $S:=(Z,\Pi N)$ using its conditional law given $\Pi X$. Given
the two values of $S$, couple the two erased noises through a common
$\gamma_{v,E}$, the centered Gaussian of covariance $vI$ on $E$.
More precisely, for each endpoint couple this Gaussian optimally
in squared distance to the conditional law of $P_E N$ given $S$
under $M_i$, then glue the two couplings along their Gaussian
coordinate. These conditional optimal couplings admit measurable
versions on Euclidean spaces. The resulting full pair has marginals
$M_+$ and $M_-$ and retains the chosen optimal projected coupling.

Write $\Delta$ for the difference of the two coupled values and
put $\delta_i:=D(M_i\Vert P)-D(M'_i\Vert\rho')$. Under $P$ the
erased Gaussian is independent of $S$, and $\Pi X$ is a function
of $S$. The entropy chain rule and data processing bound the
expected conditional relative entropy of that erased noise by
$\delta_i$. The Gaussian quadratic transport inequality and
$|x-y|^2\le2|x-z|^2+2|y-z|^2$ now give
\[
 \E[|P_E\Delta N|^2]\le 4v(\delta_++\delta_-).
\]
For $v=0$ the erased noises vanish and this bound also holds.
Consequently
\[
 \E[|P_E\Delta X|^2]\le
 4\sum_i \E_{M_i}[|P_E(Z-z_0)|^2]+8v(\delta_++\delta_-).
\]
If $|\Delta X|\ge R$, the identity for a difference of squares
bounds $|\Delta X|-|\Pi\Delta X|$ by $|P_E\Delta X|^2/R$.
If $|\Delta X|<R$, this difference is at most $R$ and the
Lipschitz property forces at least one of the two exceptional
events in the hypothesis. Taking expectations and using
$|\Delta X|\ge f(X_+)-f(X_-)$ proves the desired estimate, since
$\delta_+/u+\delta_-/w$ pays $8v(\delta_++\delta_-)/R$.
\end{proof}

\begin{lemma}[Latent barycenter separation in a temperature interval]
\label{lem:recursive_band_signal}
Fix $c_0>0$, $C_0\ge1$ and $P_0\ge1$.
Let $L\ge1$, $k\ge L^{3/10}$ and $1\le t\le C_0k^{1/3}$.
Let $Z\sim\sigma$ be centered and log-concave on its Euclidean affine
hull, with curvature at least $1/s$, $s\le C_0L$, and
$C_P(\sigma)\le P_0$ for fixed $P_0\ge1$. A uniform covariance
bound suffices for this last hypothesis by Lemma~\ref{lem:kls_poincare}
after whitening. Suppose that $\sigma$
is obtained, up to centering, by projecting a tilt of a centered
log-concave law $\xi$ with directional $\psi_{3/2}$ scale at most one.
Assume the logarithm of the second density moment of this tilt
relative to $\xi$ is at most $C_0k$. Set
\[
 A_{\tau,f}(h):=\log\E_\tau[e^{h(f-\E_\tau[f])}],\quad
 v:=\delta k,\quad b:=2P_0+1+v/2,\quad
 \rho:=\sigma*\gamma_v,\quad w_0:=1/k ,
\]
where $\gamma_v$ has covariance $vI$. Suppose
$A_{\sigma,f}(h)\le C_0kt^3$ for every $1$-Lipschitz $f$ and
$|h|\le 4t$.
There are constants $D,A,\delta>0$ depending only on $C_0,c_0,P_0$,
which may be fixed for all such sources and temperatures, with the
following properties for sufficiently large $k$. Maximize
\[
 \frac{A_{\rho,f}(u)}u+\frac{A_{\rho,f}(-w)}w-b(u+w)
       -Dk(u-t)^2-Ab(w-w_0)^2/w_0
\]
over $1$-Lipschitz $f$, $t/2\le u\le2t$ and $w_0/2\le w\le2w_0$.
Suppose this penalized supremum is at least $c_0kt^2$.
A maximum is attained, and at every maximum both temperatures are
interior. Center $f$ under $\rho$. Tilt the independent pair
$(Z,N)$, $N\sim\gamma_v$, by $e^{uf(Z+N)}$ or $e^{-wf(Z+N)}$
to obtain $Q_+,Q_-$, respectively. Write $m_\pm:=\E_{Q_\pm}[Z]$,
$d_*:=|m_+-m_-|$, $L_-:=\d(Q_-)_Z/\d\sigma$ and
$g(z):=\E_N[f(z+N)]$. Then
\[
 d_*^2\ge c k^3t^5/(s+v),\qquad
 u(\operatorname{sd}_\sigma(g)+w\sqrt v+w)
       +(u/w)\|L_--1\|_{L^2(\sigma)}\le C k^{-1/3}d_* .
\]
Write $\nu_\pm$ for the respective laws of $Z+N$, and
$a:=(A_{\rho,f}(u)-A_{\rho,f}(-w))/(u+w)$. Then $a\ge ckt^2$,
\[
 \Pr_{\nu_-}[f>a/2]\le Ce^{-ckt^2},\qquad
 \Pr_{\nu_+}[f<3a/4]\le Ce^{-ckt^3}.
\]
For every unit $e$,
$\Pr_{Q_+}[|e^\top Z|>x]\le\min\{1,C\exp(Ckt^3-cx^{3/2})\}$.
In particular the physical lower and upper endpoints of a calibrated
coupling are at distance at least $a/4$ except with probability
$Ce^{-ckt^2}$. All constants are independent of the projected dimension.
\end{lemma}
\begin{proof}
Write $A_f(h):=A_{\rho,f}(h)$. Conditional Gaussian concentration
applied before integrating in $Z$ gives $A_f(h)\le C kt^3$ for
$|h|\le4t$. The same argument and Poincar\'e iteration for the
$1$-Lipschitz Gaussian average give $A_f(h)\le b h^2$ for
$|h|\le P_0^{-1/2}$. These estimates hold uniformly for
$0<\delta\le1$. Choose $D$ large using the first
estimate so that both endpoints in $u$ have smaller objective.
The entropy $I_-:=D(\nu_-\Vert\rho)$ satisfies
$I_-\le A_f(-2w)\le4bw^2$. Thus the unpenalized $w$ derivative
is $I_-/w^2-b\in[-b,3b]$. Fix $A\ge5$ to exclude the endpoints in
$w$. Positive curvature, the compact temperature interval and local
uniform compactness after subtracting $f(0)$ give attainment by
Gaussian domination. The remaining choice of $\delta$ is made below.

In the notation $I_+:=D(\nu_+\Vert\rho)$, convexity gives
$I_+\le A_f(2u)\le Ckt^3$. Pure second variation in $u$ gives
$\Var_{\nu_+}[f]\le2Dku+2I_+/u^2\le Ckt$.
Also $\Var_{\nu_-}[f]\le Cb$ by Cauchy--Schwarz. Indeed the weak density has bounded $L^2(\rho)$ norm, and the fourth
centered moment of $f$ under $\rho$ is at most $Cb^2$ by Poincar\'e
for the product of $\sigma$ and $\gamma_v$. Put $h_\pm:=\d\nu_\pm/\d\rho$.
The same small-temperature bound gives $\|h_--1\|_2\le Cw\sqrt b$.
The positive objective implies $A_f(u)/u\ge bu+c kt^2$, since
$A_f(-w)/w\le bw$. In particular $a\ge ckt^2$. Chernoff at a
sufficiently small fixed positive temperature, then Cauchy--Schwarz
with $h_-$, bounds $\Pr_{\nu_-}[f>a/2]$ as claimed
because $b\le C(1+\delta k)$. On $f<3a/4$ one has
$h_+/h_-\le e^{-(u+w)a/4}$, proving the other physical tail bound.

First variation in $f$ gives
$\int (l-f)\d(\nu_+-\nu_-)\le0$ for every $1$-Lipschitz $l$.
Thus in an optimal coupling $X\sim\nu_-,Y\sim\nu_+$ we have
$Y-X=rG$, where $r:=|Y-X|=f(Y)-f(X)$ and
$G:=\nabla f(X)=\nabla f(Y)$ almost surely. Indeed both marginals
are absolutely continuous and equality forces the endpoint gradients
on each nonzero segment. Put $W:=\E[r]$, $T:=\E[G]$ and
$C_\pm:=\operatorname{Cov}_{\nu_\pm}(f,\nabla f)$.
The entropy identity gives
$W=A_f(u)/u+A_f(-w)/w+I_+/u+I_-/w$.
Consequently $W':=W-v(u+w)\ge ckt^2$ after decreasing $\delta$,
$W\le Ckt^2$ and $\|r-W\|_2\le C\sqrt{kt}$.

Write $V:=-\log(\d\rho/\d x)$ and
$S:=\operatorname{sym}\E[G(\nabla V(Y)-\nabla V(X))^\top]$.
Convolution gives $I/(s+v)\preceq D^2V\preceq I/v$, by
log-concave marginalization and Gaussian differentiation. Translate
the test by $y$ and vary $(u,w)$ along $(u+z,w-z)$.
The spatial block of the Hessian is $S-(u+w)TT^\top$ and its mixed
column is $C_+-C_-$. Indeed the spatial derivative is the difference
of endpoint mean gradients, and differentiating it on the translated
reference densities uses $\E_{\nu_+}[\nabla V]=uT$ and
$\E_{\nu_-}[\nabla V]=-wT$. Both signed Gibbs temperatures increase
along the indicated line. Differentiation for Lipschitz $f$ follows
by moving spatial derivatives onto the density, whose Hessian bound
and Gaussian tails ensure integrability. Minus the pure $z$ derivative
of order two, denoted $D_0$, is nonnegative and satisfies
$D_0\le 2Dk+2Ab/w_0+2I_+/u^3+2I_-/w^3\le C(k+b/w_0)$.
Calibration and Gaussian integration by parts give the exact identity
$W'T=m_+-m_--C_++C_-$.
Since $k\to\infty$, we have $W'^2\ge2(u+w)D_0$ for all large
$k$ after fixing $\delta$ sufficiently small. Negative semidefiniteness
of the joint Hessian and completion of the square give
\[
 S\preceq
 \frac{(u+w)(m_+-m_-)(m_+-m_-)^\top}{W'^2-(u+w)D_0}.
\]
If $D_0=0$, its mixed column vanishes and the same inequality follows
from the spatial block. Since $\tr[S]\ge W/(s+v)$, taking traces
gives the asserted lower bound on $d_*^2$.

For each unit $e$, Cauchy--Schwarz with the original tilt and
integration of the directional tail imply
$\|e^\top Z\|_{L^q(\sigma)}\le C(q+k)^{2/3}$ for $q\ge1$,
including the subtraction of the projected mean. At either Gibbs endpoint
the logarithm of the second latent density moment relative to $\sigma$
is at most $Ckt^3$ by conditional Jensen and $A_f(2u),A_f(-2w)$.
This gives the claimed upper latent tail. For a rank-$j$ orthogonal
projection $P$, Poincar\'e applied in an orthonormal basis of its range
gives $\E_\sigma[|PZ|^2]\le jP_0$. Applying Lemma~\ref{lem:euclidean_moment_comparison}
to $PZ$ with $p=q$ and using the directional bound above gives
$\||PZ|\|_{L^q(\sigma)}\le C(\sqrt j+q^{2/3})$ for $q\ge C k t^3$.
Markov at each such $q$, followed by Cauchy--Schwarz with the
endpoint densities and tail integration, yields
$\|PZ\|_{2,Q_\pm}\le C(\sqrt j+(kt^3)^{2/3})$.
For $d_P:=\|PG\|_2$, integration by parts in the Gaussian noise gives
$\|PN\|_{2,Q_\pm}\le\sqrt{vj}+v|r_\pm|d_P$,
where $r_+:=u$ and $r_-:=-w$. Lift the physical endpoints to their
conditional latent variables. The identity $Y-X=rG$ and
$\|r-W\|_2\le C\sqrt{kt}$ show that
$W'd_P\le C(\sqrt{kt}+\sqrt{(1+v)j}+(kt^3)^{2/3})$. Hence,
with $M:=\E[GG^\top]$,
\[
 \tr[PM]\le C(k^{-2/3}+j/(kt^4)),\qquad
 \|M\|_{\rm HS}\le C(k^{-2/3}+k^{-1/2}t^{-2}).
\]
Indeed the eigenvalues above $2C/(kt^4)$ have total mass at most
$2Ck^{-2/3}$, and the remaining squared eigenvalues sum to at most
$2C/(kt^4)$ since $\tr[M]\le1$. Taking a rank-one projection also
gives $|T|^2\le C k^{-2/3}$. The exact $W'T$ identity and the
endpoint variance estimates improve this to
\[
 |T|\le C d_*/(kt^2)+C k^{-5/6}/t^{3/2}.
\]

For completeness, let $H_\pm$ be the mean distributional Hessians
of $f$ against $(h_\pm-h_\mp)_+\rho$, defined by integration by
parts. Set $D_H:=H_--H_+=(u+w)M-S$, using the Gibbs scores. Couple
the residual measures by calibrated transport and let $J$ be the
unnormalized integral of the reciprocal transport length.
When the lower endpoint has $f\le a/2$, the length is at least $a/2$.
On $a/2<f<a$, its density divided by $a-f$ is at most $(u+w)h_-$.
The lower endpoint tail above shows $J\le C/(kt^2)$.
Translating the endpoints separately and differentiating the
Lipschitz inequality twice gives
$y^\top H_+y-x^\top H_-x\le J|y-x|^2$.
The excess densities are in $W^{1,1}$, so moving one derivative
to the densities justifies the Hessians, and $1/r$ dominates the
symmetric second difference of the Euclidean norm up to a constant.
Thus $D_H\succeq0$, and in an eigenbasis of $H_-$ the scalar
discriminant gives $\lambda_i^2\le(J+\lambda_i)(D_H)_{ii}$.
Consequently $\|H_-\|_{\rm HS}\le\sqrt{J\tr[D_H]}+\|D_H\|_{\rm HS}$.
The spatial Hessian bound and $\tr[S]\ge0$ yield
$\|S\|_{\rm HS}\le2(u+w)|T|^2$ and $\tr[D_H]\le u+w$.

One also has $\|\E_\rho[D^2f]-H_-\|_{\rm HS}\le Cw+Ce^{-ckt^2}$.
For the density difference $1-h_-$ this follows by integration by
parts, $\|h_--1\|_2\le Cw\sqrt b$, and
$\E_\rho[\nabla V\nabla V^\top]\preceq I/v$, testing against any
matrix with Hilbert--Schmidt norm one. Differentiating $h_-$ costs
at most $w$. The overlap $\min\{h_+,h_-\}$ has integral at most
$Ce^{-ckt^2}$ by splitting at $a/2$, and exponentially small $L^2$
norm by interpolation with the bounded $L^4$ norm of $h_-$. Its
gradient costs at most $(u+w)\int\min\{h_+,h_-\}\d\rho$.
It follows that
\[
 \|\E_\sigma[D^2g]\|_{\rm HS}
 \le C((kt)^{-1/2}+tk^{-2/3}+k^{-1/2}/t+w),
\]
since $\E_\sigma[D^2g]=\E_\rho[D^2f]$.
Applying Bessel's inequality in the second Gaussian chaos to each component of $\nabla f$
gives $\|D^3g\|_{\rm HS}\le\sqrt2/v$. Three applications of
Poincar\'e, first to $g$, then componentwise to $\nabla g$ and
$D^2g$, show
\[
 \operatorname{sd}_\sigma(g)
 \le C(|\E_\sigma[\nabla g]|+\|\E_\sigma[D^2g]\|_{\rm HS}+1/v).
\]
Here $|\E_\sigma[\nabla g]-T|\le\|1-h_-\|_1\le Cw\sqrt b$.
Combining the bounds gives
\[
 u(\operatorname{sd}_\sigma(g)+w\sqrt v+w)
 \le C(d_*/(kt)+k^{-5/6}/\sqrt t
          +t^2k^{-2/3}+t/\sqrt k).
\]
For $g_-(z):=-w^{-1}\log\E_N[e^{-wf(z+N)}]$, conditional Gaussian
concentration gives $\sup_z|\nabla g_-(z)-\nabla g(z)|\le Cw\sqrt v$
by Cauchy--Schwarz with the density of the weak Gaussian tilt.
Thus $\operatorname{sd}_\sigma(g_-)\le\operatorname{sd}_\sigma(g)+Cw\sqrt v$.
The function $g_-$ is $1$-Lipschitz and $L_-$ is its normalized
exponential tilt at $-w$. A first-order Taylor expansion and the uniform
Poincar\'e exponential bound on $g_--\E_\sigma[g_-]$ give
$\|L_--1\|_2\le Cw(\operatorname{sd}_\sigma(g_-)+w)$.
Finally $d_*\ge c k^{-1/6}t^{5/2}$ because $s+v\le Ck^{10/3}$.
The four terms on the right, divided by $d_*$, are bounded respectively
by $C/(kt)$, $Ck^{-2/3}/t^3$, $Ck^{-1/2}/\sqrt t$ and
$Ck^{-1/3}/t^{3/2}$. This proves the stated ratio.
\end{proof}

\subsection{Tilt budgets and raw second moments}

\begin{lemma}[Barycenter and weak endpoint at higher temperatures]
\label{lem:high_temperature_barycenter_and_weak_endpoint}
In Lemma~\ref{lem:recursive_band_signal} allow all $t\ge1$ and all
sufficiently large $k$, independently of $s$ and $L$. Allow the
order-two divergence of the original tilt to be at most $C_0kt^3$.
The attainment, interiority, endpoint tail bounds and lower bound
$d_*^2\ge c k^3t^5/(s+v)$ still hold. The upper bound for the weak
endpoint becomes
\[
 u(\operatorname{sd}_\sigma(g)+w\sqrt v+w) +(u/w)\|L_--1\|_{L^2(\sigma)} \le C d_*(\frac{1}{kt} +\frac{\sqrt{s+v}}{k^{13/6}\sqrt t} +\frac{\sqrt{s+v}}{k^2t^{3/2}}).
\]
The ordinary law also satisfies $\Pr_\rho[f>a/2]\le C e^{-ckt^2}$.
\end{lemma}
\begin{proof}
Use the proof of Lemma~\ref{lem:recursive_band_signal} through its
joint second variation. With its notation, $W'\ge ckt^2$ and
$D_0\le C(k+\delta k^2)$, so $(u+w)D_0/(W')^2\le
C/(kt^3)+C\delta/t^3$. Thus the same fixed choice of $\delta$
works for all $t\ge1$. The ordinary tail bound follows from the
small-temperature Chernoff estimate there before changing to the
weak law. The order-two comparison now gives
$\|e^\top Z\|_{L^j(\sigma)}\le C(j+kt^3)^{2/3}$ for centered $Z$ and
every unit $e$. The Euclidean moment comparison is used only at
orders $j\ge Ckt^3$. Consequently the projected latent moment bound
and all the subsequent estimates of $T$ and $\E_\sigma[D^2g]$ in
that proof hold with the same constants. Before its last substitution
the weak endpoint estimate is at most
\[
 C(d_* /(kt)+k^{-5/6}/\sqrt t+t^2k^{-2/3}+t/\sqrt k).
\]
Dividing the last three terms by the lower bound
$c k^{3/2}t^{5/2}/\sqrt{s+v}$ proves the assertion, since
$k^{-7/3}t^{-3}\le k^{-2}t^{-3/2}$.
\end{proof}

\begin{lemma}[Directional second moments of the calibrated transport]
\label{lem:recursive_calibrated_angular_moment}
Under the hypotheses of Lemma~\ref{lem:high_temperature_barycenter_and_weak_endpoint}, let
$(X,Y)$ be the calibrated coupling of the weak and positive physical
endpoints in Lemma~\ref{lem:recursive_band_signal}. Write
$G:=\nabla f(X)=\nabla f(Y)$, $M:=\E[GG^\top]$, $z_0:=\E_\sigma[Z]$ and
\[
 K_\pm:=\E_{Q_\pm}[(Z-z_0)(Z-z_0)^\top].
\]
Then
\[
 M\preceq \frac{C(K_++K_-)}{k^2t^4}+C e^{-c kt^2}I.
\]
In particular, every orthogonal projection $P$ of rank $j\ge1$ satisfies
\[
 \tr[PM]\le C(k^{-2/3}+j/(k^2t^4)),
 \qquad \|M\|_{\rm HS}\le C(k^{-2/3}+1/(kt^2)).
\]
\end{lemma}
\begin{proof}
Write $r:=|Y-X|$, so that $Y-X=rG$. Lift $X$ and $Y$ to latent
endpoints $Z_-$ and $Z_+$ using their conditional laws. Given the
physical endpoint $x$, the Gibbs density is constant on the fiber.
Consequently the conditional mean of the added Gaussian equals
$v\nabla V(x)$ at either endpoint, where $e^{-V}$ is the ordinary
physical density. Fix a unit vector $e$ and put $b_e:=e^\top M e$,
$q_e:=e^\top(K_++K_-)e$. The variable $G$ is a function of either
endpoint. Thus the coupling and the conditional mean formula give
\[
 \E[r(e^\top G)^2]
 =\E[(e^\top(Z_+-Z_-))(e^\top G)]+v e^\top S e,
\]
where $S$ is the symmetrized score matrix in
Lemma~\ref{lem:recursive_band_signal}. The first term is at most
$\sqrt{2q_e b_e}$ by Cauchy--Schwarz. Put $d:=m_+-m_-$.
The joint second variation in the same lemma, as applied in
Lemma~\ref{lem:high_temperature_barycenter_and_weak_endpoint}, yields
$S\preceq C t dd^\top/(k^2t^4)$.
Jensen's inequality gives $(e^\top d)^2\le2q_e$.

For $R:=c_0kt^2$ with $c_0>0$ sufficiently small,
$\Pr[r<R]\le C e^{-c kt^2}$ by endpoint separation. Since
$|G|\le1$ and $v=\delta k$, it follows that
\[
 b_e\le C e^{-c kt^2}
       +\frac{C\sqrt{q_e b_e}}{kt^2}
       +\frac{Cq_e}{k^2t^5}.
\]
Young's inequality and $t\ge1$ give the matrix bound. The projected
latent moment estimate in Lemma~\ref{lem:high_temperature_barycenter_and_weak_endpoint}
gives $\tr[P(K_++K_-)]\le C(j+(kt^3)^{4/3})$.
Taking the trace against $P$ proves the first scalar estimate, since
$e^{-ckt^2}\le C/(k^2t^4)$. The eigenvalues of $M$ exceeding
$2C/(k^2t^4)$ have total mass at most $2Ck^{-2/3}$ by that estimate.
The remaining squared eigenvalues sum to at most $2C/(k^2t^4)$
because $\tr[M]\le1$. This proves the Hilbert--Schmidt estimate.
\end{proof}

\subsection{Projection ranks and the energy of the current width}

\begin{lemma}[Subdividing a simultaneous raw moment projection]
\label{lem:raw_moment_projection_subdivision}
Let two positive semidefinite matrices live on a common Euclidean
space. At the beginning of a sequence of operations both have
operator norm at most $D_0$. Fix a threshold $D>0$ and an even
integer $m$. While the span of their two eigenspaces above $D$
has dimension greater than $m$, select a space $F$ containing
the first $m/2$ eigenvectors, in decreasing eigenvalue order, of
each matrix. Choose $F$ as the span of those vectors. Replace
each matrix by its compression onto $F^\perp$ after a perturbation
of Hilbert--Schmidt norm at most $b$. The perturbation can depend
on $F$, and the new matrices are positive semidefinite.

Assume up to each tested state that both raw matrices have at
most $Q$ eigenvalues above $D/2$, and that $C b\sqrt Q/D<m/4$
for a sufficiently large absolute $C$. If $N$ such operations
are started before the first state where the span has dimension
at most $m$, every prefix satisfies
\[
 N\le C Q/m,\qquad
 \max_{\lambda=1,2}\{\|S_{\lambda,N}\|_{\rm op}\}
 \le D_0+C b(1+\sqrt{Q}/m).
\]
When the actual span has dimension at most $m$, erasing that span
after one more perturbation of Hilbert--Schmidt norm at most $b$
leaves both raw norms at most $D+b$.
\end{lemma}
\begin{proof}
Write $l:=m/2$. In every unfinished state at least one matrix has at
least $l$ eigenvalues above $D$. Use
$\phi(x):=\min\{1,(2x/D-1)_+\}$ and the sum of the two traces
of $\phi$. Pure compression removes at least $l$ units of this
potential. At a state of active rank at most $Q$ the comparison
between its new matrices and the pure compression changes the
potential by at most $C b\sqrt Q/D$ by Hoffman--Wielandt. In
this comparison it suffices to have the active-rank bound on the
post-operation matrices and on the pure compressions, the latter
inheriting it from the pre-operation matrices. The initial
potential is at most $2Q$, which proves the bound on $N$.

For a positive semidefinite matrix $A$ put
$K_r(A):=r^{-1}\sum_{j=1}^r\lambda_j(A)$ in decreasing order.
After removing a space that contains the first $l$ eigenvectors,
the largest $r$ remaining eigenvalues have average at most
$K_{r+l}(A)$ by the min--max principle. Hoffman--Wielandt
bounds the change in this average from the perturbation by
$b/\sqrt r$. For either matrix and any valid $r$ this gives
$K_r(S_{i+1})\le K_{r+l}(S_i)+b/\sqrt r$. Iterate from the
last state with $r=1$; all indices exist since each operation
removes at least $l$ dimensions. The resulting estimate is
\[
 \|S_N\|_{\rm op}\le D_0+b\sum_{i=0}^{N-1}(1+il)^{-1/2}
 \le D_0+b(1+2\sqrt{N/l}).
\]
The preceding bound on $N$ proves the assertion. The final
compression leaves both unperturbed norms at most $D$ and its
perturbation costs at most $b$ in operator norm.
\end{proof}

\begin{lemma}[Raw moments and likelihoods for subdivided affine updates]
\label{lem:cubic_affine_auxiliary_rank_budget}
Let $\pi$ be centered and log-concave on its affine hull with
$a_{3/2}(\pi)\le1$. Choose $D$ exceeding $64$ times the larger
of one and the raw moment norm of $\pi$. Fix $0<\epsilon<1/3$,
$S_*:=k^{1+\epsilon}$, and an even integer $m$ with
$S_*^{3/4}/m=o(1)$. In particular $m$ may be the largest even
integer below $c_m k$ for any fixed $c_m>0$. Consider consecutive common
orthogonal erasures, with each tilt vector $h_i e_i$ lying in the
space erased by that operation; directions $e_i$ have norm one.
Pure projections correspond to zero tilt. Allow either multiplier
\[
 W_i(x):=e^{h_i c_i}(1+h_i(e_i^\top x-c_i))_+
       \quad\hbox{or}\quad W_i(x):=e^{h_i e_i^\top x},
\]
where the shift $c_i$ may depend on the current state and has
absolute value at most $\sqrt{2D}$ whenever both raw moment
norms before the operation are at most $2D$. For example the
ordinary scalar mean satisfies this condition. The fixed
multiplicative constants have no effect on the normalized laws.
The two actual laws are the retained projections of the original
lifts with densities $W^\lambda/Z_\lambda$ relative to $\pi$,
where $W:=\prod_i W_i$, $Z_\lambda:=\E_\pi[W^\lambda]$
and $\lambda\in\{1,2\}$. All states up to the first crossing of
$S_*$ are allowed, where $S:=\sum_i h_i^2$.

Main moves have $|h_i|\le\sqrt\tau$. Group them into a block until
the total squared main tilt in that block first reaches $\tau$,
so every completed block has spent between $\tau$ and $2\tau$.
At its end let $F$ be the span of the two raw eigenspaces above
$D$. If $\dim F>m$, purge a chunk containing the first $m/2$
eigenvectors of each raw matrix (use their common span), and
repeat the test. Otherwise purge $F$ and start a new main block.
If $F=0$, no purge operation is needed. Each purge may first use
either type of multiplier above with $e_i$ in the selected space
and $|h_i|\le h_c$, before erasing that entire space. Choose
$\tau,h_c>0$ sufficiently small in terms of $D$ only. Then, for
$k$ sufficiently large, on every prefix including prefixes inside
a main block or inside a sequence of purges,
\begin{align*}
 &\max_{\lambda\in\{1,2\}}
       \{\|\E_{\lambda}[XX^\top]\|_{\rm op}\}\le 2D
       \quad\hbox{on the retained space},\\
 &\#\{\hbox{purge chunks}\}\le C_D(1+S),\qquad
 D_2(W\pi/Z_1\Vert\pi)\le C_D(1+S),\\
 &\sum_{\rm purge\ chunks}\dim F_i\le C_D(1+S)\sqrt{Q_*},
 \qquad Q_*:=C_D(1+S_*^{3/2}).
\end{align*}
One may choose $Q_*$ to bound, at all these states, the number of
eigenvalues above $D/2$ of either raw matrix. The notation $X$
in the raw bounds denotes the retained vector. All global likelihood
comparisons are on the full original space.
\end{lemma}
\begin{proof}
\emph{A group beginning at bounded raw moments.}
Before the first violation of the stated raw moment bounds, let $\sigma$
be one starting retained law of raw norm at most $2D$ and fix a
group of moves with $b:=\sum_i h_i^2\le2\tau$; the group can be
a single purge step with $b\le h_c^2$. Lift all its directions to
the starting retained space; they are orthonormal since each
is erased before the next. Put $g:=\sum_i h_i e_i$ and let
$V$ be the product of these normalized multipliers on this space.
For the affine factors put $x_i:=h_i(e_i^\top X-c_i)$. Then
\[
 0\le e^{g^\top X}-V
 \le e^{g^\top X}\min\{1,C\sum_{i\ \mathrm{affine}}x_i^2\}.
\]
Indeed when all $|x_i|\le1/2$ use
$x_i-Cx_i^2\le\log(1+x_i)\le x_i$; outside this event the
minimum on the right is one if $C\ge4$. For $\lambda=1,2,4$
the analogous bound for $e^{\lambda g^\top X}-V^\lambda$ holds
with $C$ enlarged. By the bounded raw norm and scalar log-concave
moment estimates, $\|\sum_i x_i^2\|_{L^4(\sigma)}\le C_D b$,
$\|e^{\lambda g^\top X}\|_{L^4(\sigma)}\le C_D$ and
$\|e^{\lambda g^\top X}-1\|_{L^2(\sigma)}\le C_D\sqrt b$ for
sufficiently small $b$. It follows that
\[
 \|V^\lambda-1\|_{L^2(\sigma)}\le C_D\sqrt b.
\]
In particular its mean lies between $1/2$ and $2$ after reducing
$\tau,h_c$. For $\lambda=1,2$, pairing its normalized likelihood
minus one with a quadratic test bounds the Hilbert--Schmidt change
of the raw matrix before the common projection by $C_D\sqrt b$.
In detail $\Var_\sigma[X^\top A X]\le
4 C_P(\sigma)\E_\sigma[|AX|^2]\le C_D\|A\|_{\rm HS}^2$
by the affine Poincaré inequality and bounded raw moment.
These arguments apply separately to the true $\lambda$th law at
the group's start, and compression contracts the Hilbert--Schmidt
norm. Each such group changes each $\log Z_\lambda$,
$\lambda=1,2$, by at most $C_D$. For a partial main block this
uses its starting law directly, so the bound is independent of
the number of its main moves.

\emph{A preliminary rank guard.}
To close all estimates simultaneously, stop provisionally just
after the first failure of the raw bound or just after the total
number of purge chunks first exceeds $S_*^{3/2}$, as well as at
the requested first crossing of $S_*$. Until and including any
of these events, $S\le S_*+C_D$ and all tested group starting
laws have the required raw bound, except that the final state
itself need not have been used to start a group. All shifts on
the group inspected at this final state were taken at previously
admissible states. The preceding group estimate and the completed
main-block count $\le S/\tau$ give
\[
 |\log Z_1|+|\log Z_2|\le C_D(1+S_*+S_*^{3/2}).
\]
On the original space $W\le\exp(g_{\rm tot}^\top X)$ with
$|g_{\rm tot}|^2=S$. The original directional bound and Young's
inequality give $\log Z_4\le C(1+S_*^{3/2})$. Consequently
the true square lift has divergence
$D_2(W^2\pi/Z_2\Vert\pi)=\log Z_4-2\log Z_2\le C_D(1+S_*^{3/2})$.
The ordinary lift satisfies the same provisional bound via
$\log Z_2-2\log Z_1$. Data processing and
Lemma~\ref{lem:cholesky_pivot_entropy_bound} applied on the
retained space show that either raw matrix has at most
$Q_*:=C_D(1+S_*^{3/2})$ eigenvalues above $D/2$. One may order
these selected eigenvectors first so their pivots are their raw
standard deviations; the corresponding original pivots are at
most $\sqrt{D/64}$. The two inputs to the pivot lemma are
log-concave: every positive affine part is log-concave on its
positive half-space and zero outside, and projection preserves
log-concavity.

\emph{Uniform raw norm through a sequence of purges.}
Set $b_0:=C_Dh_c$. Immediately after the last chunk of a sequence,
both raw norms are at most $D+b_0$, since the remaining pure
compression has norm at most $D$. Every full or partial main
block from this state therefore has raw norm at most
$D+b_0+C_D\sqrt{2\tau}$. The same holds from the initial root.
For an unfinished sequence of chunk erasures use
Lemma~\ref{lem:raw_moment_projection_subdivision}, with initial bound
$D_0:=D+b_0+C_D\sqrt{2\tau}$ and perturbation $b_0$ per chunk.
The auxiliary and ordinary matrices obey its hypotheses even at
the provisionally stopped state by the preceding rank guard.
Since $\sqrt{Q_*}/m=o(1)$, that lemma bounds
each raw norm through the entire sequence by
$D+b_0+C_D\sqrt{2\tau}+Cb_0(1+\sqrt{Q_*}/m)<2D$
with the chosen small $h_c,\tau$. Thus the raw guard cannot fail.

\emph{Rank and number of chunks on a prefix.}
Use the sum of the two traces of
$\phi(x):=\min\{1,(2x/D-1)_+\}$ as in
Lemma~\ref{lem:raw_moment_projection_subdivision}. At a complete or partial
main block the difference from the pure compression in
Hilbert--Schmidt norm is $C_D\sqrt{2\tau}$, and hence the
increase over the block-start potential is at most $C_D\sqrt{Q_*}$
by Hoffman--Wielandt. At the nonfinal chunks the pure projection
drops at least $m/2$ units of potential, since at least one
matrix has that many eigenvalues above $D$. At a final chunk
of rank $r$ the sum of the two drops is at least $r$, since the
erased space is the span of the two active eigenspaces.
The optional multiplier at any chunk costs at most
$C_Dh_c\sqrt{Q_*}$ in this comparison. The initial potential
is zero. Let $N$ denote the number of nonfinal chunks on the
prefix and $R$ the number of completed main blocks plus one.
There are at most $R$ final chunks, even when a prefix stops inside
a sequence. Summing and absorbing the errors of the nonfinal
chunks using $\sqrt{Q_*}/m=o(1)$ gives
\[
 mN+\sum_{\rm final}r_i\le C_D R\sqrt{Q_*}.
\]
Nonfinal chunks each have rank at most $m$. Also
$N\le C_D R\sqrt{Q_*}/m=o(R)$, and $R\le 1+S/\tau$.
Since $S\le S_*+C_D$, the number of purge chunks cannot exceed
the provisional threshold $S_*^{3/2}$. This proves both asserted
prefix bounds on rank and count. Finally, the actual count of
groups in the partition estimate for $\log Z_1,\log Z_2$ is now
$O_D(1+S)$ on every prefix. Substitution into
$D_2(W\pi/Z_1\Vert\pi)=\log Z_2-2\log Z_1$ proves the sharper
ordinary divergence estimate.
\end{proof}

\begin{lemma}[Temperature maximization with a larger source comparison]
\label{lem:temperature_maximization_with_larger_budget}
Fix $\epsilon:=1/100$ and $0<\eta\le1/300$. Let $k$ be sufficiently
large, $1\le t\le k^\eta$, $p:=kt^3$, $w_0:=1/k$ and
$D_*:=C_* k^{1+\epsilon}$. Let a centered log-concave root $\pi$ have
directional $\psi_{3/2}$ scale at most one and Lipschitz $\psi_{3/2}$
scale at most $C_*k^{1/3}$. Suppose a latent state $\sigma$ is a
projection of a changed root of order-two divergence at most $D_*$
relative to $\pi$, with latent curvature at least $1/s$ and uniformly
bounded raw second moment operator and Poincar\'e constant. Set
\[
 P_*:=p+t k^{1/3}(1+D_*)^{2/3},\qquad q_*:=1+D_*+P_*,\qquad \bar q:=k^{1+2\epsilon}.
\]
Use the temperature maximum of Lemma~\ref{lem:recursive_band_signal}
with the coefficient $C_+\bar q/t^3$ in front of $(u-t)^2$. The weak
temperature coefficient, $v:=\delta k$, and $b:=b_0+v/2$ are as in that
lemma, with constants fixed for all states. The width is at most
$CP_*/t$. Whenever its maximum is at least $c_0kt^2$, it is attained
at interior temperatures. The common physical lower and upper
separation exceptions at distance $R:=c kt^2$ are at most
$C e^{-ckt^2}$, including the ordinary physical lower exception.
One may ensure $8v\max\{u,w\}\le R$. The score and mean bounds are
\[
 S\preceq C t dd^\top/(k^2t^4),\qquad
 |d|^2\ge c k^3t^5/(s+v),\qquad d:=m_+-m_-.
\]
For the weak latent likelihood $L_-$ one has
$(u/w)\|L_--1\|_2\le C$ and $\|L_-\|_4\le C$. Holding all constants
fixed, these estimates apply uniformly up to the indicated source
comparison. The positive joint Gibbs law has order-two divergence at
most $CP_*$ relative to $\sigma\otimes\gamma_v$. Its centered
directional tails are at most $\min\{1,C\exp(Cq_*-c x^{3/2})\}$, where
the centering is the ordinary latent mean. For each rank-$j$ projection
$P$ the centered latent squared moments at the two endpoints are at most
$C(j+q_*^{4/3})$.
\end{lemma}
\begin{proof}
Let $g$ be any $1$-Lipschitz test of the retained latent variable.
Its pullback is $1$-Lipschitz at the root. Under the root law, the probability that the pullback differs
from its mean by at least $x$ is at most
$C\exp(-c x^{3/2}/\sqrt k)$. By data processing and Cauchy--Schwarz,
the absolute centered deviation under $\sigma$ is stochastically bounded
by $C k^{1/3}(1+D_*+E)^{2/3}$ where $E$ is a unit exponential. Use
$(a+b)^{2/3}\le a^{2/3}+b^{2/3}$ and Young's inequality on $E^{2/3}$.
The shift to the present mean is at most $Ck^{1/3}(1+D_*)^{2/3}$.
Thus the centered log moment at $h$ is at most
$C(1+k|h|^3+|h| k^{1/3}(1+D_*)^{2/3})$. For a physical test $f$,
condition on the latent variable first. Conditional Gaussian
concentration costs $vh^2/2$, and $g(z):=\E_N[f(z+N)]$ is
$1$-Lipschitz. This proves $A_{\rho,f}(h)\le CP_*$ uniformly for
$|h|\le 8t$. At $|h|\le c$ the local Poincar\'e exponential-moment
estimate for $g$, plus the same Gaussian cost, instead gives
$A_{\rho,f}(h)\le b h^2$ (after fixing $b_0$). In particular the
weak term of the width is $O(bw)$, proving the upper bound.

The compactness and heat smoothing argument for attainment in
Lemma~\ref{lem:recursive_band_signal} uses only positive curvature.
At $u=t/2$ or $u=2t$, the new penalty costs at least $C_+\bar q/(4t)$,
which dominates $P_*/t$ and excludes these boundaries upon choosing $C_+$ large. On a weak
boundary, $0\le I_-:=D(\nu_-\Vert\rho)\le A_{\rho,f}(-2w)\le Cbw^2$.
Consequently the derivative of its unpenalized term minus $bw$ lies
between $-b$ and $Cb$. The same fixed weak quadratic penalty excludes
both weak boundaries. The joint order-two divergence at the positive
endpoint is at most $A_{\rho,f}(2u)\le CP_*$, by centering and Jensen.

Write $A_f$ for the centered physical log moment. Positive width
implies $A_f(u)/u\ge bu+c_0kt^2$, as the weak term is at most $bw$.
Thus $a:=(A_f(u)-A_f(-w))/(u+w)\ge ckt^2$. Chernoff at a small
fixed positive temperature bounds $\Pr_\rho[f>a/2]$ by $Ce^{-ckt^2}$,
when $\delta$ is sufficiently small, and a bounded weak likelihood
second moment gives the weak lower exception. Here $f$ is centered
under $\rho$. On $f<3a/4$, the positive-to-weak likelihood ratio
is at most $e^{-(u+w)a/4}$. This bounds the positive exception by
$Ce^{-ckt^3}$. After fixing a small $R:=c kt^2\le a/4$, decrease
$\delta$ as required. The temperature constants remain uniform under
this choice.

In the calibrated coupling of the band lemma, denote its length by
$r$, its mean by $W$ and put $W':=W-v(u+w)$. Its entropy formula
gives $W'\ge ckt^2$ after decreasing $\delta$. The second variation
in $u$ bounds $\Var_{\nu_+}[f]$ by
$2 C_+(\bar q/t^3)u+2I_+/u^2\le C\bar q/t^2$. The negative pure second
derivative $D_0$ along $(u+z,w-z)$ is at most
\[
 C(\bar q/t^3+b k+I_+/u^3+I_-/w^3)\le C(\bar q/t^3+b k).
\]
Indeed the nonnegative variance terms of the unpenalized second
derivatives may be discarded. Hence
$(u+w)D_0/(W')^2\le C\bar q/(k^2t^6)+C\delta/t^3+C/k$. The first
term tends uniformly to zero since $\bar q=k^{1+2\epsilon}=o(k^2)$.
Choosing $\delta$ small gives the same square-completion bound on
$S$ as in the band lemma. Its trace is at least $W/(s+v)$, proving
the lower bound on $|d|^2$.

Directional and Euclidean moments of a projection at either latent
endpoint now use order $C q_*$. Indeed transfer tails from the root to
the state and then to the positive or weak Gibbs law by two applications
of Cauchy--Schwarz, using the uniform root directional scale and the
Euclidean moment comparison in Lemma~\ref{lem:recursive_band_signal}.
The current raw bound controls the chosen ordinary mean in Euclidean
norm. This gives all stated moment and tail bounds.

For the weak claim the proof of Lemma~\ref{lem:recursive_calibrated_angular_moment}
uses only separation, the just established $S$ upper bound, and Gaussian
conditioning to give, for $M:=\E[GG^\top]$,
\[
 M\preceq C(K_++K_-)/(k^2t^4)+Ce^{-ckt^2}I .
\]
The rank-one bound gives
$|T|\le\sqrt{\|M\|_{\rm op}}\le C(q_*^{2/3}+1)/(kt^2)$, where
$K_\pm$ are the latent second moments about the ordinary mean, $G$ is
the calibrated gradient and $T:=\E[G]$. For each $z$ Gaussian integration
by parts expresses $\partial_{ij}g(z)$ as
$v^{-1/2}\E[B_i\partial_j f(z+\sqrt v B)]$ for a standard Gaussian
$B$. Applying Bessel's inequality to the orthonormal functions $B_i$
and summing in $j$ gives $\|D^2g(z)\|_{\rm HS}\le v^{-1/2}$.
The ordinary and weak physical measures differ in total variation by
at most $Cw\sqrt b$ by the small-temperature exponential bound. Since
the calibrated gradient has norm at most one,
$|\E_\sigma[\nabla g]-T|\le Cw\sqrt b$. Two ordinary Poincar\'e
inequalities now give
$\operatorname{sd}_\sigma(g)\le C(|T|+w\sqrt b+v^{-1/2})$.
As in the band lemma the weak likelihood obeys
$(u/w)\|L_--1\|_2\le C u(\operatorname{sd}_\sigma(g)+w(1+\sqrt v))$.
Since $q_*\le C k^{1+\epsilon+3\eta}$ and $\eta+\epsilon<1/20$,
this bound tends uniformly to zero.
The bounded fourth moment of $L_-$ follows directly from the local
ordinary Poincar\'e estimate for the $1$-Lipschitz function
$-w^{-1}\log\E_N[e^{-wf(z+N)}]$. This proves the claims.
\end{proof}

\begin{lemma}[The weak endpoint from quadratic tests]
\label{lem:recursive_quadratic_weak_barycenter}
In Lemma~\ref{lem:temperature_maximization_with_larger_budget} take $S_*:=k^{1+\epsilon}$
and abbreviate $q:=\bar q$. Use the same two temperature penalties. Suppose its maximum is at least $c_0kt^2$.
Center the latent law $\sigma$ at its mean.
Write $Z,N$ for the latent variable and its independent Gaussian
noise, $\rho$ for the law of $Z+N$, and $Q_\pm$ for the two
joint Gibbs laws at a maximizer. If their centered latent raw
matrices satisfy $\E_{Q_\pm}[ZZ^\top]\preceq C I$, then,
with $m_\pm:=\E_{Q_\pm}[Z]$, $d_*:=|m_+-m_-|$ and
$L_-:=\d(Q_-)_Z/\d\sigma$, one has
\[
 (u/w)|m_-|+(u/w)\|L_--1\|_2
 \le C(\frac{d_*}{kt}+k^{-1+5\epsilon}).
\]
Constants may depend on the fixed raw, band and Poincar\'e bounds.
\end{lemma}
\begin{proof}
The enlarged log moment bound is
$C(k^{1/3}t S_*^{2/3}+\sqrt{kS_*}t+kt^3)\le Cq$.
The argument for temperature maximization applies with this $q$:
the upper bound $D_0$ for the negative second derivative along
$(u+z,w-z)$ is at most $C_Dq/t^3+C(1+v)k$. After division by
$(W-v(u+w))^2/(u+w)$ this is at most $C_Dq/k^2+C v/k+o(1)$,
as required for $v/k$ fixed sufficiently small.
Write $X,Y$ for the weak and positive calibrated endpoints,
$r:=|Y-X|$, $W:=\E[r]$, $G:=\nabla f(X)=\nabla f(Y)$,
$M:=\E[GG^\top]$ and $T:=\E[G]$. The width and entropy identities,
temperature second variation, endpoint separation and joint
variation in the band proof give, respectively,
\[
 ckt^2\le W\le Cq/t,\qquad
 \Var_{\nu_+}[f]\le Cq/t^2,\qquad
 \Var_{\nu_-}[f]\le Ck,\qquad
 \Pr[r<R]\le Ce^{-ck}
\]
at $R:=c_1 kt^2$ for sufficiently small $c_1>0$. The score matrix
satisfies $S\preceq Ct(m_+-m_-)(m_+-m_-)^\top/W^2$ and
$\tr[S]\ge0$. Here $\nu_\pm$ denote the two physical endpoint
laws, and calibration gives $\|r-W\|_2\le C\sqrt q$.
In particular $\|S\|_{\rm HS}\le Ct d_*^2/W^2$. Its positive
trace is bounded by the displayed rank-one trace, and its negative
trace in absolute value is no larger. Here $d_*\le C$ by the
latent raw bounds. The conditional Gaussian score identity in
Lemma~\ref{lem:recursive_calibrated_angular_moment} gives,
for every unit $e$ and $b_e:=e^\top M e$,
\[
 R(b_e-Ce^{-ck})\le C\sqrt{b_e}+Cv t/W^2 .
\]
It follows that $\|M\|_{\rm op}\le C/k^2$ and, using
$\tr[M]\le1$, that $\|M\|_{\rm HS}\le C/k$.
The identity for $(W-v(u+w))T$ in
Lemma~\ref{lem:recursive_band_signal} and Cauchy--Schwarz in
each direction now give
\[
 |T|\le C(d_* /(kt^2)+\sqrt q/k^2).
\]
Indeed each covariance of $f$ with $\nabla f$ is bounded in norm
by its endpoint standard deviation times $\sqrt{\|M\|_{\rm op}}$.

Let $H_\pm:=\E_{\nu_\pm}[D^2 f]$, understood by integration
by parts. Fix a symmetric matrix $A$ of Hilbert--Schmidt norm
one and put $D_A:=\E[Y^\top AY-X^\top AX]$. Expanding
$Y=X+rG$ and replacing $r$ by $W$ in the cross term costs at
most $C\sqrt{qk}$, since $\|AX\|_{2,\nu_-}\le C\sqrt k$.
For this last estimate, $\|AZ\|_{2,Q_-}\le C$ by the raw bound,
and $\|AN\|_{2,Q_-}\le C\sqrt v$ by H\"older and the bounded
second moment of the weak joint density. Also
\[
 |\E[r^2 G^\top AG]|
 \le W^2\|M\|_{\rm HS}
       +2W\|r-W\|_2\sqrt{\|M\|_{\rm op}}+\E[(r-W)^2]
 \le C q^2/k .
\]
Here $\E[|AG|^2]\le\|M\|_{\rm op}$ and $|G|\le1$.
Gaussian integration by parts at the weak endpoint gives
$\E_{Q_-}[N^\top AG]=v\langle A,H_- - w M\rangle$,
where $\langle\cdot,\cdot\rangle$ is the Hilbert--Schmidt
inner product. Bounded latent raw moments control
$|\E_{Q_-}[Z^\top AG]|\le C$. Consequently
\[
 |D_A-2Wv\langle A,H_-\rangle|\le C q^2/k .
\]

There is also an expansion of $D_A$ at the two individual
endpoints. Write $D_A^Z:=\E_{Q_+}[Z^\top AZ]-\E_{Q_-}[Z^\top AZ]$.
One and two Gaussian integrations by parts give respectively the
mixed and pure noise terms. The identity
$H_+-H_-=S-(u+w)M$ from the Gibbs scores gives
\[
 D_A={} D_A^Z+ 2v(u\E_{Q_+}[Z^\top AG]+w\E_{Q_-}[Z^\top AG]) +v^2\langle A,(u+w)H_-+uS-w(u+w)M\rangle .
\]
These integrations can be read distributionally by integrating
one gradient of $f$ against the Gaussian and the Lipschitz
Gibbs density. Equivalently mollify $f$ first: its gradients
are bounded, converge almost everywhere, and integration by
parts expresses each Hessian integral using only first gradients.
For both signs the mixed expectation is $O(1)$ by the raw bounds.

We verify $|D_A^Z|\le Cq$. Split $A$ into its largest
$\lceil q^2\rceil$ singular directions and the remainder $A_1$,
respecting eigenvalue signs. The first part has nuclear norm
at most $Cq$, so the raw bounds suffice there. For
$A_1$ one has $\|A_1\|_{\rm op}\le1/q$. Poincar\'e implies
$\|h-\E[h]\|_j\le C j\||\nabla h|\|_j$, $j\ge2$:
apply Poincar\'e to $|h-\E[h]|^{j/2}$ and H\"older to get
$\|h-\E[h]\|_j\le\|h-\E[h]\|_{j/2}+Cj\||\nabla h|\|_j$,
and iterate down to $j\le2$. Apply this first to $Z^\top A_1Z$
and then to $|A_1Z|$, whose mean is bounded by the ordinary raw
bound. The resulting centered moment is
$O(j+j^2/q)$ at $j:=\max\{2,\lceil q\rceil\}$. Each latent Gibbs
density has log second moment at most $Cq$ against $\sigma$,
by conditional Jensen and the physical log moment bound. Its
$L^{j/(j-1)}$ norm is at most $e^{Cq/j}$ by interpolation
with its unit $L^1$ norm. H\"older proves the claim.
The terms involving $S$ and $M$ in the last expansion cost
at most $Cq^2/k$ by the preceding bounds. Comparing expansions
and using $2W-v(u+w)\ge c kt^2$ yields
\[
 \|H_-\|_{\rm HS}\le C q^2/k^3=C k^{-1+4\epsilon}.
\]

Write $h_-:=\d\nu_-/\d\rho$. The conditional expectation
$L_-(z):=\E_N[h_-(z+N)]$ has mean one and
$\nabla h_-=-wh_-\nabla f$ almost everywhere. One Gaussian
integration by parts and the weak noise identity above give
\[
 \E_\sigma[\nabla L_-]=-wT,\qquad
 \E_\sigma[D^2 L_-]=-(w/v)\E_{Q_-}[G N^\top]=-w(H_- -wM).
\]
For each component $i$ of $-wh_-\nabla f$ and each fixed $z$,
the matrix of its smoothed second derivatives has entries given by
pairing that component at $z+N$ with
$(N_jN_l-v\mathds{1}[j=l])/v^2$. With $B:=N/\sqrt v$, the functions
$B_jB_l$ for $j<l$ and $(B_j^2-1)/\sqrt2$ are orthonormal in
Gaussian space. Bessel's inequality, counting each off-diagonal
entry twice, yields
\[
 \E_\sigma[\|D^3 L_-\|_{\rm HS}^2]
 \le (2w^2/v^2)\E_\rho[h_-^2|\nabla f|^2]
 \le Cw^2/v^2.
\]
The last bound follows from the weak centered log moment at $-2w$.
All these Gaussian derivative identities follow by approximation
of the Lipschitz exponent and integration against the Gaussian;
the stated second moment makes the derivatives square integrable.
Three applications of the Poincar\'e inequality of $\sigma$, first
to $L_-$ and then to the entries of its gradient and Hessian, give
\[
 \|L_--1\|_2\le C(
    |\E_\sigma[\nabla L_-]|+
    \|\E_\sigma[D^2L_-]\|_{\rm HS}+
    (\E_\sigma[\|D^3L_-\|_{\rm HS}^2])^{1/2})
 \le Cw(d_* /(kt^2)+k^{-1+4\epsilon}).
\]
For each unit $e$, $|e^\top m_-|\le
\|e^\top Z\|_{2,\sigma}\|L_--1\|_2$. Since $u\le Ct\le
C k^\epsilon$, these estimates prove the conclusion.
\end{proof}

\begin{lemma}[Short scalar changes at bounded and slowly growing temperatures]
\label{lem:short_scalar_changes}
Fix $0<\sigma_0<1/20$, $\sigma_0/2<\epsilon<1/10$ and $0<\eta<1/20$.
Take $1\le t\le k^\eta$, $u\asymp t$, $w\asymp1/k$,
$v\asymp k$, $R\asymp kt^2$, $8vu\le R$, and $\theta:=u/R$.
Use a Gibbs pair $Q_+,Q_-$ in Lemma~\ref{lem:recursive_projected_width}
with lower and upper endpoint separation exceptions at most $Ce^{-c k}$.
The base is $P:=\sigma\otimes\gamma_v$. Fix a unit vector $e$ and
$U:=e^\top(Z-\E_\sigma[Z])$. Suppose the ordinary latent law is
log-concave with uniformly bounded raw second moment operator, the
weak latent density $L_-$ obeys $\|L_-\|_4\le C$ and
$(u/w)\|L_--1\|_2\le C$, and the upper endpoint satisfies
\[
 \Pr_{Q_+}[|U|>x]\le \min\{1,C\exp(C k^{1+4\eta+\sigma_0}-c x^{3/2})\}.
\]
Put $b_k:=k^{1/2-\epsilon}$. The width change $\Delta$ compares the
child's supremum on $e^\perp$ with the parent test at the same
temperatures. In each of the following cases a scalar change of base
followed by erasure of $e$ gives $u\Delta\ge c\theta+c k^{-\sigma_0}h^2$
for some $|h|=o(1)$, uniformly as $k\to\infty$.
\begin{enumerate}
\item If $\Pr_{Q_+}[|U|>b_k]\ge k^{-40}$, the change is an exponential tilt
      $e^{hU}$, and the gain is at least $\log k$.
\item If $\Pr_{Q_+}[|U|>b_k]< k^{-40}$ and $\E_{Q_+}[U^2]>D$, where $D$
      is a sufficiently large fixed constant, the change is an
      exponential tilt with $|h|:=C_0\sqrt\theta$.
\item Suppose $\Pr_{Q_+}[|U|>b_k]< k^{-40}$, $\E_{Q_+}[U^2]\le D$,
      $d:=\E_{Q_+}[U]\ge c_0k^{-(1+\sigma_0)/2}t^{5/2}$, and
      $|z_-|\le d/4$ for $z_-:=(u/w)\E_{Q_-}[U]$. The change has
      log-concave density proportional to $(1+hU)_+$ with
      $h:=C_1\theta/d$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $A(h,U)$ be either indicated weight and $N_0:=\E_\sigma[A]$.
Use the changed base with density $A/N_0$ and the negative competitor
with density $A/\E_{Q_-}[A]$ relative to $Q_-$. Its squared moment of
$U$ is bounded by a constant, by H\"older, the uniform ordinary scalar
exponential moment, and $\|L_-\|_4\le C$. Its separation exception
is at most $Ce^{-c'k}$ by Cauchy--Schwarz. For the exponential weight,
the usual compensated expansion gives
\[
  \log N_0\le C h^2,\qquad
  (u/w)\log(\E_{Q_-}[A]/N_0)=h z_-+O(h^2),\qquad |z_-|\le C.
\]
For the affine weight its ordinary normalizer is
$1+O(e^{-c/|h|})$ since $\E_\sigma[U]=0$. Using
$|\E_{Q_-}[(-1-hU)_+]|\le Ce^{-c/|h|}$ by H\"older gives
\[
 (u/w)\log(\E_{Q_-}[A]/N_0)
 =h z_-+O((w/u)h^2 |z_-|^2+(u/w)e^{-c/|h|}).
\]
The constants are uniform for small $h$. Below $h$ is polynomially
small in $k$, so the last exponential error is negligible.

For the second and third cases use the positive density proportional to
$A\exp(-b\theta U^2)$ relative to $Q_+$, with $b$ greater than the
positive squared-moment coefficient in the projection lemma. Write
$N_+$ for its normalizer. In both cases $|h|b_k=o(1)$, so the no-tail
condition yields $N_+\ge1/2$ for large $k$. The pointwise density
before normalization grows at most polynomially in $k$: for the
exponential weight $h^2/\theta=O(1)$ in the second case, and the
affine weight costs at most $1+C|h|/\sqrt\theta$. Thus its separation
exception remains exponentially small. The projection lemma and the
two entropy variational identities give, since the positive quadratic
penalty pays its entire projection moment,
\[
 u\Delta\ge \log N_+-\log N_0+(u/w)\log(\E_{Q_-}[A]/N_0)-C\theta.
\]
The exponentially small errors times $uR$ are included here.

In the second case take the two signs of $h$ with $h^2=C_0^2\theta$.
The average of $e^{h z_-}N_+$ over the signs equals
$\E_{Q_+}[e^{-b\theta U^2}\cosh(h(U+z_-))]$.
On $|U|\le b_k$ one has $b\theta U^2=o(1)$, so $e^{-x}\ge1-x$
and $\cosh y\ge1+y^2/2$ bound this integrand below by
$1-b\theta U^2+(h^2/4)(U+z_-)^2$. The upper-tail comparison in
the statement gives $\|U\|_{4,Q_+}\le C k^{(2/3)(1+4\eta+\sigma_0)}$.
Consequently the omitted second moment is $o(k^{-10})$.
Use $(U+z_-)^2\ge U^2/2-z_-^2$ and take $C_0^2\ge16b$.
The average is then at least $1+c h^2\E_{Q_+}[U^2]-C h^2$.
Here $h^2\E_{Q_+}[U^2]=o(1)$ because the second moment on the core
is at most $b_k^2$. Taking the better sign, then the logarithm in
the projection bound and choosing $D$ sufficiently large gives
$u\Delta\ge c\theta+c h^2$.

In the third case $h:=C_1\theta/d\le C k^{-1/2+\sigma_0/2}t^{-7/2}$,
so $h b_k=o(1)$. On the core the affine weight equals $1+hU$.
The omitted mass and first moment are at most $k^{-40}$ and
$\sqrt D k^{-20}$. Using $e^{-b\theta U^2}\ge1-b\theta U^2$ gives
$N_+\ge1+h d-C_D\theta-o(\theta)$. Since $h d=C_1\theta$, its
logarithm is at least $hd-C_D\theta-o(\theta)$. The weak expansion
loses at most $hd/4+o(\theta)$. Taking $C_1$ large yields
$u\Delta\ge c\theta$ with room for a second such credit. The lower
bound on $d$ implies $k^{-\sigma_0}h^2\le C\theta/t^6$, as needed.

Finally, in the first case the tail bound at
$x_k:=C_2 k^{(2/3)(1+4\eta+\sigma_0)}$ gives mass at most $k^{-50}$
beyond $x_k$ for large $C_2$. By sign and dyadic subdivision, after
orienting $e$ one can select a bin $B\le U\le2B$ with mass at least
$k^{-42}$, $B\ge b_k/2$, $B\le x_k$. Set
$h:=H_0(\theta B+\log(k)/B)$, which is polynomially small since
$(2/3)(1+4\eta+\sigma_0)<1$. Use the exponential tilt and the
positive competitor $Q_+$ conditioned on this bin. Its exception is
at most $Ck^{42}e^{-ck}$ and its erased squared moment is at most
$4B^2$. The projection and variation bounds now give
\[
 u\Delta\ge hB-42\log k-C\theta B^2-C h^2-C|h|-C\theta .
\]
Taking $H_0$ larger than the fixed coefficients proves the claim.
\end{proof}

\begin{lemma}[Simultaneous raw ranks for positive affine updates]
\label{lem:raw_ranks_for_positive_affine_updates}
Use the two original lifts, short main blocks and purge chunks
of Lemma~\ref{lem:cubic_affine_auxiliary_rank_budget}, replacing each
affine multiplier by
\[
 \exp(h_i c_i+\phi(h_i(e_i^\top X-c_i))),
\]
where $\phi(x):=\log(1+x)$ for $x\ge-1/2$ and $\phi(x):=2x+1-\log 2$ for $x<-1/2$.
Allow $S_*\le C_* k^{7/4}$ and $m\ge c_m k$. Up to and including
the first crossing of $S_*$, the two retained raw operators are at
most $2D$. On every prefix, including a partial main block or an
unfinished purge sequence, the number of chunks is $O(1+S)$,
$D_2(W\pi/Z_1\Vert\pi)\le C(1+S)$, and the total chunk rank is
at most
\begin{equation}\label{eqn:positive_affine_update_rank_bound}
 C(1+S)\log^2(2+S).
\end{equation}
The scalar width estimates of Lemma~\ref{lem:short_scalar_changes}
for its affine move also hold with this multiplier.
\end{lemma}
\begin{proof}
The function $\phi$ is concave and $x-Cx^2\le\phi(x)\le x$ on the
whole line. Every factor is positive and log-concave. Group the steps
into completed main blocks, individual purge chunks, and the final
partial main block if present. For either lift, on a group of energy
$b$ from a retained law of raw operator at most $2D$, the proof
of Lemma~\ref{lem:cubic_affine_auxiliary_rank_budget} gives a change
of $\log Z_\lambda$ of absolute value at most $C_D$ and a change of the
raw matrix from its pure compression of Hilbert--Schmidt norm at
most $C_D\sqrt b$. Indeed its starting estimate on the product $V$
within the group follows here from
\[
 0\le \exp(g^\top X)-V
 \le \exp(g^\top X)\min\{1,C\sum_i h_i^2(e_i^\top X-c_i)^2\},
 \qquad g:=\sum_i h_i e_i,
\]
where the sum in the error runs only over affine factors. The same
estimate with adjusted constants holds for the first two powers.
All shifts are bounded as long as the previous states satisfy the
raw guard.

Stop provisionally at the first violation of the raw moment bound, at the end of the first $k^3$
groups, or at the prescribed energy crossing, whichever occurs first. Consider any prefix
through this stop and let $J$ be its group count, padding the last
group boundary to a dyadic grid by repetitions. Write $P_{\lambda,a}$
and $Z_{\lambda,a}$ for the full original lift and its normalizer
at group boundary $a$. All the tilt directions in an interval
$[a,b]$ lie in the space retained at $a$. They are orthonormal,
and their squared tilts sum to $s_{ab}$. At every left endpoint
with valid raw bound, the quadratic lower bound for $\phi$ yields
\[
 D(P_{\lambda,a}\Vert P_{\lambda,b})
 \le \log Z_{\lambda,b}-\log Z_{\lambda,a}
          +C_D(\sqrt{s_{ab}}+s_{ab}),\qquad \lambda=1,2.
\]
Indeed the sum of the linear terms pairs the mean at $a$ with a
vector of norm $\sqrt{s_{ab}}$, and each centered squared scalar
has expectation at most $C_D$ there. Pure repetitions have zero
divergence even at the provisional stop. At each dyadic length
the disjoint intervals partition the path. The normalizers therefore
telescope and their sum of differences is at most $C_DJ$ by the
group estimate. The sum of their divergences is at most
$C_D(J+\sqrt{JS}+S)\le C_D(J+S)$.

At the pre-operation boundary of a nonfinal chunk, at least one
raw matrix has $m/2$ eigenvalues above $D$. Charge its first $m/2$
eigenvectors to that lift. At a final chunk charge an orthonormal
basis of each of the two high eigenspaces to its own lift. The two
dimensions together dominate the rank of this chunk. For a fixed
lift all charged vectors are orthonormal since each charged space is
erased at that operation.

For a vector $e$ charged at boundary $i$ put
$a_j(e):=\E_{P_{\lambda,j}}[(e^\top X)^2]^{1/2}$, $0\le j\le i$.
Its increase from $a_0(e)\le\sqrt{D/64}$ to $a_i(e)>\sqrt D$ is at
least a fixed positive constant. Telescope over the canonical
dyadic partition of $[0,i]$, which has at most $C\log(2+J)$
intervals, then apply Cauchy--Schwarz. On any interval $[a,b]$ the
vectors assigned to it form an orthonormal set in the retained space
at $b$. Both endpoint raw operators there are bounded by $2D$.
Indeed all charged intervals end no later than a pre-operation
boundary, strictly before any first failed post-operation state.
In a coupling the sum of their squared scalar
$L^2$ norm changes is at most the mean squared displacement of the
projected laws. Eq.~\eqref{eqn:spectral_two_law_entropy_transport}
and data processing bound this by $C_D D(P_{\lambda,a}\Vert
P_{\lambda,b})$ for an optimal coupling. Summing over dyadic
lengths and both lifts bounds the number of charges by
$C_D(J+S)\log^2(2+J)$.

Write $N$ for the nonfinal chunk count and $R$ for total chunk rank
on this prefix. Each nonfinal chunk has rank at most $m$, and final
chunks occur at most once per completed main block. Each completed
main block has energy at least $\tau$. The charge bound gives
\[
 mN+R\le C_D(J+S)\log^2(2+J),\qquad J\le C_D(1+S)+N.
\]
Since $J\le k^3+1$ and $m\ge c_m k$, absorption gives
$N\le C_D(1+S)\log^2(2+k)/m$ and $J\le C_D(1+S)$. Energy is at
most $S_*+O_D(1)$, so the provisional group count cannot be
reached. Substituting the bound on $J$ proves
Eq.~\eqref{eqn:positive_affine_update_rank_bound}.

It remains to show that the raw moment bound holds at every step. After any final chunk the
unperturbed retained raw norm is at most $D$, and its perturbation
costs $b_0:=C_D h_c$. Thus a complete or partial main block starts
at raw norm at most $D+b_0$ and reaches at most
$D_0:=D+b_0+C_D\sqrt{2\tau}$. Within a purge sequence, the Ky Fan
recurrence in Lemma~\ref{lem:raw_moment_projection_subdivision} uses only
the removal of the first $m/2$ eigenvectors of each matrix at every
nonfinal chunk and the Hilbert--Schmidt bound $b_0$ for its
perturbation. After $n$ nonfinal chunks the operator is at most
\[
 D_0+b_0\sum_{j=0}^{n-1}(1+jm/2)^{-1/2}
 \le D_0+C b_0(1+\sqrt{N/m}).
\]
Here $\sqrt{N/m}\le C\sqrt{1+S_*}\log(2+k)/m=o(1)$.
Choosing $\tau,h_c$ sufficiently small rules out a first raw
failure, including within a sequence. The group estimate and
$J\le C_D(1+S)$ imply
$\log Z_2-2\log Z_1\le C_D(1+S)$.

For the scalar affine move, the positive weight equals $1+hU$ on
$hU\ge-1/2$, dominates $(1+hU)_+$ everywhere, and is at most one
on $hU<-1/2$. The ordinary and weak expectations differ from their
positive-part counterparts by $O(\exp(-c/|h|))$ by the ordinary
scalar exponential moment and the weak fourth likelihood moment.
The positive normalization lower bound is preserved by domination.
The positive pointwise envelope after quadratic damping is still
$1+C|h|/\sqrt\theta$, and the weak separation and moment comparisons
still follow by H\"older. This proves the claimed width transfer.
\end{proof}

\begin{lemma}[Weak endpoint under a larger comparison budget]
\label{lem:weak_endpoint_with_larger_budget}
In Lemma~\ref{lem:temperature_maximization_with_larger_budget}, use a fixed comparison
budget $S_*\ge kt^3$, $D_*:=C_*S_*$, and take $\bar q:=C_1 S_*$
for a sufficiently large fixed $C_1$ in the positive temperature
penalty. Assume $1\le t=o(\sqrt{k})$ and
\[
 S_*^{2/3}/(kt)\le C_2,\qquad S_* /(k^2t^6)=o(1).
\]
Then the conclusions of that lemma hold with uniform constants
depending only on the fixed comparison and band constants, including
$C_2$. If the current penalized width is $\mathcal W\ge c_0kt^2$,
then its common score matrix and centered barycenter difference $d$
satisfy
\[
 S\preceq Ctdd^\top/\mathcal W^2,\qquad
 |d|^2\ge c\mathcal W^3/((s+v)t).
\]
If in addition both endpoint latent raw second moment operators about
the ordinary latent mean are bounded by a fixed constant, then
\[
 (u/w)\|L_--1\|_{L^2(\sigma)}+(u/w)|m_-|\le Ct/k .
\]
The constants may depend on the fixed parameters and raw bounds.
\end{lemma}
\begin{proof}
Here $p:=kt^3$, $P_*:=p+tk^{1/3}(1+D_*)^{2/3}$ and
$q_*:=1+D_*+P_*$. Since $S_*\ge kt^3$, we have
$P_*+q_*\le C S_*$, so the same compactness, boundary and
order-two comparisons apply. In the joint Hessian calculation
$\bar q/(k^2t^6)=o(1)$. Choosing $v:=\delta k$ with fixed small
$\delta>0$ gives the same endpoint separation. If $W:=\E[r]$ is
the length of the calibrated transport, its entropy identity and
nonnegative temperature penalties give $W\ge\mathcal W$.
Since $v(u+w)\le C\delta kt$ and $\mathcal W\ge c_0kt^2$,
$W':=W-v(u+w)\ge W/2$. The same joint Hessian estimate yields
$S\preceq Ctdd^\top/W^2$. Combining it with
$\tr[S]\ge W/(s+v)$ proves the two stated bounds.
The crude weak bound before use of the raw
endpoint assumption is
\[
 (u/w)\|L_--1\|_2
 \le C((1+q_*^{2/3})/(kt)+t/\sqrt{k})\le C.
\]
Indeed this is the angular estimate and the two ordinary
Poincar\'e inequalities in the final paragraph of the larger-band
proof. Its weak fourth moment bound uses only the
local ordinary Poincar\'e estimate.

Assume the endpoint raw bound and translate the ordinary latent law
to mean zero. Write $J(x):=\nabla f(x)$, $V:=-\log(\d\rho/\d x)$ and
$D(x):=\operatorname{Cov}(Z\mid X=x)/v=I-vD^2V(x)$. Let $r,G,S$
be the length, common gradient, and score matrix of the calibrated
coupling. We have $|d|=|m_+-m_-|\le C$ and
\[
 0\le\tr[S]\le C |d|^2/(k^2t^3).
\]
For a chord of length $r\ge R$ let $x_s:=X_-+sG$ for $0\le s\le r$
and $q(s):=1-G^\top D(x_s)G$. Then $|G|=1$ and $0\le q\le1$.
We prove the improved differential inequality
\[
 |q'(s)|\le 2\sqrt{q(s)}/\sqrt v .
\]
Under the ordinary posterior at $x_s$, let $F$ be the centered
projection of $Z$ on $G$. This posterior has curvature at least
$1/v$, so the bilinear form
$v\E[\langle\nabla a,\nabla b\rangle]-\operatorname{Cov}(a,b)$
is positive semidefinite. Its diagonal at $F$ is $v q(s)$.
Its diagonal at $F^2$ is at most $4v\E[F^2]\le4v^2$. Its cross
term is $-\E[F^3]$, since $\E[F]=0$. Cauchy--Schwarz gives
$|\E[F^3]|\le2v^{3/2}\sqrt{q(s)}$. Gaussian differentiation along
the chord gives $q'(s)=-\E[F^3]/v^2$. The posterior has Gaussian
tails, so these polynomial tests and differentiations are justified.

It follows by first regularizing $\sqrt{q}$ by $\sqrt{q+\lambda}$
that $\sqrt{q}$ is $1/\sqrt v$-Lipschitz. If $D_0:=\max_{0\le s\le r}\{q(s)\}$, a
one-sided interval of length $\sqrt{vD_0}/2$ adjacent to a maximizer
has $q\ge D_0/4$ and lies in $[0,r]$, choosing the longer side.
Indeed $r\ge R\ge ck\gg\sqrt v$. Consequently
\[
 D_0^{3/2}\le C v^{-1/2}\int_0^r q(s)\d s
 = C\sqrt v G^\top(\nabla V(X_+)-\nabla V(X_-)).
\]
This score integrand is nonnegative on all chords. Taking expectation,
using the separation exception and H\"older, yields
\[
 \E_{\nu_-}[1-J^\top DJ]\le C(\sqrt v\tr[S])^{2/3}
      +Ce^{-ck}\le C|d|^{4/3}/(kt^2)+Ce^{-ck}.
\]
The same upper bound with altered constants holds under $\rho$.
Indeed for the centered test $f$ the local positive and negative
logarithmic moments at a small fixed parameter are $O(k)$ by
ordinary Poincar\'e and conditional Gaussian concentration. Thus
$|f|\le C_2 k$ with $\rho$-probability at least $1-Ce^{-ck}$.
On $\{|f|\le C_2 k\}$, the weak likelihood $h_-:=\d\nu_-/\d\rho$ is bounded below.
In particular $\E_\rho[J^\top(I-D)J]\le C/k$.

Fix a matrix $B$ of Hilbert--Schmidt norm one. Total variance gives
\[
 \E_\rho[(BX)^\top D(BX)]
 \le v^{-1}\Var[Z^\top BZ+Z^\top BN]\le C.
\]
Here ordinary Poincar\'e bounds the first variance by
$C\E[|(B+B^\top)Z|^2]\le C$, and independence gives the second
variance $v\E[|B^\top Z|^2]\le Cv$. Inserting $I=D+(I-D)$ in
$\E_\rho[J^\top B X]$, two Cauchy--Schwarz inequalities bound this
expectation in absolute value by $C+C(k^{-1}\E[|BX|^2])^{1/2}\le C$.
Also $\E[|BZ|^2]\le C$. Hence $|\E[J^\top BN]|\le C$. Multiplying
the integrand by $h_-$ costs at most
$\|h_--1\|_{L^2(\rho)}(\E[|BN|^2])^{1/2}\le C$, by the small
temperature estimate. Gaussian differentiation therefore gives
$\|\E_\sigma[D^2 L_-]\|_{\rm HS}\le C w/v$, since
$L_-(z)=\E_N[h_-(z+N)]$ and $\nabla h_-=-wh_-J$.

The calibrated angular estimate with bounded endpoint raw moments
also gives $\|M\|_{\rm op}\le C/k^2$ for $M:=\E[GG^\top]$, exactly
as in Lemma~\ref{lem:recursive_quadratic_weak_barycenter}. Thus
$|\E_\sigma[\nabla L_-]|=w|\E[G]|\le Cw/k$. Applying Bessel's inequality in the second Gaussian
chaos to each component of $-wh_-J$ gives
$\E_\sigma[\|D^3L_-\|_{\rm HS}^2]\le(2w^2/v^2)\E_\rho[h_-^2|J|^2]
\le Cw^2/v^2$. Three applications of ordinary Poincar\'e to
$L_-$, its gradient and its Hessian give $\|L_--1\|_2\le Cw/k$.
Pairing with centered unit linear functions gives $|m_-|\le Cw/k$.
Finally $u\asymp t$, proving the claim.
\end{proof}

\begin{lemma}[Scalar credit at the measured transport width]
\label{lem:scalar_credit_at_transport_width}
Fix $0\le\zeta\le1/2$ and positive uniform constants. Suppose
$L\le C k^{4+\zeta}$, $1\le t\le Ck^{\zeta/2}$,
$u\asymp t$, $w\asymp1/k$, $v\asymp k$ and $R\asymp kt^2$,
with $8vu\le R$. Put $\theta:=u/R$. Use the Gibbs endpoints,
ordinary raw moment bound, weak likelihood bounds and separation
exceptions of Lemma~\ref{lem:short_scalar_changes}.
In a chosen unit direction write $U:=e^\top(Z-\E_\sigma[Z])$,
$d:=\E_{Q_+}[U]$ and $z_-:=(u/w)\E_{Q_-}[U]$. Fix a sufficiently
small tilt cutoff $h_c>0$ for the ordinary scalar exponential
moments and block length. Assume that, for a uniformly polynomial
$q\ge2$ and a sufficiently small fixed $c_q>0$, the directional
tail obeys
\[
 \Pr_{Q_+}[|U|>x]\le \min\{1,C\exp(Cq-cx^{3/2})\},
 \qquad q^{2/3}\le c_q kt .
\]
Take $W\ge ckt^2$. Choose any fixed $\gamma$ with
$\zeta/2<\gamma<1/2$ and put $b_k:=k^{1/2-\gamma}$.
For a sufficiently large fixed $D$, suppose one of the following holds.
\begin{enumerate}
\item $\Pr_{Q_+}[|U|>b_k]\ge k^{-40}$.
\item $\Pr_{Q_+}[|U|>b_k]<k^{-40}$ and $\E_{Q_+}[U^2]>D$.
\item $\Pr_{Q_+}[|U|>b_k]<k^{-40}$, $\E_{Q_+}[U^2]\le D$,
      $d>0$, $d^2\ge cW^3/(Lt)$ and $|z_-|\le d/4$.
\end{enumerate}
In each case a scalar tilt of length $|h|\le h_c$ followed by erasing
its direction gives
\begin{equation}\label{eqn:scalar_credit_at_transport_width}
 u\Delta\ge c'\theta+c'\min\{1,kW^3/L\}h^2 .
\end{equation}
The length is $o(1)$ in the second and third cases. In the first
two cases the tilt is exponential and the coefficient
of $h^2$ may be replaced by a fixed positive constant. The constant
$c_q$ may be chosen after $h_c$ and the uniform band bounds. In the
third case the multiplier is $(1+hU)_+$. One may instead use the
everywhere positive log-concave multiplier $w_1(hU)$, where
$w_1(x):=1+x$ for $x\ge-1/2$ and $w_1(x):=\exp(2x+1)/2$ otherwise.
\end{lemma}
\begin{proof}
The two entropy variational identities in
Lemma~\ref{lem:short_scalar_changes} apply to either
exponential multiplier and to either affine multiplier above.
For the last assertion, $\log w_1$ is concave by the matching
value and derivative at $-1/2$. In the region where $w_1(hU)$
differs from $1+hU$, its difference has absolute value at most
$C(1+|hU|)\mathds{1}[|U|>1/(2|h|)]$. The ordinary scalar
exponential moment and the bounded weak $L^4$ norm give error
$O(e^{-c/|h|})$ in both normalizers. On the core $|U|\le b_k$,
all the affine multipliers used below equal $1+hU$.

For the first case, cut the upper tail at
$C'(q+\log k)^{2/3}$. Its omitted mass is at most $k^{-60}$.
On one sign, a dyadic interval $B\le |U|\le2B$ has mass at least
$k^{-42}$ with $B\ge b_k/2$. Orient $e$ toward that sign and take
$h:=H_0(\theta B+\log(k)/B)$. For every fixed $H_0$ this is
at most $C H_0 c_q+o(1)$, since $b_k$ is a positive power of $k$.
The marked
competitor conditioned on this shell preserves separation, has
squared erased moment at most $4B^2$, and gains at least $hB$ in
log units before paying its conditioning cost. The exponential
normalization, weak endpoint and projection bounds give
\[
 u\Delta\ge hB-42\log k-C\theta B^2-C(|h|+h^2+\theta).
\]
Choose $H_0$ large enough for a gain at least $\log k$, then choose
$c_q$ small enough that $h\le h_c$ for large $k$. The exponential
normalizer and weak expansion are uniform on this fixed interval.
Its tilted weak competitor preserves the exponentially small separation
exception by Cauchy--Schwarz and the ordinary exponential moment.
The terms $C(|h|+h^2+\theta)$ are bounded. Thus a fixed short
length in this case suffices, independently of the later choice of $D$.

In the second case use $h:=\pm C_0\sqrt\theta$. Both
$\theta b_k^2=o(1)$ and $|h|b_k=o(1)$. Averaging the two signs
in the compensated positive normalizer of the scalar lemma gives
the integrand $e^{-b\theta U^2}\cosh(h(U+z_-))$, with $b$
a fixed projection constant. On the core this is at least
$1-b\theta U^2+(h^2/4)(U+z_-)^2$. The omitted mass and second
moment are negligible compared with the terms retained here.
Indeed $q^{2/3}\le c_q kt$ and $t\le Ck^{1/4}$ give
$(\E_{Q_+}[U^4])^{1/4}=O(k^{5/4})$, so the omitted second moment
is $O(k^{-35/2})$ by Cauchy--Schwarz. In particular
$h^2\E_{Q_+}[U^2]=o(1)$. As in the scalar lemma, first choose
$C_0^2\ge16b$, then $D$ large enough. Taking the better sign and
subtracting the $O(h^2+\theta)$ errors gives $u\Delta\ge c'(h^2+\theta)$.

In the third case put $h:=C_1\theta/d$. Since
$W\ge ckt^2$ and $L\le C k^{4+\zeta}$, we have
$h\le C k^{-1/2+\zeta/2}t^{-7/2}$ and $h b_k=o(1)$.
In particular $h$ is polynomially small even at $\zeta=1/2$.
Denote the chosen multiplier by $A_h$, its ordinary integral by
$N_0$ and the integral of $A_he^{-b\theta U^2}$ under $Q_+$ by $N_+$.
In the positive variational identity for the changed base, use the
competitor of density $A_he^{-b\theta U^2}/N_+$ relative to $Q_+$.
In log units its payoff changes by
$\log N_+-\log N_0+b\theta\E_{M_+}[U^2]$, where $M_+$ is this
competitor. The last term pays its entire scalar projection cost.
The weak competitor weighted by $A_h$ contributes
$(u/w)\log(\E_{Q_-}[A_h]/N_0)$ and has uniformly bounded erased second
moment. Write $C_k:=\{|U|\le b_k\}$. On $C_k$ the chosen
multiplier is $1+hU\in[0,1+o(1)]$. Using
$e^{-b\theta U^2}\ge1-b\theta U^2$ there yields
\[
 N_+\ge 1+hd-\Pr_{Q_+}[C_k^c]-|h|\E_{Q_+}[|U|\mathds{1}[C_k^c]]
              -b\theta(1+o(1))\E_{Q_+}[U^2].
\]
The omitted first absolute moment is at most $\sqrt D k^{-20}$.
Thus $\log N_+\ge hd-C_D\theta-o(\theta)$, using $hd=C_1\theta$.
Also $N_0=1+O(e^{-c/|h|})$ and
$\E_{Q_-}[A_h]=1+h(w/u)z_-+O(e^{-c/|h|})$ for either multiplier.
Taylor's formula gives the weak contribution $hz_-+o(\theta)$ since
$u/w$ is polynomial and $|hz_-|\le C_1\theta/4$. The separation
errors as in the scalar lemma apply since the positive compensated
weight is bounded by $1+C|h|/\sqrt\theta$ and its normalizer is
bounded below. We obtain $u\Delta\ge 3C_1\theta/4-C_D'\theta-o(\theta)$.
Fix $C_1$ large enough. Finally
\[
 \frac{\theta}{h^2}=\frac{d^2}{C_1^2\theta}
 \ge c''\frac{kW^3}{L}.
\]
Splitting the positive gain into two fixed fractions proves
Eq.~\eqref{eqn:scalar_credit_at_transport_width}.
\end{proof}

For a changed root of order-two cost $S_*(t)$ the directional tail
comparison in Lemma~\ref{lem:temperature_maximization_with_larger_budget} allows
$q=C(1+S_*(t)+kt^3)$. Indeed
$t k^{1/3}S_*(t)^{2/3}=(kt^3)^{1/3}S_*(t)^{2/3}$ is bounded by
the larger of its two inputs. Consequently $t=o(k^{1/3})$ and
$S_*(t)\le c_*(kt)^{3/2}$ suffice on fixing $c_*>0$ sufficiently
small in terms of $c_q$ and the comparison constants. This includes
$S_*:=k^{1+e}$ with fixed $e<1/2$ throughout the stated range,
and also a sufficiently small constant times $k^{3/2}$ at $t=1$.

\subsection{Restriction costs and weak endpoint estimates}

\begin{lemma}[Weak endpoint at the separation-scale smoothing variance]
\label{lem:weak_endpoint_at_separation_scale}
Use the two-temperature width with $v:=\delta kt$, $w_0:=1/(kt)$,
$u\in[t/2,2t]$, $w\in[w_0/2,2w_0]$, and $b:=b_0+v/2$. Use
positive penalty $C_+E(u-t)^2/t^3$ and weak penalty
$C_- b(w-w_0)^2/w_0$. Put $p:=kt^3$ and suppose that
$1\le t\le Ck^{2/3}$, $p\le c_*E$, $E\le Ck^3$, and
$E/(k^2t^6)=o(1)$, with $0<c_*\le1$.
Let the retained latent law $\sigma$ have bounded raw second moment
operator and Poincar\'e constant and latent curvature at least
$1/s$. Assume that each $1$-Lipschitz test on
$\rho:=\sigma*\gamma_v$ has centered logarithmic moments at most
$c_*E$ for $|a|\le8t$ and at most $ba^2$ for $|a|\le c$.
At a maximum of penalized width
$V\ge c_0kt^2$, let $d:=m_+-m_-$ for latent endpoint means
centered about $\E_\sigma[Z]$, put $W:=\E[|X_+-X_-|]$ for the mean calibrated length, and write $L_-:=\d(Q_-)_Z/\d\sigma$. For sufficiently
large fixed penalty coefficients and sufficiently small fixed
$\delta>0$, the band estimates give
\[
 W\ge V,\qquad |d|^2\ge c W^3/((s+v)t).
\]
Also $tV\le Cc_*E+C t$, the positive joint order-two divergence
from the incoming ordinary joint law is at most $c_*E$, and
for the centered maximizing test $f$ there are a threshold $a$
and $R:=c_1kt^2$ for which
\[
 \Pr_{\rho}[f>a]+\Pr_{\nu_-}[f>a]\le Ce^{-c kt^2},
 \qquad \Pr_{\nu_+}[f<a+R]\le Ce^{-c kt^3},
 \qquad 8v\max\{u,w\}\le R .
\]
Suppose that in the fixed coordinates of the root $\sigma$ has bounded
raw second moment operator and is a projection of a lift of order-two
divergence at most $C_DE$ from a centered log-concave root of
bounded directional $\psi_{3/2}$ scale. Write $U:=Z-\E_\sigma[Z]$.
If a unit top eigenvector $e_*$ of $\E_{Q_+}[UU^\top]$ satisfies
$\Pr_{Q_+}[|e_*^\top U|>\gamma kt]\le k^{-80}$ for fixed $\gamma$,
then
\[
 (u/w)(|m_-|+\|L_--1\|_{L^2(\sigma)})+\|L_-\|_{L^4(\sigma)}
 \le C.
\]
If both endpoint latent raw operators about the ordinary mean
are bounded by a fixed constant, then
\[
 \frac uw(|m_-|+\|L_--1\|_{L^2(\sigma)})\le C/k .
\]
For the normalized root of Theorem~\ref{thm:cubic_profile_posterior}
with a mark of depth at most $2q$ and mean distance at least
$c q/h$, take $t:=C_2h\ge1$, $q\asymp kt^3$. The initial penalized
width at $(t,w_0)$ is at least $c_Ikt^2$ for fixed sufficiently
large $C_2$ and small $\delta$. \end{lemma}
\begin{proof}
Writing $A(z)$ for the centered physical log moment, the relative
entropies satisfy $I_+\le A(2u)\le c_*E$ and
$I_-\le A(-2w)\le C b w^2$. On the positive boundary the quadratic
penalty costs at least $C_+E/(4t)$, which dominates the unpenalized
width there for a large fixed $C_+$. The weak derivative excluding
its quadratic penalty is $I_-/w^2-b\in[-b,Cb]$, so the derivative
of $-C_-b(w-w_0)^2/w_0$ excludes both weak boundary points for
a large fixed $C_-$. Attainment and calibration follow from
Lemma~\ref{lem:recursive_band_signal}. The entropy formula gives $W\ge V$.
The bound on $A(u)/u$, together with $A(-w)/w\le bw=O(1)$,
gives the asserted width upper bound. The order-two divergence
is $A(2u)-2A(u)\le c_*E$.
In the joint translation and temperature Hessian calculation the
negative pure temperature derivative is at most
$C(E/t^3+b/w_0)$, so after multiplication by $(u+w)/W^2$
it is at most
\[
 C(\frac{E}{k^2t^6}+\frac{\delta}{t}+\frac1{kt^2}).
\]
Since $v(u+w)\le C\delta kt^2$, the mixed square completion gives
$S\preceq Ct dd^\top/W^2$ for the common score matrix $S$.
Its trace is at least $W/(s+v)$. Center $f$ under $\rho$ and set
$z_0:=(A(u)-A(-w))/(u+w)$. Since $A(-w)/w\le bw$, positive
width implies $A(u)/u\ge c_0kt^2+bu$, hence $z_0\ge c_2kt^2$.
Set $a:=z_0/2$ and $R:=c_1kt^2\le z_0/4$. On $f<3z_0/4$ the
positive-to-weak likelihood ratio is at most
$\exp(-(u+w)z_0/4)$, which proves the positive exception.
At a fixed sufficiently small positive temperature, ordinary
Chernoff costs $O(1+v)$ in the log normalizer, while
$v/(kt^2)\le\delta$. Choosing $\delta$ small gives the ordinary
exception. Cauchy--Schwarz gives the weak one since the weak
physical likelihood has bounded fourth moment by $A(-4w)\le16bw^2$.
Conditional Jensen also gives $\|L_-\|_4\le C$.
We may take $8v\max\{u,w\}\le R$ by reducing $\delta$.

For the passing top-axis assertion, two applications of
Cauchy--Schwarz transfer the root directional tail to
$\Pr_{Q_+}[|e^\top U|>x]\le \min\{1,C\exp(C_DE-cx^{3/2})\}$
uniformly in the unit vector $e$. The bounded ordinary raw moment gives a bounded shift in each
unit direction when subtracting the retained mean. Tail integration therefore gives
$\|e^\top U\|_{4,Q_+}\le C(1+E)^{2/3}\le C'k^2$. The passing
test on the top axis and Cauchy--Schwarz bound its second
moment by $(\gamma kt)^2+Ck^4k^{-40}$, so
$\E_{Q_+}[UU^\top]\preceq C(kt)^2 I$. The corresponding weak
raw operator is bounded by its fourth likelihood moment and
ordinary scalar log-concave moments. Thus $|d|\le Ckt$.
Write $G$ for the common gradient of a calibrated pair. For
$b_e:=\E[(e^\top G)^2]$ the Gaussian posterior mean identity gives
\[
 R(b_e-Ce^{-ckt^2})\le Ckt\sqrt{b_e}+v e^\top S e
 \le Ckt\sqrt{b_e}+Ck.
\]
Indeed the left side is bounded by $\E[r(e^\top G)^2]$, where
$r$ is chord length. In this expectation insert
$\E[Z\mid X]=X-v\nabla(-\log\rho)(X)$ at both physical
endpoints; Cauchy--Schwarz costs their two scalar posterior
mean norms times $\sqrt{b_e}$. The score term is bounded using
$vt|d|^2/W^2\le Ck$. Solving yields
$b_e\le C/t^2$, and hence $t|\E[G]|\le C$.
Write $h_-:=\d\nu_-/\d\rho$. The mean gradient of $L_-$ is
$-w\E[G]$. Applying Bessel's inequality in the first Gaussian chaos to the Gaussian
derivative of each component of $-w h_-\nabla f$ bounds the
squared $L^2(\sigma)$ Hilbert--Schmidt Hessian norm by
$(w^2/v)\E_\rho[h_-^2]$. Two ordinary Poincar\'e inequalities
therefore give $\|L_--1\|_2\le Cw(|\E[G]|+v^{-1/2})$. In
particular $u/\sqrt v\le C_\delta\sqrt{t/k}\le C$. Pairing
with centered unit linear functions proves the claim for $m_-$.

Translate $\sigma$ to mean zero and assume the two endpoint raw
bounds. Write $\tau:=\tr[S]\le Ct|d|^2/W^2$, and let
$G$ be the common endpoint gradient. For $b_e:=\E[(e^\top G)^2]$
the posterior mean identity on the calibrated coupling gives
\[
 R(b_e-Ce^{-ckt^2})\le C\sqrt{b_e}+v e^\top S e .
\]
Here $|d|\le C$ and $vt/W\le C$, so $b_e\le C/R^2$, uniformly in
$e$. In particular $|\E[G]|\le C/R$.

Put $J(x):=\nabla f(x)$ and $D(x):=\operatorname{Cov}(Z\mid X=x)/v$.
The one-dimensional posterior deficit calculation in
Lemma~\ref{lem:weak_endpoint_with_larger_budget} has its constants
unchanged: $\sqrt{1-G^\top D G}$ is $1/\sqrt v$-Lipschitz
along a calibrated chord and $R\gg\sqrt v$. It yields
\[
 \E_{\nu_-}[1-J^\top DJ]\le
 C(\sqrt v\,\tau)^{2/3}+Ce^{-ckt^2}.
\]
After centering $f$ under $\rho$, we obtain from the small-temperature estimate that
$|f|\le C_1 kt$ with $\rho$-probability at least $1-Ce^{-ckt}$.
On $\{|f|\le C_1 kt\}$, the weak physical likelihood $h_-:=\d\nu_-/\d\rho$ is bounded
below since $w\asymp1/(kt)$. Consequently
\[
 v\E_\rho[J^\top(I-D)J]
 \le C v(\sqrt v\,\tau)^{2/3}+Ce^{-c'kt}
 \le C(v\sqrt t/W)^{4/3}|d|^{4/3}+Ce^{-c'kt}\le C.
\]
For $\|B\|_{\rm HS}=1$, the ordinary total variance bound from
that lemma gives $\E_\rho[(BX)^\top D(BX)]\le C$. Since
$\E[|BX|^2]\le C+v$ and $\E[|BZ|^2]\le C$, decomposing
$I=D+(I-D)$ now gives $|\E[J^\top BN]|\le C$. Passing to
$Q_-$ costs at most
$\|h_--1\|_2(\E[|BN|^2])^{1/2}\le C w\sqrt{(1+v)v}\le C$.

Differentiate $L_-(z)=\E_N[h_-(z+N)]$, using
$\nabla h_-=-wh_-J$. The first derivative has mean $-w\E[G]$.
Gaussian differentiation of one further derivative and the preceding
bilinear estimate bound the Hilbert--Schmidt norm of the mean
Hessian by $Cw/v$. Differentiating each component of $-wh_-J$
twice against the Gaussian and applying Bessel's inequality to
its degree-two Gaussian chaoses gives
$\E_\sigma[\|D^3L_-\|_{\rm HS}^2]\le 2 w^2\E_\rho[h_-^2]/v^2$.
Three Poincar\'e inequalities, applied to the likelihood, its
gradient and its Hessian, therefore give
\[
 \|L_--1\|_2\le Cw(1/R+1/v).
\]
Pair with centered unit linear functions to bound $|m_-|$ by
the same quantity. Since $u\asymp t$ and $v=\delta kt$, this proves
the claimed estimate.

To verify the starting width, test the negative distance to the root
mark. Its centered log moment at $t$ is at least
$t c q/h-2q\ge 2q$ by the choice of $C_2$. Reverse heat contraction
pulls the test back to the smoothed root with the same law, by
Lemma~\ref{lem:reverse_heat_contraction}. Its centered negative log
moment is nonnegative. The two quadratic penalties vanish at
$(t,w_0)$, and $b(t+w_0)\le C t+C\delta kt^2$. Fix $\delta$ small
using $q/t\ge ckt^2$ and take $k$ large. This proves the initial
width statement under the stated assumptions.

\end{proof}

\begin{lemma}[Transport of centered laws after Gaussian convolution]
\label{lem:cubic_centered_smoothed_transport}
Let $\alpha$ and $\zeta$ be log-concave laws on a common Euclidean
space, with covariance operators at most $R^2I$, $R>0$. Write
$\alpha^\circ,\zeta^\circ$ for their translates to mean zero,
$\gamma_v:=N(0,vI)$ and $b:=D(\zeta\Vert\alpha)<\infty$. For $v\ge 2R^2$,
\[
 W_1(\alpha^\circ*\gamma_v,\zeta^\circ*\gamma_v)
 \le C R^2 \sqrt{b/v}
\]
provided $|\E_\zeta[X]-\E_\alpha[X]|\le C_0R$, with $C$ depending
only on $C_0$. Consequently the distance between the uncentered
convolutions is at most $|\E_\zeta[X]-\E_\alpha[X]|+CR^2\sqrt{b/v}$.
\end{lemma}
\begin{proof}
Translate both laws by the same vector so that their raw second
moments are at most $(1+C_0^2)R^2 I$. Write $a:=D(\alpha\Vert\zeta)$.
We first prove the preliminary estimate
\[
 W_1(\alpha^\circ*\gamma_s,\zeta^\circ*\gamma_s)
 \le (C R^2/\sqrt{s})\sqrt{b(1+\log(1+a/b))}
 \qquad (s>0)
\]
when the two laws have positive continuous densities and finite
entropies in both directions. The case $b=0$ is immediate. Restrict
to the same large ball and renormalize. Use the path $\lambda_u$,
$0\le u\le1$, constructed in the proof of
Eq.~\eqref{eqn:spectral_two_law_entropy_transport} on that ball.
Every $\lambda_u$ is log-concave with raw second moment bounded
by $C R^2 I$. There is a continuous nonincreasing function $m$
with $m(0)=a$, $m(1)=-b$ and $\int_0^1 u\d(-m(u))=b$ such that
\[
 D_{\rm sym}(\lambda_u,\lambda_{u'})
 \le (u'-u)(m(u)-m(u'))\qquad(0\le u<u'\le1).
\]
Here $a,b$ denote the restricted entropies for this part of the proof.

Fix a $1$-Lipschitz test $f$ and write $F:=f*\gamma_s$.
For every $x$,
$\|D^2 F(x)\|_{\rm HS}^2\le 1/s$.
Indeed $(D^2 F)_{ij}(x)=s^{-1/2}\E[\partial_i f(x+\sqrt s G)G_j]$
for a standard Gaussian $G$. Bessel's inequality in $j$, summed in
$i$, gives the bound since $|\nabla f|\le1$ almost everywhere.

For sufficiently close $u,u'$, compactness of the ball and the
continuity of the normalized log densities in this path ensure
$1/2\le\d\lambda_{u'}/\d\lambda_u\le2$. For $0\le h\le1$ put
$\nu_h:=(1-h)\lambda_u+h\lambda_{u'}$, $c_h:=\E_{\nu_h}[X]$, and
$G_h(x):=F(x-c_h)$. The affine Poincar\'e bound on $\lambda_u$
and comparison of densities give $C_P(\nu_h)\le C R^2$. Hence
\[
 \Var_{\nu_h}
   [G_h(X)-\langle\E_{\nu_h}[\nabla G_h],X\rangle]
 \le C_P(\nu_h)^2\E_{\nu_h}[\|D^2G_h\|_{\rm HS}^2]\le C R^4/s,
\]
by Poincar\'e on the scalar and then each component of its gradient.
The derivative of $\int G_h\d\nu_h$ is the signed integral of the
test in this variance against $\lambda_{u'}-\lambda_u$.
The squared $L^2(\nu_h)$ norm of the signed density is at most
$C D_{\rm sym}(\lambda_u,\lambda_{u'})$, by the bounded density
ratios and $(r-1)^2\le C(r-1)\log r$ for $1/2\le r\le2$.
Integrating the resulting Cauchy--Schwarz bound proves that this
short interval costs at most
\[
 (C R^2/\sqrt{s})\sqrt{(u'-u)(m(u)-m(u'))}.
\]
Subdivision and Cauchy--Schwarz give the same bound for any interval.
On $[0,b/(a+b)]$ the squared factor inside the square root is at
most $b$. On the remaining intervals obtained by doubling the left
endpoint up to one, $(u'-u)(m(u)-m(u'))\le\int_u^{u'}y\d(-m(y))$.
There are $O(1+\log(1+a/b))$ intervals, giving the preliminary estimate
after summing and taking the supremum over $f$. Increasing balls exhaust
the space. The two entropies converge by integrability of the log ratios
under both laws, and the centered convolutions converge in $W_1$.

For the general pair first convolve both laws with $\gamma_{R^2}$.
The resulting raw moments are still bounded by $C R^2 I$ and both
densities are positive and smooth. Their forward entropy $b'$ is at
most $b$ by data processing. Their reverse entropy satisfies
$a'\le W_2(\alpha,\zeta)^2/(2R^2)\le C b$ by joint convexity on
Gaussian kernels along an optimal coupling and
Eq.~\eqref{eqn:spectral_two_law_entropy_transport}. Applying the
preliminary estimate with $s:=v-R^2\ge v/2$ now gives the result:
$b'(1+\log(1+a'/b'))\le C b$ since $x(1+\log(1+y/x))$ is increasing
in $x>0$ for each $y\ge0$. The Gaussian convolutions preserve means,
and the final uncentered inequality follows by translation.
\end{proof}

\begin{lemma}[Short projections above the linear temperature scale]
\label{lem:cubic_superlinear_short_projections}
Put $p:=kt^3$, $t\ge1$, $m_0:=kt$, $v:=\delta kt$, and $w_0:=1/(kt)$.
Use the short blocks of Lemma~\ref{lem:raw_ranks_for_positive_affine_updates} and the penalized temperatures of Lemma~\ref{lem:weak_endpoint_at_separation_scale}. Fix the tilt cutoff $h_c$ sufficiently small for the ordinary scalar exponential moment, then take $\gamma$ and $c_m$ sufficiently small in terms of $h_c$ and the projection constant. Suppose
\[
 L\le C k^{5/2}p^2,\qquad E\le C\sqrt{k}p .
\]
At the tested state assume the ordinary latent raw and Poincar\'e bounds,
an original order-two cost at most $C_DE$ from a centered root with
bounded directional $\psi_{3/2}$ scale, and the band comparisons:
$u\asymp t$, $w\asymp w_0$, $W\ge V\ge ckt^2$, $R\asymp kt^2$,
$8v\max\{u,w\}\le R$, and the separation and order-two estimates of
Lemma~\ref{lem:weak_endpoint_at_separation_scale}. Assume its small-temperature
physical quadratic bound and the score and mean estimates
\[
 S\preceq C t (m_+-m_-)(m_+-m_-)^\top/W^2,\qquad
 d^2:=|m_+-m_-|^2\ge c V^3/(Lt).
\]
On passing the hard tests at radius $\gamma kt$ and probability
$m_0^{-80}$, each short main erasure has a tilt $|h|\le h_c$ with
\[
 u\Delta V\ge c|h|^2\min\{1,kV^3/L\}.
\]
A passing auxiliary space of rank $r\le c_m kt$ has a tilt of length at
most $h_c$ with
\[
 u\Delta V\ge c|h|^2-C(1+(t/k)^{2/3})r/(kt).
\]
All small-order estimates and constants are uniform for $t\ge1$ as $k$ tends to infinity. If the sum of
the auxiliary ranks is at most $C_D E\log^2(e m_0)$, their total debit
in units of $t$ times width is $o(p)$.
\end{lemma}

\begin{proof}
Center the ordinary latent law $\sigma$. Let $Z$ denote its point,
$N\sim\gamma_v$ independent, $X:=Z+N$, and put
$D(X):=\operatorname{Cov}(Z\mid X)/v$. Write $J:=\nabla f$,
$h_-:=\d\nu_-/\d\rho$ for the weak physical likelihood, and
$L_-(z):=\E_N[h_-(z+N)]$, where $\rho$ is the ordinary physical law.
Two Cauchy--Schwarz transfers of the root directional tail give
a positive endpoint scalar fourth moment norm $O_D((1+E)^{2/3})$.
Since $E=O(m_0^3)$, an omitted event of probability $m_0^{-40}$
has scalar second moment $O(m_0^{-16})=o(1/(kt))$.
Consequently the passing test on the top raw axis gives
$A:=\|\E_{Q_+}[ZZ^\top]\|_{\rm op}^{1/2}\le C kt$.
The weak raw operator is bounded by the fourth weak likelihood
moment and ordinary log-concave scalar moments. Thus $d\le A+C$.
The Gaussian posterior mean identity on a calibrated chord, applied as in
Lemma~\ref{lem:weak_endpoint_at_separation_scale} to $b_e:=\E[(e^\top J)^2]$ under the
calibrated endpoint coupling, gives for every unit $e$
\[
 R(b_e-Ce^{-ckt^2})\le C(1+A)\sqrt{b_e}+C vt d^2/W^2.
\]
The endpoint gradients agree on the coupling. The display and $A\le Ckt$
give $t|\E_{\nu_-}[J]|\le C(1+A)/(kt)+o(1)\le C$.

We need a likelihood estimate which also reflects the size of $A$.
Set $q_J:=J^\top(I-D)J$. In the chord argument of
Lemma~\ref{lem:weak_endpoint_with_larger_budget}, the function
$\sqrt{1-J^\top D J}$, with the common unit direction fixed along
a chord, is $1/\sqrt v$-Lipschitz. The integral of its square along
that chord is $v$ times the directional score difference. Since
$R\gg\sqrt v$, the integration argument in that lemma yields
\[
 v\E_{\nu_-}[q_J]
 \le C v(\sqrt v\tr[S])^{2/3}+Ce^{-c'kt^2}
 \le C t^{-2/3} d^{4/3}+Ce^{-c'kt^2}.
\]
This calculation retains $d$ in the trace estimate throughout.
The local quadratic log moment bound gives $|f-\E_\rho[f]|\le C v$
with $\rho$-probability at least $1-Ce^{-cv}$. On $\{|f-\E_\rho[f]|\le C v\}$,
$h_-$ is bounded below by a fixed constant since $wv=O(1)$. Thus the last estimate
holds under $\rho$ as well, with an additive $Ce^{-c'v}$.

We estimate the first four derivatives of $L_-$. For $s>0$ let
$X_s:=Z+N_s$ with independent $N_s\sim\gamma_s$, write
$T_s g:=\E[g(Z)\mid X_s]$, $b_s:=T_s Z$, and let $\rho_s$ be
the density of $X_s$. For each unit $e$, $\|e^\top b_s\|_2\le C/\sqrt s$.
Indeed for a test $l(X_s)$, Cauchy--Schwarz, ordinary Poincar\'e and
the Gaussian Bessel bound give
\[
 |\E[(e^\top Z)l(X_s)]|^2
 \le C\Var_\sigma[(l*\gamma_s)(Z)]
 \le C\E[|\nabla(l*\gamma_s)(Z)|^2]\le (C/s)\E[|l(X_s)|^2].
\]
Fix a matrix $B$ of Hilbert--Schmidt norm one. The signed density
$g_s\rho_s$ for $g_s:=s^{-1}\E[Z^\top BN_s\mid X_s]$ is the
negative divergence of $B^\top((Z\sigma)*\gamma_s)$ and evolves by
the heat equation. Splitting $N_s$ into two independent increments
of variance $s/2$, $g_s$ is the conditional expectation given
$X_s$ of $(2/s)b_{s/2}(X_{s/2})^\top BN'$ for the last increment $N'$.
This follows by symmetry of the two noises and conditioning on the
first observation and the independent increment. Thus $\|g_s\|_2\le C/s$.
For any ratio $l_s$ of a signed heat density to $\rho_s$, integration by
parts gives $\partial_s\Var_{\rho_s}[l_s]=-\E[|\nabla l_s|^2]$ and
\[
 \partial_s\E[|\nabla l_s|^2]
 =-\E[\|D^2l_s\|_{\rm HS}^2]+
     2\E[(\nabla l_s)^\top D^2\log\rho_s\nabla l_s]\le0 .
\]
These identities follow first for smooth data with cutoffs and then give
the same Dirichlet bound for $L^2$ initial data at any positive time
by approximation and lower semicontinuity. On $[v/2,v]$ they imply
$\|\nabla g_v\|_2\le C v^{-3/2}$. They also give
$\|\nabla T_v(Z^\top BZ)\|_2\le C/\sqrt v$, since ordinary
Poincar\'e gives $\Var[Z^\top BZ]\le C$.
Differentiate $vg_v=b_v^\top BX-T_v(Z^\top BZ)$ and use
$\nabla b_v=D$, $\|B^\top b_v\|_2\le C/\sqrt v$ to obtain
$\|DBX\|_2\le C/\sqrt v$.

Write $\Delta:=\E_{\nu_-}[q_J]$. Conditioning on $X$ replaces $N$ by
$X-b_v(X)$ in $\E_{Q_-}[J^\top BN]$. Split
$I=D+(I-D)$ in the $BX$ term. Its first part costs $C/\sqrt v$
by the preceding bound and $\|h_-\|_2\le C$. Its second costs
$\sqrt{\Delta\E_{\nu_-}[|BX|^2]}\le C\sqrt{v\Delta}$ by ordinary
log-concave scalar fourth moments and $\|B\|_{\rm HS}=1$.
The $B b_v$ contribution is at most $C/\sqrt v$ by the estimate for
$b_v$. Since $\nabla h_-=-wh_-J$, Gaussian differentiation gives
\[
 \|\E_\sigma[D^2L_-]\|_{\rm HS}
 \le Cw(v^{-3/2}+\sqrt{\Delta/v}).
\]

For the next derivative fix a tensor $T_{ijl}$ of Hilbert--Schmidt norm
one, symmetric in its last two indices. In this calculation sum repeated
indices. Put $\Sigma:=\E[ZZ^\top]$, $c_j:=T_{ijl}\Sigma_{il}$ and
\[
 H_i:=T_{ijl}(N_jN_l/v-\delta_{jl}),\qquad
 Q_i:=T_{ijl}((X_jX_l-\Sigma_{jl})/v-\delta_{jl}).
\]
Gaussian orthogonality gives $\||H|\|_2\le\sqrt2$.
The centered quadratic in $Z$ and the two mixed terms in $Q-H$
give $\||Q-H|\|_2\le C/\sqrt v$ by ordinary Poincar\'e and
independence. We also have $\E[Q^\top DQ]\le C/v$. In fact
$vQ^\top DQ=\Var[Z^\top Q\mid X]$.
From $vZ^\top Q$ subtract the $X$-measurable term $2c^\top X$.
The difference is the sum of
\[
 T_{ijl}Z_i(N_jN_l-v\delta_{jl}),\qquad 2T_{ijl}(Z_iZ_l-\Sigma_{il})N_j,\quad T_{ijl}(Z_iZ_jZ_l-Z_i\Sigma_{jl}-Z_j\Sigma_{il}-Z_l\Sigma_{ij}).
\]
The first variance is $O(v^2)$ by Gaussian orthogonality. The second
is $O(v)$ by independence and the centered quadratic variance bound.
The last is $O(1)$ by ordinary Poincar\'e, since each gradient
coordinate is a sum of three centered quadratic contractions and the
sum of their variances is $O(\|T\|_{\rm HS}^2)$. Total variance
gives the claimed conditional estimate. Inserting $I=D+(I-D)$ and
using $\||Q|\|_2\le C$ yields
$|\E[J^\top Q]|\le C(v^{-1/2}+\sqrt{\E_\rho[q_J]})$ under the
ordinary joint law. Replacing $Q$ by $H$ costs $C/\sqrt v$.
Changing to the weak joint law then costs at most
$\|h_--1\|_2\||H|\|_2=O(w\sqrt v)=O(v^{-1/2})$ by the
local quadratic log moment. Gaussian differentiation consequently gives
\[
 \|\E_\sigma[D^3L_-]\|_{\rm HS}
 \le C(w/v)(v^{-1/2}+\sqrt{\E_\rho[q_J]}).
\]
The first derivative has mean $-w\E_{\nu_-}[J]$. Three Gaussian
derivatives applied to the average of $-wh_-J$ and Bessel's inequality
at Hermite degree three give
$\E_\sigma[\|D^4L_-\|_{\rm HS}^2]\le 6w^2\E_\rho[h_-^2]/v^3$.
Thus four applications of ordinary Poincar\'e to $L_-$ and its first
three derivatives, followed by the chord bounds at the ordinary and
weak endpoints above, yield
\[
 B_-:=(u/w)\|L_--1\|_2
 \le Cu(|\E_{\nu_-}[J]|+v^{-3/2}+d^{2/3}/(vt^{1/3})).
\]
For $z_F:=(u/w)\E_{Q_-}[P_F Z]$ one has $|z_F|\le C B_-$ by
the centered ordinary raw bound.
The angular estimate therefore gives $B_-+|z_F|\le C(1+(t/k)^{1/3})$.
We also have $B_-+|z_F|^2\le C+o(1)A^2$, since $d\le C+A$.

If $A$ is below a fixed constant, the angular inequality above
gives $|\E_{\nu_-}[J]|\le C/R$, since $vt/R=O(1)$ and $d\le C$.
Thus
\[
 B_-+(u/w)|m_-|
 \le C((kt)^{-1}+(k\sqrt v)^{-1}+d^{2/3}/(kt^{1/3}))=o(d).
\]
Indeed $L\le C k^{5/2}p^2$ implies $d\ge c k^{-3/4}t^{-1/2}$.
Dividing the three terms by $d$ gives upper bounds
$C k^{-1/4}t^{-1/2}$, $C k^{-3/4}$ and $C k^{-3/4}t^{-1/6}$.
Thus $d_+:=|m_+|\ge d/2$ and the weak translated mean on its line
has magnitude at most $d_+/4$ for large $k$.

Put $b:=k^{1/8}t^{1/3}$ and $\theta:=u/R\asymp1/(kt)$.
Then $(1+B_-)/b=o(1)$, $\sqrt\theta b=o(1)$ and
$(\theta/d)b\le Ck^{-1/8}t^{-1/6}=o(1)$.
In every positive competitor first intersect with the separated side
before selecting a shell or doing the damped integral. The discarded
positive mass is $Ce^{-cp}$. On the scalar core all weights used in
the lower bounds below are bounded by an absolute constant there, so
this deletion costs $o(\theta)$ in their integrals. Every resulting
positive competitor is supported on that side, including at $t=1$.
For the exponential weak competitor in a scalar direction $e$ take
weight $T_h:=\exp(hZ_e)$. Its ordinary normalizer has logarithm $O(h^2)$,
and $\|T_h-1-hZ_e\|_{2,\sigma}\le C h^2$ for $|h|\le h_c$ by the
ordinary scalar exponential moment. Pairing with $L_--1$ therefore gives
\[
 (u/w)\log(\E_{Q_-}[T_h]/\E_\sigma[T_h])=h z_e+O(B_- h^2).
\]
Here the ratio is bounded below by a positive constant by Jensen and
the bounded weak mean. The quadratic logarithm error is controlled
using $|z_e|\le C B_-$ and $(w/u)|z_e|\le C$. This also applies on
the line of any auxiliary tilt vector. For the positive affine
multiplier the difference from $1+hZ_e$ in the ordinary and weak
normalizers is $O(e^{-c/|h|})$ by the ordinary scalar exponential
moment and the weak fourth likelihood bound, as in
Lemma~\ref{lem:raw_ranks_for_positive_affine_updates}. For either weak
reweighting the normalizer is bounded below and H\"older gives an
$O(e^{-c'kt^2})$ separation exception and $O(r)$ erased second moment
on a rank-$r$ erasure. The error in
Lemma~\ref{lem:recursive_projected_width} is therefore
$O(uR e^{-c'kt^2})=o(\theta)$ in log units.
If the selected scalar has mass at least $m_0^{-40}$ beyond $b$,
the intersection of this tail with the separated side and the passing ball gives a signed dyadic shell $[s,2s]$ of mass
at least $m_0^{-42}$ between the core and $\gamma kt$.
Apply the scalar exponential tilt $h:=H_0(\theta s+\log(m_0)/s)$
and condition the positive competitor on this shell. Its entropy cost is at most $42\log m_0$ and its erased second moment is at most $4s^2$. The lower bound
for its log gain is
\[
 hs-42\log m_0-C\theta s^2-C(|h||z_e|+(1+B_-)h^2+\theta).
\]
Choose $H_0$ large and then $\gamma$ small. Since $\log(m_0)/b=o(1)$ uniformly for $t\ge1$, the tilt stays below $h_c$,
and $(1+B_-+|z_e|)/s=o(1)$ absorbs the extra costs into $hs$,
leaving credit at least $\log m_0$.

If the scalar tail beyond $b$ has mass below $m_0^{-40}$ and the
top positive raw moment is large, use the top eigenvector and
the two signs $h:=\pm C_0\sqrt\theta$.
In the compensated scalar average of
Lemma~\ref{lem:scalar_credit_at_transport_width} the integrand is
$e^{-b_{\rm d}\theta Z_e^2}\cosh(h(Z_e+z_e))$.
On $|Z_e|\le b$ the damping and the argument of the hyperbolic
cosine are uniformly $o(1)$ in the exponent and in absolute value,
respectively. The inequality $(Z_e+z_e)^2\ge Z_e^2/2-z_e^2$
and the fourth moment tail estimate give a lower bound for this
average of $1+c h^2 A^2-C h^2(1+z_e^2)$ after choosing $C_0$ large.
The relative error from taking its logarithm is $o(1)$ in the
positive term because $h^2 A^2=o(1)$ on this branch.
The scalar ordinary and weak quadratic remainders are
$O((1+B_-)h^2)$ as in that same comparison.
Since $z_e^2+B_-\le C+o(1)A^2$, a sufficiently large fixed raw
threshold yields credit $c(h^2+\theta)$ for one sign.
In the bounded-raw branch with a passing core, use the barycenter line
and the positive affine tilt $h:=C_1\theta/d_+$. Here $|h|b=o(1)$,
the weak translated mean is at most $d_+/4$, and
$e^{-c/|h|}=o(m_0^{-A_1})$ for every fixed $A_1$.
On the scalar core the multiplier is $1+hZ_e$. Its damped positive normalizer is at least $1+hd_+-C_D\theta-o(\theta)$ by the bounded second moment and the passing tail estimate. The weak linear term has magnitude at most $hd_+/4$, and the normalizer errors above are $o(\theta)$. Choosing $C_1$ sufficiently large leaves a gain of at least $c\theta$ in log units.
Its ratio $\theta/h^2\ge c d^2/\theta\ge c kV^3/L$ proves the
claimed main credit.

For an auxiliary erasure its weak quadratic error costs at most
$C(1+B_-)|h|^2$ and its weak second moment is $O(r)$ by the
bounded fourth likelihood moment. Restrict the positive competitor to the separated side and use its weight proportional to $\exp(h^\top U_F-b_{\rm d}\theta|U_F|^2)$, where $U_F:=P_FZ$ and $z_F:=(u/w)\E_{Q_-}[U_F]$. After the quadratic term pays the positive erased moment, the log gain is at least
\[
 \log\E_{Q_+}[\mathds{1}_{\rm sep}\exp(h^\top(U_F+z_F)-b_{\rm d}\theta|U_F|^2)]-C(1+B_-)|h|^2-Cr\theta .
\]
Here $\mathds{1}_{\rm sep}$ denotes the indicator of the positive separated side. Set
$D_1:=2+C'(1+B_-)$ above the full quadratic coefficient, and
$a_0:=1-4D_1 b_{\rm d}\theta$. We have $D_1\theta=o(1)$.
Average the exponential after multiplying by $e^{-D_1|h|^2}\mathds{1}[|h|\le h_c]$ against the Gaussian with mean $-2b_{\rm d}\theta z_F/a_0$ and covariance $(2b_{\rm d}\theta/a_0)I_F$. Completing the square at $P_F Z=y$ gives the factor $a_0^{r/2}\exp(-b_{\rm d}\theta |z_F|^2/a_0)$ times the probability of the cutoff ball, where the Gaussian has
mean $2b_{\rm d}\theta y$ and covariance $2b_{\rm d}\theta I_F$.
On the passing ball the mean and centered expected length are at
most $h_c/4$ for fixed small $\gamma,c_m$. Thus truncation to
$|h|\le h_c$ costs $O(e^{-c/\theta})$ there.
The determinant and translation have combined log loss at most
$C D_1r\theta+C\theta|z_F|^2$. The passing ball intersected
with the positive separated side has mass at least
$1-m_0^{-80}-Ce^{-cp}$. The resulting auxiliary credit is at least
$c|h|^2-Cr\theta(1+B_-^2)$, which proves the claim.
Finally $E\le C\sqrt kp$ gives
\[
 \frac{(1+(t/k)^{2/3})E\log^2(e m_0)}{ktp}
 \le C\log^2(e m_0)(k^{-1/2}t^{-1}
                     +k^{-7/6}t^{-1/3})=o(1).
\]
Indeed $\log^2(e m_0)\le C\log^2(ek)(1+\log^2(et))$, and $t^{-1/3}\log^2(et)$ is bounded for $t\ge1$.
\end{proof}

\begin{lemma}[Soft restrictions with the clipping dimension chosen at the current depth]
\label{lem:adaptive_clipping_dimension}
In the two-temperature slab argument put $p:=kt^3$, $k\to\infty$,
$t\ge1$, $E:=\eta\sqrt{k}p$ and $v:=\delta kt$. Let $m$ be the
largest even integer below $c_m kt$, with the usual fixed chunk
coefficient. Take a centered log-concave root of bounded directional $\psi_{3/2}$ scale. At each tested incoming state of width at least $c_Ikt^2/2$ and ordinary original order-two cost at most $C_D E$, assume the band has $u\asymp t$ and separation $R\ge ckt^2$ with $8v\max\{u,w\}\le R$. The ordinary and weak separation errors contribute $o(1)$ in units of $u$ to the projection estimate. The positive joint endpoint has order-two divergence at most $\epsilon_0 E$ from the incoming base for a sufficiently small fixed $\epsilon_0$, and its separation exception has probability $o((kt)^{-80})$. A primary trigger supplies a space $F$ of rank at most $m$ on which the positive probability of a centered projection of length greater than $\gamma kt$ is at least $(kt)^{-80}$, for fixed $\gamma>0$. Take $c_m$ sufficiently small in terms of $\gamma$. The
centered weak log moment divided by $w$ is bounded. Use bounded
short tilts along the orthogonal spaces about to be erased, with the
positive affine or exponential factors of Lemma~\ref{lem:raw_ranks_for_positive_affine_updates}.
Then the construction can maintain both retained raw operators at most $2D$
and total original ordinary order-two divergence $O_D(E)$ through
the first completed crossing of $S=E$ or $B=E$, where $S$ is total
squared short tilt and $B$ total ordinary restriction cost.
Through this crossing $B\le2E$. The sum of the auxiliary short
ranks and all compound ranks is at most $C_D E\log^2(ekt)$.
For any fixed $\epsilon>0$, by choosing $\eta$ small and then $k$
large there are nonnegative debits $d_i$ at the completed compounds
such that, on each completed prefix,
\[
 t\Delta V_i+d_i\ge c b_i,\qquad \sum_i d_i\le\epsilon p ,
\]
where $b_i$ is the ordinary log cost of compound $i$. Moreover
the sum over short auxiliary spaces of
$(1+(t/k)^{2/3})\dim(F)/(kt)$ is $o(p)$ uniformly for $t\ge1$.
\end{lemma}
\begin{proof}
Write $\pi$ for the centered root and $T$ for the product of all
positive short multipliers on the original space. Use as ordinary
and comparison lifts
\[
 P:=T e^{-\Phi}\pi/Z_P,\qquad Q:=T^2\pi/Z_Q
\]
with $\Phi$ the sum of the scalar distance penalties below.
Their retained marginals supply the two simultaneous raw tests of
Lemma~\ref{lem:raw_ranks_for_positive_affine_updates}, using the fixed original
origin. Both lifts remain log-concave. Multiplying by a soft
factor or by a short factor preserves the ordinary lower curvature,
as does each orthogonal marginalization.
Every scalar bin $[s,2s]$ uses the incoming centered coordinate, with
its center fixed throughout this compound. The marked competitor is
restricted to the exact bin, and $\Phi$ gains its distance penalty
with slope at least $s/E^{1/3}$. All recorded bin axes are mutually
orthogonal. A failed short test starts a primary reset on its
prescribed space $F$. An emergency reset starts after
$\lfloor c_2m\rfloor$ consecutive nonfinal short purge chunks,
with a fixed small $c_2>0$. It has $F=0$, no primary bin, and the
incoming positive competitor is first conditioned on the separated
side. A reset ends the current main block and purge sequence. No
short multiplier is chosen until its terminal pure projection.
Put $\ell:=\log(ekt)$. In this argument all scalar cutoffs
can be taken to be fixed powers of $kt$, since $E\le C(kt)^3$.
Also $p/E=1/(\eta\sqrt k)$, $E^{1/3}/m=O(\eta^{1/3}/\sqrt k)$,
and $\ell=o(m)$. In particular a primary bin still has ordinary cost
at least $c\gamma kt$ and marked cost at most one sixteenth of its
ordinary cost. Indeed its entry space has rank at most $m$, so a
$1/2$-net has at most $5^m$ points. After discarding exceptional positive points, choose a signed axis and a dyadic bin up to a fixed power of $kt$. The root moment at order $C_DE$ and the two order-two transfers discard $o((kt)^{-80})$ mass beyond this cutoff. The total marked log cost is $O(m+\ell)$, and the
ordinary scalar tail and distance penalty bound its normalizer
by $Ce^{-c_Ds}+e^{-s^2/(2E^{1/3})}$, where $s\ge c\gamma kt$.
Take $c_m$ sufficiently small in terms of $\gamma$.
The positive separation exception is smaller than half the
triggering probability for all sufficiently large $k$.

Fix a large constant $A$ and put $a^2:=A E^{4/3}/p$.
At each inner prefix of ordinary cost $b$, including the initial
prefix $b=0$ at an emergency, use
\[
 q(b):=\max\{1,\lceil A b/m\rceil\}.
\]
Recompute $q(b)$ together with the proposed erasure at every new
prefix. Write $I$ for the span of bin axes already recorded within
this compound. In $I^\perp$ take $J$ to be the sum of the projection
of $F$ and the two current raw eigenspaces above $D/8$ on
$(I+F)^\perp$. Put $j:=\dim J$. The terminal erasure is $I+J$,
including when $J=0$. After an empty emergency erasure both raw
bounds are already at most $D/8$ and the preceding purge chunks
have removed dimensions. In $J$ let $J_1$ contain the top $\min\{q(b),j\}$
conditional ordinary raw directions and let $J_2$ be its orthogonal
complement. The counting estimate of Lemma~\ref{lem:cholesky_pivot_entropy_bound}
bounds the ordinary trace on $J_2$ by $C_D(j+b^2/q(b))$.
Condition the mark to the terminal clipping event
\[
 |P_{J_1}U|\le K a\sqrt{q(b)},\qquad
 |P_{J_2}U|\le K(\sqrt j+b/\sqrt{q(b)})
\]
when this event has marked probability at least one half,
where $U$ is the incoming centered variable. Otherwise one of its
two inequalities fails with marked probability at least $1/4$.
In any dimension $d\ge1$ the spherical second and fourth moments
give a fixed positive probability that a random signed coordinate of a
fixed vector has value exceeding $c$ times its norm divided by
$\sqrt d$. Thus failure on $J_1$ provides a direction with fixed
marked probability above $cKa$, since $\dim J_1\le q(b)$. Among
dyadic bins above this threshold, one at index $l\ge0$ has marked
mass at least $c'/(1+l)^2$. Its lower endpoint $s\ge 2^l cKa$
therefore gives marked cost $\chi\le C s^2/a^2$ independently of
$\dim J_1$. Take slope $s/E^{1/3}$ for this bin and the primary bin.
For failure on $J_2$, put $g:=(\sqrt j+b/\sqrt{q(b)})/\sqrt{\dim J_2}$.
The trace estimate and Markov's inequality allow removal of a set
of directions of arbitrarily small fixed spherical measure so that
the remaining ordinary scalar raw standard deviation is at most
$C_Dg$. Spherical averaging as above on the remaining directions
now gives a signed axis with fixed positive marked probability above
$cKg$. Take an occupied dyadic bin as before, with
$s:=2^l cKg$ and slope $h:=\max\{s/E^{1/3},K'(1+\log(1+l))/s\}$.
Its ordinary soft normalization is bounded by the ordinary scalar
probability above $s/2$ plus $e^{-hs/2}$. The scalar log-concave
tail at raw scale $C_Dg$ implies that its ordinary log cost $\beta$
is at least $c_D\min\{K2^l,K'(1+\log(1+l))\}-C_D$.
Choose $K,K'$ large enough that $\beta\ge1$, the marked cost
satisfies $\chi\le\beta/16$, and $hs\le s^2/E^{1/3}+C_D\beta$. Each recorded axis is erased, irrespective
of how the later spaces $J_1,J_2$ change. Thus each compound terminates.

Here are the simultaneous prefix bounds. Write $H_0,H_1$ for the
numbers of started primary and emergency resets, $N$ for the nonfinal
short purge chunks and $U_*:=\sum_l s_l^2$. On a prefix with
$S\le E+O(1)$ and $B\le2E$, provisionally stopped at a first
failed raw test or $E$ emergencies, there are $O_D(1+S+H_0+H_1)$
short groups, obtained by collecting consecutive short factors into
groups of energy at most $2\tau$ within each interval between resets.
Every complete energy group except the last in its interval spends
at least $\tau$. By the bounded-energy group estimate in
Lemma~\ref{lem:raw_ranks_for_positive_affine_updates}, a group changes each
log partition function by $O_D(1)$ because it starts with raw bound $2D$,
uses orthogonal directions and bounded shifts, and uses the first or
second power of the short factors respectively. A reset costs its
ordinary log normalization for $P$ and zero for $Q$. A partial reset
has the same property. As $H_0\le C(1+B/m)$, it follows that
$|\log Z_P|+|\log Z_Q|=O_D(1+E)$.
Also $D_2(P\Vert\pi)\le\log Z_Q-2\log Z_P$, since $\Phi\ge0$.
With $w_* :=\sum_l s_le_l$, the pointwise penalty satisfies
$E^{1/3}\Phi\ge cU_*-w_*^\top Z$ since $a^2=A\eta^{4/3}kt$
tends to infinity, the lower-space bins have sufficiently large
fixed endpoints, and all entry scalar centers are bounded.
The event $w_*^\top Z\ge cU_*/2$ has original probability at most
$Ce^{-cU_*^{3/4}}$ by the directional root tail. On its complement
the penalty is at least $cU_*/(2E^{1/3})$. Using
$\int T^2\d\pi=Z_Q$ and Cauchy--Schwarz in these two pieces proves
$U_*\le C_D E^{4/3}$, including on a partial compound.

The Hilbert--Schmidt perturbations from a short main block and
a purge chunk are $C_D\sqrt{2\tau}$ and $C_D h_c$,
respectively, by the same bounded-energy estimate.
The emergency after $\lfloor c_2m\rfloor$ consecutive nonfinal chunks
bounds the accumulated Ky Fan error by $C_D h_c(1+\sqrt{c_2})$ in the
purge recurrence of Lemma~\ref{lem:raw_ranks_for_positive_affine_updates}.
Taking the fixed block and tilt cutoffs small rules out a first
failed post-operation test, including in interrupted runs.
Every finished compound resets both operators to $D/8$.

To count ranks, put checkpoints at main-block ends, short purge
chunks and completed resets, recording a final partial main block
when present. Write $J_0$ for their count. Charge the high directions
of both lifts at each short purge as in Lemma~\ref{lem:raw_ranks_for_positive_affine_updates}:
each nonfinal chunk contributes at least $m/2$ directions, while
the charges at each final chunk dominate its rank. At a compound
exit take each lift's orthonormal high eigenbasis in $(I+F)^\perp$.
For members with incoming scalar raw moment below $D/16$ and outgoing
eigenvalues $d_j>D/8$, project onto these directions and scale the
$j$th output by $\sqrt{D/(8d_j)}$. The two raw operators are now
bounded, and every such scalar raw standard deviation changes by a
fixed positive amount. Their number is bounded by $C_D$ times the
outgoing-to-incoming relative entropy, by
Eq.~\eqref{eqn:spectral_two_law_entropy_transport}, data processing
and the scalar $L^2$ triangle inequality. This entropy is at most
the log normalization of the full soft restriction for $P$, and is
zero for $Q$. Thus all such directions cost $O_D(B)$.
Charge the other high directions at their incoming checkpoint,
where the scalar raw moment is at least $D/16$.
All charged directions for one lift are orthonormal, since they
are erased at their associated operation. Taking $D$ sufficiently
large compared with the root raw moment, every charged direction has
gained a fixed amount of scalar raw standard deviation since the root.

Telescope these gains on each coordinate's canonical dyadic
partition of the path from the root to its charged checkpoint.
For a given interval the sum of squared gains for its assigned
orthonormal coordinates is bounded by $C_D$ times the reverse
entropy, from its earlier lift to the later lift. Indeed these
coordinates survive the full interval, their endpoint projected raw
operators are bounded, and the same transport inequality applies.
For an interval of short energy $s$ the quadratic lower bound
on the logarithm of the affine multiplier, its bounded centering,
and orthogonality bound its reverse entropy by its log partition
change plus $C_D(\sqrt s+s)$ and, for $P$, the sum of $C_Dh_l s_l$
over its soft bins with slopes $h_l$. Each bin axis was present
at the left endpoint with bounded scalar raw moment.
The last sum over a full dyadic level costs
$O_D(U_*/E^{1/3}+B)$ by the choice of slopes. Log partition changes
telescope over disjoint intervals at a level after padding the final
prefix by repetitions so that every level covers it. Thus the sum of
reverse entropies per level is $O_D(E+\sqrt{J_0S})$ for the
two lifts together. There are $O(\ell)$ levels since each run
of nonfinal chunks has length at most $c_2m$, yielding
$J_0\le C_D(1+m)(1+E)$ provisionally. Cauchy--Schwarz on
each dyadic partition costs a second factor $O(\ell)$. With $N$
nonfinal chunks and $R_{\rm high}$ the rank sum of the short
purges and compound high raw spaces, we have
\[
 mN+R_{\rm high}\le C_D(E+\sqrt{J_0 S})\ell^2,\qquad
 J_0\le C_D(1+S+H_0+H_1)+N .
\]
Using $\sqrt{J_0S}\le (J_0+S)/2$ and $\ell^2=o(m)$ gives
$mN+R_{\rm high}\le C_D E\ell^2$. Consequently
\[
 H_1\le C_D E\ell^2/m^2,\qquad H_0\le C_D E^{4/3}/m^2 .
\]
The first bound excludes the emergency stop. Besides these
ranks, prescribed primary spaces cost at most $mH_0=O_D(E^{4/3}/m)$,
and the lower and upper bin axes cost at most $B+C_DU_*/a^2$.
This gives the asserted total rank. None of these bounds uses a
fixed upper-space dimension or $E\ge m^2$.

For a first proposed partial crossing of $2E$, the preceding prefix
satisfies these estimates. The cutoff at a fixed power of $kt$
there loses negligible marked mass by the root moment at order $C_DE$,
the two order-two comparisons and the current marked cost $O(E)$.
A new nonprimary bin costs at most $C\ell$ in marked log probability. The primary and lower-space costs are at most
$b/16$, while the total previous upper-space cost is at most
$C_DU_*/a^2\le C_Dp/A$. Since the new ordinary multiplier equals
one on the retained mark, Cauchy--Schwarz from the incoming joint
law gives $b\le\epsilon_0E+b/8+C_Dp/A+C\ell$ for the entire current
compound, including a possible final clipping cost $\log 2$ in the
absolute constant. This is at most $E/2$ after rearrangement for
small $\epsilon_0$ and large $k$. Its starting cumulative cost was at
most $E$, excluding the proposed partial crossing.

At the end of compound $i$ of rank $j_i$, use its terminal
$q_i:=q(b_i)$. The clipping event and all recorded exact bins bound
the marked squared erased moment by
\[
 C_D(j_i+\sum_{l\in i}s_l^2+a^2q_i+b_i^2/q_i).
\]
The ordinary incoming counterpart is $O_D(j_i)$. In the log units
of the projection comparison their coefficient is $O_D(1/m)$.
The two terms depending on $q_i$ satisfy
\[
 \frac{b_i^2}{q_i m}\le\frac{b_i}{A},\qquad
 \frac{a^2q_i}{m}\le C A\eta^{4/3}(1+A b_i/m).
\]
Choose $A$ large to absorb the first into a small fraction of the
ordinary width credit. As $m\to\infty$, the term linear
in $b_i$ in the second bound can also be absorbed. At this same erasure the projected
ordinary latent laws have raw bounds $2D,D/8$ and relative entropy
at most $b_i$ in the outgoing-to-incoming direction. Their physical
laws are both convolved with $\gamma_v$. By
Lemma~\ref{lem:cubic_centered_smoothed_transport} their one-Wasserstein
distance is at most $C_D(1+\sqrt{b_i/v})$, since the difference of
means has norm at most $C_D$ by the two raw bounds. The slab width comparison uses this physical distance
and the bounded weak log moment divided by $w$. Its total transport
and weak cost is therefore at most $C_Dt(1+\sqrt{b_i/v})$.
For a primary, $b_i\ge c_Dm$, so this costs $O_D(1/k)b_i$.
For an emergency it costs at most a small fraction of $b_i$
and $C_D'(t+t^2/v)=O_D(t)$. The marked conditioning costs were
charged to $b_i/16$, $C_D p/A$ in total, and $O_D(1)$ per final
clipping or initial emergency separation. Thus, using $u\asymp t$,
one can retain $c b_i$ of positive width credit and the sum of
all residual debits in units of $t$ times width is bounded by
\[
 C_D(p/A+(E\ell^2+E^{4/3})/m+
        (1+A\eta^{4/3})(H_0+H_1)+tH_1).
\]
To see the width credit explicitly, write $P_0$ for the incoming joint law of latent input and independent Gaussian noise, $Q_+$ for its tilt by $e^{uf}$, and $P_1:=e^{-\phi}P_0/e^{-b_i}$ for the soft restriction. Here $\phi$ depends only on the latent variable and vanishes on the retained mark $A_i$, of positive probability $Q_+(A_i)=e^{-c_i}$. With $M:=Q_+(\cdot\mid A_i)$ one has exactly
\[
 \E_M[f]-D(M\Vert P_1)/u=(\log\E_{P_0}[e^{uf}]+b_i-c_i)/u .
\]
Use primes for the projected physical laws. Entropy duality at $u$ and Jensen's inequality at $-w$ bound the outgoing width below by $W_1(M',P_1')-D(M'\Vert P_1')/u$. Replacing $P_1'$ by $P_0'$ costs at most $W_1(P_1',P_0')$, bounded above in this proof. Lift an optimal coupling of $M',P_0'$ to the full variables as in Lemma~\ref{lem:recursive_projected_width}. The erased noises of both ordinary joint laws are independent Gaussians. By the entropy chain rule the conditional Gaussian transport on the marked side costs at most $2v(D(M\Vert P_1)-D(M'\Vert P_1'))$ in squared distance. The comparison of full and projected distances therefore charges at most $4/R$ times the sum of the two erased latent second moments, the ordinary separation error times $R$, and $8v/R$ times the entropy difference. The positive mark lies on the separated side. Since $8vu\le R$, the entropy difference pays the last term. Subtracting the incoming width leaves the exact credit $(b_i-c_i)/u$ and the stated transport, moment, separation and centered weak log-moment costs.

Now $E^{4/3}/(mp)=O(\eta^{4/3})$ and $H_0/p=O(\eta^{4/3}/m)$.
Also $E\ell^2/(mp)=O(\eta\ell^2/(\sqrt k t))$ and
$tH_1/p=O_D(\eta\ell^2/(k^{3/2}t))$.
Both tend uniformly to zero since $t\ge1$ and
$\log^2(ekt)\le 2\log^2(ek)+2\log^2 t$.
Choose $A$ large and then $\eta$ small to obtain the claimed debit
bound. Multiplying the short rank bound divided by $mp$ by
$1+(t/k)^{2/3}$ adds at most
$C_D\eta\ell^2/(k^{7/6}t^{1/3})=o(1)$ uniformly for $t\ge1$.
\end{proof}

\begin{theorem}[The cubic profile at and above square-root depth]
\label{thm:cubic_profile_square_root_depth}
Let $\mu$ be centered and log-concave on its Euclidean affine hull of
dimension $n\ge1$, with $a:=a_{3/2}(\mu)<\infty$ and $L:=\log(en)$.
For every $p_0\ge\log2$,
\[
 \frac{p_0}{h_\mu(p_0)^3}
 \le C a^3 \max\{1,L^{2/5}p_0^{-4/5}\}.
\]
\end{theorem}
\begin{proof}
Fix the dimension bound $n$. Put $G(z):=\max\{1,L^{2/5}z^{-4/5}\}$.
Let $M:=\sup_{\xi,z}K_\xi(z)/G(z)$, with the supremum over $z\ge\log2$
and centered log-concave laws of positive affine dimension at most $n$
with $a_{3/2}(\xi)\le1$, where $K_\xi(z):=z/h_\xi(z)^3$.
By Eq.~\eqref{eqn:isoperimetric_profile_lower_bound} at $\alpha=3/2$, every normalized source of dimension at most $n$ has $h_\xi(z)\ge c\min\{\sqrt{z/L},z^{1/3}\}$ and hence $K_\xi(z)\le C\max\{L^{3/2}/\sqrt z,1\}$. Since $z\ge\log 2$ and $G\ge1$, this makes $M$ finite for each fixed $n$.
If these suprema are unbounded, take a sequence with $M\to\infty$
and a law and depth with $k:=K_\xi(p_0)\ge M G(p_0)/2$.
Set $t:=C_2h_\xi(p_0)\ge1$ as in Lemma~\ref{lem:weak_endpoint_at_separation_scale},
and write $p:=kt^3=C_2^3p_0$, $b:=kt$. Then $k\to\infty$,
$p_0\ge c k$ by the affine Cheeger estimate, and
\[
 L\le C(k/M)^{5/2}p^2.
\]
All limits below are uniform for $t\ge1$ along this sequence.

Apply Theorem~\ref{thm:cubic_profile_posterior} at variance
$C_0\max\{L,p_0^{2/3}\}$. A fixed dilation and recentering give
a centered root $\pi$ in the normalized class, with inverse curvature
at most $C(L+p^{2/3})$. At some depth $p'\in[p_0/2,2p_0]$ it
has a set of perimeter divided by mass at most $C h_\xi(p_0)$.
Replace the set by a perimeter minimizer of that mass. The tube estimate of
Lemma~\ref{lem:minimizer_distance_coordinate} bounds its tube
probability at radius $p'/(2h_\pi(p'))$ by $e^{-p'/2}$. Thus its
mean distance is at least $c p_0/h_\xi(p_0)$.
Use the temperatures, smoothing variance $v:=\delta kt$, and
penalties of Lemma~\ref{lem:weak_endpoint_at_separation_scale}. Its initial test
at $u=t$, $w=1/(kt)$ gives width $V_0\ge c_Ikt^2$.
The fixed small $\delta$ and the block and tilt cutoffs are chosen as there
and in Lemma~\ref{lem:cubic_superlinear_short_projections}.

Set $E:=\eta\sqrt{k}p$, with fixed small $\eta>0$, and put
$\Lambda:=C(L+p^{2/3}+kt)$, large enough to bound the inverse
curvature of every retained latent law plus $v$. Indeed convex penalties,
concave log multipliers and marginalization preserve the latent lower
curvature. Our choice gives
\[
 p/E\to0,\qquad E/(k^2t^6)\to0,\qquad
 \frac{\Lambda}{k^3t^3 E}
 \le \frac{C}{\eta}
 (M^{-5/2}+k^{-5/2}p^{-4/3}+\frac{kt}{k^{5/2}p^2})\to0 .
\]
In particular $\Lambda\le Ck^{5/2}p^2$.

For every normalized root, integration of $1/h_\pi(z)$ from the median
gives the
following bound on either tail of a $1$-Lipschitz function centered at
its median, at probability $e^{-z}$ for $z\ge1$.
\[
 H(z):=CM^{1/3}(L^{2/15}z^{2/5}+z^{2/3}).
\]
In fact $1/h_\pi(z)\le M^{1/3}(L^{2/15}z^{-3/5}+z^{-1/3})$.
Integration of the tail absorbs the difference between the mean
and the median into the same bound with a larger constant. Since
$M L^{2/5}\le Ck p^{4/5}$ and $M\le2k$,
\[
 \frac{t H(E)}{E}
 \le C((p/E)^{3/5}+(p/E)^{1/3})\to0 .
\]
This uses the same supremum on the selected source and on the root.
The function $H(z)/z$ is decreasing. At any tested law with
ordinary original order-two divergence at most $C_D E$,
Cauchy--Schwarz therefore bounds the deviation of a retained
$1$-Lipschitz latent test about its root mean by
$H(C_D'(E+1)+2Y)$ in distribution, with $Y$ a unit exponential
and a fixed adjustment for the two tails.
Integration, recentering at the retained mean, and adding
the Gaussian log moment $O(vt^2)=O(p)$, as in the last part of
Lemma~\ref{lem:weak_endpoint_at_separation_scale}, bound the centered physical
log moments for $|z|\le8t$ by $o(E)$. The local quadratic bound is
$(b_0+v/2)z^2$ for small fixed $|z|$, by the ordinary Poincar\'e
bound at every bounded-raw state and conditional Gaussian concentration.

We specify the band estimates used here since $t$ is unrestricted.
At $V\ge V_0/2$ the positive penalty on the boundary dominates
the physical log moment divided by $u$. The local quadratic bound
controls the weak temperature derivative by $C(b_0+v/2)$, as in
Lemma~\ref{lem:weak_endpoint_at_separation_scale}. Its temperature Hessian
calculation has error at most
$C(E/(k^2t^6)+\delta/t+1/(kt^2))$. This is small for the fixed
choice of $\delta$ and large $k$. Consequently the maximum is in
the interior, $u\asymp t$, $w\asymp1/b$, and its calibrated mean
length satisfies $W\ge V$. The joint score matrix and the endpoint
latent means satisfy
\[
 S_{\rm score}\preceq Ct(m_+-m_-)(m_+-m_-)^\top/W^2,
 \qquad |m_+-m_-|^2\ge cV^3/(\Lambda t).
\]
The ordinary and weak separation exceptions are $Ce^{-c kt^2}$,
the positive exception is $Ce^{-cp}$, and the separation
$R:=c_R kt^2$ satisfies $8v\max\{u,w\}\le R$. These conclusions
use the likelihood crossing and small-temperature Chernoff bound
in the same lemma. They require only $v/(kt^2)\le\delta$ and the
preceding moment and Hessian inequalities. In particular the order-two divergence of the positive endpoint
from its incoming joint base is $o(E)$. The centered weak log moment divided by $w$ is $O(1)$,
and the physical log moments imply $tV=o(E)$ at each tested state,
also at the first completed crossing.

Use Lemma~\ref{lem:cubic_superlinear_short_projections} with
$\Lambda$ in place of $L$ on each short move and
Lemma~\ref{lem:adaptive_clipping_dimension} on each restriction.
The latter lemma verifies the raw and original order-two bounds
inductively up to and including the first crossing of either
the accumulated squared tilt $S=E$ or ordinary log cost $B=E$.
All moment estimates just used are applied at the preceding tested
state, and the estimates inside a single restriction are those of
that lemma. In particular no temperature maximum is taken inside it.
Choose $\eta$ small and then $k$ large so that the sum of all
debits, including the auxiliary rank charges, is at most $V_0/4$
in width units on every prefix.

Let $Y_j$ be the width $V_j$ plus these cumulative debits. As long as
the width at the preceding step satisfies the lower bound, each increment of
$Y_j$ is nonnegative and hence $V_j\ge3Y_j/4\ge3V_0/4$. This
maintains the band lower bound through termination. A completed
compound of ordinary log cost $b_i$ gains at least $c b_i/t$ in
$Y$. A short move of squared length $s_i$ gains at least
$(c s_i/t)\min\{1,kV_i^3/\Lambda\}$. Integrate
$F'(y):=t+\Lambda t/(ky^3)$ along this increasing sequence. For $Y_{i+1}\le2Y_i$
the increment of $F$ is at least $c s_i$ by the short-move
estimate and $V_i\ge3Y_i/4$. For $Y_{i+1}>2Y_i$ this follows from
$s_i\le h_c^2$ and $tY_i\ge tV_0$. Consequently
\[
 B\le CtV_j,\qquad
 S\le CtV_j+\frac{C\Lambda t}{kV_0^2}
 \le CtV_j+\frac{C\Lambda}{k^3t^3}.
\]
At a first completed crossing both upper bounds are $o(E)$, which
is impossible. Short operations and primary compounds each erase
a retained direction. An emergency erasing no direction has already
completed a nonempty sequence of erasures. Thus the remaining dimension
must reach zero, where the penalized width is nonpositive.
This contradicts the maintained positive lower bound and proves
that $M$ is bounded. Dilation gives the factor $a^3$.
\end{proof}

\subsection{Gaussian smoothing and short tilts}

\begin{lemma}[Gaussian smoothing and signed heat estimates]\label{lem:cubic_signed_heat_estimates}
Let $Z$ be centered and log-concave with Poincar\'e constant at most one. For independent $N_s\sim N(0,sI)$ write $X_s:=Z+N_s$, $\rho_s:=\mathcal L(X_s)$ and $K_s l(z):=\E[l(z+N_s)]$. For $s>0$ and $j\in\{1,2\}$,
\[
 \E[\|\nabla^j K_s l(Z)\|_{\rm HS}^2]\le j!s^{-j}\E[l(X_s)^2],\qquad
 \|\E[A(Z)\mid X_s]\|_2\le s^{-1/2}\|A(Z)\|_2
\]
for $l\in L^2(\rho_s)$ and centered $A(Z)\in L^2$. If the signed measure $r_u\rho_u$ evolves by Gaussian convolution on $[s/2,s]$, then $\|\nabla r_s\|_{L^2(\rho_s)}\le (2/s)^{1/2}\|r_{s/2}\|_{L^2(\rho_{s/2})}$.
\end{lemma}
\begin{proof}
At each $z$, Gaussian differentiation expresses $\nabla^j K_s l(z)$ through the degree-$j$ Hermite coefficients of $l(z+N_s)$. Bessel's inequality gives $\|\nabla^j K_s l(z)\|_{\rm HS}^2\le j!s^{-j}\E[l(z+N_s)^2]$. Integrating gives the first estimate. For the second, pair $A(Z)$ against $K_s l(Z)-\E[l(X_s)]$ and apply Poincar\'e and the case $j=1$. Finally, write $E(u):=\int|\nabla r_u|^2\d\rho_u$. The two heat equations and integration by parts give
\[
 (\int r_u^2\d\rho_u)'=-E(u),\qquad -E'(u)=\int(\|\nabla^2r_u\|_{\rm HS}^2-2\nabla r_u^\top\nabla^2\log\rho_u\,\nabla r_u)\d\rho_u\ge0
\]
since $\rho_u$ is log-concave. Integrating the first identity proves the claim. One may first use smooth bounded initial ratios, then approximate in $L^2(\rho_{s/2})$ using contraction under common heat flow and lower semicontinuity of the gradient energy.
\end{proof}

\begin{lemma}[The weak likelihood after Gaussian smoothing]\label{lem:cubic_second_order_weak_likelihood}
Let $Z$ be centered and log-concave with Poincar\'e constant at most one. Let $X_s:=Z+N_s$ for independent $N_s\sim N(0,sI)$ and put $D_s:=\operatorname{Cov}(Z\mid X_s)/s$. For a $1$-Lipschitz function $f$ and $0<w\le C_1/s$ write $h(x):=e^{-wf(x)}/\E[e^{-wf(X_s)}]$, $J:=\nabla f$, $L_-(z):=\E[h(z+N_s)]$, and $\Delta:=\E[hJ^\top(I-D_s)J]$, evaluating $h,J$ at $X_s$ inside expectations. For sufficiently large $s$ depending only on $C_1$,
\[
 \|L_-(Z)-1\|_2\le C(C_1)w(|\E[hJ]|+e^{-c(C_1)s}+\sqrt{\Delta/s}).
\]
\end{lemma}
\begin{proof}
Denote by $A$ the operator
$A H(X_s):=\E[H(Z)\mid X_s]$ on vector fields. On centered fields
$\|AH\|_2\le s^{-1/2}\|H\|_2$. Indeed its adjoint is Gaussian
convolution $A^*F(z)=\E[F(z+N_s)]$. Apply the Poincar\'e inequality componentwise under the latent law
and Bessel's inequality to the first derivatives under the Gaussian law. This gives
$\|A^*F-\E[F]\|_2^2\le\E[\|D(A^*F)(Z)\|_{\rm HS}^2]\le s^{-1}\|F\|_2^2$.
Also, for $P_X:=\mathds{1}[1/2\le D_s\le 1]$,
Lemma~\ref{lem:cubic_flat_projector_exponential} gives
$\|P_XAH\|_2\le Ce^{-cs}\|H\|_2$. Its proof uses the signed Gaussian
expansion independently of the present likelihood estimate. Pair
$A^*(hJ)$ against an arbitrary centered unit field $H$ and split
$AH=P_XAH+(I-P_X)AH$. The first term costs $Ce^{-cs}\|h\|_2$.
For the second put $q:=J^\top(I-D_s)J$ and use
$|(I-P_X)J|^2\le 2q$. Cauchy--Schwarz gives a bound
$s^{-1/2}(2\E[h^2q])^{1/2}$. The constant part of $A^*(hJ)$ has norm
$|\E[hJ]|$. Since $\nabla L_-=-wA^*(hJ)$, ordinary Poincar\'e bounds
$\|L_--1\|_2$ by $w$ times the sum of these three bounds.

To estimate the weighted deficit, center $f$ at its ordinary mean.
Condition on $Z$ and use Gaussian concentration, then use ordinary
Poincar\'e on the $1$-Lipschitz function $\E[f(Z+N_s)\mid Z]$.
This gives $\log\E[e^{\lambda f}]\le C(1+s)\lambda^2$ for
$|\lambda|\le c$. Hence $\Pr[|f|>C_2s]\le Ce^{-cs}$ for a fixed
$C_2$, and $\E[h^4]\le C(C_1)$ as $4w\le c$ for large $s$.
On $|f|\le C_2s$ we have $h\le e^{C_1C_2}$ by Jensen. On the
complement use $0\le q\le1$ and Cauchy--Schwarz. Together these give
$\E[h^2q]\le C(C_1)\Delta+Ce^{-cs}$ and prove the estimate.
\end{proof}

\begin{lemma}[Scalar projection estimated by its conditional mean]
\label{lem:cubic_projection_current_predictor}
In the scalar case of Lemma~\ref{lem:recursive_projected_width} take
$P:=\sigma\otimes N(z\sqrt v e,vI)$, $X:=Z+N$, $U:=e^\top Z$,
$T:=e^\top X$ and $\Pi:=I-ee^\top$. Suppose each joint competitor
$M_i$ has density relative to $P$ depending only on $X$.
Let $g:\mathbb R\to\mathbb R$ be Lipschitz and continuously differentiable
with $g'\le\beta$ for some $0\le\beta<1$, and put
\[
 B_i:=\E_{M_i}[|\E_P[U\mid X]-g(T)|^2],\qquad k:=1-\beta .
\]
If $Rk^2>2v(u+w)$, the latent projection cost is at most
\[
 \frac{(\sqrt{B_+}+\sqrt{B_-})^2}{Rk^2-2v(u+w)} .
\]
In particular $g=0$ and $R\ge8v\max\{u,w\}$ give a cost at most
$4(B_++B_-)/R$. The projected reference law is
$(\Pi_\#\sigma)*N(0,vI_{e^\perp})$.
\end{lemma}
\begin{proof}
First let $v>0$. Given $\Pi X=y$, write $\rho_y$ for the ordinary
law of $T$ and $\nu$ for its law under either competitor.
Use the common scalar reference $\gamma$ with density proportional to
$e^{-V}$, where $vV'(s)=s-z\sqrt v-g(s)$. Its curvature is at least $k/v$.
The law $\rho_y$ is a mixture of $N(z\sqrt v+U,v)$ over the ordinary
conditional law of $U$ given $y$. Thus $\phi:=\log(\d\rho_y/\d\gamma)$ satisfies
\[
 v\phi'(T)=\E_P[U\mid X]-g(T),\qquad
 \phi''(T)=\Var_P[U\mid X]/v^2-g'(T)/v\ge-\beta/v .
\]
The function $\phi$ has at most quadratic growth in absolute value on each
fiber. Indeed $V$ has at most quadratic growth, and restricting the mixture
to a bounded interval of latent means of positive mass gives a Gaussian
lower bound for its density. Its density is bounded above by $(2\pi v)^{-1/2}$.

Write $W:=W_2(\nu,\gamma)$, $b:=v\|\phi'\|_{L^2(\nu)}$, and let
$\eta_s$ be the quadratic transport interpolation from $\nu$ to $\gamma$.
The entropy chain rule gives $D(\nu\Vert\rho_y)<\infty$ on almost every
fiber. Since $\nu$ has finite second moment there and $\phi$ has at most
quadratic growth, $D(\nu\Vert\gamma)=D(\nu\Vert\rho_y)+\E_\nu[\phi]<\infty$.
Apply Lemma~\ref{lem:strong_quadratic_transport} on the line with $t=v/k$ to get
\[
 D(\nu\Vert\gamma)-D(\eta_s\Vert\gamma)
 \ge \frac{k}{2v}s(2-s)W^2 \qquad(0\le s\le1).
\]
Integrating the tangent inequality for $\phi$ in the same coupling
gives $\E_{\eta_s}[\phi]-\E_\nu[\phi]\ge-sbW/v-\beta s^2W^2/(2v)$.
Add the inequalities and use $D(\eta_s\Vert\rho_y)\ge0$ to get
\[
 2vD(\nu\Vert\rho_y)\ge(2ks-s^2)W^2-2sbW .
\]
Taking $s=(k-b/W)_+$ when $W>0$ proves
$kW\le b+\sqrt{2vD(\nu\Vert\rho_y)}$.

Couple optimally in the projected space for $W_1$ and glue the two
fiber laws through $\gamma$. Let $\delta_i$ be the mean conditional
entropy discarded at endpoint $i$. The conditional law of $U$ given
$X$ agrees with the ordinary one at both endpoints. Minkowski's
inequality and the fiber estimate bound the $L^2$ norm of the erased
displacement by
\[
 k^{-1}(\sqrt{B_+}+\sqrt{B_-}
       +\sqrt{2v(u+w)}\sqrt{\delta_+/u+\delta_-/w}).
\]
Here Cauchy--Schwarz bounds $\sqrt{\delta_+}+\sqrt{\delta_-}$.
As in Lemma~\ref{lem:recursive_projected_width}, divide the squared
displacement by $R$ on the separated pairs and use the same exceptional
term on the other pairs. The entropy credit is $\delta_+/u+\delta_-/w$.
For $A,c\ge0$ and $D>c^2$, completing the square gives
$\sup_{x\ge0}((A+cx)^2/D-x^2)=A^2/(D-c^2)$.
This proves the cost with $D=Rk^2$ and $c^2=2v(u+w)$.
For $v=0$ we have $T=U$. The function $s-g(s)$ has a unique zero $s_0$,
and $|T-s_0|\le|T-g(T)|/k$. Gluing through $s_0$ gives the same
displacement estimate directly.
\end{proof}

\begin{lemma}[A short tilt chosen jointly with the two temperatures]
\label{lem:joint_temperature_short_tilt}
Use the main checkpoints of Lemma~\ref{lem:adaptive_clipping_dimension},
with $p:=kt^3$, $v:=\delta kt$, $R:=c_Rkt^2$, $E:=\eta\sqrt{k}p$,
$k,t\to\infty$, and incoming width at least $cR$. Assume the band
estimates in the proof of Theorem~\ref{thm:cubic_profile_square_root_depth}
at this checkpoint and its unprojected exponential tilts of length
at most a sufficiently small fixed $r_*$. In particular the centered
physical log moments at temperatures of absolute value at most $8t$
are $o(E)$. Suppose that at every such maximizing band of width at
least the incoming width the latent mean difference has length
$d\ge d_0$, where $vd_0\to\infty$.
Then a main step earns at least $c|h|^2$ in units of $t$ times width
for a short exponential tilt $h$ in the space erased. The step is
either a scalar projection or the primary restriction of
Lemma~\ref{lem:adaptive_clipping_dimension}, with its usual additional
credit and debit. The constant $c>0$ is independent of the checkpoint.
\end{lemma}
\begin{proof}
Let $V(\xi)$ be the optimized penalized band width when the incoming
latent law is tilted by $\exp(\xi^\top Z)$. Choose $\xi,f,u,w$ attaining
the maximum of $tV(\xi)-A|\xi|^2$ on $|\xi|\le r_*$, where $A\ge1$
is fixed. Attainment follows by fixing $f(0)=0$ and taking a locally
uniform limit of tests. In each finite dimension the positive curvature
of the incoming law gives Gaussian domination uniformly on these compact
tilt and temperature sets. The unprojected gain is
\[
 Y:=t(V(\xi)-V(0))\ge A|\xi|^2 .
\]
At this maximum center the tilted ordinary latent law $\sigma$ and
write $Q_i,\nu_i$ for its joint and physical endpoints, respectively.
Use $\boldsymbol d:=m_+-m_-$, $d:=|\boldsymbol d|$, with
$m_i:=\E_{Q_i}[Z]$. In the calibrated coupling write
$X_+-X_-=rG$, $T:=\E[G]$, $W:=\E[r]$ and $s:=\nabla(-\log\rho)$,
where $\rho:=\sigma*\gamma_v$. Here the gradients of the maximizing
test agree at the two endpoints and equal $G$ almost surely.
Put $S:=\operatorname{sym}\E[G(s(X_+)-s(X_-))^\top]$.

We first retain the mean gradient in the translation and temperature
calculation of Lemma~\ref{lem:recursive_band_signal}. Let $D_0$ be
minus the second derivative along $(u+z,w-z)$ of the penalized width and
$C_i:=\operatorname{Cov}_{\nu_i}(f,\nabla f)$. The joint Hessian and the
calibration identity give
\[
 (C_+-C_-)(C_+-C_-)^\top \preceq D_0((u+w)TT^\top-S),\quad (W-v(u+w))T=\boldsymbol d-C_++C_- .
\]
The band error bound of Lemma~\ref{lem:weak_endpoint_at_separation_scale} gives
$D_0(u+w)\le (W-v(u+w))^2/2$ and $W-v(u+w)\ge cW$.
Taking the trace in the first inequality gives
$|C_+-C_-|\le\sqrt{D_0(u+w)}|T|$, since $\tr[S]\ge0$.
Substitution in the second identity yields $|T|\le Cd/W$.
For the weak latent likelihood $L_-$ put $B:=(u/w)\|L_--1\|_2$.
The weak chord deficit $\Delta$ satisfies
$v\Delta\le Ct^{-2/3}d^{4/3}+Ce^{-cv}$ by the deficit calculation in
Lemma~\ref{lem:cubic_superlinear_short_projections}. This calculation
uses the score upper bound and separation. Applying
Lemma~\ref{lem:cubic_second_order_weak_likelihood}, after a fixed
rescaling for the bounded ordinary Poincar\'e constant, gives
\[
 B+(u/w)|m_-|\le C(td/W+t e^{-cv}+d^{2/3}/(kt^{1/3}))=o(d).
\]
Here the weak temperature is $w=O(1/v)$, so the exponential remainder of the lemma applies. Since $W\ge cR$, $v\asymp kt$, and $vd\to\infty$, we have $t e^{-cv}/d=o(1)$ and $d^{-1/3}/(k t^{1/3})=O((k^2vd)^{-1/3})$.
For the weak mean use the centered ordinary covariance bound.
The tilt gradient of the active band in units of $u$ is
$g:=\boldsymbol d+(1+u/w)m_-$. In particular $|g-\boldsymbol d|=o(d)$.
Thus $\xi\ne0$. Write $e:=\xi/|\xi|$ and $U:=e^\top Z$.
Spherical stationarity gives $g\in\operatorname{span}(e)$, whence
$|e^\top\boldsymbol d|\ge(1-o(1))d$.

Test the scalar $U$ at the ordinary hard cutoff $\gamma kt$ on the
positive joint endpoint. If it fails, use the tilt $\xi$ and the
prescribed primary space $\operatorname{span}(e)$. The tilt earns
$Y\ge A|\xi|^2$ before the primary. Suppose it passes. We show that
either one fixed additional signed tilt on this same line gives the
assertion, or $\E_{Q_+}[U^2]+d^2\le C$. Fix $h_1>0$ with
$r_*+h_1$ smaller than the short tilt cutoff and use $h:=\pm h_1$.
Write $V_h'$ for the projected width after this additional tilt.
The compensated scalar comparison in the proof of
Lemma~\ref{lem:cubic_superlinear_short_projections} gives
\[
 u(V_h'-V(\xi))\ge
 \log\E_{Q_+}[e^{hU-C(u/R)U^2}\mathds{1}[\text{sep}]]
 -C(1+B).
\]
Indeed one optimizes the positive competitor on the separated side,
charging $CuU^2/R$ in the projection inequality. The ordinary
exponential normalizer is bounded, and the weak logarithmic
normalizer relative to it, multiplied by $u/w$, differs from
$h(u/w)e^\top m_-$ by $O(Bh^2)$. The weak erased second moment
is bounded by the ordinary exponential moment and the fourth weak
likelihood moment. These are the scalar estimates in that comparison.
If $u(V_h'-V(\xi))\ge h_1^2$ for a sign, then this gain together with
$Y$ pays a fixed multiple of $|\xi+he|^2$. The two exponential
multipliers combine into this single tilt, up to normalization.
Otherwise summing the two exponentials bounds
\[
 \E_{Q_+}[e^{h_1|U|/2}\mathds{1}[\text{sep}]
                  \mathds{1}[|U|\le\gamma kt]]\le 2e^{C(1+B)}
\]
after decreasing the fixed $\gamma$. Integration of the resulting
tail bound, capped at one, bounds the second moment on this event by
$C(1+B)^2$. On the omitted event use the positive separation
exception $Ce^{-cp}$, the passing probability bound $(kt)^{-80}$,
and $\|U\|_{4,Q_+}\le C(1+E)^{2/3}\le Cv^2$ from the two
order-two transfers of the root directional tail. Thus
$\|U\|_{2,Q_+}\le C(1+B)$. Alignment, $|m_-|=o(d)$, and $B=o(d)$
now give $d+\|U\|_{2,Q_+}\le C$.

At $|\xi|=r_*$ the ordinary scalar projection costs $O(1/v)$ in
log units by Lemma~\ref{lem:recursive_projected_width} and separation.
The gain $Y\ge A r_*^2$ pays this cost and the asserted credit.
In the remaining interior case full stationarity gives
\[
 g=2A(u/t)\xi,\qquad d\asymp_A |\xi|.
\]
Keep the active $u,w$ fixed. Write $F(x,z)$ for $u$ times the
unpenalized band objective with an additional latent tilt $xe$
and with test $f(\cdot+z\sqrt v e)$. Temperature penalties are
constant in these variables. Denote by $F_{ij}$ its derivatives
at $(0,0)$. The smoothness in $z$ follows by translating the
Gaussian density, also for Lipschitz $f$. The latent tilt
derivatives follow by exponential domination. Maximality gives
\[
 |F_{xz}|^2\le (2Au/t-F_{xx})(-F_{zz}).
\]
Here $F_{xx}=\Var_{Q_+}[U]-\Var_\sigma[U]
+(u/w)(\Var_{Q_-}[U]-\Var_\sigma[U])
\ge-C(1+B)$, by pairing $U^2$ with $L_--1$ and using the
bounded ordinary fourth moment. For the weak squared mean use
$(u/w)|\E_{Q_-}[U]|\le CB$ and $|\E_{Q_-}[U]|\le C$.
Also $F_{zz}=uv(S_{ee}-(u+w)T_e^2)$, where $T_e:=e^\top T$.
The rank-one upper bound $S\preceq Ct\boldsymbol d\boldsymbol d^\top/W^2$
and $\tr[S]\ge0$ imply $|S_{ee}|\le Ctd^2/W^2$, by taking
the trace on $e^\perp$ for the lower bound. Consequently
\[
 |F_{xz}|/(u\sqrt v)\le C_A d/W .
\]
Put $b(x):=\E_\sigma[U\mid Z+N=x]$, with independent
$N\sim\gamma_v$, $G_e:=e^\top G$, and $J:=\E[rG_e^2]$.
Gaussian integration by parts in the spatial translation gives
\[
 F_{xz}/(u\sqrt v) =\operatorname{Cov}_{\nu_+}(b,G_e)-\operatorname{Cov}_{\nu_-}(b,G_e) =J-vS_{ee}-(e^\top\boldsymbol d)T_e .
\]
For the second identity use $b(X_+)-b(X_-)=rG_e-v e^\top(s(X_+)-s(X_-))$.
As $vt\le CR\le CW$ and $d$ is bounded, we obtain $J\le C_A d/W$.

To estimate the squared predictor at the positive endpoint use
$0\preceq\nabla s\preceq I/v$, which along each chord gives
\[
 v|s(X_+)-s(X_-)|^2\le rG^\top(s(X_+)-s(X_-)).
\]
Write $A(a):=\log\E_\rho[\exp(a(f-\E_\rho[f]))]$ and let $P_+(a)$ be the positive temperature penalty including its linear term. Comparison with $a=t$ at fixed $f,w$ gives $|u-t|=o(t)$, since the centered log moments are $o(E)$, the linear term varies by $O(vt)=o(E/t)$ on the band, and the quadratic term is $C_+E(a-t)^2/t^3$. At the maximum $P_+'(u)=I_+/u^2$, where $I_+:=uA'(u)-A(u)\le A(2u)=o(E)$. For $|\lambda|\le t/4$, optimality at fixed $f,w$ gives
\[
 A(u+\lambda)\le (u+\lambda)(A(u)/u+P_+(u+\lambda)-P_+(u)).
\]
Subtract $A(u)+\lambda A'(u)$ and use $P_+''=2C_+E/t^3$. The centered log moment at the positive endpoint is at most $CE\lambda^2/t^2$. At the weak endpoint its centered log moment at a sufficiently small fixed negative temperature is $O(v)$ by the ordinary local quadratic bound and $\E_{\nu_-}[f]\le\E_\rho[f]$. Since $r=f(X_+)-f(X_-)$ and $W:=\E[r]\ge ckt^2\gg v$, Chernoff's inequality gives, for $x\ge W$,
\[
 \Pr[r>W+x]\le 2\exp(-c\min\{x,tx,t^2x^2/E\}).
\]
At $x=W$ the minimum is at least $c\min\{W,p/\sqrt{k}\}\gg\log v$. For $x\ge W$ it grows at least linearly in $x/W$. Also $W=O(E/t+v)$ by the endpoint moment bounds and convexity of $A$. Integration gives $\E[r^2\mathds{1}[r>2W]]=O(v^{-40})$.

On $r\le 2W$ use $\E[G^\top(s(X_+)-s(X_-))]=\tr[S]\le Ctd^2/W^2$ and nonnegativity of the chord score. On the complement use the $1/v$-Lipschitz bound on $s$. As $vt\le CW$, this gives
\[
 v^2\E[|s(X_+)-s(X_-)|^2]\le Cd^2+O(v^{-40}),\qquad
 \E[r^2G_e^2]\le 2WJ+O(v^{-40}).
\]
At the weak endpoint $\E_{\nu_-}[b^2]\le C/v$: the ordinary
predictor has squared norm at most $C/v$ by Gaussian smoothing
and ordinary Poincar\'e, and bounded fourth moment by conditional
Jensen. The weak physical likelihood $l$ satisfies
$\|l-1\|_4\le Cw\sqrt v$ by the local quadratic bound, so use
$l\le2+(l-1)^2$. Combining the predictor difference identity with
these estimates yields
\[
 \E_{\nu_+}[b^2]+\E_{\nu_-}[b^2]\le C_A(d+1/v).
\]
Lemma~\ref{lem:cubic_projection_current_predictor} and separation bound
the erasure cost in units of $t$ times width by
$C_A(d/v+1/v^2)+O(v^{-40})=o(d^2)$.
Thus the gain $Y$ pays this cost and a fixed multiple of $|\xi|^2$.
\end{proof}

\section{Dimension-free bounds for directional tails}\label{sec:dimension_free_directional_tails}

\subsection{Main result}

\begin{theorem}[Dimension-free modified log-Sobolev inequality, formal version of Theorems~\ref{thm:intro_lipschitz_concentration} and~\ref{thm:intro_modified_log_sobolev}]
\label{thm:dimension_free_modified_log_sobolev}
Let $\mu$ be centered and log-concave on its affine hull of
 dimension $n\ge1$, where $1<\alpha<2$, $q:=\alpha/(\alpha-1)$, $a:=a_\alpha(\mu)<\infty$ and $P:=C_P(\mu)$. Set $K_{\mu,q}(z):=z/h_\mu(z)^q$, so $K_{\mu,3}=K_\mu$.
\begin{enumerate}[label=(\alph*),ref=\thetheorem(\alph*)]
\item\label{thm:dimension_free_profile_and_entropy} The profile and concentration scale satisfy
\[
 \sup_{z\ge\log 2}K_{\mu,q}(z)\le C_\alpha a^q,\qquad L_\alpha(\mu)\le C_\alpha a.
\]
For every positive locally Lipschitz function $f\in L^2(\mu)$ for which both integrals below are finite,
\[
 \operatorname{Ent}_\mu(f^2)\le 3P\int |\nabla f|^2\d\mu+
 C_\alpha a^q\int f^{2-q}|\nabla f|^q\d\mu .
\]
One may restrict the quadratic integral to $D:=\{f\le(4/3)\|f\|_{4/3}\}$ and the power integral to $D^c$. For $3/2\le\alpha<2$, the inequality with both integrals over the whole space also holds with $2P$ in place of $3P$.
\item\label{thm:cubic_curvature_power_bound} Suppose $\alpha=3/2$, $a\le1$ and $\mu$ has density $e^{-V}$ on its affine hull, where $V(x)-|x|^2/(2S)$ is convex for some $S>0$. For every real $r\ge1$,
\[
 \sup_{p\ge\log 2}K_\mu(p)\le Cr\max\{1,S^{1/r}\},
\]
where $C$ is universal.
\end{enumerate}
\end{theorem}
\begin{proof}
\textbf{Proof of Part (a).}
Apply Lemma~\ref{lem:pair_profile} to the law of $X/a$ for $X\sim\mu$. Dilation divides each hazard by the dilation factor and multiplies $K_{\mu,q}$ by the $q$th power of that factor. Thus $K_{\mu,q}(z)\le C_\alpha a^q$ at every depth. For a $1$-Lipschitz function, integration of the reciprocal hazard from a median bounds each of the two quantile displacements at depth $p$ by
\[
 \int_{\log 2}^p \frac{\d z}{h_\mu(z)}\le C_\alpha a p^{1/\alpha},\qquad p\ge\log 2 .
\]
Integration of these tails controls the mean-to-median displacement by $C_\alpha a$ and gives $L_\alpha(\mu)\le C_\alpha a$. For entropy, the profile bound and Lemma~\ref{lem:poincare_normalization} give
\[
 B(0)=2^q\sup_{p\ge2}K_{\mu,q}(p)\le C_\alpha a^q,\qquad P^{q/2}\le C_\alpha a^q .
\]
Apply Lemma~\ref{lem:power_split}. On $D$ we have $2(f/\|f\|_{4/3})^{2/3}\le 2(4/3)^{2/3}\le3$. This gives the bound on the two restricted integrals, and extending both integrals proves the displayed inequality. For $3/2\le\alpha<2$ we have $2<q\le3$, so the corresponding case of Theorem~\ref{thm:higher_power_coefficient_poincare_scale} at $A=0$ gives the assertion with $2P$.

\textbf{Proof of Part (b).}
Put $T:=\max\{1,S\}$ and $j:=\log(eT)$. The curvature of $\mu$ is at least $I/T$. Theorem~\ref{thm:cubic_profile_under_curvature} gives $K_\mu(p)\le C\max\{1,j^{3/2}/\sqrt p\}$. For $p\ge j$ the right-hand side is at most $Cj$. For $\log 2\le p\le j$ the affine Cheeger bound gives $K_\mu(p)\le Cp\le Cj$. Finally, $\log x\le x-1$ at $x=T^{1/r}$ gives $j\le 1+r(T^{1/r}-1)\le rT^{1/r}=r\max\{1,S^{1/r}\}$.
\end{proof}

\subsection{Polynomial tests and variance deficits}

\begin{lemma}[Mixed third moments at the scalar marginal variance]
\label{lem:cubic_mixed_variance_deficit}
Let $P$ be $1/v$-strongly log-concave on a Euclidean space, $v>0$.
For a unit vector $G$ and any vector $e$, write
$A:=G^\top(Z-\E[Z])$, $U:=e^\top(Z-\E[Z])$ for $Z\sim P$,
$\sigma^2:=\E[U^2]$ and $q:=1-\E[A^2]/v$. Then
\[
 |\E[AU^2]|\le C\sqrt v \sigma^2\sqrt{q(1-q)}.
\]
\end{lemma}
\begin{proof}
Zero variances give the assertion immediately. Put $g:=A/\sqrt v$
and $T:=U/\sigma$. The joint law of $(g,T)$ is log-concave and,
writing its potential as $V$, the function $V(g,T)-g^2/2$ is convex.
Indeed subtracting the quadratic $(G^\top z)^2/(2v)$ from the centered
original potential preserves convexity, and marginalization of the
resulting log-concave measure under the two linear tests preserves
log-concavity. Translation by the original mean only changes the potential
by an affine function. The covariance operator of $(g,T)$ is at most
two because the sum of its marginal variances is at most two. The
Poincar\'e constant of this law is consequently at most a universal
constant by the affine Poincar\'e inequality in dimension at most two.

First assume the two-dimensional law is smooth and nondegenerate,
and let $\mathcal L:=\Delta-\nabla V\cdot\nabla$.
Solve $-\mathcal L\psi=g$ in the mean-zero Dirichlet space.
The Poincar\'e inequality gives this solution. The integrated
Bochner identity and $D^2V\succeq\operatorname{diag}(1,0)$ give
\[
 \E[\|D^2\psi\|_{\rm HS}^2]+\E[(\partial_g\psi)^2]
 \le \E[g^2]=1-q.
\]
Also $\E[\partial_g\psi]=\E[g^2]=1-q$ by testing the equation
against the coordinate $g$. Thus
$\E[\|D^2\psi\|_{\rm HS}^2]\le q(1-q)$ and
$\Var[\partial_T\psi]\le Cq(1-q)$ by Poincar\'e.
Testing the equation against $T^2$ now gives
\[
 |\E[gT^2]|=2|\E[T\partial_T\psi]|
 \le2\sqrt{\Var[\partial_T\psi]}.
\]
All integrations by parts use square-integrable tests and gradients.
The integrated Bochner bound follows also by applying it to smooth
cutoffs and using the graph-norm core of the smooth Langevin generator.

Here is a regularization that also covers lower-dimensional joint
laws. Add an independent $N(0,\epsilon I_2)$ to $(g,T)$, divide the
first coordinate by $\sqrt{1+\epsilon}$ and recenter. The convolution
has Hessian lower bound $\operatorname{diag}((1+\epsilon)^{-1},0)$
before rescaling. This follows by completing the Gaussian square in
the first coordinate and applying Pr\'ekopa's theorem to the remaining
log-concave integrand. The same argument using a degenerate prior on
its affine hull is valid for a singular initial law. The convolved
potential is smooth with bounded Hessian and the covariance norms stay
bounded. Normalize the second coordinate by its new standard deviation
to restore variance one, which preserves the directional Hessian
lower bound. For these smooth potentials, the gradient is globally
Lipschitz, the smooth compactly supported functions are a graph-norm
core, and the preceding Dirichlet and Bochner argument applies.
Convergence of the moments through degree three gives the desired
bound. Multiplication by $\sqrt v \sigma^2$ completes the proof.
\end{proof}

\begin{lemma}[Polynomial expansion for a signed Gaussian convolution]
\label{lem:cubic_signed_appell_heat_expansion}
Let $Z$ be centered with Poincar\'e constant at most one,
$N_v\sim N(0,vI)$ independent of $Z$, and $X:=Z+N_v$, $v\ge1$.
Write $A_d^\sigma,A_d^\rho$ for the centered Appell tensors of the
latent and physical laws and $U_j:=H_j(N_v/\sqrt v)$ for the
standard Gaussian Hermite tensor. Write
$Q_d(T):=v^{-d/2}T:A_d^\rho(X)$ for any possibly output-valued
coefficient tensor $T$. Fix $r$ and $M$. Let $C(Z)$ be a possibly
output-valued tensor field whose Hilbert--Schmidt norm is square-integrable,
with $\|C\|_2\le1$. In the following expression we contract $r$ indices
of $C(Z)$ with $U_r$. The function
\[
 F(X):=\E[C(Z):U_r\mid X]
\]
admits an expansion $F=\sum Q_j(T_j)+R$ with a bounded number
of terms of bounded degree, where
$\sum_j\|T_j\|_{\rm HS}\le C_{r,M}$,
$\|R\|_2\le C_{r,M}v^{-M}$, and
$\|\nabla R\|_2\le C_{r,M}v^{-M-1/2}$
if $Z$ is log-concave. When $\E[C]=0$, all coefficient
norms have one additional factor $v^{-1/2}$.
All bounds are independent of the dimension of the output.
\end{lemma}
\begin{proof}
For any centered Hilbert-valued $g(Z)$ in $L^2$, there is a
tensor $\tau_g$ with one extra coordinate, $\|\tau_g\|_2\le\|g\|_2$,
such that $\E[g l]=\E[\tau_g\nabla l]$, componentwise, for scalar
tests. This follows by the Riesz representation theorem on the
gradient space and the Poincar\'e inequality, then summing squares.
For a bounded smooth output-valued test against $X$, Gaussian
integration by parts, followed by this latent identity applied to
a Gaussian derivative of its convolution, gives the exact recursion
\[
 \E[g(Z):U_j\mid X]=v^{-1/2}\E[\tau_g(Z):U_{j+1}\mid X].
\]
Split every random coefficient into its mean and centered part.
A deterministic coefficient $B$ can in turn be rewritten by the
Appell addition formula as
\[
 \E[B:U_j\mid X]=Q_j(B)
  -\sum_{l=1}^j\binom jl v^{-l/2}
   \E[(B:A_l^\sigma(Z)):U_{j-l}\mid X].
\]
The displayed random coefficients are centered. Their $L^2$ norms
are at most $C_l\|B\|_{\rm HS}$: repeated Poincar\'e on Appell
contractions and differentiation give
$\|D:A_l^\sigma(Z)\|_2\le l!\|D\|_{\rm HS}$ for a scalar
contraction, and one sums over all free indices. All tensors in
the displayed formula are symmetrized in the Hermite indices as needed.

Begin with the given test, split its coefficient and use both rules.
Every newly created unexpanded term has a factor at least $v^{-1/2}$,
possibly after deterministic extraction of its $Q_j$ term. Stop a
branch when its accumulated power is at least $M$. At most $2\lceil
M\rceil+2$ rounds occur, and the degrees, number of terms and their
coefficient norms are bounded solely in terms of $r,M$. A centered
initial test begins with the first recursion. The ordinary $L^2$ norm
of every terminal conditional term is bounded by Gaussian orthogonality
and conditional Jensen. Its physical density times the output marginal
is a signed derivative of order $j$ of the heat evolution of the
initial measure weighted by its random coefficient, multiplied by
$v^{j/2}$. Holding this multiplier fixed while varying heat time
from $v/2$ to $v$ gives an ordinary signed heat flow, whose density
ratio at $v/2$ has $L^2$ norm at most $C_j$ by the same Gaussian
calculation. The heat dissipation bound in
Lemma~\ref{lem:cubic_signed_heat_estimates} gives the asserted
extra $v^{-1/2}$ for the final derivative. Apply it componentwise
and sum the squared norms. This argument treats all coefficients
as fixed at the target variance $v$, including coefficients of
Appell polynomials introduced during the recursions.
\end{proof}

\begin{theorem}[Polynomial tests and the high posterior covariance subspace]
\label{thm:polynomial_tests_high_posterior_covariance}
In Lemma~\ref{lem:cubic_signed_appell_heat_expansion}, assume $Z$ is
log-concave, set $D:=\operatorname{Cov}(Z\mid X)/v$, and let
$P_X:=\mathds{1}[1/2\le D\le 1]$. For all fixed nonnegative integers
$q,M$, every deterministic tensor $T$ of Hilbert--Schmidt norm at
most one, whose normalized Appell contraction $Q_q(T)$ is a vector,
satisfies
\[
 \|P_X Q_q(T)\|_2\le C_{q,M}v^{-M}.
\]
Consequently $\|P_X\E[C(Z)\mid X]\|_2\le C_Mv^{-M}\|C(Z)\|_2$
for any vector-valued $C$ of finite squared norm. In particular the
bound holds for every fixed unit vector.
\end{theorem}
\begin{proof}
Symmetrize $T_{i,a_1,\ldots,a_q}$ in the last $q$ indices. Write
$A_{1,q}^{Z,X}$ for the joint Appell tensor with one latent index
and $q$ physical indices and form
$B_q:=v^{-q/2}T:A_{1,q}^{Z,X}$. With summation over repeated indices, set
\[
 (B_{q-1,*})_j:=v^{-(q-1)/2}T_{i,a_1,\ldots,a_{q-1},j}
 (A_{1,q-1}^{Z,X})_{i,a_1,\ldots,a_{q-1}} .
\] Put $b:=\E[Z\mid X]$. Differentiating the normalized
joint generating function in the latent variable at zero expresses
$B_q$ as $Z^\top Q_q(T)$ minus a deterministic polynomial in $X$.
With physical generating variable $y$, that polynomial is the
$q$th derivative of
\[
  (\nabla\log\E[e^{y^\top Z}])\, e^{y^\top X}/\E[e^{y^\top X}],
\]
contracted with $v^{-q/2}T$. Differentiation in $X_j$ introduces
the factor $y_j$, giving $q/\sqrt v$ times the corresponding
polynomial at degree $q-1$ with the last index fixed at $j$.
The derivative of $Q_q$ obeys the same lowering formula. Since
$\nabla b=D$, these terms cancel in the exact identity
\[
 DQ_q(T)=\nabla\E[B_q\mid X]
 -(q/\sqrt v)\E[B_{q-1,*}\mid X].
\]
At $q=0$ the second term is zero.

Independence and the joint Appell generating function give
\[
 B_q=\sum_{j=0}^q\binom qj v^{-j/2}
  (T:A_{j+1}^\sigma(Z)):U_{q-j}.
\]
Every latent coefficient is centered with bounded $L^2$ norm,
by the contraction estimate in Lemma~\ref{lem:cubic_signed_appell_heat_expansion}. The same
holds componentwise with squared norms summed for $B_{q-1,*}$.
Use Lemma~\ref{lem:cubic_signed_appell_heat_expansion} with
arbitrarily large truncation order $N$. Differentiating its
polynomial terms brings down a factor $j/\sqrt v$ and leaves
a normalized contraction with the same bounded coefficient tensor.
Thus
\[
 DQ_q(T)=\sum_{j\le J(q,N)} Q_j(C_j)+R,
 \qquad \sum_j\|C_j\|_{\rm HS}\le C_{q,N}/v,\qquad
 \|R\|_2\le C_{q,N}v^{-N}.
\]
The index notation allows repeated degrees. In particular all large
traces of cumulants that could occur in the individual differentiated
polynomials were canceled in the exact identity before any estimate.

We proceed by induction on $M$, simultaneously for all fixed $q$.
For $M=0$ the Poincar\'e constant of $X$ is at most $1+v$ and
the Appell contraction bound gives $\|Q_q(T)\|_2\le q!2^{q/2}$.
For the next integer $M$, take $N:=M$ in the last expansion and use
$|P_X y|\le2|P_X D y|$. Apply the induction bound at $M-1$ to
each of its finitely many normalized vectors $Q_j(C_j/\|C_j\|)$.
Multiplication by the coefficient sum $C_{q,N}/v$ gives the result.
Finally apply Lemma~\ref{lem:cubic_signed_appell_heat_expansion}
to $\E[C(Z)\mid X]$ and the established estimate to each of its
Appell terms.
\end{proof}

\begin{lemma}[Exponential suppression on the high posterior covariance subspace]
\label{lem:cubic_flat_projector_exponential}
In Theorem~\ref{thm:polynomial_tests_high_posterior_covariance} there are universal
$c,C>0$ such that, for every square-integrable vector field $H(Z)$,
\[
 \|P_X\E[H(Z)\mid X]\|_2\le C e^{-cv}\|H(Z)\|_2 .
\]
\end{lemma}
\begin{proof}
Normalize $\|H\|_2=1$. Use the two exact expansions of the preceding
lemma and theorem. At degree $j$ divide every physical Appell contraction,
every conditional Hermite contraction, and every gradient of a conditional
Hermite contraction by $\sqrt{j!}$. Normalize its coefficient in
Hilbert--Schmidt $L^2$ norm, recording its norm outside the term.
Write $(j)_l:=j!/(j-l)!$. Count the explicitly gained factors of
$v^{-1/2}$ by an integer $a$, initially zero. Fix $m\ge2$ and stop the
expansion of a term when first $a\ge m$.

The following rules give bounds including the degree normalization.

\begin{itemize}
\item Splitting a random coefficient into its mean and centered part
gives two coefficients of norm at most one. A centered Stein transfer
raises degree $j$ to $j+1$, charges one unit to $a$, and costs at most
$\sqrt{j+1}$ besides $v^{-1/2}$.
\item A deterministic conditional Hermite gives its physical Appell
term and its corrections. The correction dropping $l\ge1$ indices
charges $l$ units and costs at most
$\binom jl l!\sqrt{(j-l)!/j!}=\sqrt{(j)_l}$, by repeated latent
Poincar\'e. Differentiation of an extracted physical Appell term lowers
its degree by one, charges one unit, and costs $\sqrt j$. A differentiated
constant vanishes.
\item At a projected Appell term use $|P_X y|\le2|P_X D y|$ and the
joint Appell identity for $DQ_j$. In the gradient term of its two joint
expansions, extracting latent Appell degree $l+1$ charges $l$ units and
costs at most $(l+1)\sqrt{(j)_l}$ apart from the factor two. The second
expansion first lowers degree to $j-1$ at cost $\sqrt j$ and one unit,
then has the same rule at degree $j-1$. The latent coefficient furnished
by either expansion is centered, including when $l=0$.
\end{itemize}

These rules apply to gradient nodes before taking the gradient. Thus a
Stein transfer or Appell correction never differentiates a random
coefficient. The only degree increases are individual Stein transfers,
each accompanied by an increase of $a$. The initial degree is zero,
so every degree encountered is at most $m$. The product of the numerical
multipliers on a path of total charge $a$ is at most
$C^{a+1}(m+1)^{a/2}$. Indeed each charged unit costs at most
$\sqrt{m+1}$, $l+1\le2^l$ in joint expansions, and there are at most
a fixed number of successive steps with zero charge. For the latter
fact a deterministic Hermite may give an Appell term without charge,
and a projected Appell term may give a degree-preserving gradient node
without charge, but the new coefficient is centered and the next
Stein transfer has charge one.

For completeness the number of paths ending at any total charge $a$ is
at most $C^{a+1}$ independently of $m$. At each node, the number of children
of any given charge $l$ is bounded by a universal constant, since the
index in each sum is determined by that charge. The positive charges
form a composition of $a$, of which there are at most $2^a$. Between
successive positive charges, and before the first or after the last,
there is a uniformly bounded number of zero-charge steps with a
uniformly bounded number of choices. Multiplying these counts proves
the assertion, including for a final step that crosses $m$.

Suppose $m\le v/4$. At a terminal normalized conditional Hermite
node its unprojected $L^2$ norm is at most one, by contraction of
conditional expectation and Gaussian orthogonality. At a physical
Appell node the addition formula gives an unprojected norm at most
\[
 \sum_{l=0}^j v^{-l/2}\sqrt{(j)_l}\le2
 \qquad(j\le m),
\]
using the same latent contraction bound and Gaussian orthogonality on
each term. At a gradient node, hold the target Gaussian derivative
multiplier fixed at $v^{j/2}/\sqrt{j!}$. At time $v/2$ its signed
density ratio then has norm at most $2^{j/2}$. Propagating it to time
$v$ bounds the gradient norm by $2^{(j+1)/2}/\sqrt v$ by the signed
heat estimate. Equivalently the conditional law of $Y:=X_{v/2}$ given
$X_v$ has covariance at most $(v/2)I$, and the derivative of the
conditional expectation of a scalar ratio $r(Y)$ is
$(2/v)\operatorname{Cov}(r(Y),Y\mid X_v)$. Cauchy--Schwarz and
integration give the same estimate and allow approximation in $L^2$.
All statements sum in squared norm over free tensor indices.

Since $j\le m\le a$ at every leaf, the terminal bounds can be
absorbed into $C^{a+1}$. Thus the projected norm is at most
\[
 C\sum_{a\ge m} (C\sqrt{(m+1)/v})^a .
\]
Take $m:=\lfloor c_0v\rfloor$ with universal $c_0>0$ small enough
that the ratio is at most $1/2$ for all sufficiently large $v$.
The sum is $O(e^{-cv})$. Conditional Jensen handles the bounded
remaining range of $v$.
\end{proof}

\begin{lemma}[A mixed cumulant linear in the variance deficit]
\label{lem:cubic_mixed_score_variance_deficit}
Let $Z$ be $1/v$-strongly log-concave, $G,e$ unit vectors,
$A:=G^\top(Z-\E[Z])$, $U:=e^\top(Z-\E[Z])$,
$\sigma^2:=\E[U^2]$, and $q:=1-\E[A^2]/v$. Then
\[
 |\E[A^2 U]|\le C v\sigma q\log(e/q),
\]
where the product on the right is zero at $q=0$.
\end{lemma}
\begin{proof}
If $\sigma=0$ there is nothing to prove. As in
Lemma~\ref{lem:cubic_mixed_variance_deficit}, first consider
the smooth nondegenerate normalized pair $(g,T):=(A/\sqrt v,U/\sigma)$
with log density $-V$, where $D^2V\succeq E:=\operatorname{diag}(1,0)$,
$\E[g^2]=1-q$, $\E[T^2]=1$, both means vanish and the covariance
operator is at most two. We may first assume bounded Hessian of $V$.
Write $e_1:=(1,0)$ and $\mathcal L:=\Delta-\nabla V\cdot\nabla$.
Let $f:=\nabla\psi$, where $-\mathcal L\psi=g$ in the mean-zero
Dirichlet space. Integrated Bochner as in that lemma gives
$\E[\|\nabla f\|_{\rm HS}^2]+\E[f^\top D^2V f]=1-q$, and
testing against $g$ gives $\E[f_1]=1-q$. Thus
\[
 J:=(1-f_1)^2+\|\nabla f\|_{\rm HS}^2+f^\top(D^2V-E)f
 \ge0,\qquad \E[J]=q .
\]
The differentiated equation is
$(-\mathcal L+D^2V)f=e_1$ in the weak vector form. This follows
by differentiating the smooth equation locally and using the
global Dirichlet estimates just given. Compactly supported smooth
tests are dense in the form norm, by truncation and smoothing since
the potential is smooth with bounded Hessian.

There is a universal $c>0$ for which
\[
 \E[e^{c|T|}J]\le C .
\]
To prove this, let $s:=\pm c$, $m\ge1$ and $w:=\exp(\min\{sT,m\})$.
Let $\E_w[\cdot]$ denote normalization by $\E[w]$. The function $\log w$
is concave, so the tilted law is log-concave. The centered scalar
log-concave exponential moment, the fourth moment bounds for
the coordinates, and Cauchy--Schwarz show uniformly that this
two-dimensional law has bounded covariance operator, hence bounded
Poincar\'e constant. Moreover $c_1\le\E[w]\le C_1$ and
$\E[w^{-1}]\le C_1$, uniformly in $m$ and small $c$, by the
same scalar exponential moment bound and $\E[T^2]=1$. Therefore
\[
 |\E_w[f_2]-\E[f_2]|\le C\sqrt{\Var_w[f_2]},\qquad
 \E_w[f_2^2]\le C+C\E_w[|\nabla f_2|^2].
\]
Indeed apply Cauchy--Schwarz to $\E_w[(f_2-\E_w[f_2])(\E[w]/w)]$,
use $\E[f_2]=\E[Tg]$ by testing the original scalar equation
against $T$, and apply the tilted Poincar\'e inequality.

Since $w$ is bounded and $|\nabla w|\le c w$, test the weak vector
equation against $w f$, using form approximation. With
$A_0:=\E_w[\|\nabla f\|_{\rm HS}^2+f^\top D^2Vf]$, we obtain
\[
 A_0\le\sqrt{\E_w[f_1^2]}
  +c \sqrt{\E_w[|f|^2]\E_w[\|\nabla f\|_{\rm HS}^2]}
 \le \sqrt{A_0}+C c (1+A_0).
\]
Here $D^2V\succeq E$ and the preceding estimate control both
components of $f$. Choosing $c$ small and absorbing gives $A_0\le C$,
whence $\E_w[J]\le C$. Monotone convergence in $m$ and summation
over the two signs give the exponential bound.

For $|s|<c/2$ let $P_s$ have density proportional to $e^{sT-V}$,
and put $q_s:=1-\Var_s[g]$. Its Hessian remains
$D^2V$ and its Poincar\'e constant is uniformly bounded. For
any vector field $h$ in the form domain under $P_s$, completing
the square in that form gives
\[
 q_s\le\E_s[(1-h_1)^2+\|\nabla h\|_{\rm HS}^2+h^\top(D^2V-E)h].
\]
Indeed if $f_s:=\nabla(-\mathcal L_s)^{-1}(g-\E_s[g])$, then
$(-\mathcal L_s+D^2V)f_s=e_1$ in weak vector form.
The difference of the right side at $h$ and at $f_s$ is the
nonnegative quadratic form of $h-f_s$. Its value at $f_s$ is
$1-\E_s[(f_s)_1]=1-\Var_s[g]$. The field $f$ above
belongs to the tilted form domain: the energy follows from the
exponential estimate, and its $L^2(P_s)$ norm follows by Fatou
from the uniform tilted estimates for $f_1,f_2$. Consequently
$q_s\le\E_s[J]$ with equality at zero. Both sides are differentiable
at zero by the scalar moment bounds and the exponential bound on
$J$. Taking their derivatives gives $-\E[g^2T]=\E[TJ]$.
If $q>0$, apply Jensen to the probability density $J/q$:
\[
 |\E[TJ]|\le\E[|T|J]\le(q/c)\log(\E[e^{c|T|}J]/q)
 \le Cq\log(e/q).
\]
At $q=0$ the same identity gives zero.

For a general original measure use the normalized Gaussian
convolution of the pair described in
Lemma~\ref{lem:cubic_mixed_variance_deficit}. The resulting smooth
potentials have bounded Hessian, satisfy the same directional Hessian
lower bound, and have uniformly bounded covariance operators.
All constants are absolute. Passage to the limit through third
moments, including $q\log(e/q)\to0$ at $q=0$, and multiplication
by $v\sigma$ complete the proof.
\end{proof}

\begin{lemma}[The covariance deficit as a vector along a chord]
\label{lem:cubic_chord_vector_deficit}
Let $Z$ be log-concave, $N\sim N(0,vI)$ independent of $Z$, and put
$D(x):=\operatorname{Cov}(Z\mid Z+N=x)/v$. For a unit vector $G$,
$r>0$, and $x_y:=x_0+yG$, set $q_y:=G^\top(I-D(x_y))G$. Then
for either endpoint $x_*$ of the chord,
\[
 \min\{r,\sqrt v\}|(I-D(x_*))G|^2\le C\int_0^r q_y\d y .
\]
\end{lemma}
\begin{proof}
Write $B_y:=(I-D(x_y))G$. Since $0\preceq D\preceq I$,
$|B_y|^2\le q_y$. For each unit $e$, the derivative of
$e^\top D(x_y)G$ is the posterior centered mixed moment with two
copies of $G^\top Z$ and one copy of $e^\top Z$, divided by $v^2$.
The posterior is $1/v$-strongly log-concave, so the standard deviation
of the latter projection is at most $\sqrt v$.
Lemma~\ref{lem:cubic_mixed_score_variance_deficit} and
$q\log(e/q)\le C\sqrt q$ on $[0,1]$ give
$|B'_y|\le C\sqrt{q_y/v}$ by taking the supremum over $e$.
Set $h:=\min\{r,\sqrt v\}$. For $0\le y\le h$,
\[
 |B_0|^2\le2q_y+(Ch/v)\int_0^h q_u\d u
\]
by Cauchy--Schwarz. Integrate in $y$ and use $h^2\le v$.
Reversing the chord gives the other endpoint.
\end{proof}

\subsection{Mean displacement at separated endpoints}\label{sec:cubic_chord_displacement}

\begin{lemma}[The mean displacement at a separated pair of endpoints]
\label{lem:separated_endpoint_mean_displacement}
Use a temperature-maximizing band in Lemma~\ref{lem:joint_temperature_short_tilt} at a state
with bounded ordinary raw operator, but without its hypothesis on the
size of the latent mean difference. Write $p:=kt^3$, $v:=\delta kt$,
$R:=c_Rkt^2$, and $E:=\eta\sqrt{k}p$ with the same fixed constants.
Suppose $k,t\to\infty$ and the centered physical log moments up to
$8t$ are $o(E)$. Use its separation estimates, weak likelihood bound,
and score estimate
\[
 W:=\E[r]\ge cR,\qquad
 \tau:=\E[G^\top(s(X_+)-s(X_-))]\le Ct d^2/W^2,
 \qquad d:=|m_+-m_-|.
\]
Here $s:=-\nabla\log\rho$ for the ordinary smoothed law
$\rho$, and $X_+-X_-=rG$ is the calibrated coupling.
For all sufficiently large indices,
\[
 d\le CW e^{-cv}
 \qquad\text{or}\qquad
 d\ge cW/t .
\]
In particular, if $L\to\infty$, $d\ge c_0L^{-1/2}$ for a fixed $c_0>0$,
and $v/\log(eL)\to\infty$, then $d\ge cW/t\ge c'v$.
\end{lemma}
\begin{proof}
The first alternative holds when $d=0$. For $d>0$ put $e:=(m_+-m_-)/d$.
For a centered ordinary latent variable
$Z$ and independent noise $N\sim N(0,vI)$ put
\[
 b(x):=\E[Z\mid Z+N=x],\qquad
 D(x):=\operatorname{Cov}(Z\mid Z+N=x)/v.
\]
Both endpoint likelihoods depend only on $Z+N$, so
$d=\E[e^\top(b(X_+)-b(X_-))]$. Gaussian differentiation gives
$\nabla b=D$ and $v\nabla s=I-D$, where $0\preceq D\preceq I$.

The weak endpoint satisfies the two estimates below, with
$P_x:=\mathds{1}[1/2\le D(x)\le 1]$.
\[
 \|P_{X_-}e\|_2\le Ce^{-cv},\qquad
 \|D(X_-)e\|_2\le C/v .
\]
For the first apply Lemma~\ref{lem:cubic_flat_projector_exponential}
with the constant field $e$ after a fixed dilation for the bounded
ordinary Poincar\'e constant. For the second, at variance $v/2$,
the centered scalar posterior mean of $e^\top Z$ has ordinary
$L^2$ norm at most $C/\sqrt v$ by first Gaussian chaos and
Poincar\'e, as in Lemma~\ref{lem:cubic_signed_heat_estimates}.
Evolving its signed density to variance $v$ bounds the gradient norm
there by $C/v$ by the signed heat estimate of that lemma. This gradient
is $D(x)e$. To transfer both bounds to the weak law, center the band
test $f$ at its ordinary mean. The local quadratic log moment bound
gives $\Pr_\rho[|f|>C_1v]\le Ce^{-cv}$ for a fixed large $C_1$.
The weak density $e^{-wf}/\E_\rho[e^{-wf}]$ has bounded second
moment and is bounded by a fixed constant on $|f|\le C_1v$, since
$w=O(1/v)$. Both random vectors have norm at most one.

Take $H:=C_H\sqrt{k}R$ for sufficiently large fixed $C_H$.
The positive and weak endpoint Chernoff estimates in
Lemma~\ref{lem:joint_temperature_short_tilt} give
$\Pr[r>H+y]\le Ce^{-cE-cty}$ for $y\ge0$.
Hence $W\le 2H$ for all sufficiently large indices, and $W,t$ are polynomially bounded in $v$.
We also use concentration about the mean chord length. The temperature
comparison in the proof of Lemma~\ref{lem:joint_temperature_short_tilt},
at fixed test and weak temperature, gives for $y\ge W$
\[
 \Pr[r>W+y]\le 2\exp(-c\min\{y,ty,t^2y^2/E\}).
\]
Indeed, temperature maximality bounds the centered log moment of the
positive endpoint test at $|\lambda|\le t/4$ by $CE\lambda^2/t^2$.
The weak endpoint has centered log moment $O(v)$ at a fixed negative
temperature, and calibration gives $r=f(X_+)-f(X_-)$. Applying the
two Chernoff bounds gives the display since $W\ge ckt^2\gg v$.
At $y=W$ the minimum is at least $c\min\{kt^2,\sqrt{k}t^3\}\gg\log(ev)$,
and for $y\ge W$ it grows at least proportionally to $y/W$.
Integrating and using the polynomial bound on $W$ gives, for each fixed $M>0$,
\[
 \E[r^3\mathds{1}[r>2W]]=O_M(v^{-M}),\qquad \|r\|_2\le CW.
\]

Put $D_-:=D(X_-)$, $P:=P_{X_-}$ and $h:=\min\{r,\sqrt v\}$.
Along a positive-length chord put $x_y:=X_-+yG$ and
$q_y:=G^\top(I-D(x_y))G$. The score identity and
Lemma~\ref{lem:cubic_chord_vector_deficit} give
\[
 \E[\int_0^r q_y\d y]=v\tau,\qquad
 \E[h|(I-D_-)G|^2]\le Cv\tau.
\]
The part of $\E[r e^\top D_-G]$ on the range of $P$ has absolute
value at most $\|r\|_2\|Pe\|_2\le CW e^{-cv}$. On the complementary
subspace $|(I-P)G|\le2|(I-D_-)G|$. Set $r^2/h:=0$ at $r=0$.
For $r\le2W$ we have $r^2/h\le4W^2/\sqrt v$. The third-moment tail bound
controls the remaining chords since $|D_-e|\le1$. Weighted Cauchy--Schwarz
therefore bounds the complementary part by
\[
 C\sqrt{v\tau} \E[(r^2/h)|D_-e|^2]^{1/2}
 \le C\sqrt{v\tau}(Wv^{-5/4}+O(v^{-10}))=o(d).
\]
The last step uses $\tau\le Ct d^2/W^2$, $t=O(v)$ and $W\ge ckt^2$.

It remains to bound the Taylor remainder in $e^\top(b(X_+)-b(X_-))$
after its linear term $r e^\top D_-G$. Differentiating the posterior
covariance in the chord direction and applying
Lemma~\ref{lem:cubic_mixed_score_variance_deficit}, with the directional standard deviation at most $\sqrt v$, gives
\[
 |\partial_y(e^\top D(x_y)G)|\le C v^{-1/2} q_y\log(e/q_y)\le C v^{-1/2}q_y^{3/4}.
\]
The bound is zero at $q_y=0$. Taylor's formula integrates it against $r-y$. On $r>2W$, use $q_y^{3/4}\le\sqrt{q_y}$, Cauchy--Schwarz on the coupling and the length variable, and $\E[\int_0^r q_y\d y]=v\tau$. The expected absolute remainder is at most
\[
 C\sqrt{\tau}\E[r^3\mathds{1}[r>2W]]^{1/2}=o(d).
\]
On $r\le2W$ extend $q_y$ by zero to the rest of the coupling space times $[0,2W]$. Its average is at most $z:=\min\{1,v\tau/(2W)\}$. By concavity of $a\mapsto a^{3/4}$ the short-chord contribution is at most $CW^2z^{3/4}/\sqrt v$.

Using $\tau\le Ct d^2/W^2$, the last bound is at most
\[
 C v^{1/4}t^{3/4}W^{-1/4}d^{3/2}\le C\sqrt t d^{3/2},
\]
using $W\ge ckt^2\ge c'vt$. If $0<d\le 1/v$, this is $o(d)$ since
$t/v=1/(\delta k)\to0$. Combining with the linear term and the long chords
gives $d\le CW e^{-cv}$. In the rest of the proof take $d>1/v$.
Then $CW e^{-cv}=o(d)$, and $O(v^{-3})=o(d/\sqrt v)$.

In the normalized chord coordinate $u$, put
\[
 S:=r/\sqrt v,\qquad D_u:=D(X_-+\sqrt v uG)\qquad(0\le u\le S).
\]
Set $q(u):=G^\top(I-D_u)G$ and $\sigma(u):=\sqrt{e^\top D_u e}$.
The contribution of a zero-length chord is zero. Define
$Q:=\int_0^S q(u)\d u$ and $B:=\sqrt{SQ}$. The score identity gives
$\E[Q]=\sqrt v \tau$. It follows that
\[
 \E[B^2\mathds{1}[r\le2W]]\le 2W\tau\le Ct d^2/W.
\]
In this coordinate the posterior of $Z/\sqrt v$ is tilted at unit
speed in direction $G$. Differentiating a covariance gives the centered
third moment with one extra factor in direction $G$.
Lemmas~\ref{lem:cubic_mixed_variance_deficit}
and~\ref{lem:cubic_mixed_score_variance_deficit}, applied at variance
one, therefore give
\[
 |(\sigma^2)'(u)|\le C\sigma(u)^2\sqrt{q(u)},\qquad
 |(e^\top D_uG)'|\le C\sigma(u) q(u)\log(e/q(u)).
\]
We use the continuous value zero at $q(u)=0$.

At the weak endpoint, $\E[\sigma(0)^{2m}]\le C_m v^{-m}$ for every
fixed positive integer $m$. Indeed the posterior variance in direction
$e$ is bounded by its posterior second moment. Conditional Jensen,
followed by Cauchy--Schwarz with the weak endpoint likelihood, bounds
$v^m\E[\sigma(0)^{2m}]$ by a constant times the square root of the
ordinary moment $\E[|e^\top Z|^{4m}]$. This moment is bounded in terms
of $m$ by log-concavity and the bounded ordinary raw operator.
Thus $\Pr[\sigma(0)>v^{-1/4}]=O_N(v^{-N})$ for every fixed $N$.
For $r\le2W$ the normalized Taylor remainder
\[
 \mathcal R:=\int_0^S e^\top(D_u-D_0)G\d u
\]
has absolute value at most $2S$, which is polynomially bounded in $v$. Hence the
exceptional weak endpoints on these chords contribute $O(v^{-3})$
in normalized units. The chords with $r>2W$ already contribute
$o(d/\sqrt v)$ by the long-chord estimate above.

Consider now $0<r\le2W$ and $\sigma(0)\le v^{-1/4}$. Fix a sufficiently
small absolute $c_1>0$ and put $\Lambda:=c_1\log(ev)$. Take $\ell:=S$
if $B\le\Lambda$, and $\ell:=S\Lambda^2/B^2$ otherwise. On $[0,\ell]$,
Cauchy--Schwarz gives $\int_0^\ell\sqrt{q(u)}\d u\le\sqrt{\ell Q}\le\Lambda$.
Integrating the differential inequality for $\sigma^2$ gives
$\sigma(u)\le v^{-1/4}\exp(C\Lambda)\le v^{-1/8}$ there.
For each fixed $M$ and $0\le a\le1$,
$a\log(e/a)\le C_M\log(ev)a+O_M(v^{-M})$, by splitting at
$a=v^{-2M}$. The second differential inequality now yields
\[
 S\int_0^\ell |(e^\top D_uG)'|\d u
 \le C v^{-1/8}\log(ev)B^2+O(v^{-3})
 \le CB^2/\Lambda+O(v^{-3}),
\]
where $M$ is fixed large enough to absorb the polynomial bound on $S^2$.
If $B\le\Lambda$, this bounds $|\mathcal R|$ on the full chord.

If $B>\Lambda$, write $a_u:=e^\top(I-D_u)G$. Since
$0\preceq I-D_u\preceq I$, we have $|a_u|\le\sqrt{q(u)}$ and
$|\mathcal R|\le S|a_0|+B$. Averaging $|a_0|\le |a_u|+
\int_0^\ell |(e^\top D_zG)'|\d z$ over $0\le u\le\ell$ gives
\[
 S|a_0|\le S\sqrt{Q/\ell}+CB^2/\Lambda+O(v^{-3}).
\]
Here $S\sqrt{Q/\ell}=B^2/\Lambda$, and $B\le B^2/\Lambda$.
Thus the expected absolute remainder from all retained chords is at
most $C W\tau/\Lambda+O(v^{-3})$. The normalized mean displacement
is the sum of the normalized linear term and the expected signed
remainder. The linear term and the discarded chords together give
$o(d/\sqrt v)$, so
\[
 \frac{d}{\sqrt v}\le o(d/\sqrt v)+\frac{Ct d^2}{W\log(ev)}.
\]
Absorption gives $d\ge cW\log(ev)/(t\sqrt v)$ on the remaining branch.
In particular $d\ge c\sqrt v$ and $W/v^{3/2}\le C(t/v)d=o(d)$,
since $W\ge c'vt$ and $v=\delta kt$ with $k\to\infty$.

Fix a sufficiently small constant $\lambda>0$. For independent
$N_u\sim N(0,uI)$ let $X_u:=Z+N_u$, write $\rho_u$ for its density,
and set
\[
 M:=\frac{\exp(\lambda e^\top Z)}{\E[\exp(\lambda e^\top Z)]},\qquad
 a_\lambda:=\E[ZM],\qquad g_u(x):=\E[M\mid X_u=x].
\]
The centered one-dimensional marginals of $Z$ have bounded variance
and uniform exponential tails by log-concavity. Thus
$\|M\|_2+\|M^{-1}\|_2+|a_\lambda|\le C$, where the last bound follows
by testing against unit vectors. We first show that
\[
 \E[|\nabla\log g_v(X_-)-a_\lambda/v|]\le C v^{-3/2}.
\]
Put $b_u(x):=\E[Z\mid X_u=x]$ and
$j_u(x):=a_\lambda^\top(x-b_u(x))/u$. For a smooth test $l$ let
$K_u l(z):=\E[l(z+N_u)]$ and $m:=\E[\nabla K_u l(Z)]$.
Gaussian integration by parts gives
$j_u\rho_u=-a_\lambda^\top\nabla\rho_u$ and $\E[j_u(X_u)l(X_u)]=a_\lambda^\top m$.
Consequently
\begin{align*}
 |\E[(g_u(X_u)-1-j_u(X_u))l(X_u)]|
 &= |\E[(M-1)(K_u l(Z)-\E[K_u l(Z)]-m^\top Z)]|\\
 &\le C\|\nabla^2 K_u l\|_{L^2(\mathrm{HS})}\le (C/u)\|l(X_u)\|_2.
\end{align*}
The first inequality applies the ordinary Poincar\'e inequality to the
affine remainder and then to each component of its gradient. The second
is the degree-two Gaussian estimate of
Lemma~\ref{lem:cubic_signed_heat_estimates}. Hence
$\|g_u-1-j_u\|_{2,\rho_u}\le C/u$. Its product with $\rho_u$ evolves
by the heat equation. The signed heat estimate of the same lemma on
$[v/2,v]$ gives $\|\nabla g_v-\nabla j_v\|_{2,\rho}\le Cv^{-3/2}$.
Now $\nabla j_v=(I-D)a_\lambda/v$. Since $D^2\preceq D$ and
$\E_\rho[D]\preceq\operatorname{Cov}(Z)/v$ by total covariance,
$\|Da_\lambda\|_{2,\rho}\le C/\sqrt v$. The centered smoothing estimate
of that lemma applied to $M-1$ gives $\|g_v-1\|_{2,\rho}\le C/\sqrt v$.
Conditional Jensen gives $\|1/g_v\|_{2,\rho}\le\|1/M\|_2$. Dividing by
$g_v$ and applying Cauchy--Schwarz yields
$\E_\rho[|\nabla\log g_v-a_\lambda/v|]\le Cv^{-3/2}$.
Also $|\nabla\log g_v|\le\lambda$ everywhere. Indeed this gradient is
the difference of the tilted and ordinary posterior means divided by $v$.
Along the tilt from $0$ to $\lambda$, the derivative of the posterior mean
is its covariance applied to $e$, and each tilted posterior has covariance at
most $vI$ by strong log-concavity. The weak likelihood is bounded on
$|f|\le C_1v$ and its complement has exponentially small weak probability
by Cauchy--Schwarz and the bounds above. This proves the weak-endpoint estimate.

Write $F:=-\log\rho$ and $J:=\log g_v$. The tilted density $g_v\rho$ is
log-concave by convolution. Its tangent inequality at $x$, followed by
the convexity inequality for $F$ at $y$, gives
\[
 J(y)-J(x)\le (y-x)^\top\nabla J(x)+(y-x)^\top(s(y)-s(x)).
\]
To average the linear term, let $H_{xy}$ be the average Hessian of $F$
on $[x,y]$. Since $0\preceq H_{xy}\preceq I/v$, we have
$|s(y)-s(x)|^2\le (y-x)^\top(s(y)-s(x))/v$. Taking $x=X_-$ and $y=X_+$,
using $b(x)=x-vs(x)$ and applying Cauchy--Schwarz to the chord length
and directional score difference, we obtain
\[
 |\E[rG]-(m_+-m_-)|\le\sqrt{vW\tau}\le Cd.
\]
On $r\le2W$ the expected score term in the tangent inequality is at most
$2W\tau$. On $r>2W$ use $|J(X_+)-J(X_-)|\le\lambda r$ and the
third-moment tail estimate above. Subtracting $a_\lambda/v$ from the
gradient and using the weak-endpoint estimate now gives
\[
 \E[J(X_+)-J(X_-)]\le Cd/v+CW/v^{3/2}+2W\tau+o(1).
\]
By Jensen, $\lambda e^\top b(x)\le J(x)+\log\E[\exp(\lambda e^\top Z)]$.
At the weak endpoint $\E[J(X_-)]\le\E[g_v(X_-)]\le C$ and
$\E[|e^\top b(X_-)|]\le C$ by conditional Jensen and the bounded
second moment of the weak likelihood. Therefore
\[
 \lambda d\le C+Cd/v+CW/v^{3/2}+2W\tau+o(1).
\]
Since $d\to\infty$ and $W/v^{3/2}=o(d)$ on this branch, absorption gives
$\lambda d/2\le 2W\tau\le Ct d^2/W$. Thus $d\ge cW/t$.
Finally, $W$ is polynomially bounded in $v$, so $v/\log(eL)\to\infty$
implies $W e^{-cv}=o(L^{-1/2})$. The curvature lower bound excludes the
first alternative, and $W\ge c'vt$ gives the stated linear bound.
\end{proof}

\subsection{The cubic profile under a curvature bound}

\begin{theorem}[The cubic profile under a curvature bound]
\label{thm:cubic_profile_under_curvature}
Let $S\ge1$ and let $\mu$ be a centered log-concave law of positive finite affine dimension with $a_{3/2}(\mu)\le1$. Let $V$ denote its potential. Suppose that $V(x)-|x|^2/(2S)$ is convex on the affine hull. For every $z\ge\log2$,
\[
 K_\mu(z)\le C\max\{1,\log(eS)^{3/2}/\sqrt z\}.
\]
\end{theorem}
\begin{proof}
For $S\ge1$ let $\mathcal C_S$ consist of
all centered log-concave laws of positive finite affine dimension with
$a_{3/2}\le1$ and potential curvature at least $I/S$ on their hull.
Set $j:=\log(eS)$, $G(z):=\max\{1,j^{3/2}/\sqrt z\}$ and
$M:=\sup_{\xi\in\mathcal C_S,z\ge\log2}K_\xi(z)/G(z)$.
This supremum is finite independently of dimension. Indeed affine
Cheeger and Gaussian isoperimetric comparison give
\begin{align*}
K_\xi(z)\le C\min\{z,S^{3/2}/\sqrt z\}\le CS.
\end{align*}

Suppose along a sequence $M\to\infty$, hence $S\to\infty$. Take a
witness $k_0:=K_\xi(z)\ge MG(z)/2$. Let $m:=\lfloor M^{1/10}\rfloor$
and take $m$ independent copies at depth $q:=mz/2$. Convolve their
product with a standard Gaussian on its hull and contract space by a
fixed factor to obtain a smooth centered root $\pi\in\mathcal C_S$.
Indeed the product has bounded directional scale by
Lemma~\ref{lem:cubic_tensor_depth_amplification}. Gaussian convolution
gives a bounded upper potential Hessian and changes the inverse
curvature from $S$ to at most $S+1$, by completing the square and
Pr\'ekopa's theorem. A fixed contraction restores both bounds. Since
convolution decreases the profile as in Theorem~\ref{thm:cubic_profile_posterior},
the tensor comparison and the definition of $M$ imply, for $k:=K_\pi(q)$,
\[
 c k_0/\sqrt m\le k\le MG(q)\le2k_0,\qquad z\ge c k_0,
 \qquad Mj^{3/2}\le C k\sqrt q .
\]
The last inequality follows from $Mj^{3/2}\le 2k_0\sqrt z$ and the
lower bound for $k$. Put $t:=C_2h_\pi(q)$, $p:=kt^3=C_2^3q$,
$v:=\delta kt$, $R:=c_Rkt^2$ and $E:=\eta_0\sqrt{k}p$ with the fixed
constants of Theorem~\ref{thm:cubic_coefficient_depth_bound}. Then $k\to\infty$,
$t^3\ge cm$, $v^3\asymp k^2q\ge cM^2j^3$, and $v\le CS$ by the
Gaussian bound on $K_\pi(q)$. In particular $v/j\to\infty$.

We verify the inputs to the restriction proof of
Theorem~\ref{thm:cubic_coefficient_depth_bound}. The root's own minimizing set at
depth $q$ furnishes $V_0\ge cR$ by the same initial distance test.
Integration of $1/h_\pi$ and centering at the mean give the two-sided
tail scale $H(u):=CM^{1/3}(u^{2/3}+j^{1/2}u^{1/2})$, $u\ge1$.
The cube of $tH(E)/E$ is at most
\[
 C M/k^{3/2}+C Mj^{3/2}p/(k E^{3/2})=o(1).
\]
Indeed $M/k^{3/2}\le C m^{3/4}/\sqrt M\to0$, and the second term
is at most $C(p/E)^{3/2}$. Since $H(u)/u$ decreases, order-two
transfer from the root, recentering and the Gaussian increment give
centered physical log moments $o(E)$ through temperature $8t$ on all
tested prefixes of original cost $O(E)$. Explicitly the transferred
tail is bounded by $H(C(E+1)+2Y)$ with $Y$ a unit exponential, and
the independent noise costs $O(vt^2)=O(p)$. Provisional short tilts
have the same bounds since their two lift log normalizers change by
$O(1)$ at a bounded-raw checkpoint, as in that theorem.

The temperature Hessian error $O(E/p^2+\delta/t+1/(kt^2))$ tends to
zero. The band therefore has the quoted separation and weak likelihood
estimates, and $tV=o(E)$. The lower curvature persists under tilts,
convex penalties and marginalization. After adding the noise its
inverse is at most $S+v\le CS$. Thus at widths $V\ge cR$ the score
estimate gives $d^2\ge cV^3/(St)\ge c/S$, where $d$ is the latent
mean separation. Lemma~\ref{lem:separated_endpoint_mean_displacement}
applies with $L=S$, since its hypotheses on that parameter are exactly
this lower bound and $v/\log(eS)\to\infty$. It gives $d>v^{-1/4}$,
so $vd/\sqrt k\to\infty$ on the full test ball. Use
Lemma~\ref{lem:joint_temperature_short_tilt} at main steps and
Lemma~\ref{lem:adaptive_clipping_dimension} at restrictions, with the
auxiliary steps of Theorem~\ref{thm:cubic_coefficient_depth_bound}. As there,
the cumulative debits are at most $V_0/4$ up to either budget crossing.
The adjusted width $Y_i$ is nondecreasing, $V_i\ge3Y_i/4$, and the
sum of squared tilt and ordinary restriction costs is at most
$CtY_i=o(E)$. Neither budget threshold can be reached. In dimension zero the
width cannot be positive, which gives a contradiction. All these steps take place on one finite
product. We have proved $K_\xi(z)\le CG(z)$ throughout $\mathcal C_S$.
\end{proof}

\subsection{The cubic inequality at individual levels}

\begin{lemma}[An entropy estimate localized by level]
\label{lem:cubic_local_entropy}
Let $\mu$ be centered and log-concave on its affine hull of dimension
$n\ge1$, with $a:=a_{3/2}(\mu)<\infty$. Put $P:=C_P(\mu)$,
$\ell:=\log(e\log(en))$ and, for $p\ge\log 2$,
\[
 R(p):=\min\{\sqrt P p,\ a\max\{\sqrt{\ell p},p^{2/3}\}\}.
\]
Then $p/h_\mu(p)\le C R(p)$. For a positive locally Lipschitz
$f\in L^2(\mu)$ put $t:=\log(f^2/\E_\mu[f^2])$,
$s:=|\nabla\log f|$ and $A:=\{t>2\}$. There are universal constants
$c,C>0$ such that, whenever the right-hand side is finite,
\[
 \operatorname{Ent}_\mu(f^2)\le
 P\int_{A^c}|\nabla f|^2(2+C\frac{\sqrt P s}{1+\sqrt P s})\d\mu
 +C\int_A f^2(R(t)s-ct)_+\d\mu .
\]
In particular the last integrand vanishes for $\sqrt P s\le c$.
On $A$, with $d:=(s-c/(2\sqrt P))_+$, one has
\[
 (R(t)s-ct)_+\le C\min\{\sqrt P t d,\ a^2\ell d^2+a^3d^3\}.
\]
\end{lemma}
\begin{proof}
First take $a=1$ and put $L:=\log(en)$. For $p$ above a universal
constant take $S:=C_0\max\{L,p^{2/3}\}$ in
Theorem~\ref{thm:cubic_profile_posterior}. After a fixed contraction
the posterior $\pi$ has directional scale at most one, inverse
curvature at most $S$ and $h_\pi(q)\le C h_\mu(p)$ at some
$q\in[p/2,2p]$. Thus
\[
 K_\mu(p)\le C K_\pi(q)
 \le C\max\{1,\log(eS)^{3/2}/\sqrt p\}
 \le C\max\{1,\ell^{3/2}/\sqrt p\},
\]
where the first step follows from the comparison of the two hazards
and depths, the second step follows from
Theorem~\ref{thm:cubic_profile_under_curvature}, and the third step
follows from $\log(eS)\le C(\ell+\log(ep))$ and
$\log(ep)^3\le Cp$. Taking cube roots in
$(p/h_\mu(p))^3=p^2K_\mu(p)$ and dilating back gives the second
term in $R(p)$.

For the first term, Lemma~\ref{lem:poincare_normalization}(b),(c) applied to
the distance from a set of mass at least one half gives a radius
$C\sqrt P p$ at exceptional probability $e^{-p}$. Hence
Lemma~\ref{lem:milman_concentration_isoperimetry} gives
$h_\mu(p)\ge c_0/\sqrt P$. In dimension one adjoin an independent
uniform coordinate on $[-\sqrt P,\sqrt P]$ and use cylinder sets
as in Lemma~\ref{lem:concentration_to_isoperimetric_profile}.
Since $P\le Ca^2$ by Lemma~\ref{lem:poincare_normalization}(a), this also
covers bounded $p$ in the second term.

Normalize $\E_\mu[f^2]=1$ and put $w:=f^2$, $M:=e^2$,
$g:=\min\{f,e\}$, $u:=(g-1)_+$ and $v:=\Var_\mu[g]$. Write
\[
 x:=\sqrt P s,\qquad J:=\int_{A^c} w\frac{x^3}{1+x}\d\mu .
\]
We claim that $v^{3/2}+\E_\mu[u^3]\le CJ$. Indeed
\[
 v\le P\int |\nabla g|^2\d\mu
 =\int_{A^c} w x^2\d\mu\le (2J)^{2/3}+2J,
\]
where the first step follows from Poincar\'e, the second step
follows from truncation, and the third step follows from H\"older
on $x\le1$ and $x^2\le2x^3/(1+x)$ on $x>1$. Since $v\le1$,
this gives $v^{3/2}\le CJ$. Also $\E_\mu[g]\le1$, so
$\E_\mu[u^2]\le v$. Applying Poincar\'e to $u^{3/2}$ gives
\[
 \E_\mu[u^3]\le v^{3/2}+\frac94\int_{A^c}u w x^2\d\mu .
\]
On $x>1$ the integral is at most $CJ$ since $u\le e-1$.
On $x\le1$ use $u w x^2\le\epsilon u^3+C_\epsilon w x^3$
by Young's inequality and $w\le M$. Absorb the first term for
small fixed $\epsilon$. This proves the claim and also gives
$\mu(A)\le CJ$ since $u=e-1$ on $A$.

For $T>M$ set $H_T:=\int_M^T(\log z)\Pr_\mu[w>z]\d z$.
If $b:=\Pr_\mu[w>z]>0$, then $p:=-\log b\ge\log z$.
Since $R(p)/p$ is nonincreasing, the profile estimate gives
$b\log z\le C R(\log z)\mathcal I_\mu(b)$. Thus
\begin{align*}
 H_T&\le C\int_M^T R(\log z)\operatorname{Per}_\mu(\{w>z\})\d z\\
 &\le C_1\int_{M<w<T} w R(t)s\d\mu\\
 &\le C_1\int_A w(R(t)s-ct)_+\d\mu
       +C_1 c\int_{M<w<T}w\log w\d\mu ,
\end{align*}
where the first step follows from the definition of the profile,
the second step follows from coarea and $|\nabla w|=2ws$, and
the third step follows by taking the positive part after subtracting
$ct$. For $\Psi(z):=z\log z-z+1$ and $M<w<T$ one has
$w\log w\le2\Psi(w)=2\Psi(M)+2\int_M^w\log z\d z$.
Thus $\int_{M<w<T}w\log w\d\mu$ is at most
$2\Psi(M)\mu(A)+2H_T$. Choose $2C_1c\le1/2$ and let $T$ tend
to infinity to obtain
\[
 H:=\lim_{T\to\infty}H_T\le CJ+C\int_A w(R(t)s-ct)_+\d\mu .
\]

Finally put $D:=1-\E_\mu[g^2]$. Then $D=\E_\mu[(w-M)_+]\le H/2$
and $D\le1$. We have $1-\E_\mu[g]\le D+v$. Consequently
\begin{align*}
 \operatorname{Ent}_\mu(w)&=\E_\mu[\Psi(g^2)]+H\\
 &\le 2v+2(1-\E_\mu[g])^2+C\E_\mu[u^3]+H\\
 &\le 2P\int_{A^c}|\nabla f|^2\d\mu+C(J+H),
\end{align*}
where the first step follows by integrating $\Psi'$ above $M$,
the second step follows from the scalar Taylor bound in the proof of
Theorem~\ref{thm:higher_power_coefficient_poincare_scale}, and the third
step follows from Poincar\'e and $D^2+v^2+\E_\mu[u^3]\le C(H+J)$.
This proves the entropy estimate by homogeneity.

Since $R(t)\le\sqrt P t$, the positive part is bounded by
$(R(t)d-ct/2)_+$. This is at most $\sqrt P t d$. For $t\le\ell^3$
use $R(t)\le a\sqrt{\ell t}$ and maximize
$a\sqrt{\ell t}d-ct/2$ over $t\ge0$ to get $Ca^2\ell d^2$.
For $t\ge\ell^3$ use $R(t)\le at^{2/3}$ and maximize
$at^{2/3}d-ct/2$ to get $Ca^3d^3$.
Thus on $A$ the positive part is at most $Ca^3s^3$ outside the region
\[
 2<t<\ell^3,\qquad c/\sqrt P<s<\ell/a .
\]
Inside this region $a^2\ell d^2\le C a^3\ell s^3$ since $P\le Ca^2$.
This argument alone gives the cubic coefficient $Ca^3\ell$.
\end{proof}

\subsection{The cubic cost in the gradient directions}

We also estimate the entropy by ordering the gradient directions separately on each range of levels.

\begin{theorem}[The cubic cost in an ordered orthonormal basis]
\label{thm:cubic_gradient_directions}
Let $X\sim\mu$, where $\mu$ is centered and log-concave on its affine
hull of dimension $n\ge1$, with $a:=a_{3/2}(\mu)<\infty$. Put
$P:=C_P(\mu)$, $\ell:=\log(e\log(en))$ and
$I_j(f):=\int f^{2-j}|\nabla f|^j\d\mu$.
For a positive locally Lipschitz $f\in L^2(\mu)$ with finite
$I_2(f),I_3(f)$ write
\[
 t:=\log(f^2/\E_\mu[f^2]),\qquad s:=|\nabla\log f|,\qquad
 B:=\{2<t<\ell^3,\ c/\sqrt P<s<\ell/a\}.
\]
For any finite Borel partition $\mathcal J$ of $(2,\infty)$ put
\[
 M_J:=\int_{B\cap\{t\in J\}}\frac{|\nabla f|}{f}
              \nabla f\nabla f^\top\d\mu,\qquad J\in\mathcal J.
\]
Choose an ordered orthonormal basis $(e_{J,i})_{i=1}^n$
for each $J$ and put $d_{J,i}:=\sum_{j=1}^i\E[\langle X,e_{J,j}\rangle^2]$.
Then
\begin{align*}
 \operatorname{Ent}_\mu(f^2)
 &\le 2P I_2(f)+C a^3 I_3(f)\\
 &\quad+C\sum_{J\in\mathcal J}\sum_{i=1}^n
 \min\{P\sqrt{d_{J,i}},a^2\sqrt P\ell\}\,e_{J,i}^\top M_J e_{J,i}.
\end{align*}
In particular, writing $\lambda_i(M_J)$ for the eigenvalues in
nonincreasing order, we have
\[
 \operatorname{Ent}_\mu(f^2)\le 2P I_2(f)+C a^3
 (I_3(f)+\sum_{J\in\mathcal J}\sum_{i=1}^n
       \min\{\sqrt i,\ell\}\lambda_i(M_J)).
\]
The constants $c,C>0$ are universal.
\end{theorem}
\begin{proof}
Use $R$ from Lemma~\ref{lem:cubic_local_entropy}. For any
$1$-Lipschitz $F$ and $p\ge\log 2$, the two deviations from a median
at probability $e^{-p}$ are at most
\[
 \int_{\log 2}^p\frac{\d z}{h_\mu(z)}
 \le C\int_{\log 2}^p\frac{R(z)}z\d z
 \le C'R(p),
\]
where the quantile bound follows by integrating the reciprocal hazard,
the first inequality follows from Lemma~\ref{lem:cubic_local_entropy},
and the second inequality follows since $R(z)/\sqrt z$ is nondecreasing.

\smallskip\noindent\textit{A change of scale at depth $r$.}
Fix $J$ and suppress its index. For $r\ge2$ define
\[
 b_i(r):=\min\{R(r),(a^3+P\sqrt{d_i})^{1/3}r^{2/3}\},\qquad
 T_r e_i:=e_i/b_i(r),\qquad \nu_r:=(T_r)_\#\mu.
\]
We claim that $h_{\nu_r}(p)\ge c_0 r$ for all $p\ge r$.
Let $k$ be the number of indices with $b_i(r)<R(r)$ and let $Q$
project onto the first $k$ directions. Set $d_0:=0$. Then
$d_k\le P r^2$ since $R(r)\le\sqrt P r$. We have
\begin{align*}
 \E[|QT_rX|^2]
 &=\sum_{i=1}^k\frac{d_i-d_{i-1}}{b_i(r)^2}\\
 &\le \frac1{P^{2/3}r^{4/3}}\sum_{i=1}^k\frac{d_i-d_{i-1}}{d_i^{1/3}}\\
 &\le \frac1{P^{2/3}r^{4/3}}\int_0^{d_k}x^{-1/3}\d x\le 3/2,
\end{align*}
where the first step follows from orthogonality, the second step follows
from the formula for $b_i(r)$ on the first $k$ directions, the third
step follows from monotonicity of $x^{-1/3}$, and the fourth step
follows from $d_k\le P r^2$.
Since $\|QT_r\|_{\rm op}\le1/(ar^{2/3})$, the directional assumption
gives $\E[|\langle e,QT_rX\rangle|^q]^{1/q}\le C(q/r)^{2/3}$ for
$q\ge1$ and $|e|=1$. Lemma~\ref{lem:euclidean_moment_comparison}
therefore gives
\[
 \E[|QT_rX|^q]^{1/q}\le C(1+(q/r)^{2/3}).
\]

For a $1$-Lipschitz $F$, let $m$ be a median of
$F((I-Q)X/R(r))$. Then
\[
 |F(T_rX)-m|\le |QT_rX|+|F((I-Q)X/R(r))-m|.
\]
For $p\ge\log 2$ the right-hand side is at most $C(1+p/r)$ except
on an event of probability at most $e^{-p}/2$. Indeed apply Markov's inequality at order
$q:=p+\log 8$ to the first term and the median estimate at depth
$q$ to the second term, using $R(q)/R(r)\le\max\{1,q/r\}$
for the two deviations.
Taking $F$ to be the distance from a set of $\nu_r$-mass at least
one half shows first that $|m|\le C'$ at $p=\log 2$, and then that
$C''(1+p/r)$ is a concentration radius for $\nu_r$ at depth $p$.
Lemma~\ref{lem:milman_concentration_isoperimetry} gives
$h_{\nu_r}(p)\ge c_1\min\{p/(1+p/r),e^p\}$, proving the claim.
In dimension one the claim follows directly from
$h_{\nu_r}(p)=b_1(r)h_\mu(p)$, $b_1(r)\ge c R(r)$ and the
monotonicity of $p/R(p)$.

\smallskip\noindent\textit{Integration over the levels.}
Normalize $\E_\mu[f^2]=1$ and put $w:=f^2$, $A:=\{t>2\}$.
Restore the index $J$. For $t\in J$ write
\[
 D(t)e_{J,i}:=b_{J,i}(t)e_{J,i}.
\]
For $T>e^2$ we claim that
\[
 H_T:=\int_{e^2}^T (\log z)\Pr_\mu[w>z]\d z
 \le C\int_{e^2<w<T} w|D(t)\nabla\log f|\d\mu .
\]
Indeed split the integral according to $\log z\in J\cap[r,2r)$,
where $r=2^j$, $j\ge1$. On each piece fix the map $T_r$ for this
$J$. If $b:=\Pr_\mu[w>z]>0$, then $-\log b\ge\log z\ge r$ by
Markov's inequality. Hence $b\log z\le (2/c_0)\mathcal I_{\nu_r}(b)$.
Apply coarea to $w\circ T_r^{-1}$ under $\nu_r$ on this piece.
After pulling back, its gradient has norm $|T_r^{-1}\nabla w|$,
which is at most $2w|D(t)\nabla\log f|$ since every $b_{J,i}$
is nondecreasing. Summing proves the claim.

The truncation argument of Lemma~\ref{lem:cubic_local_entropy}
now gives, for a sufficiently small universal $c>0$,
\begin{align*}
 \operatorname{Ent}_\mu(w)
 &\le P\int_{A^c}|\nabla f|^2(2+C\frac{\sqrt P s}{1+\sqrt P s})\d\mu\\
 &\quad+C\int_A w(|D(t)\nabla\log f|-ct)_+\d\mu .
\end{align*}
Indeed the estimate below $e^2$ is unchanged. Above $e^2$ we subtract
$ct$ inside the positive part and use
\[
 \int_{e^2<w<T}w\log w\d\mu\le 2(e^2+1)\mu(A)+2H_T
\]
to absorb the term $2CcH_T$. The same truncation estimate controls
$\mu(A)$. Take $T$ to infinity.

On $A$ the norm in the last integral is at most $R(t)s$.
The positive part vanishes for $s\le c/\sqrt P$ and is at most
$Ca^3s^3$ for $t\ge\ell^3$ or $s\ge\ell/a$ as in
Lemma~\ref{lem:cubic_local_entropy}. For $2<t<\ell^3$ we have
\[
 R(t)^3/t^2\le\min\{P^{3/2}t,a^3\ell^{3/2}/\sqrt t\}
 \le a^2\sqrt P\ell,
\]
where the first step follows from the two terms defining $R$ and
the second step follows by taking their geometric mean with weights
$1/3$ and $2/3$. For $t\in J$ put $s_i:=\langle e_{J,i},\nabla\log f\rangle$.
On $B$ we obtain
\begin{align*}
 (|D(t)\nabla\log f|-ct)_+
 &\le C |D(t)\nabla\log f|^3/t^2\\
 &\le C s\sum_{i=1}^n b_{J,i}(t)^3s_i^2/t^2\\
 &\le C a^3 s^3+C s\sum_{i=1}^n
      \min\{P\sqrt{d_{J,i}},a^2\sqrt P\ell\}s_i^2,
\end{align*}
where the first step follows by restricting to a positive difference,
the second step follows from Jensen's inequality with weights
$s_i^2/s^2$, and the third step follows from the definition of
$b_{J,i}$ and the estimate for $R(t)^3/t^2$.
Integrate against $w\d\mu$ and restore the normalization. The error
on $A^c$ is at most $C P^{3/2}I_3(f)$, which gives the first bound
since $P\le Ca^2$ by Lemma~\ref{lem:poincare_normalization}.
Choosing an eigenbasis for each $M_J$ in nonincreasing order and
using $d_{J,i}\le iP$ by Poincar\'e proves the second bound.
\end{proof}

Since $\sum_{J\in\mathcal J}\tr[M_J]\le I_3(f)$, replacing all
weights by $\ell$ yields the cubic coefficient $Ca^3\ell$.

\subsection{Gaussian observations in the gradient directions}

We use different noise variances in the ordered basis. The estimate
on the first coordinates uses their directional scale. On the other
coordinates it suffices to control the covariance after observing
the first ones.

\begin{lemma}[A change of scale at a prescribed depth]
\label{lem:ordered_coordinate_rescaling}
Use the notation of Theorem~\ref{thm:cubic_gradient_directions} for
one ordered basis, suppressing $J$. Normalize $P=1$ by dilation and
put $b:=\max\{1,a\}$ and $L_i:=\log(ei)$. For $r\ge2$ put
\[
 v_i(r):=\min\{r,b^{3/2}\sqrt r+L_i\},\qquad
 u_i(r):=\min\{v_i(r),b^3+\sqrt{d_i}\},\qquad
 T_r e_i:=u_i(r)^{-1/3}e_i.
\]
Then $h_{(T_r)_\#\mu}(p)\ge c r^{1/3}$ for all $p\ge r$.
\end{lemma}
\begin{proof}
Put $S_p e_i:=v_i(p)^{-1/3}e_i$. We first show that
\[
 h_{(S_p)_\#\mu}(p)\ge c p^{1/3},\qquad p\ge2.
\]
For bounded $p\ge2$ this follows from $h_\mu(p)\ge c$ by
Lemma~\ref{lem:cubic_local_entropy}, since $S_p$ is a contraction.
Indeed pulling back Lipschitz approximations of a set under a
contraction can only decrease the gradient integral. For $p\le b^3$
we have $S_p=p^{-1/3}I$, so the same lower bound on $h_\mu$ suffices.
In dimension one and for $p>b^3$ use $v_1(p)\ge b^3$ and
$h_\mu(p)\ge c p^{1/3}/a$ by Lemma~\ref{lem:cubic_local_entropy}.

Take $n\ge2$ and $p>b^3$ above a universal constant. Put
\[
 z:=b p^{2/3},\qquad k:=\#\{i:L_i\le p\},\qquad
 s_i:=A p^{1/3}v_i(p)^{2/3},
\]
where $A$ is a large universal constant. Observe the coordinates of
$X$ with independent centered Gaussian errors of variances $s_i$.
Since $p>b^3$, we have $s_i\ge Az$ for all $i$ and $s_i=Ap$ for $i>k$.
Write $Y$ for the first $k$ outputs and $\pi_y$ for the posterior
law of $X$ given $Y=y$.

\smallskip\noindent\textit{Covariance after the first observation.}
We claim that
\[
 \Pr[\|\operatorname{Cov}_{\pi_Y}(X)\|_{\rm op}>2]\le e^{-2z}.
\]
We use the following estimate from the proof of
Lemma~\ref{lem:spectral_adaptive_covariance_exit}. With its notation,
for $0<\delta\le1$ we have
\[
 \Pr[\sup_{0\le u\le t}\|A_u\|_{\rm op}\ge(1+\delta)M_0]
 \le Cd\exp(-c\delta^2/(M_0t)).
\]
Indeed normalize $M_0=1$ and stop at $1+\delta$. Before the stop
$A_u\preceq2I$, so the same trace estimate gives
$U(t)\le d(e^{C\lambda^2 t}-1)$. On a hit the stopped martingale
has largest eigenvalue at least $\delta$ since the drift is negative
semidefinite. Thus $\tr[F(\lambda M_t)]\ge F(\lambda\delta)$ for
$F(x):=e^x-1-x$. Take $\lambda:=c_0\delta/t$ with $c_0$ small and
use Markov's inequality when $\delta^2/t$ is large. Otherwise the
bound follows by increasing $C$. Scaling back proves the estimate.

Put $U_j:=2^jz$ for $0\le j\le m$, where $m$ is the first index
with $U_m\ge p$. Divide the first $k$ indices into the block
$L_i\le U_0$ and the blocks $U_{j-1}<L_i\le U_j$ for $j\ge1$.
Observe them in this order, omitting empty blocks. Each block has
at most $e^{U_j}$ coordinates. On block $j$ we have $s_i\ge m_j$,
where
\[
 m_0:=Az,\qquad m_j:=A p^{1/3}(U_j/2)^{2/3}\quad(j\ge1).
\]
Use the observation of Lemma~\ref{lem:spectral_adaptive_covariance_exit}
for time $1/m_j$ with diagonal entries $\sqrt{m_j/s_i}$ on this block
and zero elsewhere. Dividing each observed terminal coordinate by its
time and its diagonal entry gives exactly the required noisy coordinate.
The terminal values are sufficient by the Gaussian likelihood.

Put $\delta_j:=K\sqrt{U_j/m_j}$ with $K$ a large universal constant.
Then
\[
 \sum_{j=0}^m\delta_j
 \le \frac{CK}{\sqrt A}(1+\sum_{j=1}^m(U_j/p)^{1/6})
 \le \frac{C'K}{\sqrt A}\le\log 2,
\]
where the first step follows from the formulas for $m_j$, the second
step follows by summing the geometric series with $U_m<2p$, and
the third step follows by choosing $A$ sufficiently large.
The initial covariance norm is at most one by Poincar\'e. All
successive posteriors are log-concave. Until a block increases the
covariance norm by a factor greater than $1+\delta_j$, the norm is at
most two since $\prod_j(1+\delta_j)\le2$. Conditional on the preceding
outputs with no such increase, the probability of this failure in
block $j$ is at most $Ce^{U_j}\exp(-cK^2U_j)\le e^{-4U_j}$ by the
estimate above. Summing over $j$ proves the claim.

\smallskip\noindent\textit{Entropy of the observations.}
We use a direct estimate for Gaussian noise. Let $\xi\le e^d\eta$
be probability laws with $d\ge1$. Suppose the distance to any set of
$\eta$-mass at least one half is at most $R u^\beta$ except
on a set of $\eta$-mass at most $e^{-u}$ for $u\ge d$, where $1/2\le\beta\le1$.
For noise variance $s>0$ we have
\[
 D(\xi*\gamma_s\Vert\eta*\gamma_s)\le\log 2+CR^2d^{2\beta}/s.
\]
Indeed put $P_s F(x):=\E[F(x+\sqrt s G)]$ for a standard Gaussian
$G$. For bounded continuous $F$ with $\int P_s e^F\d\eta=1$, the
set $D_F:=\{P_s e^F\le2\}$ has $\eta$-mass at least one half.
For $y\in D_F$,
\[
 P_s F(x)\le\log P_s e^F(y)+|x-y|^2/(2s)\le\log 2+|x-y|^2/(2s),
\]
where the first step follows from entropy duality for the two
Gaussian translates and the second step follows from $y\in D_F$.
Under $\xi$ the probability of distance greater than $R(d+u)^\beta$
from $D_F$ is at most $e^{-u}$ for $u\ge0$. Thus its second moment
is at most $CR^2d^{2\beta}$. Take the infimum over $y$, integrate
against $\xi$ and take the supremum over $F$ to obtain the estimate.

Fix a Borel set $E$ of mass $e^{-p}$ and let the marked input be
$\mu(\cdot\mid E)$. Write $Q_E,Q$ for the marked and ordinary laws
of $Y$. The ordinary marginal on the first $k$ coordinates has
directional scale at most $b$. By the median bound in the proof of
Theorem~\ref{thm:cubic_gradient_directions} on this marginal, we can
take $R:=Cb$ and $\beta:=2/3$ for $d:=p$. Indeed
$\log(e\log(ek))\le C\log(ep)\le Cp^{1/3}$ since $k\le e^p$.
Let $D_0$ be the relative entropy for these outputs with all noise
variances equal to $Az$. Then
\[
 D(Q_E\Vert Q)\le D_0\le\log 2+Cb^2 p^{4/3}/(Az)\le Cz/A,
\]
where the first step follows from data processing upon adding
independent Gaussian errors of variances $s_i-Az$, the second step
follows from the Gaussian noise estimate since the marked marginal
is dominated by $e^p$ times the ordinary marginal, and the third step
follows from $z=bp^{2/3}\ge A$ for sufficiently large $p$.
The exceptional event in the covariance estimate therefore has marked
probability at most $(Cz/A+\log 2)/(2z)$ by data processing for its
indicator.

If $k<n$, put $g:=\d Q_E/\d Q$ and $q(y):=p-\log g(y)$. The marked
posterior is $\pi_y(\cdot\mid E)$ and $\pi_y(E)=e^{-q(y)}$.
On the good event the remaining marginal of $\pi_y$ has covariance
norm at most two. By Lemma~\ref{lem:kls_poincare} after whitening
and Lemma~\ref{lem:poincare_normalization}(b),(c), its distance bound holds with
$R:=C$ and $\beta:=1$. When also $q(y)\le2p$, the Gaussian noise
estimate with $d:=2p$ and $s:=Ap$ bounds the conditional relative
entropy of the remaining outputs by $\log 2+Cp/A\le C'p/A$.
Everywhere it is at most $q(y)$ by data processing. Since
$Q_E(q>p+x)\le e^{-x}$ for $x\ge0$, the contribution from $q>2p$
is at most $(2p+1)e^{-p}$. By the chain rule the total output
relative entropy is at most
\[
 Cz/A+Cp/A+2p(Cz/A+\log 2)/(2z)+(2p+1)e^{-p}\le p/100
\]
for $A$ and then the lower threshold on $p$ sufficiently large,
since $p^{2/3}\le z\le p$. When $k=n$ the first term alone suffices.

\smallskip\noindent\textit{Perimeter under the full observation.}
Applying $S_p$ to the outputs gives the observation of $S_pX$ with
noise covariance $sI$ for $s:=Ap^{1/3}$. Write $\sigma:=(S_p)_\#\mu$,
$D:=S_p E$, and let $h$ be the ratio of the marked and ordinary
output densities in these coordinates. Let $\rho$ be the ordinary
output density and $\tau_y$ the ordinary posterior of $S_pX$.
Under the marked output the mean of $(\log h)_+$ is at most
$p/100+1/e$ since $-x\log x\le1/e$ on $[0,1]$. Hence with marked
probability at least one half, $\tau_y(D)=e^{-p}h(y)\le e^{-p/2}$.

The density $\rho$ is log-concave as a Gaussian convolution of a
log-concave law. For $Z\sim\tau_y$, completing the square gives
\[
 \log\E_{\tau_y}[e^{\langle v,Z\rangle}]
 =\langle v,y\rangle+s|v|^2/2+\log\rho(y+sv)-\log\rho(y).
\]
Bounding $\log\rho$ by its tangent at $y$ shows that the centered
log moment is at most $s|v|^2/2$. Thus $a_2(\tau_y)\le C\sqrt s$.
Lemma~\ref{lem:subgaussian_log_sobolev} and Herbst's argument give
concentration radius $C\sqrt{su}$ at depth $u\ge\log 2$.
Lemma~\ref{lem:milman_concentration_isoperimetry} therefore gives
$\operatorname{Per}_{\tau_y}(D)/\tau_y(D)\ge c\sqrt{p/s}$ on the
stated event. Consequently
\begin{align*}
 c\sqrt{p/s}&\le\int\frac{\operatorname{Per}_{\tau_y}(D)}{\tau_y(D)}
 h(y)\rho(y)\d y\\
 &=e^p\int\operatorname{Per}_{\tau_y}(D)\rho(y)\d y\\
 &\le e^p\operatorname{Per}_\sigma(D),
\end{align*}
where the first step follows from the marked probability bound,
the second step follows from Bayes' rule, and the third step follows
by averaging a common sequence of Lipschitz approximations and using
Fatou's lemma. Indeed take a sequence between zero and one converging
$\sigma$-almost everywhere to the indicator of $D$ with gradient
integrals tending to its perimeter. It converges almost everywhere
under each $\tau_y$, and the average posterior gradient integral is
the original one. Taking the infimum over $E$ gives the asserted
profile bound for $S_p$.

\smallskip\noindent\textit{The first directions.}
For $2\le y\le p$, $S_p S_y^{-1}$ is a contraction. Thus
$h_{(S_p)_\#\mu}(y)\ge c y^{1/3}$, also for $\log 2\le y<2$ by the
bound on $h_\mu$. Integrating the reciprocal hazard as in
Theorem~\ref{thm:cubic_gradient_directions} bounds both deviations
of a $1$-Lipschitz function of $S_pX$ from its median by $Cp^{2/3}$
at exceptional probability $e^{-p}$ on each side.

Let $Q_0$ project onto the indices with $u_i(p)<v_i(p)$. Each such
index has $d_i\le p^2$. With $d_0:=0$,
\[
 \E[|Q_0 T_p X|^2]\le\sum_{d_i\le p^2}\frac{d_i-d_{i-1}}{d_i^{1/3}}
 \le\int_0^{p^2}x^{-1/3}\d x=3p^{4/3}/2,
\]
where the first step follows from $u_i(p)\ge\sqrt{d_i}$ on these
indices, the second step follows by monotonicity of $x^{-1/3}$,
and the third step follows by integration.
Since $\|Q_0 T_p\|_{\rm op}\le1/b$, Lemma~\ref{lem:euclidean_moment_comparison}
gives $\E[|Q_0 T_p X|^p]^{1/p}\le Cp^{2/3}$. For a $1$-Lipschitz $F$
let $m_F$ be a median of $F((I-Q_0)S_pX)$. Then
\[
 \Pr[|F(T_pX)-m_F|>Cp^{2/3}]\le3e^{-p}
\]
by Markov's inequality and the median estimate, since
$(I-Q_0)T_p=(I-Q_0)S_p$.

Finally fix $r\ge2$ and $y\ge\log 2$. Take $p:=y+\log 8$.
We have $\|T_r T_p^{-1}\|_{\rm op}\le\max\{1,(p/r)^{1/3}\}$ since
$u_i(p)$ is nondecreasing and $u_i(p)/p$ is nonincreasing.
Apply the preceding estimate to the distance from a set of
$(T_r)_\#\mu$-mass at least one half, composed with $T_r T_p^{-1}$
and divided by this Lipschitz bound. The distance is zero with
probability at least one half, so the absolute value of the center
is at most the deviation radius. Thus $C\max\{y^{2/3},y/r^{1/3}\}$
is a concentration radius for $(T_r)_\#\mu$ at depth $y$.
Lemma~\ref{lem:milman_concentration_isoperimetry} proves the result
in dimension at least two. In dimension one, $d_1\le1$ and
$u_1(r)\ge\min\{r,b^3\}$, so the two original bounds
$h_\mu(p)\ge c\max\{1,p^{1/3}/a\}$ give the result directly.
\end{proof}

\begin{theorem}[A choice of the cubic weights]
\label{thm:cubic_ordered_weights}
Use the notation of Theorem~\ref{thm:cubic_gradient_directions}, with
$c$ sufficiently small. For each $J\in\mathcal J$ choose
$\ell\le H_J\le\ell^{3/2}$. Put
\[
 \omega_i(H):=\min\{\sqrt i,H,\ell^{3/2}/\sqrt H+\log(ei)\}.
\]
Then
\[
 \operatorname{Ent}_\mu(f^2)\le 2P I_2(f)+C a^3
 (I_3(f)+\sum_{J\in\mathcal J}\sum_{i=1}^n
 \omega_i(H_J)\lambda_i(M_J)).
\]
Here the eigenvalues are in nonincreasing order and $C$ is universal.
\end{theorem}
\begin{proof}
Dilate to $P=1$ and normalize $\E_\mu[f^2]=1$. Then
$b:=\max\{1,a\}\le Ca$ by Lemma~\ref{lem:poincare_normalization}. Take the
ordered eigenbasis of $M_J$ on each $J$. For $t\in J$ define the
diagonal entries of $D(t)$ in this basis by
\[
 D_i(t):=\begin{cases}
 t^{2/3}u_i(t)^{1/3},&t\le H_J,\\
 \min\{R(t),(a^3+\sqrt{d_{J,i}})^{1/3}t^{2/3}\},&t>H_J,
 \end{cases}
\]
where $u_i$ is from Lemma~\ref{lem:ordered_coordinate_rescaling} for this
basis and $R$ is from Lemma~\ref{lem:cubic_local_entropy}.

The coarea estimate of Theorem~\ref{thm:cubic_gradient_directions}
holds with this $D$. Indeed split each level range also at $H_J$.
Below the cut, on $\log z\in J\cap[r,2r)$ with $r=2^j$, $j\ge1$,
use $r^{-2/3}T_r$. By Lemma~\ref{lem:ordered_coordinate_rescaling} and
dilation its image law has hazard at least $cr$ at every depth
$p\ge r$. The inverse map has entries
$r^{2/3}u_i(r)^{1/3}\le D_i(t)$ for $r\le t\le H_J$ in this range.
Above the cut use the original map on each dyadic interval, even
when its lower endpoint lies below $H_J$. Only monotonicity of
the second formula for $D_i$ is used on this piece. Hence with
$A:=\{t>2\}$ the same truncation gives
\[
 \operatorname{Ent}_\mu(f^2)\le 2 I_2(f)+Ca^3 I_3(f)
 +C\int_A f^2(|D(t)\nabla\log f|-ct)_+\d\mu .
\]

In both ranges $D_i(t)\le t$, so the positive part vanishes for
$s\le c$. For $t>H_J$ its bound outside $B$ is unchanged. For
$t\le H_J$ we have $t\le\ell^{3/2}\le\ell^3$, and when $s\ge\ell/a$
we have $ts\le\ell^{3/2}s\le Ca^3s^3$ since $a\ge c_0$.

On $B$, in either range $D_i(t)^3/t^2\le C a^3(1+\sqrt i)$
since $d_{J,i}\le i$ by Poincar\'e. For $t\le H_J$ we have
\[
 u_i(t)\le\min\{H_J,b^{3/2}\sqrt{H_J}+\log(ei)\}.
\]
For $t>H_J$ we have
\[
 D_i(t)^3/t^2\le R(t)^3/t^2\le a^3\ell^{3/2}/\sqrt{H_J},
\]
where the first step follows from the second formula for $D_i$ and
the second step follows from $H_J<t<\ell^3$. Since
$\sqrt{H_J}\le\ell^{3/2}/\sqrt{H_J}\le H_J$, both estimates give
\[
 D_i(t)^3/t^2\le Ca^3\omega_i(H_J).
\]
Apply Jensen's inequality with weights
$\langle e_{J,i},\nabla\log f\rangle^2/s^2$ as in
Theorem~\ref{thm:cubic_gradient_directions} and integrate on $B$.
The integral for direction $i$ on $J$ is $e_{J,i}^\top M_J e_{J,i}$,
which equals $\lambda_i(M_J)$. Restoring both normalizations proves
the stated bound.
\end{proof}

Taking $H_J:=\ell$ gives the weights $\min\{\sqrt i,\ell\}$.
For a bound in terms of a single matrix put
\[
 M_f:=\int\frac{|\nabla f|}{f}\nabla f\nabla f^\top\d\mu,\qquad
 \theta_k:=\frac{\sum_{i>k}\lambda_i(M_f)}{I_3(f)},\qquad 1\le k\le n,
\]
with $\theta_k:=0$ if $I_3(f)=0$. Then
\[
 \operatorname{Ent}_\mu(f^2)\le 2P I_2(f)+Ca^3 I_3(f)
 (\ell^{3/4}+\log(ek)+\ell\theta_k^{1/3}).
\]
Indeed for one level range $M_J\preceq M_f$, so
$\lambda_i(M_J)\le\lambda_i(M_f)$ by the min-max principle. Also
$\tr[M_f]=I_3(f)$. The first $k$ weights are at most
$\ell^{3/2}/\sqrt H+\log(ek)$ and all remaining weights are at
most $H$. Take $H:=\min\{\ell^{3/2},\ell\theta_k^{-2/3}\}$,
using $H:=\ell^{3/2}$ when $\theta_k=0$.

\subsection{A dimension-free bound for the isoperimetric profile}
\begin{lemma}\label{lem:pair_profile}
Fix $1<\alpha<2$ and $q:=\alpha/(\alpha-1)$. In this and the following lemmas constants may depend on $\alpha$. For every centered log-concave law $\mu$ on its affine hull of dimension $n\ge1$ with $a_\alpha(\mu)\le1$,
\[
 \sup_{z\ge\log 2} K_{\mu,q}(z)\le C.
\]
\end{lemma}
\begin{proof}
Lemma~\ref{lem:concentration_to_isoperimetric_profile} gives $h_\mu(z)\ge c$ for $z\ge\log 2$ and $h_\mu(z)\ge c z^{1/q}$ for $z\ge(\log(en))^{\alpha/(2-\alpha)}$. Thus the supremum is finite in each dimension. If the assertion fails, take a sequence and depths $p$ with $k:=K_{\mu,q}(p)$ at least half the supremum and $k\to\infty$. Put $H:=h_\mu(p)$, so that
\[
 p=kH^q\to\infty,\qquad
 \sigma:=\max\{1,H\}=o(p^{1/q}).
\]
Identify the affine hull with Euclidean space and let $Z$ have the law of the dilation by $H$ of a sample from $\mu$. Then $a_\alpha(Z)\le\sigma$, $C_P(Z)\le C\sigma^2$ by Lemma~\ref{lem:poincare_normalization}, and
\[
 \sup_{z\ge\log 2}K_{Z,q}(z)\le2H^q k=2p,\qquad h_Z(p)=1.
\]
The supremum here concerns just the dilated law in this member of the sequence. Its bound gives Eq.~\eqref{eqn:pair_conc}. Indeed for either sign of a $1$-Lipschitz function, integrating the reciprocal hazard from a median to depth $l\ge1$ bounds the displacement by
$\int_{\log 2}^l(2p/z)^{1/q}\d z\le C p^{1/q}l^{1/\alpha}$. If $A$ is a closed median sublevel set and $v(r):=\Pr[d_A(Z)>r]$, coarea and symmetry of the profile give $-v'(r)\ge\mathcal I_Z(v(r))$ for almost every $r>0$. The distance has gradient of norm one off $A$ almost everywhere, so $v$ is absolutely continuous there. Integrate the inequality for $-\log v$ until $v\le e^{-l}$. Integrating the resulting tails bounds the mean-to-median distance by $C p^{1/q}$. Also Theorem~\ref{thm:higher_power_coefficient_poincare_scale} with $A=0$ and $\epsilon=1$ gives Eq.~\eqref{eqn:pair_input}, since $B(0)\le2^{q+1}p$ and $C_P(Z)^{q/2}\le C p$.

By Lemma~\ref{lem:minimizer_distance_coordinate} at depth $p$ for this dilated law there is a $1$-Lipschitz coordinate of mean $p-1+e^{-p}$ with mass $e^{-p}$ at zero. Its negative gives $B_Z(4)\ge4(p-1+e^{-p})-p\ge p$ for large $p$, in the notation of Lemma~\ref{lem:pair_entropy}. Thus Lemma~\ref{lem:flat_score_density_construction} produces a sequence with $V\asymp p^{q+3}$ satisfying Eqs.~\eqref{eqn:pair_size} and~\eqref{eqn:pair_flat}, contradicting Lemma~\ref{lem:score_flatness_incompatibility}.
\end{proof}

\subsection{Two Gaussian observations of the same source}
\begin{lemma}\label{lem:score_flatness_incompatibility}
Fix $1<\alpha<2$ and put $q:=\alpha/(\alpha-1)$. Consider a sequence of centered log-concave vectors $Z$ of possibly varying dimension. Let $p\to\infty$ and $1\le\sigma\le p^{1/q}$. Suppose $C_P(Z)\le C\sigma^2$, $a_\alpha(Z)\le\sigma$ and, for every $1$-Lipschitz $F$ and $l\ge1$,
\begin{equation}\label{eqn:pair_conc}
 \Pr[|F(Z)-\E[F(Z)]|>C p^{1/q}l^{1/\alpha}]\le 2e^{-l}.
\end{equation}
Use an independent standard Brownian motion $B$ and set
\[
 X_s:=Z+B_s,\qquad \rho_s:=\text{density of }X_s,\qquad
 U_s(x):=-s\nabla^2\log\rho_s(x)=I-\operatorname{Cov}(Z\mid X_s=x)/s.
\]
Write $P$ for the joint law. Let $V\ge c_0 p^{q+3}$ for a fixed $c_0>0$ and put $X:=X_V$. There is no sequence of positive smooth densities $h(X)$ of mean one with $\d Q=h(X)\d P$ and $g:=\nabla\log h$ satisfying, with fixed positive constants,
\begin{align}
 |g| \le L,\quad \E_P[h(X)^2]\le e^{Cp},\quad
 \E_Q[|g(X)|^2]\ge c,\quad \E_Q[\|Dg(X)\|_{\rm HS}^2]\le C/p,
 \label{eqn:pair_size}
\end{align}
\begin{align}\label{eqn:pair_flat}
 \E_Q[g(X)^\top U_s(X_s)g(X)] \le C/p\qquad(0<s\le V).
\end{align}
It suffices to assume Eq.~\eqref{eqn:pair_flat} at $s=V$ and $s=C_*\sigma^2$ for a sufficiently large fixed $C_*$. The conclusion also holds for varying $3/2\le\alpha<2$ if $\sigma^2/p\to0$ and the constants in the hypotheses are uniform.
\end{lemma}
\begin{proof}
Gaussian differentiation gives the covariance formula, and $0\preceq U_s\preceq I$ by log-concavity. Fix $s=C_*\sigma^2$ with $C_*$ sufficiently large that $\operatorname{Cov}(Z)\preceq sI/4$. Put $Y:=X_s$, and under $P$ take $X'$ to be an independent copy of $X$ conditionally on $Y$, using a fresh Gaussian increment of variance $V-s$. Define
\[
 a(x):=\sqrt{h(x)}g(x),\qquad R(y):=\E_P[a(X)a(X)^\top\mid Y=y],
 \qquad \tau:=\E_P[\tr[R(Y)]]\in[c,L^2].
\]
On the fixed linear span of the vectors $a(x)$ the matrix $R(y)$ is positive definite for every $y$, by positivity of the Gaussian density and continuity. Inverses below are taken on that span and extended by zero. Define
\[
 k:=a(X)^\top R(Y)^{-1/2}a(X'),\qquad \d\widehat Q:=k^2\d P/\tau.
\]
Since $\E_P[k^2\mid Y,X]=|a(X)|^2$, this is a probability law. The same identity holds with $X'$ in place of $X$.

Using this joint law avoids any dependence on the smallest positive eigenvalue of $R(y)$ when differentiating the matrix square root. By Lemma~\ref{lem:matrix_square_root_derivative_and_entropy} the relative entropy of $\widehat Q$ with respect to $P$ is at most $C(V+p)$ and
\[
 \E_P[\|D\sqrt{R}(Y)\|_{\rm HS}^2]
 \le C/p+C\tau\E_{\widehat Q}[g(X)\cdot g(X')].
\]
The norm on the left sums squares over all three indices. To estimate the signed term, put $b_y(x):=R(y)^{-1/4}a(x)$. For a bounded vector field $z$ define $\mathcal B(z):=\E_{\widehat Q}[z(X)\cdot z(X')]$. Since $k^2$ is the inner product of $b_Y(X)^{\otimes 2}$ and $b_Y(X')^{\otimes 2}$, conditional independence gives
\[
 \tau\mathcal B(z)=\E_P[\|\E_P[z(X)\otimes b_Y(X)^{\otimes 2}\mid Y]\|_{\rm HS}^2]\ge0.
\]
Let $\Pi(x)$ be the spectral projection of $U_V(x)$ onto eigenvalues at most $1/2$ and put $v:=\Pi g$. By Eq.~\eqref{eqn:pair_flat} at $V$ and the marginal identities,
\[
 \mathcal B(g-v)\le\E_{\widehat Q}[|g(X)-v(X)|^2]
 \le (2L^2/\tau)\E_Q[g(X)^\top U_V(X)g(X)]\le C/p.
\]
Lemma~\ref{lem:pair_overlap} gives $\mathcal B(v)\le C/p$. The squared norm identity yields $\mathcal B(g)\le2\mathcal B(v)+2\mathcal B(g-v)\le C/p$. Consequently $\E_P[\|D\sqrt R(Y)\|_{\rm HS}^2]\le C/p$.

For fixed $\alpha$ we have $\sigma^2/p\le p^{2/q-1}=o(1)$. The Poincar\'e constant of $Y$ is at most $C_P(Z)+s$ by variance decomposition. Apply this estimate entrywise, with $M:=\E_P[\sqrt{R(Y)}]$, to obtain
\[
 \E_P[\|\sqrt{R(Y)}-M\|_{\rm HS}^2]\le C\sigma^2/p=o(1),
 \qquad \tr[M^2]=\tau-o(1).
\]
Consequently $\E_P[\|R(Y)-M^2\|_*]=o(1)$, where $\|\cdot\|_*$ denotes the trace norm. Indeed expand the difference of squares as two products with one factor $\sqrt{R(Y)}-M$ and use Cauchy--Schwarz for Hilbert--Schmidt norms. Total covariance gives $\E_P[U_s(Y)]\succeq 3I/4$. We conclude that
\[
 \E_Q[g(X)^\top U_s(Y)g(X)]
 =\E_P[\tr[R(Y)U_s(Y)]]
 \ge 3\tr[M^2]/4-o(1),
\]
contradicting Eq.~\eqref{eqn:pair_flat}.
\end{proof}

\begin{lemma}\label{lem:matrix_square_root_derivative_and_entropy}
With the notation of Lemma~\ref{lem:score_flatness_incompatibility}, Eq.~\eqref{eqn:pair_size} implies
\[
 D(\widehat Q\Vert P)\le C(V+p),\qquad
 \E_P[\|D\sqrt R(Y)\|_{\rm HS}^2]\le
 C/p+C\E_P[k^2 g(X)\cdot g(X')].
\]
\end{lemma}
\begin{proof}
For a nonnegative random variable write
$\operatorname{Ent}(F):=\E[F\log F]-\E[F]\log\E[F]$.
The entropy of $\tr[R(Y)]/\tau$ is at most $Cp$ by Jensen and the second moment of $|a(X)|^2/\tau$. Conditionally on $Y=y$, the Gaussian log-Sobolev inequality on the two independent increments gives
\[
 \operatorname{Ent}(k^2\mid Y=y)
 \le 2(V-s)\E_P[|\nabla_X k|^2+|\nabla_{X'} k|^2\mid Y=y].
\]
In these derivatives $R(y)$ is fixed. Averaging the first square in $X'$ gives $\|Da(X)\|_{\rm HS}^2$ since the columns of $Da$ lie in the fixed span. The other square has the same integral. As
\[
 Da=\sqrt h(Dg+gg^\top/2),\qquad
 \E_P[\|Da(X)\|_{\rm HS}^2]\le C,
\]
the entropy chain rule after division by $\tau$ proves the first bound. These integrability bounds also justify applying the Gaussian inequality by truncation.

For the derivative estimate, fix $y$ and diagonalize $R(y)$ on its span in a fixed orthonormal basis with positive eigenvalues $q_j$. Write $\E_y[\cdot]$ for conditional expectation given $Y=y$. Differentiating the square of $\sqrt R$ gives
\[
 (\partial_i\sqrt R)_{jl}=
 \frac{\E_y[h g_i g_j g_l]+\E_y[h(\partial_i g_j)g_l]+\E_y[h g_j\partial_i g_l]}
 {\sqrt{q_j}+\sqrt{q_l}},
\]
with all fields at $X$. Indeed Gaussian convolution makes $R$ smooth, and the derivative may be transferred to the integrand by integration by parts for almost every $y$ using the preceding integrability. The basis at $y$ is held fixed throughout the differentiation. For the second term use the denominator bound $\sqrt{q_l}$ and Bessel's inequality for $g_l/\sqrt{q_l}$ under the measure with weight $h$ relative to the conditional Gaussian. Summing its square over $i,j,l$ gives at most $\E_y[h\|Dg\|_{\rm HS}^2]$. Interchanging $j,l$ treats the third term. For the first term the sum of squares is at most
\[
 \frac14\sum_{i,j,l}\frac{\E_y[h g_i g_j g_l]^2}{\sqrt{q_jq_l}}
 =\frac14 \E_y[k^2 g(X)\cdot g(X')],
\]
by the arithmetic-geometric mean inequality and conditional independence. The sum of squares shows that this signed conditional expectation is nonnegative. Bounding the square of the sum of the three terms by three times the sum of their squares and integrating proves the estimate.
\end{proof}

\begin{lemma}\label{lem:pair_overlap}
In Lemma~\ref{lem:score_flatness_incompatibility}, for $s=C_*\sigma^2$, take $X,X'$ conditionally independent given $Y=X_s$ as in its proof. Put $m:=(V/p^2)^{1/(q+1)}$ and let $\Pi(x)$ be the spectral projection of $U_V(x)$ onto eigenvalues at most $1/2$. Let $v(x)$ be any measurable vector of length at most $L$ in the range of $\Pi(x)$. Every law $Q_*$ with $D(Q_*\Vert P)\le C(V+p)$ satisfies
\[
 \E_{Q_*}[|v(X)\cdot v(X')|]\le C'/m\le C''/p.
\]
\end{lemma}
\begin{proof}
By definition $V=p^2m^{q+1}$ and $m\ge c_0^{1/(q+1)}p$. If $\log V/\log p\to\infty$, then $1/m\le p^{-3}$ eventually.

Set $t:=mV$ and fix $A>3(3L^2+2)$. Take independent $X,\widetilde X$ with density $\rho_V$. By Lemma~\ref{lem:random_projection_directional_tail}, some fixed $K$ satisfies
\[
 \Pr[|\Pi(X)e|\ge K/m]\le e^{-At}
\]
for every deterministic unit vector $e$. Condition on $\widetilde X$ and take $e$ in the direction of $v(\widetilde X)$ when nonzero. Since $v(X)=\Pi(X)v(X)$, we obtain
\[
 \E[e^{t v(X)\cdot v(\widetilde X)}]
 \le e^{t L^2 K/m}+e^{t L^2-At}.
\]
We transfer this bound to observations sharing the same $Y$. For an auxiliary independent standard Gaussian vector $N$, put
\[
 F_N(x):=\exp(\sqrt{t}N\cdot v(x)-t|v(x)|^2/2).
\]
Gaussian integration gives $\E_N[F_N(x)F_N(x')]=e^{t v(x)\cdot v(x')}$.
Consequently the independent expression is $\E_N[(\E_X[F_N(X)])^2]$ and the expression with shared $Y$ is $\E_{N,Y}[(\E_P[F_N(X)\mid Y,N])^2]$.

Set $M:=(3L^2+2)t$ and $F_N^*:=\min(F_N,e^M)$. The discarded term has second moment at most $e^{-M}\E_{N,X}[F_N(X)^3]\le e^{-2t}$. For fixed $N$ write $a_N:=\E_X[F_N^*(X)]$ and $r(Y):=\E_P[F_N^*(X)\mid Y,N]$. If $a_N<e^{-2M}$ then $\E_Y[r^2]\le e^M a_N\le e^{-M}$. Otherwise $F_N^*/a_N\le e^{3M}\le e^{AmV}$. Lemma~\ref{lem:smoothed_likelihood_tail_and_second_moment} with input $Y$ and noise variance $V-s\ge V/2$ gives
\[
 \E_Y[r^2]\le a_N^2 e^{C p m^{q/2}}.
\]
Indeed $Y$ satisfies Eq.~\eqref{eqn:pair_conc} with a modified constant by conditioning first on $Z$, using Gaussian concentration with $\sqrt{s}\le C p^{1/q}$ and applying Eq.~\eqref{eqn:pair_conc} to the Gaussian average. Since $\E_N[a_N^2]$ is bounded by the independent expression, averaging in $N$ and using conditional Jensen on the discarded part gives
\[
 \log \E_P[e^{t v(X)\cdot v(X')}]\le C p m^{q/2}+tL^2K/m+C\le C'V.
\]
For the negative sign replace the second factor by $F_{-N}$ and apply Cauchy--Schwarz in $(N,Y)$ to the two conditional means. This gives the same bound, since $N$ and $-N$ have the same law. Sum the two estimates and use the entropy inequality for $t|v(X)\cdot v(X')|$. The bound is $(D(Q_*\Vert P)+C'V+\log 2)/t\le C''/m$.
\end{proof}

\begin{lemma}\label{lem:random_projection_directional_tail}
Use $m=(V/p^2)^{1/(q+1)}$ and $\Pi$ from Lemma~\ref{lem:pair_overlap}. For each fixed $D>0$ there is a fixed $K>0$ such that for $\theta:=K/m$ and every deterministic unit vector $e$,
\[
 \Pr[|\Pi(X)e|\ge\theta]\le e^{-DmV}
\]
for sufficiently large $p$.
\end{lemma}
\begin{proof}
On the indicated event $A$ the conditional variance of $e\cdot Z$ given $X$ is at least $V\theta^2/2$. Its centered fourth moment is at most $C V^2$, since every linear tilt of the posterior has covariance at most $VI$ by Gaussian differentiation and log-concavity. Integrating the tilted variance twice gives the centered Gaussian moment bound. Thus the conditional fourth moment about zero is at most $C\theta^{-4}$ times the square of the conditional second moment, including when the mean is nonzero. Applying Cauchy--Schwarz to the second moment on and off the event
$B:=\{|e\cdot Z|\ge\theta\sqrt V/2\}$ shows $\Pr[B\mid X]\ge c\theta^4$ on $A$. Since $V=p^2m^{q+1}$ and $\sigma\le p^{1/q}$, we have
\[
 (\theta\sqrt V/\sigma)^\alpha\ge K^\alpha p^{\alpha(1-1/q)}m^{\alpha(q-1)/2}
 =K^\alpha p m^{q/2}.
\]
Thus $\Pr[B]\le 2\exp(-c K^\alpha p m^{q/2})$ by the directional hypothesis.

If $\Pr[A]\ge e^{-DmV}$, apply Lemma~\ref{lem:smoothed_likelihood_tail_and_second_moment} to $F:=\mathbf 1_A/\Pr[A]$ with input $Z$ and noise variance $V$. For $r(Z):=\Pr[A\mid Z]/\Pr[A]$ we obtain
\[
 \Pr[B\mid A]=\E[\mathbf 1_B r(Z)]
 \le (\Pr[B]\E[r(Z)^2])^{1/2}
 \le \sqrt 2\exp((C_D-c K^\alpha)p m^{q/2}/2).
\]
Choose $K$ so that $c K^\alpha\ge C_D+1$. The last bound is $o(\theta^4)$, contradicting the conditional lower bound on $A$.
\end{proof}

\begin{lemma}\label{lem:smoothed_likelihood_tail_and_second_moment}
Use $\alpha,q$ from Lemma~\ref{lem:score_flatness_incompatibility}. Let $Z_0$ satisfy Eq.~\eqref{eqn:pair_conc}, let $N_0$ be an independent Gaussian of covariance $vI$ with $V/2\le v\le V$, and take $0\le F\le e^M$ with $\E[F(Z_0+N_0)]=1$. Put $r(z):=\E[F(z+N_0)]$. For every fixed $D>0$ and every $m\ge1$ with $M\le DmV$, the following estimates hold for all sufficiently large $p$,
\[
 \Pr[\log r(Z_0)>x]\le e^{-3x}\quad(x\ge C_D p m^{q/2}),\qquad
 \E[r(Z_0)^2]\le e^{C'_D p m^{q/2}}.
\]
The constants here and in Lemmas~\ref{lem:pair_overlap} and~\ref{lem:random_projection_directional_tail} may be chosen uniformly for $3/2\le\alpha<2$ when the input constants are uniform.
\end{lemma}
\begin{proof}
Tilting $N_0$ by $F(z+N_0)/r(z)$ changes its mean to $v\nabla\log r(z)$ by Gaussian differentiation and costs relative entropy at most $M-\log r(z)$. Testing the entropy against linear functions gives
$v|\nabla\log r(z)|^2/2\le M-\log r(z)$.
Hence $G:=\sqrt{M-\log r}$ is $1/\sqrt{2v}$-Lipschitz, by regularization at zero. A median of $G(Z_0)$ is at least $\sqrt{M-\log 4}$ when $M>\log 4$, by Markov's inequality. We may assume $M\ge x$ as the event is empty otherwise. For $x\ge 4$ the distance below that median on $\{\log r>x\}$ is at least $c x/\sqrt M$. Eq.~\eqref{eqn:pair_conc} also holds about a median after adjustment of constants, by its bound at fixed $l$. Thus the tail is at most
\[
 2\exp(-c(V/M)^{\alpha/2}x^\alpha/p^{\alpha-1})
\]
for sufficiently large $p$ in the stated range of $x$. Indeed
\[
 (V/M)^{\alpha/2}(x/p)^{\alpha-1}
 \ge D^{-\alpha/2} C_D^{\alpha-1}m^{(q(\alpha-1)-\alpha)/2}
 =D^{-\alpha/2} C_D^{\alpha-1}.
\]
Choose $C_D$ so the exponent in the tail bound is at most $-4x$. This choice is uniform for $3/2\le\alpha<2$ since $\alpha-1\ge1/2$. Integrating against $2e^{2x}$ above the threshold and using the trivial probability bound below it gives the second moment estimate. The choices of $K$ in Lemma~\ref{lem:random_projection_directional_tail} and of the constants in Lemma~\ref{lem:pair_overlap} are then uniform in the same range.
\end{proof}
\subsection{Mean displacement after Gaussian smoothing}
\begin{lemma}\label{lem:mean_displacement_after_gaussian_smoothing}
Use the sequence of sources in Lemma~\ref{lem:score_flatness_incompatibility} with $1<\alpha\le3/2$ and $\sigma=o(p^{1/q})$. For fixed $\beta>0$ let $b:=\beta p$, $\lambda:=b/\sigma^2$, $Y:=X_b$, $\rho:=\rho_b$, $s:=-\nabla\log\rho$ and $H:=Ds$. For every $\epsilon>0$ there is a fixed $A\ge1$ depending only on $\epsilon$ such that, with $R:=Ab$, every measurable field $w$ with $|w|\le1$ satisfies, for all sufficiently large $p$,
\begin{equation}\label{eqn:pair_mean}
 |\E[w(Y)]|^2\le\epsilon j+C e^{-c\lambda},\qquad
 j:=\E[w(Y)\cdot(s(Y+Rw(Y))-s(Y))].
\end{equation}
\end{lemma}
\begin{proof}
Write $m:=\E[w(Y)]$, $d(y):=\E[Z\mid Y=y]=y-bs(y)$ and
$D(y):=\nabla d(y)=I-bH(y)=\operatorname{Cov}(Z\mid Y=y)/b$.
For $y'=y+Rw(y)$ the average Hessian on the segment has spectrum in $[0,1/b]$. Thus
$|s(y')-s(y)|^2\le(R/b)w(y)\cdot(s(y')-s(y))$ and $0\le j\le A$. For $m\ne0$ put $e:=m/|m|$. Writing $Y':=Y+Rw(Y)$ gives
\[
 |m|\le\sqrt{j/A}+\E[e\cdot(d(Y')-d(Y))]/R .
\]
For $h>0$ put $L(h):=\log\E[\exp(h e\cdot Z)]$,
$F:=\exp(h e\cdot Z-L(h))$ and $J(y):=\log\E[F\mid Y=y]$.
The density $e^J\rho$ is log-concave by convolution after a linear tilt. The upper tangent of its logarithm at $y$ and that of $\log\rho$ at $y'$ give
\[
 J(y')\le J(y)+(y'-y)\cdot\nabla J(y)+(y'-y)\cdot(s(y')-s(y)).
\]
By Jensen $h e\cdot d(y')\le J(y')+L(h)$ and $\E[J(Y)]\le0$. As $\E[d(Y)]=0$, we obtain
\begin{equation}\label{eqn:pair_tangent}
 |m|\le\sqrt{j/A}+j/h+L(h)/(Rh)+\E[w(Y)\cdot\nabla J(Y)]/h .
\end{equation}

If $h\sigma\ge1$, Lemma~\ref{lem:large_exponential_tilt} bounds the last two terms together by $C\sigma^q h^{q-2}/b$. If $h\sigma\le1$, then $L(h)\le C h^2\sigma^2$ by centering, Taylor's formula and the directional moment. Lemma~\ref{lem:small_exponential_tilt_expansion} gives
\[
 \E[w(Y)\cdot\nabla J(Y)]/h
 \le \E[w(Y)\cdot D(Y)e]+C h\sigma^3/b.
\]
Lemma~\ref{lem:directional_covariance_displacement} bounds this first term by
$C\sigma^2 b^{-3/4}\sqrt j+C e^{-c\lambda}$.
Take $h=M\sqrt j$ for fixed $M\ge1$ when $j>0$, and let $h\downarrow0$ when $j=0$. Since $q\ge3$ and $h\le M\sqrt A$, we have $h^{q-2}\le C_{A,M,q} h$. Also $\sigma^3\le\sigma^q$. In both ranges
\[
 |m|\le (A^{-1/2}+M^{-1}+C_{A,M,q}\sigma^q/b+C\sigma^2 b^{-3/4})\sqrt j+C e^{-c\lambda}.
\]
Choose $A,M$ large in terms of $\epsilon$, use $\sigma^q=o(b)$ and $\sigma^2 b^{-3/4}=o(1)$ for every fixed $\beta>0$, and square the estimate.
\end{proof}

\begin{lemma}\label{lem:large_exponential_tilt}
In the notation of Lemma~\ref{lem:mean_displacement_after_gaussian_smoothing}, when $h\sigma\ge1$,
\[
 L(h)\le C(h\sigma)^q,\qquad
 \E[|\nabla J(Y)|]\le C h^{q-1}\sigma^q/b.
\]
\end{lemma}
\begin{proof}
Let $\mu$ be the law of $Z$ and $\nu:=F\mu$. Put $l_0:=(h\sigma)^q$. Young's inequality and the directional moment give $0\le L(2h)\le C l_0$, so $D(\nu\Vert\mu)\le\log\E[F^2]\le C l_0$ and $L(h)\le C l_0$. We first show
\[
 W_2(\mu,\nu)\le C\sigma l_0^{1/\alpha}.
\]
For each rank-$l$ orthogonal projection $T$, Lemma~\ref{lem:euclidean_moment_comparison} applied to the log-concave vector $TZ$ gives
\[
 \||TZ|\|_r\le C\sigma(\sqrt l+r^{1/\alpha})\qquad(r\ge1),
\]
using the first moment bound by total projected variance and the directional hypothesis. By Markov's inequality at order $r$ and the Cauchy--Schwarz inequality applied with $F$, the probability under $\nu$ that $|TZ|>C'\sigma(\sqrt l+r^{1/\alpha})$ is at most $e^{-r}$ for all $r\ge C_1 l_0$, with suitable constants. Integrating yields $\E_\nu[|TZ|^2]\le C_2\sigma^2(l+l_0^{2/\alpha})$.

Take $T$ to project onto the eigenvalues of $\E_\nu[ZZ^\top]$ above $2C_2\sigma^2$. The estimate just proved gives $l\le l_0^{2/\alpha}$, so the $W_2$ costs of deleting this subspace at the two endpoints are at most $C\sigma l_0^{1/\alpha}$. Both projected laws on its complement are log-concave, have raw second moment matrices bounded by $C\sigma^2 I$, and have relative entropy at most $C l_0$ by data processing. Lemma~\ref{lem:two_log_concave_laws_transport} bounds their distance by $C\sigma\sqrt{l_0}$. The triangle inequality gives the claimed estimate.

For $t>0$ let $\mu_t,\nu_t$ denote convolution with a centered Gaussian of covariance $tI$. By joint convexity of relative entropy on Gaussian kernels along an optimal coupling,
$D(\mu_{b/2}\Vert\nu_{b/2})\le W_2(\mu,\nu)^2/b$.
Use the same channel of variance $b/2$ from each of these laws. At output $y$ denote the two conditional input laws by $\pi_y,\tau_y$ and their means by $m_\pi,m_\tau$. Since $J=\log(\d\nu_b/\d\mu_b)$, Gaussian differentiation gives $\nabla J(y)=2(m_\tau-m_\pi)/b$. Every linear tilt of $\tau_y$ has covariance at most $(b/2)I$ by log-concavity of $\nu_{b/2}$ and Gaussian differentiation. Integrating this bound twice and testing the entropy against linear functions gives $|m_\pi-m_\tau|^2\le b D(\pi_y\Vert\tau_y)$. Therefore the entropy chain rule in the indicated order gives
\[
 \E[|\nabla J(Y)|^2]\le (4/b)D(\mu_{b/2}\Vert\nu_{b/2})
 \le 4 W_2(\mu,\nu)^2/b^2.
\]
This proves the result since $\sigma l_0^{1/\alpha}=h^{q-1}\sigma^q$.
\end{proof}

\begin{lemma}\label{lem:small_exponential_tilt_expansion}
In Lemma~\ref{lem:mean_displacement_after_gaussian_smoothing} one has $\|D(Y)e\|_2\le C\sigma^2/b$. For $0<h\sigma\le1$,
\[
 \E[|\nabla J(Y)-hD(Y)e|]\le C h^2\sigma^3/b.
\]
\end{lemma}
\begin{proof}
For any centered $U=U(Z)$ in $L^2$, set $r_U(y):=\E[U\mid Y=y]$. We show that
\[
 \|\nabla r_U(Y)\|_2\le C\sigma\|U\|_2/b .
\]
Write $X=Z+N_1$ and $Y=X+N_2$, where $N_1$, $N_2$, and $Z$ are mutually independent and both noise vectors have covariance $bI/2$. For a smooth bounded scalar test $l$ let $K l(z):=\E[l(z+N_1)]$. Gaussian integration by parts and orthogonality of the normalized coordinates give $|\nabla K l(z)|^2\le(2/b)K(l^2)(z)$. Hence
\[
 |\E[U l(X)]|\le\|U\|_2\sqrt{\Var[K l(Z)]}
 \le C\sigma b^{-1/2}\|U\|_2\|l(X)\|_2
\]
by Poincar\'e. Thus $\|U_1(X)\|_2\le C\sigma b^{-1/2}\|U\|_2$ for $U_1(X):=\E[U\mid X]$. The second step gives $\nabla r_U(y)=(2/b)\operatorname{Cov}(X,U_1(X)\mid Y=y)$. The conditional covariance matrix of $X$ is at most $bI/2$ by log-concavity. Conditional Cauchy--Schwarz in the direction of the covariance vector proves the estimate. Taking $U=e\cdot Z$ gives the first assertion.

For $h\sigma\le1$, the directional moment and Taylor's formula imply
$\|F-1-h e\cdot Z\|_2\le C h^2\sigma^2$,
$\|F-1\|_4\le C h\sigma$ and $\|F^{-1}\|_4\le C$. For $r:=e^J$ conditional Jensen gives $\|r(Y)^{-1}\|_4\le C$ and $\|r(Y)-1\|_4\le C h\sigma$, hence $\|r(Y)^{-1}-1\|_2\le C h\sigma$. Apply the gradient estimate to $U=F-1-h e\cdot Z$ in
\[
 \nabla J-hDe=r^{-1}\nabla r_U+h(r^{-1}-1)De.
\]
Cauchy--Schwarz and the first assertion finish the proof.
\end{proof}

\begin{lemma}\label{lem:directional_covariance_displacement}
In Lemma~\ref{lem:mean_displacement_after_gaussian_smoothing}, for every fixed unit vector $e$,
\[
 |\E[w(Y)\cdot D(Y)e]|\le C\sigma^2 b^{-3/4}\sqrt j+Ce^{-c\lambda}.
\]
\end{lemma}
\begin{proof}
Let $P_y$ be the spectral projection of $D(y)$ on $[1/2,1]$. Lemma~\ref{lem:cubic_flat_projector_exponential} with constant input gives $\|P_Y e\|_2\le C e^{-c\lambda}$, after dividing the source and the observation by $C_0\sigma$ to make the source Poincar\'e constant at most one.

At fixed $y$, write $w=w(y)$, $B_t:=(I-D(y+tw))w$ and $q_t:=w^\top B_t$. Then $|B_t|^2\le q_t\le1$ and $\int_0^R \E[q_t] \d t=bj$, with $y=Y$ in the expectation. We claim $|B'_t|\le C b^{-1/2}\sqrt{q_t}$. Let $\xi$ be the posterior at $y+tw$, centered and divided by $\sqrt b$. It is $1$-strongly log-concave, so $\E[|\nabla f(\xi)|^2]-\Var f(\xi)$ is a nonnegative quadratic form by the Poincar\'e inequality for strongly log-concave measures. Apply its polarized Cauchy--Schwarz inequality to $w\cdot \xi$ and $(w\cdot \xi)(u\cdot \xi)$ for a unit $u$. The mean gradient of the product is zero and its gradient has second moment at most four. The deficit of the linear function is $q_t$. Thus
\[
 |u\cdot B'_t|=b^{-1/2}|\E[(w\cdot\xi)^2(u\cdot\xi)]|
 \le 2b^{-1/2}\sqrt{q_t},
\]
where the equality follows by differentiating the posterior covariance. On $0\le t\le\sqrt b$ this gives
$|B_0|^2\le2q_t+C b^{-1/2}\int_0^{\sqrt b} q_r \d r$ by Cauchy--Schwarz. Averaging there yields $\E[|B_0|^2]\le C\sqrt b j$. Since $|(I-P_Y)w|\le2|B_0|$, the contribution of this subspace is at most $C b^{1/4}\sqrt j\|D(Y)e\|_2$. Apply Lemma~\ref{lem:small_exponential_tilt_expansion} and add the bound for $P_Y$.
\end{proof}

\subsection{Mean displacement for gradients of quadratic envelopes}
\begin{lemma}\label{lem:pair_monotone}
Use the source assumptions of Lemma~\ref{lem:score_flatness_incompatibility} with fixed $1<\alpha<2$ and $\sigma=o(p^{1/q})$. For fixed $\beta>0$ let $b:=\beta p$, $\lambda:=b/\sigma^2$, $Y:=X_b$, $\rho:=\rho_b$, $s:=-\nabla\log\rho$ and $H:=Ds$. For every $\epsilon>0$ there is a fixed $A\ge1$, independent of $\beta$, such that for $R:=Ab$ the estimate
\[
 |\E[w(Y)]|^2\le\epsilon j+\frac{C}{p}e^{-c\lambda},\qquad
 j:=\E[w(Y)\cdot(s(Y+Rw(Y))-s(Y))]
\]
holds for all sufficiently large $p$ whenever $|w|\le1$ and $y+Rw(y)$ is almost everywhere the gradient of a convex function. Here the prefactor $C$ may depend on $\beta$.

More precisely, put $\gamma:=(2-\alpha)/2$ and $\chi:=A^{2-\alpha}(\sigma^q/b)^{\alpha-1}$. For every $A\ge1$ with $\lambda^{-1}+\chi$ sufficiently small,
\[
 |\E[w(Y)]|^2\le \frac{C}{A}j+\frac{C}{A^2 b}e^{-c\lambda}
       +C(1-c\gamma/\chi)_+^{1/\gamma}.
\]
In this estimate the constants and the smallness threshold are independent of $A,\beta$ and uniform for $3/2\le\alpha<2$ when the source constants are uniform.
\end{lemma}
\begin{proof}
Normalize the noise variance to one. Set
\[
 Z_*:=Z/\sqrt b,\quad \eta:=\sigma/\sqrt b,\quad
 v(y):=R w(\sqrt b y)/\sqrt b,\quad B:=A\sqrt b .
\]
Then $C_P(Z_*)\le C\eta^2$, $a_\alpha(Z_*)\le\eta$, $|v|\le B$ and $y+v(y)$ is a convex gradient. Write $\gamma_r$ for the centered Gaussian law of covariance $rI$, $\nu_r:=\mathcal L(Z_*)*\gamma_r$ and $\phi_r$ for the negative log density of $\nu_r$. Put
\[
 J(y):=v(y)\cdot(\nabla\phi_1(y+v(y))-\nabla\phi_1(y)),\qquad
 D_0:=\int J\d\nu_1=Rj .
\]
Gaussian differentiation and log-concavity give $0\preceq\nabla^2\phi_r\preceq I/r$, so $0\le J\le B^2$.

For $0<r\le1/4$, $0\le t\le1/2$, define
\[
 g_{r,t}:=v*\gamma_{1-r-t},\quad
 U_r(t,x):=\int |g_{r,t}(z+x)|^2\d\nu_r(z),\quad
 V_r(t,x):=\int\|\nabla g_{r,t}(z+x)\|_{\rm HS}^2\d\nu_r(z).
\]
At fixed $(t,x)$, $U_r$ is nondecreasing in $r$ by conditional Jensen, revealing more of the Gaussian increment inside $g_{r,t}$. Also $U_r(0,0)\ge|\int v\d\nu_1|^2$. Let $N_t$ be a standard Brownian motion starting at zero and set $a_0:=3/4$.

Set $r(u):=\max\{\eta^2,\eta^\alpha u^\gamma\}$ and note that $\eta^\alpha B^{2\gamma}=\chi$. For a small constant $c>0$ put
\[
 \omega:=(1-c\gamma/\chi)_+^{1/\gamma},\qquad
 u_0:=\max\{D_0,e^{-c/\eta^2},B^2\omega\},\qquad u_i:=2^i u_0 .
\]
If $u_0\ge B^2$, then $|\int v\d\nu_1|^2\le u_0$. Otherwise stop at the first $m$ with $u_m\ge B^2$. Starting at $t_0:=0$, take $t_{i+1}-t_i=C_0r(u_i)$ as in Lemma~\ref{lem:pair_doubling}. The levels below $\eta^2$ contribute at most $\eta^2+c/\log 2$ to $\sum_{i<m}r(u_i)$ since $\eta^2\le1$ and $u_0\ge e^{-c/\eta^2}$. At the remaining levels $r(u_i)=\eta^\alpha u_i^\gamma$. Their contribution is bounded by
\[
 \eta^\alpha\sum_{i<m}u_i^\gamma
 \le \chi+\chi\frac{1-(u_0/B^2)^\gamma}{2^\gamma-1}
 \le \chi+c/\log 2 .
\]
Indeed $u_m<2B^2$ and $1-(u_0/B^2)^\gamma\le c\gamma/\chi$ by the definition of $\omega$, including when $\omega=0$.

The constant $C_0$ in Lemma~\ref{lem:pair_doubling} can be chosen uniformly for $3/2\le\alpha<2$. In Lemma~\ref{lem:pair_displacement_entropy} the centered Taylor estimate, Young's inequality and the entropy test have uniform constants for $2<q\le3$. Lemma~\ref{lem:pair_conditional_cost} is independent of $\alpha$, and $a_0-1+\alpha/2\ge1/2$ in the doubling step. Choose $c$ and the upper bound on $\eta^2+\chi$ small enough that $t_m\le1/2$ and $r(u_i)\le1/4$ for $i<m$.

Apply Lemma~\ref{lem:pair_doubling} on consecutive intervals, increasing $r$ at each junction. Since $U_r\le B^2$, the last positive part vanishes. Thus
\[
 |\int v\d\nu_1|^{2a_0}\le u_0^{a_0}+C D_0\sum_{i<m}u_i^{a_0-1}\le C u_0^{a_0},
\]
where the series has ratio $2^{-1/4}$ and $D_0\le u_0$. Returning to the original variables gives
\[
 |\E[w(Y)]|^2=\frac{b}{R^2}|\int v\d\nu_1|^2
 \le \frac{C}{A^2 b}(Rj+e^{-c\lambda}+B^2\omega).
\]
This proves the quantitative estimate since $B^2=A^2 b$. Choose $A$ so that $C/A\le\epsilon$. For fixed $\alpha,\beta$ we have $\lambda^{-1}+\chi=o(1)$ since $\sigma=o(p^{1/q})$, so $\omega=0$ eventually. Substituting $b=\beta p$ proves the first assertion.
\end{proof}

\begin{lemma}\label{lem:pair_doubling}
With the notation of Lemma~\ref{lem:pair_monotone}, put $r=r(u)$ and $a_0=3/4$. There is a constant $C_0\ge1$ such that if $r\le1/4$ and $0\le t_0<t_1:=t_0+C_0r\le1/2$, then
\[
 \E[(U_r(t_0,N_{t_0})^{a_0}-u^{a_0})_+]
 \le \E[(U_r(t_1,N_{t_1})^{a_0}-(2u)^{a_0})_+]+C u^{a_0-1} D_0 .
\]
\end{lemma}
\begin{proof}
Write $\mathcal L:=\partial_t+\Delta_x/2$, $U:=U_r$, $V:=V_r$ and
\begin{align*}
 B_r(z,h)&:=\phi_r(z+h)-\phi_r(z)-\nabla\phi_r(z)\cdot h,\\
 P_{r,t}(x)&:=\int B_r(z,v(z+x+y))\d\nu_r(z)\d\gamma_{1-r-t}(y).
\end{align*}
To bound this cost, first average over $N_t$. Then $N_t+y$ has law $\gamma_{1-r}$ independent of $z$. Conditioning on $z+N_t+y$ in Lemma~\ref{lem:pair_conditional_cost} gives $\E[P_{r,t}(N_t)]\le C D_0/r$. The backward heat equation for $g_{r,t}$ gives $\mathcal L U=V$. Also $|\nabla U|^2\le4UV$ by Cauchy--Schwarz. Thus for $U>0$,
\[
 \mathcal L U^{a_0}\ge a_0(2a_0-1) U^{a_0-1}V.
\]
By Lemma~\ref{lem:pair_displacement_entropy}, on $U\ge u$ this is at least
\[
 c\min\{U^{a_0}/r,U^{a_0-1+\alpha/2}/\eta^\alpha\}
 -C u^{a_0-1}P_{r,t}(x)
 \ge c u^{a_0}/r-C u^{a_0-1}P_{r,t}(x) .
\]
Both powers are increasing, and $r\ge\eta^\alpha u^{1-\alpha/2}$. Subtract the affine function of time joining $u^{a_0}$ to $(2u)^{a_0}$ on this interval. Choose $C_0$ so that its slope is at most $c u^{a_0}/r$. Taking the positive part of the difference preserves the lower bound $-C u^{a_0-1}P_{r,t}(x)$ for $\mathcal L$. Indeed use smooth convex approximations to the positive part with derivative in $[0,1]$, vanishing on the negative half-line. They only differentiate the power where $U\ge u$. All derivatives required here are bounded for fixed dimension and level by Gaussian smoothing. Integrating along $N_t$ by It\^o's formula, passing to the limit and using $\E[P_{r,t}(N_t)]\le C D_0/r$ proves the claim.
\end{proof}

\begin{lemma}\label{lem:pair_displacement_entropy}
With the notation above, if $\eta^2\le r\le1/4$ and $0\le t\le1/2$, then at every $x$,
\[
 \min\{U_r(t,x)/r,U_r(t,x)^{\alpha/2}/\eta^\alpha\}
 \le C(V_r(t,x)+P_{r,t}(x)).
\]
\end{lemma}
\begin{proof}
Write $g(z):=g_{r,t}(z+x)$, $U:=U_r(t,x)$, $V:=V_r(t,x)$ and $m:=\int g\d\nu_r$. Since $y+v(y)$ is a convex gradient, Gaussian averaging gives $\nabla g\succeq-I$ with symmetric derivative. The map $T(z):=z+g(z)/2$ is a smooth diffeomorphism. Indeed it is the gradient of a function with Hessian at least $I/2$, so subtracting any linear function gives a unique minimizer. Let $\xi:=T_\#\nu_r$. By change of variables and integration by parts,
\[
 D(\xi\Vert\nu_r)=\int (B_r(z,g(z)/2)+\tr[\nabla g(z)/2]-\log\det(I+\nabla g(z)/2))\d\nu_r(z).
\]
The integration uses bounded $g$ and bounded derivative, with $\nabla\phi_r$ of at most linear growth. Since $l-\log(1+l)\le C l^2$ for $l\ge-1/2$, the last two terms cost at most $CV$. The first term is at most $P_{r,t}(x)/2$ by convexity in the displacement and Jensen's inequality.

For each unit $e$ and $h\ge0$, the directional moment and centering give
\[
 \log\int e^{h e\cdot z}\d\nu_r(z)\le C(r h^2+\eta^q h^q).
\]
For $h\eta\le1$ use Taylor's formula for the centered source, and otherwise use Young's inequality on $h e\cdot Z_*$. The Gaussian term is $rh^2/2$. Since $\xi$ has mean $m/2$, testing relative entropy in the direction of $m$ with $h$ a small constant times $\min\{|m|/r,|m|^{\alpha-1}/\eta^\alpha\}$ gives
\[
 D(\xi\Vert\nu_r)\ge c\min\{|m|^2/r,|m|^\alpha/\eta^\alpha\}.
\]
Finally $U-|m|^2\le C r V$ by the Poincar\'e bound $C_P(\nu_r)\le C\eta^2+r$. If $|m|^2\ge U/2$ use the entropy bounds. Otherwise $U/r\le C V$.
\end{proof}

\begin{lemma}\label{lem:pair_conditional_cost}
Use $0<r\le1/4$, $Z_r\sim\nu_r$ and $Y_1=Z_r+N$ with independent $N\sim\gamma_{1-r}$. For every $y,h$,
\[
 \E[B_r(Z_r,h)\mid Y_1=y]\le
 (C/r) h\cdot(\nabla\phi_1(y+h)-\nabla\phi_1(y)).
\]
\end{lemma}
\begin{proof}
Let $\tau:=1-r$. The conditional law at $y$ has potential $\phi_r(z)+|z-y|^2/(2\tau)$ up to a constant, and mean $y-\tau\nabla\phi_1(y)$ by Gaussian differentiation. Couple this law and the conditional law at $y+h$ by their stationary Langevin diffusions driven by common noise, with drift the negative gradient of the corresponding potential and diffusion coefficient $\sqrt2$. A stationary joint law exists by taking a weak limit of time averages started from the product of the invariant marginals. Indeed these averages are tight by the fixed marginals, and the Lipschitz drifts give continuous dependence on the initial state, so time translation leaves each limit invariant.

Write $(Z_r,Z_r')$ for the coupled positions under this joint law, $d:=Z_r'-Z_r$ and $\Delta:=\nabla\phi_r(Z_r')-\nabla\phi_r(Z_r)$. The noise cancels in the difference. Differentiating the stationary second moment of $d$ gives $\E[d\cdot\Delta+d\cdot(d-h)/\tau]=0$. All terms are integrable by the Gaussian factors in the two conditional laws. Using the two conditional means yields
\[
 \E[d\cdot\Delta+|d-h|^2/\tau]
 =h\cdot(h-\E[d])/\tau
 =h\cdot(\nabla\phi_1(y+h)-\nabla\phi_1(y)).
\]
Now $0\le B_r(Z_r,d)\le d\cdot\Delta$ by convexity. The Hessian bound $I/r$ gives $|\Delta|^2\le d\cdot\Delta/r$ by averaging on the segment. Taylor's upper bound at $d$ gives
\[
 B_r(Z_r,h)\le B_r(Z_r,d)+\Delta\cdot(h-d)+|h-d|^2/(2r)
 \le 2d\cdot\Delta+|h-d|^2/r .
\]
Taking expectations proves the result.
\end{proof}

\subsection{Quadratic envelopes under a stationary diffusion}
\begin{lemma}\label{lem:pair_flow}
Use Lemma~\ref{lem:pair_monotone} with fixed $u>0$ and $\epsilon\le1/(4u)$. For Lipschitz functions put
\[
 S_r f(y):=\sup_x\{f(x)-|x-y|^2/(2r)\},\qquad I_r f:=-S_r(-f),\qquad S_0 f=I_0 f=f.
\]
Let $f$ maximize $\log\int e^{u I_R f}\d\rho-u\int S_R f\d\rho$ over $1$-Lipschitz tests, with $\d\rho$ denoting the probability measure. Write $Z_*=\int e^{u I_R f}\d\rho$. Take a two-sided Brownian motion $W$ and let $\Phi_t$ be the map from time $-t$ to zero of
\[
 \d X=\d W-s(X)\d t/2.
\]
Set $f_t=f\circ\Phi_t$, $g_t=\nabla S_R f_t$, and let $j_t$ be $j$ of Lemma~\ref{lem:pair_monotone} for $g_t$ at a fixed path. For $0\le T\le e^{c_0\lambda}$ the following estimates hold with constants depending only on $u$ and the fixed choices above,
\begin{align}
 \int_0^T \E[j_t] \d t &\le Ce^{-c_0\lambda},\label{eqn:pair_integral}\\
 0\le \E[\int (S_R f(\Phi_T y)-S_R f_T(y))\d\rho(y)]&\le Ce^{-c_0\lambda},\label{eqn:pair_upper}\\
 0\le Z_*^{-1}\E[\int(e^{u I_R f_T(y)}-e^{u I_R f(\Phi_T y)})\d\rho(y)]&\le Ce^{-c_0\lambda}.\label{eqn:pair_lower}
\end{align}
Here $c_0>0$ may be reduced uniformly. Both integrands in Eqs.~\eqref{eqn:pair_upper} and~\eqref{eqn:pair_lower} are nonnegative for each path.
\end{lemma}
\begin{proof}
Normalize tests at zero. A locally uniformly convergent subsequence of a maximizing sequence gives a maximizer by dominated convergence. The directional condition gives every linear exponential moment of $|Y|$ in each fixed dimension by a finite net, and both envelopes at $y$ use only $|x-y|\le R$. The latter follows by moving any more distant competitor towards $y$ using the Lipschitz bound. The envelopes remain $1$-Lipschitz by translation.

The drift is globally Lipschitz and monotone decreasing. Consequently the maps contract distances by the squared distance equation. The law with density $\rho$ is stationary since the generator is $(\Delta-s\cdot\nabla)/2$ and $\nabla\rho=-s\rho$. In particular a random independent input of law $\rho$ exits with that same law after averaging over the path. The contraction inequality applied to each competitor gives $S_R f_T\le(S_R f)\circ\Phi_T$ and $I_R f_T\ge(I_R f)\circ\Phi_T$.

Put $L_t=\int S_R f_t\d\rho$, $m_t=\int g_t\d\rho$. By Lemma~\ref{lem:pair_flow_identity}, for $B_t=W_0-W_{-t}$,
\[
 \d L_t=m_t\cdot\d B_t-j_t\d t/2.
\]
Optimality and stationarity therefore imply, with $D_t=e^{u(L_t-L_0)}$,
\[
 1=\E[Z_*^{-1}\int e^{u I_R f(\Phi_t y)}\d\rho(y)]
 \le \E[Z_*^{-1}\int e^{u I_R f_t}\d\rho]\le \E[D_t].
\]
For each path the function $|y|^2/2+R S_R f_t(y)$ is convex, being the supremum over $x$ of $Rf_t(x)+x\cdot y-|x|^2/2$. Its gradient is $y+R g_t(y)$ almost everywhere. Hence Lemma~\ref{lem:pair_monotone} gives $|m_t|^2\le\epsilon j_t+\eta$ with $\eta:=Cp^{-1}e^{-c\lambda}$. The drift of $D_t$ is at most $D_t(u^2\eta/2-u j_t/4)$ by that estimate. The same calculation for $D_t^2$ gives drift at most $2u^2\eta D_t^2$. Since $|m_t|\le1$ and $0\le j_t\le A$, all stochastic integrals here are true martingales on bounded intervals. Integration gives
\[
 1\le \E[D_t]\le e^{u^2\eta t/2},\qquad
 \E[D_t^2]\le e^{2u^2\eta t},\qquad
 \int_0^T \E[D_t j_t]\d t\le 2u\eta T e^{u^2\eta T/2}.
\]
For $\eta T\le1$, $\Pr[D_t<1/2]\le4\E[(D_t-1)^2]\le C_u\eta t$. Splitting on this event gives $\int_0^T \E[j_t]\d t\le C_{A,u}\eta(T+T^2)$. This proves Eq.~\eqref{eqn:pair_integral} for small enough $c_0$. The left side of Eq.~\eqref{eqn:pair_upper} equals half this integral by stationarity and the identity for $L_t$. That of Eq.~\eqref{eqn:pair_lower} is at most $\E[D_T]-1$.
\end{proof}

\begin{lemma}\label{lem:pair_flow_identity}
For every $1$-Lipschitz $f$, the process $L_t$ above satisfies
$\d L_t=m_t\cdot\d B_t-j_t\d t/2$ in the filtration generated by $B$.
\end{lemma}
\begin{proof}
Set $F_t(z)=f_t(z-B_t)$. In these coordinates the map $z\mapsto\Phi_t(z-B_t)$ is the inverse of the ordinary flow from $0$ to $t$ with velocity $v_t(z)=s(z-B_t)/2$. Indeed follow the stochastic trajectory backwards and add $B_t$ to the position at time $-t$. This gives the stated ordinary differential equation. Its velocity is continuous in time, smooth in space and globally Lipschitz in space.

Write $G_t=S_R F_t$. It is locally Lipschitz in time and space on every fixed Brownian path. At a point of spatial differentiability the optimizing point is unique and equals $x=z+R\nabla G_t(z)$, by taking the spatial differential of the touching quadratic. Transport all competitors a time increment by the ordinary flow. Their $F$ values remain unchanged. Differentiating their quadratic costs thus gives
\[
 \partial_t G_t(z)=-\nabla G_t(z)\cdot v_t(z+R\nabla G_t(z)).
\]
Indeed the maximizing points for nearby times remain in a compact set and converge after transport to the unique optimizer. The cost quotients converge uniformly there. Thus the identity holds almost everywhere and gives the absolutely continuous time derivative.

Now $L_t=\int G_t(z)\rho(z-B_t)\d z$. The It\^o product formula on this integral gives the Brownian coefficient $\int\nabla G_t(z)\rho(z-B_t)\d z=m_t$ by integration by parts. The Laplacian term on the density gives $+\int g_t\cdot s\d\rho/2$. The time derivative of $G_t$ gives $-\int g_t(y)\cdot s(y+R g_t(y))\d\rho(y)/2$. Their sum proves the formula. To justify the integral computation one can first restrict $z$ to balls and stop when $|B_t|$ exceeds a fixed bound on a bounded time interval. On this stopped interval $G_t$ and its time derivative have at most linear growth with deterministic constants, by the flow equation and the Lipschitz bound. The first two derivatives of $\rho$ are bounded by $\rho$ times a quadratic polynomial in $1+|z|$ since $H$ is bounded. Translation by bounded vectors preserves uniform integrability of the resulting polynomial moments. Spatial truncations therefore converge in the time integrals and by the It\^o isometry in the stochastic integral. Removing the stopping gives the assertion.
\end{proof}

\subsection{Removing the intermediate noises}
\begin{lemma}\label{lem:pair_observation}
In Lemma~\ref{lem:pair_flow}, take $Y$ of law $\rho$ independent of the Brownian motion, $X=Y+W_0-W_{-T}$, $Y'=\Phi_T(Y)$, and write
\[
 F_+(y)=S_R f(y),\qquad F_-(y)=e^{u I_R f(y)/2}/\sqrt{Z_*}.
\]
For $0<T\le e^{c_1\lambda}$,
\begin{equation}\label{eqn:pair_identification}
 \E[\Var(F_+(Y')\mid X)]+\E[\Var(F_-(Y')\mid X)]\le Ce^{-c_1\lambda}.
\end{equation}
In particular the observation $X$ has the law of $Z$ plus independent Gaussian noise of covariance $(b+T)I$. If $M=F_-^2$, then
\[
 \E[|M(Y')-\E[M(Y')\mid X]|]\le C e^{-c_1\lambda/2},\qquad
 \E[|\E[M(Y')\mid W_0-W_{-T}]-1|]\le C e^{-c_1\lambda/2}.
\]
\end{lemma}
\begin{proof}
For each sign use the interpolation of Lemma~\ref{lem:pair_bridge}. Let $A_h$ denote its scalar variable after applying $k$, and $U=|A_R-A_0|$. By Lemma~\ref{lem:pair_flow}, $\E[U]\le Ce^{-c_0\lambda}$ for the upper sign and $\E[U^2]\le Ce^{-c_0\lambda}$ for the lower sign, using $(\sqrt x-\sqrt y)^2\le|x-y|$ for nonnegative $x,y$. For the upper sign, $U\le 2R$ since both envelopes differ from the common test value $f(\Phi_T Y)$ by at most $R/2$. Monotonicity gives $|A_h-A_0|\le U$. Use the predictors $\E[A_h\mid X]$ for $A_0$ and average their squared errors over $0<h<R$. The upper bound is
\[
 2\E[U^2]+\frac{2}{R}\int_0^R \E[\Var(A_h\mid X)]\d h .
\]
Lemma~\ref{lem:pair_bridge} bounds the second term by $C_u T^2 e^{-c_0\lambda}/(bR)$. Reducing the rate to $c_1>0$ gives Eq.~\eqref{eqn:pair_identification}.

The first absolute error follows by factoring a difference of squares with predictor $\E[F_-(Y')\mid X]^2$ and applying Cauchy--Schwarz, then using conditional expectation, at a cost of a factor two. For the second, conditional on the path the mean of $M(Y')$ is at most $D_T$ from the proof of Lemma~\ref{lem:pair_flow}. Both its unconditional mean and the constant comparison are one. Its $L^1$ distance from one is therefore at most $2\E[|D_T-1|]$. Apply the second moment estimate in that proof and take the conditional expectation given the increment.
\end{proof}

\begin{lemma}\label{lem:pair_bridge}
In Lemma~\ref{lem:pair_observation} let $\zeta=+1$ or $-1$ and write $Q_r=S_r$ or $I_r$, respectively. Set
\[
 V_h(y)=Q_h((Q_{R-h}f)\circ\Phi_T)(y),\qquad A_h=k(V_h(Y)),
 \quad 0\le h\le R,
\]
where $k(v)=v$ for the upper sign and $k(v)=e^{uv/2}/\sqrt{Z_*}$ for the lower sign. The function $\zeta V_h$ is nonincreasing in $h$, and
\begin{equation}\label{eqn:pair_bridge}
 \int_0^R\E[\Var(A_h\mid X)]\d h
 \le\frac{T^2}{2b}
 \begin{cases}
 \E[V_0(Y)-V_R(Y)] &(\zeta=+1),\\
 (u/4)\E[A_R^2-A_0^2] &(\zeta=-1).
 \end{cases}
\end{equation}
\end{lemma}
\begin{proof}
First interpolate the driving Brownian trajectory linearly on a uniform partition of $[-T,0]$ with step $\Delta=T/m$, writing each increment as $\sqrt\Delta a_i$ for independent standard Gaussian vectors. The map $\Phi_T$ in this proof initially uses that interpolation. It contracts and has invertible spatial derivative by the ordinary variational equation. The identities $Q_h Q_r=Q_{h+r}$ follow by minimizing the sum of the two quadratic costs. They and contraction give the claimed monotonicity, by moving a length of envelope from inside the composition to outside. Each envelope changes by at most half the change in its time parameter in uniform norm on $1$-Lipschitz inputs. Thus $V_h$ is Lipschitz in $h$.

For $0<h<R$ take optimizing points $x,z$ of the outer and inner envelopes, respectively. In the upper sign we optimize
\[
 f(z)-\frac{|z-\Phi_T(x)|^2}{2(R-h)}-\frac{|x-y|^2}{2h}.
\]
In the lower sign minimize with plus signs. The displacements have lengths at most $R-h$ and $h$. At points where $V_h$ is differentiable with respect to $y$, write $p_0=\nabla_y V_h(y)=\zeta(x-y)/h$ and $p_T=\zeta(z-\Phi_T(x))/(R-h)$. Stationarity in $x$ gives $p_0=(\nabla\Phi_T(x))^\top p_T$. This determines first $x$ and then $z$ uniquely. Hence at almost every point the other parameter derivatives can be taken at these optimizers, by compactness and the two comparison inequalities for the optimal values.

Parameterize the trajectory starting at $x$ by $0\le r\le T$, write it as $X_r^x$, and let $p_r$ be the transpose derivative of the flow from $r$ to $T$ applied to $p_T$. Then
\[
 p'_r=H(X_r^x)p_r/2,\qquad
 \partial_h V_h=-\zeta(|p_T|^2-|p_0|^2)/2,\qquad
 \nabla_{a_i}V_h=\sqrt\Delta \overline p_i,
\]
where $\overline p_i$ is the average over interval $i$. The last formula follows by varying the constant driving velocity on that interval by $\d a_i/\sqrt\Delta$. Because $0\preceq H\preceq I/b$,
\[
 |p_r-p_0|^2\le T\int_0^T |p'_v|^2\d v
 \le\frac{T}{4b}(|p_T|^2-|p_0|^2).
\]

Conditional on $X=l$, the joint density of the $a_i$ is proportional to
$\exp(-\sum_i|a_i|^2/2)\rho(l-\sqrt\Delta\sum_i a_i)$. Its potential has Hessian at least the identity, so its Poincar\'e constant is at most one. Indeed for this smooth potential with bounded Hessian, the Langevin flow with generator $\Delta_{\rm Eucl}-\nabla V_{\rm cond}\cdot\nabla$ contracts derivatives by $e^{-t}$. Integrating the derivative of its squared $L^2$ norm yields the assertion first for smooth compactly supported tests, then by truncation and approximation. The derivative of $V_h$ in these conditional coordinates is $\sqrt\Delta(\overline p_i-p_0)$ in block $i$. The derivative formulas hold for almost every conditional input for almost every $l$ by the invertible linear change of variables. Poincar\'e and the last estimate give
\[
 \E[\Var(A_h\mid X)]\le \frac{T^2}{4b}
 \E[k'(V_h)^2(|p_T|^2-|p_0|^2)].
\]
Integrating in $h$ proves Eq.~\eqref{eqn:pair_bridge} for the interpolation. In the lower sign use $k'(v)^2=(u/4)(k(v)^2)'$.

Finally the interpolated paths converge uniformly almost surely and the flow converges on compact input sets by the Lipschitz drift. On a fixed time interval in a fixed dimension all envelope values are bounded by a finite constant times $1+|Y|+\sup_{-T\le t\le0}|W_t-W_{-T}|$, by the integral equation and Gronwall. This bound has every linear exponential moment. The observation $X$ remains unchanged through the approximations, so the conditional expectations converge in $L^2$ by contraction. Dominated convergence proves the assertion for the stochastic flow.
\end{proof}

\subsection{Entropy retained by the final observation}
\begin{lemma}\label{lem:pair_entropy}
For $Z$ as in Lemma~\ref{lem:pair_monotone}, define
\[
 B_Z(v):=\sup_{\operatorname{Lip}(F)\le1}\log\E[\exp(v(F(Z)-\E[F(Z)]))].
\]
Suppose $B_Z(u)\ge p$ for fixed $u>0$. Choose $\epsilon=1/(4u)$ and $A$ as in Lemma~\ref{lem:pair_monotone}, then fix a sufficiently small constant $\beta>0$ in $b=\beta p$. Use Lemma~\ref{lem:pair_observation} at any $0<T\le e^{c_1\lambda}$. Write $Y=Z+N$ with independent Gaussian $N$ of covariance $bI$, $B:=W_0-W_{-T}$, $G:=N+B$, $X=Z+G$ and $h_0(X):=\E[M(Y')\mid X]$. Then $\log h_0$ is $3u$-Lipschitz, $\E[h_0(X)^2]\le e^{Cp}$ and
\begin{equation}\label{eqn:pair_private_entropy}
 \E_G[\operatorname{Ent}_Z(h_0(Z+G))]\ge cp.
\end{equation}
The entropy in $Z$ is taken with the Gaussian vector fixed.
\end{lemma}
\begin{proof}
By Eq.~\eqref{eqn:pair_conc}, $B_Z(v)\le C(1+p v^q)$ for $v\ge0$. Indeed the absolute deviation is dominated in distribution by $C p^{1/q}(1+E)^{1/\alpha}$ for a unit exponential $E$, so Young's inequality bounds the exponent by $C p v^q+(1+E)/2$.
The Gaussian conditional log moment bound gives $B_Y(v)\le B_Z(v)+bv^2/2$, by integrating first in $N$ and using that the Gaussian average of a test is still $1$-Lipschitz. Also $B_Y(v)\ge B_Z(v)$ by the contraction carrying the Gaussian convolution back to its log-concave input. To see this last fact write $\rho_r$ for the density with noise variance $r>0$. The velocity $-\nabla\log\rho_r/2$ solves the continuity equation for $\partial_r\rho_r=\Delta\rho_r/2$. On every compact interval in $r>0$ it is Lipschitz, so its flow transports the densities by change of variables. Convexity of $-\log\rho_r$ gives a contractive inverse from $b$ to $r<b$. Along $r\downarrow0$ these inverse maps have a locally uniform subsequential limit since their values at zero are bounded by the two first absolute moments. The limit has the desired pushforward law.

The optimum in Lemma~\ref{lem:pair_flow} is at least $p-uR$, since each envelope changes its test by at most $R/2$. Thus for $F:=I_R f$,
\[
 L_*:=\log\E[e^{u(F(Y)-\E[F(Y)])}]\ge p-uR,\qquad
 \E[M(Y')^2]\le \exp(B_Z(2u)+2bu^2-2L_*).
\]
Here $S_R f\ge F$, and $Y'$ has the same law as $Y$. Restrict $\beta$ by $uR\le p/16$ and $\beta\le1$. Fix a sufficiently small $r\in(0,1/2)$ independently of $\beta$ so that $B_Y(ru)\le C(1+p r^q u^q)+br^2u^2/2\le rp/8$ for large $p$. Convexity of the log moment of $F(Y)-\E[F(Y)]$, comparing the derivative at $u$ with the secant from $ru$, gives
\[
 \operatorname{Ent}(M(Y'))\ge\frac{r L_*-B_Y(ru)}{1-r}\ge 3rp/4.
\]
Conditional Jensen gives a second moment at most $e^{Cp}$ for $h_0(X)$ and its conditional means. Lemma~\ref{lem:pair_observation} bounds the $L^1$ distance between $h_0(X)$ and $M(Y')$, and between $\E[h_0(X)\mid B]$ and one, by $C e^{-c\lambda}$. Hence $\operatorname{Ent}(h_0(X))\ge rp/2$ and $\operatorname{Ent}(\E[h_0(X)\mid B])=o(1)$. Indeed clip the arguments of $x\log x$ to $[e^{-Dp},e^{Dp}]$ with $D>4(C+1)$. The clipped function has Lipschitz constant $1+Dp$, and the error at the two ends is bounded by $2Dp e^{-Dp}+C'e^{-Dp/2}x^2$. Here $\lambda/\log p\to\infty$.

Lemma~\ref{lem:pair_log_lip} gives the claimed Lipschitz constant. Hence $Q(g):=\E_Z[h_0(Z+g)]$ also has $3u$-Lipschitz logarithm. Conditioning on $B$ and applying Gaussian log-Sobolev in $N$ gives
\[
 \operatorname{Ent}(Q(G))=\operatorname{Ent}(\E[h_0(X)\mid B])+\E_B[\operatorname{Ent}_N(Q(B+N))]
 \le o(1)+9u^2 b/2.
\]
Take $\beta$ sufficiently small that $9u^2 b/2\le rp/8$. Subtracting this marginal entropy from $\operatorname{Ent}(h_0(X))$ proves Eq.~\eqref{eqn:pair_private_entropy}.
\end{proof}

\begin{lemma}\label{lem:pair_log_lip}
For $M$ from Lemma~\ref{lem:pair_observation}, $h_0(x)=\E[M(Y')\mid X=x]$ has a version with $3u$-Lipschitz logarithm.
\end{lemma}
\begin{proof}
Given $X=x$, the law of $Y$ has density proportional to $\rho(y)e^{-|x-y|^2/(2T)}$. The Brownian bridge after removing the linear path to $x-y$ is independent of $x,y$. For two observations $x_1,x_2$ couple the two conditional initial positions with $|y_1-y_2|\le|x_1-x_2|$. Indeed run their Langevin equations with common noise, drift $-s(y)-(y-x_i)/T$ and diffusion coefficient $\sqrt2$ from one common point. The distance has upper derivative at most $(-|y_1-y_2|+|x_1-x_2|)/T$ when positive. Each marginal converges to its stationary law by the same contraction applied against a stationary trajectory. Take a weak subsequential limit of the pairs to get the asserted coupling.

Use one common bridge in the two paths. The difference of their additive driving functions is linear with terminal difference $(x_1-y_1)-(x_2-y_2)$. By monotonicity of $s$, the final distance is at most
$|y_1-y_2|+|(x_1-y_1)-(x_2-y_2)|\le 3|x_1-x_2|$.
Since $\log M$ is $u$-Lipschitz, comparison of the expectations in both directions proves the assertion. All integrals are finite by linear growth of the drift and exponential moments of the input and bridge supremum.
\end{proof}

\subsection{The score at earlier observations}
\begin{lemma}\label{lem:flat_score_density_construction}
Under the hypotheses of Lemma~\ref{lem:pair_entropy}, assume in addition that whenever $f$ is a positive locally Lipschitz function with finite second moment and the right-hand side is finite, we have
\begin{equation}\label{eqn:pair_input}
 \operatorname{Ent}_Z(f^2)\le Cp\E[|\nabla f(Z)|^2+|\nabla f(Z)|^q/f(Z)^{q-2}] .
\end{equation}
Then there are variances $V\asymp p^{q+3}$ and densities satisfying Eqs.~\eqref{eqn:pair_size} and~\eqref{eqn:pair_flat}. One may also take $\log V/\log p\to\infty$.
\end{lemma}
\begin{proof}
Keep $b=\beta p$ and $\lambda=b/\sigma^2$. For fixed $\alpha$ we have $\lambda/\log p\to\infty$ since $\sigma\le p^{1/q}$ and $q>2$. Take $T:=p^{q+3}$ for the first assertion and $T:=e^{\kappa\lambda}$ for the second. For any sufficiently small fixed $\kappa>0$, both choices satisfy $p^{q+3}\le T\le e^{\kappa\lambda}$ for all sufficiently large $p$. Take a time $t\in[T,2T]$ from Lemma~\ref{lem:pair_lower_flow} and the likelihood $h_0$ of Lemma~\ref{lem:pair_entropy} at time $t$. With $N_*$ an independent standard Gaussian put
\[
 h_r(x):=\E[h_0(x+\sqrt r N_*)],\qquad
 g_r:=\nabla\log h_r,\qquad X^{(r)}:=X_{b+t-r}.
\]
By Lemma~\ref{lem:initial_smoothing_flatness}, at $d:=e^{-c_4\lambda}$ we have
\begin{equation}\label{eqn:pair_tiny}
 \E[h_d(X^{(d)})g_d(X^{(d)})^\top U_b(X_b)g_d(X^{(d)})]\le e^{-c_5 \lambda},
\end{equation}
where $c_4,c_5>0$ are independent of $\kappa$. By Lemma~\ref{lem:heat_evolution_flatness}, some $r\asymp p$ gives Eq.~\eqref{eqn:pair_size} for $V:=b+t-r$ and $h:=h_r$ while preserving Eq.~\eqref{eqn:pair_tiny} with $r$ in place of $d$.

Write $s_b=-\nabla\log\rho_b$ and $H_j=-\nabla^2\log\rho_j$. Differentiating the Gaussian convolution on the density at time $b$ gives
\[
 H_V(X)=\E[H_b(X_b)\mid X]-\operatorname{Cov}(s_b(X_b)\mid X)
 \preceq \E[H_b(X_b)\mid X].
\]
Multiplying by $Vh(X)g(X)g(X)^\top$ and taking expected traces costs at most $V/b$ in passing from $U_b$ to $U_V$. Since $V=b+t-r\asymp T$, choosing $11\kappa<c_5/2$ gives $(V/b)e^{-c_5\lambda}\le V^{-10}\le 1/p$ for large $p$. This gives Eq.~\eqref{eqn:pair_flat} at $V$.

For every $0<s<V$ one has
\begin{equation}\label{eqn:pair_back}
 \E[U_s(X_s)\mid X]\preceq U_V(X).
\end{equation}
Indeed $m_s(y)=\E[Z\mid X_s=y]$ has derivative $D_s=I-U_s$ between zero and $I$. Given $X$, the law of $X_s$ is a Gaussian of variance $V-s$ multiplied by a log-concave factor and normalized. The Poincar\'e estimate for strongly log-concave measures used in Lemma~\ref{lem:pair_bridge} applied to the components of $m_s$ in each direction gives
\[
 V(I-U_V(X))=\E[sD_s(X_s)\mid X]+\operatorname{Cov}(m_s(X_s)\mid X)
 \preceq\E[sD_s(X_s)+(V-s)D_s(X_s)^2\mid X].
\]
Use $D_s^2\preceq D_s$ to get Eq.~\eqref{eqn:pair_back}. Conditioning on $X$ is unchanged by the tilt. This proves Eq.~\eqref{eqn:pair_flat} at every earlier time.
\end{proof}

\begin{lemma}\label{lem:pair_lower_flow}
With the notation of Lemma~\ref{lem:flat_score_density_construction}, use $Y\sim\rho_b$ independent of $W$ and put
\[
 F_j:=I_R(f\circ\Phi_j),\qquad w_j:=\nabla F_j,\qquad
 a_j:=e^{uF_j}/Z_*,\qquad D_j:=W_0-W_{-j},
\]
where $f$ is the maximizer of Lemma~\ref{lem:pair_flow}. There is $c_3>0$ independent of sufficiently small fixed $\kappa>0$ such that some $t\in[T,2T]$ satisfies
\begin{align}
 \E[|a_t(Y)-h_0(Y+D_t)|]&\le e^{-c_3\lambda},\label{eqn:pair_approx}\\
 \E[a_t(Y)w_t(Y)^\top U_b(Y)w_t(Y)]&\le e^{-c_3\lambda}.\label{eqn:pair_initialflat}
\end{align}
Here $h_0(Y+D_t)=\E[a_0(\Phi_t Y)\mid Y+D_t]$.
\end{lemma}
\begin{proof}
Lemmas~\ref{lem:pair_flow} and~\ref{lem:pair_observation} give, uniformly through $2T$,
\[
 0\le\E[a_j(Y)-a_0(\Phi_j Y)]\le C e^{-c\lambda},\qquad
 \E[|a_0(\Phi_j Y)-\E[a_0(\Phi_j Y)\mid Y+D_j]|]\le C e^{-c\lambda}.
\]
The first difference is pointwise nonnegative by contraction. This proves Eq.~\eqref{eqn:pair_approx} at any such time.

The lower envelope satisfies
\[
 \E[a_t(Y)]-1=\frac u2\int_0^t\E[a_j(Y)w_j(Y)\cdot
       (s(Y)-s(Y-R w_j(Y)))]\d j .
\]
Indeed translate to $z=y+D_j$. The translated test is transported by velocity $s(z-D_j)/2$, and the optimizer for the infimum at a differentiability point is $z-R w_j$. Its time derivative contributes $-u a_j w_j\cdot s(y-R w_j)/2$. The Laplacian on the translated density contributes $u a_j w_j\cdot s(y)/2$ by integration by parts, and the stochastic integral has mean zero. These identities follow by the translated envelope calculation of Lemma~\ref{lem:pair_flow_identity}. The extra exponential factor is integrable under cutoff removal by the Lipschitz bound, linear drift growth and the finite exponential moments of the input and Brownian supremum in each fixed dimension and finite time.

The integrand is nonnegative. Choose $t\in[T,2T]$ where the expectation inside the integral is at most $C e^{-c\lambda}/T$. For $w=w_t(y)$ and $q(a)=w^\top U_b(y-aw)w$, Gaussian differentiation bounds $|q'(a)|\le C/\sqrt b$ since the centered posterior third moment in direction $w$ is at most $C b^{3/2}$ by the tilted covariance bound. The integral of $q$ over $[0,R]$ equals $b w\cdot(s(y)-s(y-Rw))$. Average over $[0,e^{-c'\lambda}]$ with $c'$ smaller than the decay exponent and use $\E[a_t(Y)]\le2$. This proves Eq.~\eqref{eqn:pair_initialflat} with a fixed reduced exponent.
\end{proof}

\subsection{Differentiating an initial Brownian increment}
\begin{lemma}\label{lem:initial_smoothing_flatness}
For some fixed $c_4,c_5>0$, the time $t$ of Lemma~\ref{lem:pair_lower_flow} satisfies Eq.~\eqref{eqn:pair_tiny} with $d=e^{-c_4\lambda}$.
\end{lemma}
\begin{proof}
Decompose the Brownian motion on its first interval $[-t,-t+d]$ into the increment $J\sim N(0,dI)$ and its independent bridge. Freeze $Y$, this bridge and all later increments. Write $a=a_t(Y)$ and $b_*=h_0(Y+D_t)$. We compare derivatives with respect to $J$. If $K_{r,s}$ denotes the spatial derivative of the flow between times $r,s$ measured from $-t$, evaluated on a trajectory starting at the minimizing point, then
\[
 \|K_{r,s}\|_{\rm op}\le1,\qquad
 \|I-K_{0,j}\|_{\rm op}\le j/(2b),\qquad
 D_J\Phi_t=d^{-1}\int_0^d K_{j,t}\d j .
\]
The last formula follows by inserting a linear change of path on the first interval. From $K_{0,t}=K_{j,t}K_{0,j}$ the two input derivatives of the flow differ by at most $d/(4b)$. Consequently
\begin{equation}\label{eqn:pair_deriv}
 |\nabla_J a-u a w_t(Y)|\le u a d/(4b).
\end{equation}
For the nonsmooth test, the minimizer $x$ is unique at points of differentiability with respect to $Y$. The function $f\circ\Phi_t$ has a smooth lower touching quadratic at $x$ with gradient $w_t$. Since the flow is a diffeomorphism, $f$ has a lower supporting differential there after transport. Equivalently change the minimization variable to $\Phi_t(x)$, keeping $f$ fixed. The envelope derivative in $J$ uses the covector $K_{0,t}^{-\top}w_t$ at the output. It has norm at most one by the Lipschitz bound on $f$ and the lower touch. This proves Eq.~\eqref{eqn:pair_deriv} almost everywhere.

We now bound the averaged derivative error independently of the dimension. For either $b_*$ or $a$ the logarithm is $3u$-Lipschitz in $J$, by contraction under changing the linear input or by Lemma~\ref{lem:pair_log_lip}. For either weight $U$ and each unit vector $e$ fixed given the frozen variables,
\[
 \E_J[(e\cdot J)^2U]\le C d \E_J[U].
\]
Indeed Gaussian integration by parts bounds the left side by $d\E_J[U]+3ud\E_J[|e\cdot J|U]$, and Cauchy--Schwarz gives the estimate for $d\le1$. Put $m=\E_J[b_*]$, $m'=\E_J[a]$, $r_*=\E_J[|a-b_*|]$. Gaussian integration by parts again, in the direction of the resulting mean vector, gives
\[
 |\E_J[\nabla_J(b_*-a)]|\le C\sqrt{(m+m')r_*/d}.
\]
Applying $U_b(Y)^{1/2}$ to $\E_J[\nabla_J b_*] =m g_d(Y+D_t-J)$ and using Eq.~\eqref{eqn:pair_deriv} gives
\[
 m|U_b(Y)^{1/2}g_d|\le
 u\E_J[a|U_b(Y)^{1/2}w_t|]+Cu m'd/b+C\sqrt{(m+m')r_*/d}.
\]
Average and use Cauchy--Schwarz and Eqs.~\eqref{eqn:pair_approx} and~\eqref{eqn:pair_initialflat}. The resulting bound is $C(e^{-c_3\lambda/2}+d/b+d^{-1/2}e^{-c_3\lambda/2})$. Choose $0<c_4<c_3/2$. Since the scores stay bounded, the same exponential bound holds with the norm on the left squared. The remaining sum of increments has variance $t-d$ and is independent of $Y$, proving Eq.~\eqref{eqn:pair_tiny}.
\end{proof}

\begin{lemma}\label{lem:heat_evolution_flatness}
For small fixed $\delta>0$ there is an $r\in[\delta p/2,\delta p]$ which satisfies Eq.~\eqref{eqn:pair_size} for $V=b+t-r$, $h=h_r$, as well as Eq.~\eqref{eqn:pair_tiny} with $r$ in place of $d$.
\end{lemma}
\begin{proof}
Write $K_0$ for either $I$ or $U_b(X_b)$ and put
$J_{K_0}(r):=\E[h_r(X^{(r)})g_r(X^{(r)})^\top K_0 g_r(X^{(r)})]$. Then
\[
 J_{K_0}'(r)=-\E[h_r(X^{(r)})\tr[(Dg_r)^\top K_0(Dg_r)]],
\]
with the fields evaluated at $X^{(r)}$. Condition on $X_b$ and differentiate using the forward heat equation for $h_r$ and the backward heat equation for the remaining increment density. The terms linear in $\nabla g_r$ cancel by $\partial_r g_r=\Delta g_r/2+(Dg_r)g_r$. Differentiation on compact subintervals of $(0,t)$ is justified by Gaussian differentiation and the $3u$-Lipschitz bound on $\log h_0$. Indeed positive smoothing preserves this bound and bounds every derivative of fixed order of $h_r$ divided by $h_r$ in each fixed dimension on these subintervals, by comparison with $e^{\pm3u\sqrt r|N_*|}$. Since $J_I(d)\le9u^2$, integration from $d$ and averaging yield the Jacobian bound at some indicated $r$. Monotonicity for $K_0=U_b(X_b)$ preserves Eq.~\eqref{eqn:pair_tiny}.

The likelihood $h_r(X^{(r)})$ is the conditional mean of $h_0(X_{b+t})$ given $Z$ and $B_{b+t-r}$, hence has mean one and no larger second moment. The loss of total entropy is at most $9u^2 r/2$ by conditional Gaussian log-Sobolev in the removed increment. The entropy of the Gaussian marginal, obtained by averaging over $Z$, cannot increase by conditional Jensen. Thus for small fixed $\delta$, the conditional entropy in Eq.~\eqref{eqn:pair_private_entropy} at the remaining variance is at least $c'p$. Apply Eq.~\eqref{eqn:pair_input} to $f(z)=\sqrt{h_r(z+B_V)}$ at fixed $B_V$ and integrate. Since $|g_r|\le3u$, the right side is at most $C'p J_I(r)$. All integrals are finite by the Lipschitz bound on the logarithm and exponential integrability in fixed dimension. This proves the lower bound in Eq.~\eqref{eqn:pair_size}.
\end{proof}

\begin{lemma}\label{lem:pair_relative_displacement}
Let $Z\sim\mu$ be as in Theorem~\ref{thm:dimension_free_profile_and_entropy}. Use the notation of Lemma~\ref{lem:score_flatness_incompatibility}. Put $\phi_b:=-\log\rho_b$ and
\[
 B_b(y,h):=\phi_b(y+h)-\phi_b(y)-\nabla\phi_b(y)\cdot h .
\]
For $0<r<b$ and every $y,h$,
\[
 B_b(y,h)\le\E[B_r(X_r,h)\mid X_b=y]\le (b/r)B_b(y,h).
\]
For $R>0$ let $|w|\le1$ with $y+Rw(y)$ almost everywhere the gradient of a convex function. Put $a:=a_\alpha(\mu)$ and $\Lambda:=b/(a^2+a^\alpha R^{2-\alpha})$. There are absolute constants $c,C>0$ such that
\[
 |\E[w(X_b)]|^2\le \frac{Cb}{R^2}\E[B_b(X_b,Rw(X_b))]
       +Ce^{-c\Lambda}\E[|w(X_b)|^2].
\]
In particular, for $p,K,A\ge1$, $b:=K^2a^2p^{(2-\alpha)/\alpha}$ and $R:=A\sqrt{bp}$, one has $\Lambda\ge K^\alpha/(1+A)$.
\end{lemma}
\begin{proof}
Put $s_r:=\nabla\phi_r$. For fixed $y,h$ set $F(r):=P_{b-r}(\rho_r B_r(\cdot,h))(y)$, where $P_t$ denotes convolution with $\gamma_t$. Then
\begin{align*}
 (\partial_r-\Delta/2)\phi_r&=-|s_r|^2/2,\\
 (\partial_r-\Delta/2)s_r&=-(Ds_r)s_r,\\
 F'(r)&=-P_{b-r}(\rho_r|s_r(\cdot+h)-s_r|^2)(y)/2,
\end{align*}
where the first identity follows from the heat equation for $\rho_r$, the second by spatial differentiation and the third by the product rule. Indeed the operator on $B_r$ after factoring out $\rho_r$ is $\partial_r-\Delta/2+s_r\cdot\nabla$. The terms linear in $h$ cancel since $Ds_r$ is symmetric. On compact positive variance intervals $s_r$ grows at most linearly. Spatial cutoffs can be removed since $0\le B_r\le |h|^2/(2r)$ and $|\nabla_y B_r|\le2|h|/r$.

The Hessian in $h$ lies between zero and $I/r$. Evaluating the quadratic upper bound at $h-r\nabla_h B_r$ gives $|\nabla_h B_r|^2\le 2B_r/r$. Hence $-F(r)/r\le F'(r)\le0$. Comparing $F(r)$ and $rF(r)$ with their limits at $b$ and dividing by $\rho_b(y)$ proves the first assertion.

Rescale space by $1/\sqrt b$ as in Lemma~\ref{lem:pair_monotone}. Put $\eta:=a/\sqrt b$, $B:=R/\sqrt b$, $v(y):=B w(\sqrt b y)$ and $r:=\eta^2+\eta^\alpha B^{2-\alpha}=1/\Lambda$. For $r\ge1/4$ the result follows from Jensen's inequality. Otherwise use $U_r,V_r$ of Lemma~\ref{lem:pair_monotone} and $P_{r,t}$ of Lemma~\ref{lem:pair_doubling} for the rescaled source. For $0\le t\le1/2$ we have
\[
 U_r(t,x)\le Cr(V_r(t,x)+P_{r,t}(x)),
\]
by Lemma~\ref{lem:pair_displacement_entropy}, since $U_r\le B^2$. We check uniformity for all $q>2$. Lemma~\ref{lem:poincare_normalization} and variance decomposition give $C_P(\nu_r)\le Cr$. For $|e|=1$ and $l\ge0$,
\[
 \log\int e^{l e\cdot z}\d\nu_r(z)\le Cr l^2+(C\eta l)^q.
\]
For $\eta l\le1/2$ use centering and Taylor's inequality with remainder $x^2e^{|x|}/2$ for the exponential, and otherwise use Young's inequality. The directional assumption bounds the absolute exponential moment of the normalized projection at one by an absolute constant. In the entropy test of that lemma take $l:=c\min\{|m|/r,|m|^{\alpha-1}/\eta^\alpha\}$ for $m\ne0$. Then $rl^2\le c l|m|$ and $(C\eta l)^q\le C^q c^{q-1}l|m|$, so $c$ may be absolute.

Let $N_t$ be standard Brownian motion, $D:=\E[B_b(X_b,Rw(X_b))]$ and $U(t):=\E[U_r(t,N_t)]$. Then
\[
 U'(t)=\E[V_r(t,N_t)],\qquad \E[P_{r,t}(N_t)]\le D/r,
\]
where the identity follows from the backward heat equation as in Lemma~\ref{lem:pair_doubling} and the inequality follows from the first assertion conditioned on the final observation, with displacement $v$ at that observation. Thus $U(t)\le Cr U'(t)+CD$. It follows that
\begin{align*}
 B^2|\E[w(X_b)]|^2&\le U(0)\\
 &\le CD+e^{-1/(2Cr)}U(1/2)\\
 &\le CD+e^{-1/(2Cr)}B^2\E[|w(X_b)|^2],
\end{align*}
where the first step follows from Jensen's inequality, the second by integrating the differential inequality and the third by conditional Jensen for the remaining Gaussian increment. Divide by $B^2$. The last assertion follows by substituting $R=AKap^{1/\alpha}$.
\end{proof}

\begin{lemma}\label{lem:pair_path_entropy}
With the notation of Lemma~\ref{lem:pair_relative_displacement}, fix $u,b>0$ and $R\ge Aub$ for a sufficiently large absolute $A$. Write $\rho:=\rho_b$, $s:=\nabla\phi_b$ and put
\[
 \mathcal B:=\sup_{\operatorname{Lip}(f)\le1}
 \{\log\int e^{uI_R f}\d\rho-u\int S_R f\d\rho\}.
\]
Use the envelopes and flow of Lemma~\ref{lem:pair_flow}. For any $1$-Lipschitz $f$ put $f_t:=f\circ\Phi_t$ and
\begin{align*}
 L_t&:=\int S_R f_t\d\rho, & Z_t&:=\int e^{uI_R f_t}\d\rho, & \d\pi_t&:=e^{uI_R f_t}\d\rho/Z_t,\\
 G_t&:=\mathcal B-\log Z_t+uL_t, & A_t&:=\int e^{u(I_R f)(\Phi_t y)}\d\rho(y), & l_t&:=\log(Z_t/A_t).
\end{align*}
Write $w_t^+:=\nabla S_R f_t$, $w_t^-:=\nabla I_R f_t$, $m_t^+:=\E_\rho[w_t^+]$, $m_t^-:=\E_{\pi_t}[w_t^-]$ and
\begin{align*}
 j_t^+&:=\int w_t^+(y)\cdot(s(y+Rw_t^+(y))-s(y))\d\rho(y),\\
 j_t^-&:=\int w_t^-(y)\cdot(s(y)-s(y-Rw_t^-(y)))\d\pi_t(y).
\end{align*}
Let $P$ be the law of $B_t:=W_0-W_{-t}$ on $[0,T]$, $h_T:=A_T/Z_0$, $\d Q_T:=h_T\d P$ and
\[
 \frac{\d\widehat Q_T}{\d P}:=\exp(u\int_0^T m_t^-\cdot\d B_t-(u^2/2)\int_0^T|m_t^-|^2\d t).
\]
For $\delta:=Ce^{-c\Lambda}$ with absolute constants and every $T>0$,
\begin{align*}
 \log\E_P[h_T^2\exp(2G_T+2l_T+(u/2)\int_0^T j_t^+\d t)]&\le 2G_0+2\delta u^2 T,\\
 D(Q_T\Vert P)+\E_{Q_T}[2G_T+2l_T+(u/2)\int_0^T j_t^+\d t]&\le 2G_0+2\delta u^2 T,\\
 D(\widehat Q_T\Vert P)/2+\E_{\widehat Q_T}[G_T+(u/4)\int_0^T(j_t^++j_t^-)\d t]&\le G_0+\delta u^2 T .
\end{align*}
\end{lemma}
\begin{proof}
Stationarity gives $\E_P[h_T]=1$. We have $G_t,l_t\ge0$ by the definition of $\mathcal B$ and the envelope comparison in Lemma~\ref{lem:pair_flow}. Both $j_t^\pm$ lie in $[0,R/b]$. The translated envelope calculation of Lemmas~\ref{lem:pair_flow_identity} and~\ref{lem:pair_lower_flow} gives
\[
 \d L_t=m_t^+\cdot\d B_t-j_t^+\d t/2,\qquad
 \d Z_t/Z_t=u m_t^-\cdot\d B_t+u j_t^-\d t/2.
\]
Indeed for the lower envelope the optimizer is $y-Rw_t^-(y)$ almost everywhere. Differentiating the translated density gives the Brownian coefficient $uZ_t m_t^-$ by integration by parts. The calculation only uses contraction, bounded $Ds$ and exponential integrability on finite time intervals.

The map $y+Rw_t^+(y)$ is a convex gradient almost everywhere. By Lemma~\ref{lem:pair_relative_displacement} and $B_b(y,h)\le h\cdot(s(y+h)-s(y))$,
\[
 u^2|m_t^+|^2\le u j_t^+/4+\delta u^2 .
\]
Put $M_T:=\int_0^T m_t^+\cdot\d B_t$. We have
\begin{align*}
 \log h_T+G_T+l_T
 &=G_0+u M_T-(u/2)\int_0^T j_t^+\d t\\
 &\le G_0+u M_T-u^2\langle M\rangle_T+\delta u^2 T-(u/4)\int_0^T j_t^+\d t,
\end{align*}
where the first step uses the identity for $L_t$ and the second the estimate on $m_t^+$. Multiply the inequality by two and exponentiate both sides. Then use the exponential martingale at $2u$. Jensen's inequality under $Q_T$ gives the second assertion.

Write $N_t:=\d\widehat Q_t/\d P$ on the increments up to $t$. The drift of $N_tG_t$ divided by $N_t$ is
\begin{align*}
 &-u(j_t^++j_t^-)/2-u^2|m_t^-|^2/2+u^2m_t^+\cdot m_t^-\\
 &\qquad\le -u(j_t^++j_t^-)/2-u^2|m_t^-|^2/4+u^2|m_t^+|^2\\
 &\qquad\le -u(j_t^++j_t^-)/4-u^2|m_t^-|^2/4+\delta u^2,
\end{align*}
where the drift follows from It\^o's product rule, the first inequality from Young's inequality and the second from the bound on $m_t^+$. The drift of $N_t\log N_t$ is $u^2N_t|m_t^-|^2/2$. Integrating the sum of the first drift and half the second proves the last assertion. The stochastic integrals have mean zero on bounded intervals since $|m_t^\pm|\le1$, $j_t^\pm\le R/b$ and $N_t$ has bounded moments of every fixed order there.
\end{proof}

\begin{lemma}\label{lem:pair_block_entropy}
Use Lemma~\ref{lem:pair_path_entropy} with $R:=Aub$ and a maximizer $f$ of $\mathcal B$. Put $M_0(y):=e^{u I_R f(y)}/Z_0$, $D_*:=\operatorname{Ent}_\rho(M_0)$ and, for $v,l>0$,
\[
 \mathcal C_v(l):=\sup_{h>0,\ \operatorname{Lip}(\log h)\le l}
 \frac{\E_G[\operatorname{Ent}_Z(h(Z+G))]}{\E[h(Z+G)]},
 \qquad G\sim\gamma_v
\]
with $G$ independent of $Z$. For an absolute $c_0>0$ set $L:=e^{c_0\Lambda}$, $V:=bL$ and $m:=\lceil L^5\rceil$. Then for every $0<\theta<1$,
\[
 \mathcal C_{b+V}(3u)\ge D_*-Cbu^2,\qquad
 D_*\ge \frac{\theta(B_Z(u)-uR)-B_Z(\theta u)-b\theta^2u^2/2}{1-\theta},
\]
where $B_Z$ is defined in Lemma~\ref{lem:pair_entropy} and $C$ is absolute.
\end{lemma}
\begin{proof}
The compactness argument of Lemma~\ref{lem:pair_flow} gives a maximizer. For $Y\sim\rho$ let $J(v):=\log\E[e^{v(I_R f(Y)-\E[I_R f(Y)])}]$. Then
\begin{align*}
 D_*&=uJ'(u)-J(u)\\
 &\ge (\theta J(u)-J(\theta u))/(1-\theta)\\
 &\ge (\theta\mathcal B-B_Y(\theta u))/(1-\theta),
\end{align*}
where the first step follows by differentiation, the second by convexity and the third by $I_R f\le S_R f$ and $\operatorname{Lip}(I_R f)\le1$. The contraction and Gaussian comparison in the proof of Lemma~\ref{lem:pair_entropy} give $B_Z(v)\le B_Y(v)\le B_Z(v)+bv^2/2$. Each envelope changes its test by at most $R/2$, so $\mathcal B\ge B_Z(u)-uR$.

Run the stationary diffusion of Lemma~\ref{lem:pair_flow} on $[-2mV,0]$, writing $Y_j$ for its position at time $j$. Let $P$ be its law including the driving increments, $M:=M_0(Y_0)$ and $\d Q:=M\d P$. Put
\[
 g_r:=D\Phi_r(Y_{-r})^\top\nabla I_R f(Y_0),\qquad H:=Ds.
\]
The gradient exists almost surely since $Y_0$ has a density. The variational equation gives $g'_r=-H(Y_{-r})g_r/2$. Thus $|g_r|\le1$ and $\int_0^{2mV}g_r^\top H(Y_{-r})g_r\d r\le1$ by differentiating $|g_r|^2$. Split the interval into $m$ intervals of length $2V$. Choose one with expected integral under $Q$ at most $1/m$, and in its second half choose $t+V$ by averaging so that
\[
 \E_Q[g_{t+V}^\top H(Y_{-t-V})g_{t+V}]\le1/(mV).
\]
Put $\bar g:=V^{-1}\int_t^{t+V}g_r\d r$. Cauchy--Schwarz and $H^2\preceq H/b$ give
\[
 \E_Q[\sup_{t\le r\le t+V}|g_r-\bar g|^2]\le V/(4bm).
\]

Keep $Y:=Y_{-t-V}$, the driving increments from $-t-V$ to $-t$ with sum $D$, and the later increments $B$ from $-t$ to zero. These three inputs are independent under $P$. Put $S:=Y+D$, $h(B,S):=\E_P[M\mid B,S]$ and $\d Q':=h(B,S)\d P$. We claim that
\begin{align*}
 d:=D(Q\Vert Q')&\le \frac{u^2}2\E_Q[V|g_{t+V}-\bar g|^2+\int_t^{t+V}|g_r-\bar g|^2\d r]\\
 &\le u^2V^2/(4bm).
\end{align*}
For the first step condition on $(B,S)$. The reference law is the product of the Brownian bridge and the law with density proportional to $\rho(y)e^{-|S-y|^2/(2V)}$. At fixed sum and bridge the derivative of $\log M$ in $Y$ is $u(g_{t+V}-\bar g)$, since the sum of the increments changes by the opposite amount distributed uniformly in time. A change of driving velocity by $v_r$ at time $-r$ gives differential $u\int_t^{t+V}g_r\cdot v_r\d r$ by the variational equation. Projection onto velocities of integral zero subtracts the average. Lemma~\ref{lem:strong_log_sobolev} applied to the product after scaling $Y$ by $1/\sqrt V$ gives the first step. The second follows from the oscillation estimate.

More explicitly, take finitely many orthonormal modes of integral zero in $L^2([t,t+V],\R^n)$ and average $M$ over the remaining independent Gaussian coordinates. Differentiation in $Y$ and the retained modes commutes with this average. Conditional Cauchy--Schwarz bounds the resulting integrals of $|\nabla M|^2/M$ by the corresponding full integrals. Increasing to a complete basis gives the entropy bound by martingale convergence and lower semicontinuity. These calculations hold for almost every $(B,S)$. One may first smooth $I_R f$ by Gaussian convolution. The gradients converge almost everywhere at $Y_0$ and stay bounded by one. Cutoffs and passage to the limit are justified by the exponential moments of $|Y|$ and the Brownian maximum on the fixed interval, as in Lemma~\ref{lem:pair_bridge}.

For almost every $B$ the logarithm of $h(B,\cdot)$ is $3u$-Lipschitz. Indeed weak differentiation of the conditional integral gives
\[
 \nabla_S\log h(B,S)=u\E_Q[\bar g\mid B,S]+\frac{\E_Q[Y\mid B,S]-\E_P[Y\mid B,S]}{V}.
\]
Here the direct derivative changes $D$ at fixed $Y$ and bridge. The conditional relative entropy is at most $2Vu^2$ by the same product inequality, since
\[
 V|g_{t+V}-\bar g|^2+\int_t^{t+V}|g_r-\bar g|^2\d r\le V(2+2|\bar g|)\le4V.
\]
For a law $\nu$ as in Lemma~\ref{lem:strong_log_sobolev} with parameter $v$ and no added noise, every $l$-Lipschitz $F$ satisfies
\[
 |\E_\xi[F]-\E_\nu[F]|\le l\sqrt{2vD(\xi\Vert\nu)}.
\]
Indeed applying that lemma to $e^{zF/2}$ and integrating the derivative of $z^{-1}\log\E_\nu[e^{zF}]$ gives the centered log moment bound $vl^2z^2/2$. Test relative entropy with both signs and optimize in $z>0$. Applying this estimate to linear functions of $Y$ bounds the second term in the derivative by $2u$.

Write $Y=Z+N$ with $N\sim\gamma_b$ independent of $Z$ and the increments under $P$. Extend both tilts by the same densities. Put $G:=N+D$, $v:=b+V$ and $k(B,G):=\E_Z[h(B,Z+G)]$ at fixed $(B,G)$. Write $P_0,Q_0,Q'_0$ for the marginals on $(B,G)$. Then
\begin{align*}
 D(Q'_0\Vert P_0)&\le \E_Q[\log k(B,G)]+3u\sqrt{2vd}\\
 &\le D(Q_0\Vert P_0)+3u\sqrt{2vd}\\
 &\le 4\delta u^2mV+bu^2/2+3u\sqrt{2vd}.
\end{align*}
For the first step $Q,Q'$ agree on $(B,S)$. Under $Q'$ the conditional law of $G=S-Z$ is a reflected translate of the posterior of $Z$ with variance parameter $v$. Apply the preceding estimate to $\log k(B,\cdot)$, then average by the entropy chain rule and Jensen's inequality. The second step follows from nonnegativity of $D(Q_0\Vert Q'_0)$. For the third step retain the full driving path of length $t+V$ and $N$. The path marginal has entropy at most $2\delta u^2(t+V)$ by Lemma~\ref{lem:pair_path_entropy} since $G_0=0$. At fixed path the likelihood averaged in $Z$ has $u$-Lipschitz logarithm in $N$ by contraction, so Lemma~\ref{lem:strong_log_sobolev} bounds the additional entropy by $bu^2/2$.

By the entropy chain rule,
\[
 \E_{B,G}[\operatorname{Ent}_Z(h(B,Z+G))]=D_*-d-D(Q'_0\Vert P_0).
\]
The expectation uses $P$. Its left side is at most $\mathcal C_v(3u)$ by conditioning on $B$ and using $\E_P[h(B,S)]=1$. Since $d\le bu^2/(4L^3)$ and $mV\le2bL^6$, choosing $c_0$ small enough that $\delta L^6\le C$ proves the assertion.
\end{proof}

\begin{lemma}\label{lem:pair_block_curvature}
Use the interval and likelihoods $M,h$ in the proof of Lemma~\ref{lem:pair_block_entropy}. For $0\le r\le b/2$ write $Y=Y'+N_r$ with $Y'\sim\rho_{b-r}$ and $N_r\sim\gamma_r$ independent of each other and of the driving increments under the reference law. At fixed increments put
\[
 F_r(y):=\int M(y+x)\d\gamma_r(x),\qquad
 H_r(y):=\int h(B,y+D+x)\d\gamma_r(x),
\]
where $M$ is viewed as a function of the initial position. Write $P_r$ for the reference law of $Y'$ and the increments, $\d Q_r:=F_r(Y')\d P_r$, $\d Q'_r:=H_r(Y')\d P_r$ and
\[
 A_r:=\nabla\log F_r(Y'),\qquad W_r:=\nabla\log H_r(Y'),\qquad
 \mathcal R_\mu(u):=\sup_{\operatorname{Lip}(F)\le u}
 \frac{\operatorname{Ent}_\mu(e^F)}{\E_\mu[e^F|\nabla F|^2]},
\]
where the supremum is over positive denominators. For some $r\in[b/4,b/2]$,
\begin{align*}
 \E_{Q_r}[|A_r-W_r|^2]&\le 2u^2/L^3,\\
 \E_{Q_r}[W_r^\top U_{b-r}(Y')W_r]&\le 6u^2/L^3,\\
 \E_{Q_r}[|W_r|^2]&\ge (D_*-Cbu^2)_+/(2\mathcal R_\mu(u))-2u^2/L^3.
\end{align*}
\end{lemma}
\begin{proof}
For $0<r<b/2$ we have
\[
 \frac{\d}{\d r}D(Q_r\Vert Q'_r)=-\frac12\E_{Q_r}[|A_r-W_r|^2].
\]
Indeed $F_r,H_r$ solve the forward heat equation and $\rho_{b-r}$ solves the backward heat equation. The Hessian quadratic form of $x\log(x/y)$ is $x|\d x/x-\d y/y|^2$. Applying the product rule and integrating by parts gives the identity. At fixed increments the logarithms are $u$- and $3u$-Lipschitz, respectively, so exponential integrability permits spatial cutoffs and continuity at zero. Integrate first at fixed increments and use Tonelli for the nonnegative dissipation. The integral of each likelihood against $\rho_{b-r}$ is constant in $r$, so the same bounds give continuity of the averaged dissipation at positive $r$. The initial entropy is $d$. Averaging over $[b/4,b/2]$ gives the first bound since $8d/b\le2u^2/L^3$.

The upper comparison of Lemma~\ref{lem:pair_relative_displacement} at zero displacement gives $\E[U_{b-r}(Y')\mid Y]\preceq U_b(Y)$ by taking second directional derivatives. The conditional law here is unchanged at fixed $Y$ and increments under $Q$. Differentiating the convolution gives $A_r=\E_Q[u g_{t+V}\mid Y',\text{increments}]$. Thus
\begin{align*}
 \E_{Q_r}[A_r^\top U_{b-r}(Y')A_r]
 &\le u^2\E_Q[g_{t+V}^\top U_{b-r}(Y')g_{t+V}]\\
 &\le u^2\E_Q[g_{t+V}^\top U_b(Y)g_{t+V}]\\
 &\le bu^2/(mV),
\end{align*}
where the first step follows from conditional Jensen's inequality, the second from the conditional comparison and the third from the choice of $t+V$ and $U_b=bH$. The second assertion follows from $0\preceq U_{b-r}\preceq I$ and the first assertion.

Theorem~\ref{thm:dimension_free_profile_and_entropy} applied to $e^{F/2}$ gives $\mathcal R_\mu(u)\le 3C_P(\mu)/4+2^{-q}C_\alpha a^q u^{q-2}$. A zero denominator gives zero entropy by Poincar\'e. Averaging out $N_r$ costs at most $ru^2/2$ in entropy by Lemma~\ref{lem:strong_log_sobolev}. Write $Y'=Z+N_{b-r}$ with independent Gaussian noise. The marginal entropy of the path and $N_{b-r}$ is at most $4\delta u^2mV+(b-r)u^2/2$ by the path estimate and the Gaussian argument in Lemma~\ref{lem:pair_block_entropy}. The remaining conditional entropy in $Z$ is at most $\mathcal R_\mu(u)\E_{Q_r}[|A_r|^2]$ since $\operatorname{Lip}(\log F_r)\le u$. Hence
\[
 (D_*-Cbu^2)_+\le\mathcal R_\mu(u)\E_{Q_r}[|A_r|^2].
\]
Use $|A_r|^2\le2|W_r|^2+2|A_r-W_r|^2$ to conclude.
\end{proof}

\begin{lemma}\label{lem:pair_weighted_cutoff}
Use the assumptions of Theorem~\ref{thm:dimension_free_profile_and_entropy}. For $1\le D\le1/(2-\alpha)$ put
\[
 W(x):=\min\{\log(e+x),D\},\qquad
 a_*:=\sup_{z\ge\log 2}\frac{(z/W(z))^{1/q}}{h_\mu(z)}.
\]
For a positive locally Lipschitz $f\in L^2(\mu)$ put $k:=4/3$, $s:=\|f\|_{4/3}$, $g:=\min\{f,ks\}$, $m:=\E_\mu[g]$ and $r_*:=a_*|\nabla f|/f$. Then for an absolute $C$,
\[
 \operatorname{Ent}_\mu(f^2)\le \frac23\E_\mu[(2+g/s)(g-m)^2]
       +C^q\int_{f>ks} f^2 r_*^q W(r_*)\d\mu .
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:pair_profile} and dilation, $a_*<\infty$. Suppose the right side is finite and normalize $s=1$. Write $\Psi(u):=u\log u-u+1$, $T(x):=2(x+2)(x-1)^2/3$ and, for $x\ge k$, $l(x):=1+\log(x/k)$, $J(x):=x^2 l(x)$. For $0<x\le k$ we have $\Psi(x^2)\le T(x)$, since $T$ is the third Taylor polynomial at one and the fourth derivative is $-4/x^2$. For $x>k$,
\[
 \Psi(x^2)+4(x^2-k^2)/3\le T(k)+3(J(x)-J(k))-cJ(x)
\]
with an absolute $c>0$. Indeed the Taylor inequality is strict at $k$ and the derivative on the left is at most $2J'(x)$.

Put $v(t):=\mu(f>t)$ for $t\ge k$. We have
\[
 v(t)\le C a_*\mathcal I_\mu(v(t))(W(l(t))/l(t))^{1/q}.
\]
For $0<v(t)\le1/2$ use $v(t)\le t^{-4/3}$, $l(t)\le C\log(1/v(t))$ and monotonicity of $x/W(x)$. For $v(t)>1/2$ use symmetry, $1-v(t)\ge1-k^{-4/3}$ and boundedness of $l(t)$ in this range. For $R>k$ set $T_R:=\int_{f>k}J(\min\{f,R\})\d\mu$ and $L:=l(f)$ on $\{f>k\}$. Then
\begin{align*}
 T_R-J(k)v(k)&=\int_k^R J'(t)v(t)\d t\\
 &\le C a_*\int_k^R t l(t)^{1-1/q} W(l(t))^{1/q}\mathcal I_\mu(v(t))\d t\\
 &\le C\int_{k<f<R} f^2 r_* L^{1-1/q} W(L)^{1/q}\d\mu,
\end{align*}
where the first step follows by layer integration, the second from the bound on $v(t)$ and $J'(t)\le3tl(t)$, and the third from coarea.

For any fixed $A\ge1$, $x\ge0$ and $L\ge1$,
\[
 Ax L^{1-1/q}W(L)^{1/q}\le cL+(C_A x)^q W(x).
\]
Indeed if the first term does not suffice then $L\le(Ax/c)^q W(L)$ and the left side is at most $c(Ax/c)^q W(L)$. For $q\ge3$ we have $W(L)\le2$. For $2<q<3$, $W(L)\le C\sqrt L$ gives $L\le C_A(1+x)^6$, whence $W(L)\le C_A'W(x)$ by the common cap. Applying this estimate with $A$ three times the coarea constant gives
\[
 3(T_R-J(k)v(k))\le cT_R+C^q\int_{f>k} f^2 r_*^q W(r_*)\d\mu .
\]
Choose $c<1$ throughout. Thus $T_R$ has finite limit and the term $cT_R$ cancels upon integrating the scalar comparison and letting $R$ increase to infinity.

Put $d:=1-m$, $v:=\Var_\mu[g]$ and $\Delta:=\E_\mu[f^2-g^2]$. We have $0\le d\le1$ since $\E_\mu[f]\le1$. Also $v\ge1-\Delta-m^2$ since $\E_\mu[f^2]\ge1$. Consequently
\begin{align*}
 \E_\mu[T(g)]-\tfrac23\E_\mu[(2+g)(g-m)^2]
 &=\tfrac23 d((2+m)d-2v)\\
 &\le\tfrac23 d(2\Delta-md)\\
 &\le4\Delta/3,
\end{align*}
where the first step follows by expansion, the second from the lower bound on $v$ and the third from $0\le d\le1$. This cancels the integrated term $4(x^2-k^2)_+/3$. Use $\operatorname{Ent}_\mu(f^2)\le\E_\mu[\Psi(f^2)]$ and restore $s$ by homogeneity.
\end{proof}

\begin{lemma}\label{lem:pair_uniform_profile}
Under the assumptions of Theorem~\ref{thm:dimension_free_profile_and_entropy} put $\epsilon:=2-\alpha$ and
\[
 W(x):=\min\{\log(e+x),1/\epsilon,n^{\epsilon/2}\}.
\]
For an absolute $C$ and every $z\ge\log 2$,
\[
 K_{\mu,q}(z)\le (Ca)^q W(z).
\]
For every $1$-Lipschitz $F$ and $p\ge1$,
\[
 \Pr_\mu[|F-\E_\mu[F]|>Ca p^{1/\alpha}W(p)^{1/q}]\le2e^{-p}.
\]
\end{lemma}
\begin{proof}
By dilation take $a=1$. First we prove $K_{\mu,q}(z)\le C^q/\epsilon$. For $p>\log 2$ put $H:=h_\mu(p)$. The coordinate of Lemma~\ref{lem:minimizer_distance_coordinate} has mean $p-1+e^{-p}$, mass $e^{-p}$ at zero and Lipschitz constant at most $H$. Its centered norm of order $v:=\max\{2,p\}$ lies between $e^{-p/v}(p-1+e^{-p})$ and $CvH$ by Lemma~\ref{lem:poincare_normalization}. Thus $H\ge c$ uniformly.

Suppose the assertion fails. By Lemma~\ref{lem:pair_profile} the supremum of $K_{\mu,q}$ is finite for each law and exponent. Take a sequence with $p>\log 2$ at which the value is at least half the supremum and $(\epsilon p)^{1/q}/H\to\infty$. Put
\[
 \sigma:=\max\{1,H\},\qquad k:=p^{1/q}/\sigma,\qquad Z:=HX,\quad X\sim\mu .
\]
Then $\epsilon^{1/q} k\to\infty$, $p\to\infty$, $q=o(\log p)$ and $\epsilon k^\alpha\to\infty$, since $\epsilon k^\alpha=\epsilon^\epsilon(\epsilon^{1/q}k)^\alpha$. Also $a_\alpha(Z)\le\sigma$, $C_P(Z)\le C\sigma^2$, $h_Z(p)=1$ and $\sup_z K_{Z,q}(z)\le2p$. Integration of the reciprocal hazard as in Lemma~\ref{lem:pair_profile} gives Eq.~\eqref{eqn:pair_conc} with an absolute constant since $\int_0^l z^{-1/q}\d z=\alpha l^{1/\alpha}$. The same coordinate and the exponential tail integration of Lemma~\ref{lem:pair_entropy} give
\[
 B_Z(4)\ge p,\qquad B_Z(v)\le C+p(Cv)^q\quad(v\ge0).
\]
Indeed the lower bound uses the negative coordinate divided by $H$ on the original space. For the upper bound use Young's inequality with cost $(1+E)/2$ for a unit exponential $E$. Lemma~\ref{lem:pair_weighted_cutoff} at $D=1$ gives
\[
 \operatorname{Ent}_Z(f^2)\le Cp I_2(f)+C^q p I_q(f),
\]
where the integrals are for $Z$. Here $a_*^q\le2p$ and the first term of that lemma is at most $20\Var_Z[g]/9$.

Fix $u:=4$, $R:=Ab$, $b:=\beta p$ with $A$ sufficiently large and then $\beta>0$ sufficiently small. Put $\lambda:=b/\sigma^2=\beta k^2 p^{\epsilon/\alpha}$. We have $\lambda/(q\log p)\to\infty$. For $q\ge3$ use $\sigma^2\le p^{2/3}$, and for $q\le3$ use $p^{\epsilon/\alpha}\ge(\epsilon/\alpha)\log p$ and $\epsilon k^2\to\infty$. In Lemma~\ref{lem:pair_monotone},
\[
 \chi=A^\epsilon\beta^{1-\alpha}/k^\alpha=o(\epsilon).
\]
The constants in the quantitative estimate there can be taken absolute also for $q>3$. Indeed the entropy test was checked in Lemma~\ref{lem:pair_relative_displacement}, $3/4-1+\alpha/2\ge1/4$ in Lemma~\ref{lem:pair_doubling}, and the final geometric series has ratio $2^{-1/4}$. Thus the positive part in Lemma~\ref{lem:pair_monotone} vanishes eventually and $C/A\le1/(4u)$ can be imposed before choosing $\beta$.

We give the uniform estimates in the passage from Lemma~\ref{lem:pair_flow} to Lemma~\ref{lem:flat_score_density_construction}. The bounds on the drift, envelope errors and conditional variances in Lemmas~\ref{lem:pair_flow}--\ref{lem:pair_bridge} use only $u,A,\beta$ and the preceding displacement estimate. Thus their exponential errors hold through $2T$ for $T:=e^{\kappa\lambda}$ with sufficiently small fixed $\kappa>0$. For $Y:=Z+N$, $N\sim\gamma_b$ independent, we have $B_Y(v)\le C+p(Cv)^q+bv^2/2$. Choose a fixed $\theta\in(0,1/2)$ with $B_Y(\theta u)\le\theta p/8$ eventually for all $\beta\le1$, using $q\ge2$. Choose $\beta$ so that $uR\le p/16$ and $9u^2b/2\le\theta p/8$. The secant in Lemma~\ref{lem:pair_entropy} then gives endpoint entropy at least $3\theta p/4$. The log second moment is at most $C^q p=p^{1+o(1)}$. In the entropy comparison of that proof clip at $e^{\pm p^2}$. The error is at most
\[
 C p^2e^{-c\lambda}+C e^{-p^2/2+C^q p}=o(1).
\]
Consequently Eq.~\eqref{eqn:pair_private_entropy} holds with an absolute lower constant.

The arguments of Lemmas~\ref{lem:pair_lower_flow} and~\ref{lem:initial_smoothing_flatness} use only the preceding exponential errors, the $3u$ bound on the score and the posterior covariance bound. Thus Eq.~\eqref{eqn:pair_tiny} holds with a fixed rate independent of sufficiently small $\kappa$. In Lemma~\ref{lem:heat_evolution_flatness} the loss of conditional entropy on smoothing by variance $r$ is at most $9u^2r/2$. Average the Jacobian estimate there over $[c_1p,2c_1p]$ for small absolute $c_1>0$. At the selected variance use the bound on $\operatorname{Ent}_Z(f^2)$ above for $f=\sqrt{h(Z+B_V)}$ at fixed noise. With $g:=\nabla\log h$, $\d Q:=h(X_V)\d P$ and $\tau:=\E_Q[|g(X_V)|^2]$ this gives $cp\le C^q p\tau$. The comparison of $U_b$ with $U_V$ in Lemma~\ref{lem:flat_score_density_construction} costs at most $V/b$. Reducing $\kappa$ gives $V\asymp T$ and
\begin{align*}
 |g|&\le3u,\qquad \log\E_P[h(X_V)^2]\le C^q p,\qquad \tau\ge c^q,\\
 \E_Q[\|Dg(X_V)\|_{\rm HS}^2]&\le C/p,\qquad
 \E_Q[g(X_V)^\top U_s(X_s)g(X_V)]\le V^{-10}\quad(0<s\le V),
\end{align*}
where the bound at earlier times follows from Eq.~\eqref{eqn:pair_back}. In particular $\sigma^2/p=o(\tau)$, since $\tau$ is bounded below for $q\le3$ and $\sigma^2/p\le p^{-1/3}$ for $q\ge3$.

We check the overlap estimate for these parameters. Write $X:=X_V$, $s:=C_*\sigma^2$ as in Lemma~\ref{lem:score_flatness_incompatibility} and $Y:=X_s$. We have $\log V/(q\log p)\to\infty$. For either input $Z$ or $Y$ the Gaussian averaging argument of Lemma~\ref{lem:smoothed_likelihood_tail_and_second_moment} gives
\[
 \Pr[\log r>x]\le e^{-3x}\quad(x\ge p^{6q}),\qquad
 \E[r^2]\le e^{C p^{6q}}
\]
when the log cutoff $M\le p^5 V$ and the variance belongs to $[V/2,V]$. Indeed Eq.~\eqref{eqn:pair_conc} also holds for $Y$ by Gaussian concentration and $\sqrt s\le C p^{1/q}$. For $M\ge x$ the deviation below the median in that proof is at least $cx/\sqrt M$, whereas the deviation at depth $4x$ is at most $C p^{1/q}x^{1/\alpha}/\sqrt V$. Their ratio is at least $c(x/p)^{1/q}p^{-5/2}\to\infty$ uniformly. For $x>M$ the event is empty. Integration gives the second estimate.

Put $t:=p^4V$ and $\zeta:=p^{-4}$. For the projection $\Pi$ of Lemma~\ref{lem:pair_overlap}, every fixed $A_0>0$ and every unit vector $e$,
\[
 \Pr[|\Pi(X)e|\ge\zeta]\le e^{-A_0 t}
\]
eventually. Indeed on this event Lemma~\ref{lem:random_projection_directional_tail}'s fourth moment calculation gives conditional probability at least $c\zeta^4$ for $|e\cdot Z|\ge\zeta\sqrt V/2$. The unconditional probability is at most $2\exp(-c(\zeta\sqrt V/\sigma)^\alpha)$. If the claimed bound fails, the preceding second moment estimate applied to the normalized indicator of the event bounds this conditional probability averaged over the event by
\[
 \sqrt2\exp((C p^{6q}-c(\zeta\sqrt V/\sigma)^\alpha)/2)=o(\zeta^4),
\]
by Cauchy--Schwarz and $\log V/(q\log p)\to\infty$. This is a contradiction. In Lemma~\ref{lem:pair_overlap} use this cap estimate with $A_0>3(3(3u)^2+2)$. The threefold log cutoff is at most $p^5 V$ eventually. The two exponential moments there have logarithms at most $C(p^{6q}+t\zeta+1)\le CV$. Entropy duality therefore gives overlap at most $Cp^{-4}$ for every law of relative entropy at most $CV$.

Use $a(x),R(Y),\widehat Q$ from the proof of Lemma~\ref{lem:score_flatness_incompatibility}. In Lemma~\ref{lem:matrix_square_root_derivative_and_entropy} the entropy of $\tr[R(Y)]/\tau$ is at most $C^q p+2\log(1/\tau)+C=o(V)$ by the second moment. Also $\E_P[\|Da(X)\|_{\rm HS}^2]\le C(1/p+\tau)$ since $|g|\le3u$. Thus the conditional entropy after normalization is at most $CV(1/p+\tau)/\tau\le C'V$. The preceding overlap estimate applies to $\widehat Q$. The part of the score outside $\Pi$ contributes at most $CV^{-10}/\tau$ to the quadratic form in Lemma~\ref{lem:score_flatness_incompatibility}. The derivative estimate of Lemma~\ref{lem:matrix_square_root_derivative_and_entropy} therefore gives $\E_P[\|D\sqrt R(Y)\|_{\rm HS}^2]\le C/p$. With $M_*:=\E_P[\sqrt{R(Y)}]$ we obtain
\[
 \E_P[\|\sqrt{R(Y)}-M_*\|_{\rm HS}^2]\le C\sigma^2/p=o(\tau),\qquad
 \tr[M_*^2]=\tau-o(\tau).
\]
The first estimate is Poincar\'e and the second follows by expansion. The mean trace norm of $R(Y)-M_*^2$ is $o(\tau)$ by Cauchy--Schwarz. As $\E_P[U_s(Y)]\succeq3I/4$, the expected trace of $R(Y)U_s(Y)$ is at least $3\tau/4-o(\tau)$, contradicting the bound $V^{-10}$. This proves $K_{\mu,q}(z)\le C^q/\epsilon$.

For a fixed depth $z$ put $\epsilon':=\max\{\epsilon,1/\log(e+z)\}$, $\alpha':=2-\epsilon'$ and $q':=\alpha'/(\alpha'-1)$. We have $a_{\alpha'}(\mu)\le3$ by $|x|^{\alpha'}\le1+|x|^\alpha$ and Jensen's inequality. Hence
\[
 K_{\mu,q}(z)=z^{1-q/q'}K_{\mu,q'}(z)^{q/q'}
 \le (3C)^q z^{1-q/q'}(1/\epsilon')^{q/q'}
 \le (3Ce)^q/\epsilon',
\]
where the first step is the definition, the second uses the bound just proved at $\alpha'$ and the third uses $0\le1-q/q'=q(1/\alpha'-1/\alpha)\le q/\log(e+z)$.

Finally put $N:=n^{\epsilon/2}$. For $p\ge2$ apply Lemma~\ref{lem:optimized_dimension_factor} at depth $p+2$ to the coordinate divided by $H$. The exceptional mass is less than $e^{-p}$, so $p/H\le C(\sqrt{Np}+p^{1/\alpha})$. For $p\ge\max\{2,N\}$ this gives $p^{1/q}/H\le C N^{1/q}$ since $1/q-1/2\le0$. For smaller $p$ use $H\ge c$. Continuity gives the endpoint $\log 2$ and dilation restores $a$. For the tail bound, integrate $1/h_\mu$ from $\log 2$ to $p$ as in Lemma~\ref{lem:pair_profile}. Use $W(z)\le W(p)$ on this interval and Lemma~\ref{lem:poincare_normalization}(c) for the change of center.
\end{proof}

\begin{lemma}\label{lem:pair_weighted_energy}
Use $W$ and the assumptions of Lemma~\ref{lem:pair_uniform_profile}. Put $P:=C_P(\mu)$, $r:=a|\nabla f|/f$ and $I_j(f):=\int f^{2-j}|\nabla f|^j\d\mu$. For every positive locally Lipschitz $f\in L^2(\mu)$ with finite $I_2(f),I_q(f)$,
\[
 \operatorname{Ent}_\mu(f^2)\le(2+\delta_q(f))P I_2(f)+C^q\int f^2 r^q W(r)\d\mu ,
\]
where $C$ is absolute, $\delta_q(f):=0$ for $q\le3$ or $I_2(f)=0$, and otherwise
\[
 \delta_q(f):=\min\{2/9,48\sqrt2\sqrt P (I_q(f)/I_2(f))^{1/(q-2)}\}.
\]
Also for $s:=\|f\|_{4/3}$ and $D:=\{f\le4s/3\}$,
\[
 \operatorname{Ent}_\mu(f^2)\le\frac{20P}{9}\int_D|\nabla f|^2\d\mu+C^q\int_{D^c} f^2 r^q W(r)\d\mu .
\]
\end{lemma}
\begin{proof}
Lemma~\ref{lem:pair_uniform_profile} gives $a_*\le Ca$ in Lemma~\ref{lem:pair_weighted_cutoff} with cap $\min\{1/(2-\alpha),n^{(2-\alpha)/2}\}$. Since $W(Cx)\le C'W(x)$, the second term there is bounded by the stated integral on $D^c$ with an adjusted absolute constant. The first term is at most $20\Var_\mu[g]/9$. Poincar\'e applied to $g$ gives the restricted estimate.

For the first assertion assume $I_2(f)>0$, since otherwise $f$ is constant almost everywhere. The first term of Lemma~\ref{lem:pair_weighted_cutoff} is
\[
 2\Var_\mu[g]+\frac{2}{3s}\E_\mu[(g-s)(g-m)^2].
\]
For $q>3$ we have
\begin{align*}
 \frac{2}{3s}\E_\mu[(g-s)(g-m)^2]
 &\le \frac{2}{3s}\E_\mu[|g-m|^3]\\
 &\le \frac{2(3\sqrt2)^3}{3s}P^{3/2}\int_D|\nabla f|^3\d\mu\\
 &\le 48\sqrt2 P^{3/2} I_3(f)\\
 &\le 48\sqrt2 P^{3/2} I_2(f)^{(q-3)/(q-2)}I_q(f)^{1/(q-2)},
\end{align*}
where the first step uses $m\le s$, the second Lemma~\ref{lem:poincare_normalization}(b), the third $f\le4s/3$ on $D$ and the fourth H\"older's inequality with measure $f^2\d\mu$. Take the smaller bound. For $2<q\le3$ use $(g-m)_+^3\le(4s/3)^{3-q}|g-m|^q$. Lemma~\ref{lem:poincare_normalization}(b) at order $q$ and $|\nabla g|^q\le(4s/3)^{q-2} f^{2-q}|\nabla f|^q$ almost everywhere give an upper bound $C^q P^{q/2} I_q(f)$ for the correction. Use $P\le Ca^2$ and $W\ge1$.
\end{proof}

\begin{lemma}\label{lem:pair_return_displacement}
Use the interval in the proof of Lemma~\ref{lem:pair_block_entropy} for any positive integer $m$. Write $T:=t+V$ and $Y_a^*:=Y_{-T+a}$ for $0\le a\le T$, so $Y_0^*=Y$. Denote the driving path from $-T$ to zero by $W$ and its flow from $-T$ to $-T+a$ by $\Psi_a$. Put
\[
 F:=I_R(f\circ\Psi_T),\qquad F_*:=(I_R f)\circ\Psi_T,\qquad e_0:=\E_Q[l_T].
\]
For $0<r\le b/2$ write $Y=Y'+N_r$ as in Lemma~\ref{lem:pair_block_curvature}. Let $\widetilde Q$ agree with $Q$ on $(Y',W)$ and have conditional law of $N_r$ proportional to $e^{uF(Y'+x)}\d\gamma_r(x)$. Set
\[
 d:=-R\E_{\widetilde Q}[\nabla F(Y)\mid Y',W],\qquad a_0:=e_0/u+4\sqrt{re_0}.
\]
For $0<\ell\le b$ we have
\begin{align*}
 \E_Q[|d+R A_r/u|^2]&\le4R^2 e_0/(ru^2),\\
 \E_Q[B_b(Y,d)]&\le 2Ra_0/\ell+(R/b)\sqrt{\ell R a_0/(2b)}+4(R/b)\sqrt{r e_0}\\
 &\quad+C(R^2/b)(\sqrt{r/b}+\ell/\sqrt{br}).
\end{align*}
\end{lemma}
\begin{proof}
We have $M=e^{uF_*(Y)}/Z_0$. Put $\widehat M:=e^{uF(Y)}/Z_0$. By contraction $M\le\widehat M$. At fixed $W$ the mean of $\widehat M/M$ under $Q$ is $Z_T/A_T$ in the notation of Lemma~\ref{lem:pair_path_entropy}. Therefore
\[
 u\E_Q[F(Y)-F_*(Y)]\le e_0,\qquad
 D(Q\Vert\widetilde Q)\le\E_Q[\log(\E_Q[\widehat M/M\mid Y',W])]\le e_0,
\]
where the first bound follows from Jensen's inequality, the second from the conditional density ratio and $M\le\widehat M$, and the third from Jensen's inequality at fixed $W$.

Since $F(y)-|y|^2/(2R)$ is concave, the conditional law under $\widetilde Q$ has curvature at least $1/r-u/R\ge1/(2r)$. Gaussian differentiation gives
\[
 d=-R\E_{\widetilde Q}[N_r\mid Y',W]/(ru),\qquad
 A_r=\E_Q[N_r\mid Y',W]/r .
\]
The mean comparison in Lemma~\ref{lem:pair_block_entropy} applied conditionally to linear functions proves the first assertion. Applied to the $2$-Lipschitz function $F-F_*$ it gives $\E_{\widetilde Q}[F(Y)-F_*(Y)]\le a_0$.

Put $d_0:=-R\nabla F(Y)$ and $d_a:=\Psi_a(Y+d_0)-Y_a^*$. The input $Y+d_0$ minimizes the lower envelope almost surely. Then
\begin{align*}
 \int_0^T B_b(Y_a^*,d_a)\d a
 &\le\int_0^T d_a\cdot(s(Y_a^*+d_a)-s(Y_a^*))\d a\\
 &=|d_0|^2-|d_T|^2\\
 &\le2R(F(Y)-F_*(Y)),
\end{align*}
where the first step follows from convexity, the second by differentiating the squared distance and the third by testing $I_R f$ at $Y_T^*+d_T$. Also $|d_a-d_0|^2\le a(|d_0|^2-|d_a|^2)/(4b)$ by Cauchy--Schwarz and $0\preceq Ds\preceq I/b$. The displacement derivative of $B_b$ on the ball of radius $R$ has norm at most $R/b$. Consequently
\[
 \ell^{-1}\int_0^\ell\E_{\widetilde Q}[B_b(Y_a^*,d_0)]\d a
 \le 2Ra_0/\ell+(R/b)\sqrt{\ell R a_0/(2b)} .
\]

For every $y,z$ we have
\[
 \|Ds(y+z)-Ds(y)\|_{\rm HS}\le C|z|/b^{3/2}.
\]
Indeed Gaussian differentiation gives the derivative of $Ds$ in direction $z$ as the negative posterior third central moment contracted with $z$, divided by $b^3$. For a centered posterior vector $X_c$ and a symmetric matrix $J$ of Hilbert--Schmidt norm one, the variance of $X_c^\top J X_c$ is at most $4b^2$ by posterior Poincar\'e and $\operatorname{Cov}(X_c)\preceq bI$. The variance of $z\cdot X_c$ is at most $b|z|^2$. Apply Cauchy--Schwarz and integrate on the segment.

Condition on $(Y',W)$ under $\widetilde Q$. The sum of the component variances of $s(Y_a^*+d)-s(Y_a^*)$ is at most $CrR^2/b^3$ by the preceding estimate, contraction of $\Psi_a$ and conditional Poincar\'e. Since $d$ is the conditional mean of $d_0$, the supporting plane inequality in the displacement variable and Cauchy--Schwarz give
\[
 \E_{\widetilde Q}[B_b(Y_a^*,d)]\le\E_{\widetilde Q}[B_b(Y_a^*,d_0)]+C(R^2/b)\sqrt{r/b}.
\]
At fixed $(Y',W)$ the function on the left is $2R/b$-Lipschitz in $N_r$. Replacing $\widetilde Q$ on the left by $Q$ thus costs at most $4(R/b)\sqrt{r e_0}$.

It remains to compare $Y_a^*$ with $Y$ in this expectation. Write $G(y,z):=\nabla_y B_b(y,z)$. On $|z|\le R$,
\[
 |G(y,z)|\le2R/b,\qquad \|D_zG(y,z)\|_{\rm HS}\le CR/b^{3/2},
\]
since $D_zG(y,z)=Ds(y+z)-Ds(y)$. We show that
\[
 |\E_Q[B_b(Y_a^*,d)-B_b(Y,d)]|\le Ca(uR/b+R^2/(b^{3/2}\sqrt r)),\qquad 0\le a\le\ell .
\]
The derivatives of $d$ in $Y'$ and in each driving increment have Hilbert--Schmidt norm at most $CR/\sqrt r$. Indeed differentiate its formula with $N_r$. The derivative is $-R/r$ times the conditional covariance of $N_r$ with a vector of norm at most one. The latter bound follows from contraction for the initial point and for a change of one increment by a linear ramp, followed by taking the infimum. For each component $v_i$ of that vector, $|\operatorname{Cov}(N_r,v_i)|^2\le2r\operatorname{Var}(v_i)$ under the conditional law by Cauchy--Schwarz. Sum over $i$. The corresponding derivatives of $\log M$ in $Y$ and the driving increments have norm at most $u$.

For these derivative estimates one may first interpolate the path in $F,F_*$ on a fixed partition, only in the definitions of $d,M$, and smooth in the initial point and the increments. This preserves the Lipschitz bounds and concavity after subtracting $|y|^2/(2R)$ for $F$. Let the smoothing radius tend to zero before refining the partition. The formula with $N_r$ gives convergence of $d$. The integral equation and the Lipschitz drift bound $|F_*|$ by a constant times $1+|Y|+\sup |W|$ on the fixed interval, giving exponential domination for $M$.

The reversed stationary process on $[0,a]$ has the same drift since the generator is symmetric in $L^2(\rho)$. Its driving Brownian motion $\widehat W$ is independent of $Y_a^*$ and the later forward increments. To sample $Y'$ given $Y$ use independent noise and the law proportional to $\rho_{b-r}(y')e^{-|y'-Y|^2/(2r)}$. This sampling may be made contractive in $Y$. Indeed run the Langevin equation with generator $\Delta- (\nabla\phi_{b-r}(y')+(y'-Y)/r)\cdot\nabla$ from zero for time $j$ with common noise. The derivative in $Y$ has operator norm at most $1-e^{-j/r}$ by the variational equation. Coupling to the invariant law contracts distances by $e^{-j/r}$, so passage to the limit in $j$ gives the required conditional averages. This sampling is used only for averaging the bounded function of $d$ with $Y,W$ fixed.

On a mesh $0=t_0<\cdots<t_k=a$ denote the reversed increment on the corresponding interval by $\Delta_i\widehat W$. Then
\[
 B_b(Y_a^*,d)-B_b(Y,d)=\frac12\lim\sum_i
 (G(Y_{t_i}^*,d)\cdot\Delta_i W-G(Y_{t_{i+1}}^*,d)\cdot\Delta_i\widehat W).
\]
Indeed the trapezoidal rule with $d$ fixed gives the position increments. The drift error is bounded by a constant times the sum of increment norms times the integrals of the drift norm on the corresponding intervals. The Taylor error is bounded by a constant times the sum of cubes of the position increments. Both vanish in weighted mean uniformly in $|d|\le R$ at fixed dimension, since the posterior centered moments bound the derivatives through order four at positive variance and $M$ has finite second moment.

Integrate each forward increment by parts with its bridge fixed. The point $Y_{t_i}^*$ stays fixed. Per unit time the weight contributes at most $2uR/b$ times its mass, and differentiation through $d$ costs at most $CR^2/(b^{3/2}\sqrt r)$ times the mass by the two Hilbert--Schmidt bounds. For the reversed increment $Y_{t_{i+1}}^*$ stays fixed. A unit ramp perturbation changes preceding positions with derivative of operator norm at most one. The total variation of the derivative of the forward driving path in operator norm is at most $1+a/b$, since
\[
 \Delta W=-\Delta\widehat W+\int s(Y_j^*)\d j
\]
on corresponding intervals. The derivative through $Y'$ also has operator norm at most one by the conditional sampling above. In the interpolated path the sum of the operator norms of the changes in its increments is bounded by this total variation. The chain rule therefore gives the same bounds up to an absolute factor. Summing, passing to the indicated limits and using $\E_P[M]=1$ proves the comparison. Average over $0\le a\le\ell$ and use $R\ge ub$ and $r\le b$ to conclude.
\end{proof}

\begin{lemma}\label{lem:pair_projected_displacement}
In Lemma~\ref{lem:pair_block_entropy} take $L:=e^{c_0\Lambda}$, $V:=bL$ and $m:=\lceil L^{16}\rceil$ with $c_0>0$ a sufficiently small absolute constant. Use the interval chosen in its proof for this $m$. There is $r\in[b/(4L^6),b/(2L^6)]$ with the following properties. In the notation of Lemma~\ref{lem:pair_block_curvature} put
\[
 S':=Y'+D,\qquad v:=b-r+V,\qquad h^\#(B,S'):=\E_{P_r}[F_r(Y')\mid B,S'],
\]
\[
 W^\#:=\nabla_{S'}\log h^\#(B,S'),\qquad \d Q^\#:=h^\#(B,S')\d P_r,\qquad z:=-RW^\#/u .
\]
Then $|W^\#|\le3u$ and for an absolute $C$,
\begin{align*}
 \E_{Q_r}[|A_r-W^\#|^2]&\le Cu^2/L^8,\\
 \E_{Q^\#}[|W^\#|^2]&\ge (D_*-Cbu^2)_+/(2\mathcal R_\mu(u))-Cu^2/L^8,\\
 \E_{Q^\#}[B_v(S',z)]&\le\E_{Q^\#}[B_{b-r}(Y',z)]\le Cbu^2/L^3 .
\end{align*}
\end{lemma}
\begin{proof}
Take $c_0$ so that $\delta\le CL^{-50}$ in Lemma~\ref{lem:pair_path_entropy}. Write $T:=t+V\le2mV$ and $\ell:=b/(4L^6)$. The path and interval estimates give
\[
 e_0\le Cbu^2/L^{33},\qquad d_*:=D(Q\Vert Q')\le u^2 V^2/(4bm)\le bu^2/(4L^{14}).
\]
The first estimate uses $G_0=0$ and the second is the conditional entropy estimate in Lemma~\ref{lem:pair_block_entropy}, which holds for any positive integer $m$. Average the entropy derivative of Lemma~\ref{lem:pair_block_curvature} over $[\ell,2\ell]$ to get $r$ with $\E_{Q_r}[|A_r-W_r|^2]\le2d_*/\ell$. Here $W_r$ is a function of $(B,S')$. The laws $Q_r,Q^\#$ agree on $(B,S')$. Hence
\[
 D(Q_r\Vert Q^\#)\le D(Q_r\Vert Q'_r)\le d_*,
\]
where the first step follows by the entropy chain rule and the second by averaging out $N_r$.

The differentiation of the conditional density in Lemma~\ref{lem:pair_block_entropy} gives
\[
 W^\#-\E_{Q_r}[A_r\mid B,S']
 =u\E_Q[\bar g-g_T\mid B,S']+
 \frac{\E_{Q_r}[Y'\mid B,S']-\E_{P_r}[Y'\mid B,S']}{V}.
\]
Indeed at fixed $Y'$ the direct derivative in the sum averages $u\bar g$, whereas the derivative in the initial position averages $u g_T$. The conditional entropy bound $2Vu^2$ in that lemma still holds after integrating out $N_r$ by conditional Cauchy--Schwarz for the derivatives of $F_r$. Thus $|W^\#|\le3u$. The mean square of the fraction is at most $2d_*/V$ by the conditional mean comparison. Orthogonal projection onto functions of $(B,S')$ gives
\[
 \E_{Q_r}[|A_r-W^\#|^2]\le
 \E_{Q_r}[|A_r-W_r|^2]+Cu^2 V/(bm)+4d_*/V\le Cu^2/L^8,
\]
where the first step also uses the oscillation estimate for $g_T-\bar g$ and the second uses the choices of $m,\ell$. The entropy estimate for $A_r$ at the end of Lemma~\ref{lem:pair_block_curvature} holds at every $0<r\le b/2$ since $\delta mV\le Cb$. Use $|A_r|^2\le2|W^\#|^2+2|A_r-W^\#|^2$ and equality of the two marginals to get the second assertion.

Let $d$ be the displacement of Lemma~\ref{lem:pair_return_displacement}. Here $a_0\le Cbu/L^{19}$. That lemma and the first assertion give
\[
 \E_Q[B_b(Y,d)]\le Cbu^2/L^3,\qquad \E_Q[|d-z|^2]\le CR^2/L^8 .
\]
In the interval of length $V$, let $J$ be the sum of the driving increments over the initial subinterval of length $r$. Under $P$, $J$ and $N_r$ are independent with law $\gamma_r$. For $0\le\theta\le\pi/2$ put
\[
 N(\theta):=N_r\cos\theta+J\sin\theta,\qquad K(\theta):=-N_r\sin\theta+J\cos\theta.
\]
They too are independent with law $\gamma_r$. Keeping $M,d$ as functions of the original inputs, we have
\begin{align*}
 \frac{\d}{\d\theta}\E_P[M B_b(Y'+N(\theta),d)]
 &=\E_P[M G(Y'+N(\theta),d)\cdot K(\theta)]\\
 &\le Cr(uR/b+R^2/(b^{3/2}\sqrt r)),
\end{align*}
where the first step follows by differentiation with $G:=\nabla_y B_b$ and the second by Gaussian integration by parts in $K(\theta)$ with $N(\theta)$, the bridge over the initial subinterval of length $r$, and the remaining inputs held fixed. Indeed the derivative of $\log M$ in $K(\theta)$ has norm at most $2u$. The Hilbert--Schmidt norms of $D_zG$ and the derivative of $d$ in $K(\theta)$ are at most $CR/b^{3/2}$ and $CR/\sqrt r$, respectively, by Lemma~\ref{lem:pair_return_displacement}. Its approximation argument applies with the initial subinterval of length $r$ included in the partition. Integration and the $3R/b$ bound for the displacement derivative on $|z|\le3R$ give
\[
 \E_{Q_r}[B_b(Y'+J,z)]\le Cbu^2/L^3 .
\]

Under $Q^\#$, conditionally on $(B,S')$, the density of $Y'+J$ is proportional to $\rho_b(y)\exp(-|S'-y|^2/(2(V-r)))$. The displacement $z$ is fixed and $B_b(\cdot,z)$ is $6R/b$-Lipschitz. The conditional mean comparison and the entropy chain rule give
\[
 \E_{Q^\#}[B_b(Y'+J,z)]\le\E_{Q_r}[B_b(Y'+J,z)]+(6R/b)\sqrt{2Vd_*}.
\]
Given $Y'+J,B,S'$ under $Q^\#$, the law of $Y'$ is the ordinary conditional law at variances $b-r,b$ since the remaining increments are independent under $P_r$. Thus
\begin{align*}
 \E_{Q^\#}[B_v(S',z)]&\le\E_{Q^\#}[B_{b-r}(Y',z)]\\
 &\le\frac b{b-r}\E_{Q^\#}[B_b(Y'+J,z)]\\
 &\le Cbu^2/L^3,
\end{align*}
where the first step uses the lower comparison of Lemma~\ref{lem:pair_relative_displacement} given $(B,S')$, the second uses its upper comparison given $(Y'+J,B,S')$ and the third uses $r\le b/2$ and the preceding estimates.
\end{proof}

\begin{lemma}\label{lem:pair_finite_score_overlap}
Use Lemma~\ref{lem:pair_projected_displacement} and let $P_1,Q_1$ be the laws of $(B,S')$ under $P_r,Q^\#$, respectively. Fix $0<j\le b-r$. Under $P_2$ take $Y_j\sim\rho_j$ and, conditionally on $Y_j$, take two independent observations
\[
 (B_i,X_i),\qquad X_i:=Y_j+N_i,\qquad N_i\sim\gamma_{v-j},\qquad i=1,2,
\]
where $B_i$ have the ordinary law of $B$ and are independent of $Y_j,N_1,N_2$. Put $g_i:=W^\#(B_i,X_i)$. For $t\ge1$ let
\[
 H:=1+bu^2+jt/V+B_Z(12\sqrt{t/V}).
\]
For any joint law $\Pi$ of the observations whose marginals have densities at most $K$ relative to $Q_1$,
\[
 \frac{\E_\Pi[|g_1\cdot g_2|]}{u^2}
 \le C(\frac{aH^{1/\alpha}+\sqrt{jH}}{R}
       +\frac{H+D(\Pi\Vert P_2)}t+K(\frac1L+\frac{b}{jL^3})),
\]
where $P_2$ in the relative entropy denotes its marginal on the observations and $C$ is absolute. In particular, put
\[
 a_0:=\sup_{x\ge\log 2} K_{\mu,q}(x)^{1/q},\qquad k:=\max\{1,a_0/a\},\qquad
 \eta:=\frac{2(\alpha-1)}{2\alpha-1}.
\]
For $p:=1+(u a_0)^q$, $b:=\beta p/u^2$ and $j:=\min\{b-r,C_*b/k^2\}$ with fixed $\beta,C_*>0$,
\[
 \frac{\E_\Pi[|g_1\cdot g_2|]}{u^2}
 \le C_{\beta,C_*}^q k^{-\eta}(K+D(\Pi\Vert P_2)/(Vu^2)).
\]
\end{lemma}
\begin{proof}
Write $\Sigma:=v-j\ge V$. For $0\le f\le e^M$ with $\E_{P_1}[f]=1$ and $0<M\le15t$, put $F(y):=\E[f(B,y+N)]$ with independent $B$ and $N\sim\gamma_\Sigma$. Then
\[
 \log\E[F(Y_j)^2]\le4+B_Z(\sqrt{8M/\Sigma})+4jM/\Sigma\le C H.
\]
Indeed, as in Lemma~\ref{lem:smoothed_likelihood_tail_and_second_moment}, $G:=\sqrt{M-\log F}$ is $1/\sqrt{2\Sigma}$-Lipschitz. Since $\E[F(Y_j)]=1$, we have $\E[(\sqrt M-G(Y_j))_+]\le1/\sqrt M$ by $(\log x)_+\le x$. Thus $\log F\le2+2\sqrt M(\E[G(Y_j)]-G)$. Take the log moment and use $B_{Y_j}(l)\le B_Z(l)+jl^2/2$ as in Lemma~\ref{lem:pair_entropy}.

For a single observation $(B,x)$ let $\pi_x$ be the posterior of $Y_j$ with density proportional to $\rho_j(y)e^{-|x-y|^2/(2\Sigma)}$. Put $z:=-RW^\#(B,x)/u$ and $J(B,x):=D((\operatorname{Id}+z)_\#\pi_x\Vert\pi_x)$. We have
\begin{align*}
 \E_{Q_1}[J]&=\E_{Q_1}[\int B_j(y,z)\d\pi_x(y)+|z|^2/(2\Sigma)]\\
 &\le ((b-r)/j)\E_{Q^\#}[B_{b-r}(Y',z)]+9R^2/(2\Sigma)\\
 &\le Cbu^2(b/(jL^3)+1/L),
\end{align*}
where the first step follows by translation and integration of the posterior score, the second by Lemma~\ref{lem:pair_relative_displacement} conditioned at variance $b-r$ and $|z|\le3R$, and the third by Lemma~\ref{lem:pair_projected_displacement}. In the second step one first samples $Y'$ given $(B,x)$ and then the earlier point given $Y'$. At $j=b-r$ the earlier point is $Y'$.

Put $w:=\mathds{1}[J\le H]W^\#/(3u)$. For an event $E\subseteq\{J\le H\}$ with $P_1(E)\ge e^{-4t}$, use $f:=\mathds{1}[E]/P_1(E)$ above. Under this conditioning the law of $Y_j$ is $F\rho_j$. Let $\xi$ be the law of $Y_j+z$ under the same conditioning. Then
\[
 D(\xi\Vert\rho_j)\le2D(\xi\Vert F\rho_j)+\log\E[F(Y_j)^2]\le C H,
\]
where the first step tests relative entropy against $\log F$ with reference $F\rho_j$, and the second averages the posterior translation costs and uses the second moment estimate. Also $D(F\rho_j\Vert\rho_j)\le CH$ by Jensen's inequality. For either law the norm of its mean is at most $C(aH^{1/\alpha}+\sqrt{jH})$. Indeed lift the law to $Z+N_j$ with $N_j\sim\gamma_j$ by keeping the reference conditional law given the sum. Each marginal entropy is at most $CH$. Test the first marginal against $|e\cdot Z/a|^\alpha$ for a unit vector $e$ and the second against linear functions. Subtracting the two means bounds $|\E_{P_1}[w\mid E]|$ by $C(aH^{1/\alpha}+\sqrt{jH})/R$. Taking $E$ to be a directional upper level set proves, for a sufficiently large absolute $C_1$,
\[
 \sup_{|e|=1}P_1(e\cdot w>\eta_0)\le e^{-4t},\qquad
 \eta_0:=C_1(aH^{1/\alpha}+\sqrt{jH})/R .
\]

For two independent observations the moment of $e^{t w_1\cdot w_2}$ is at most $e^{t\eta_0}+e^{-3t}$ by the directional estimate and $|w|\le1$. Apply the Gaussian calculation of Lemma~\ref{lem:pair_overlap} to $w$ with cutoff $e^{5t}$. The discarded part has second moment at most $e^{-2t}$. When the mean of the clipped function is at least $e^{-10t}$, normalization costs at most $e^{15t}$ in the supremum bound, so the estimate for $F$ above applies with the independent variable $B$ included in the average. For smaller means the conditional second moment after averaging is at most $e^{-5t}$ by the cutoff. Thus
\[
 \log\E_{P_2}[e^{t|w_1\cdot w_2|}]\le C H+t\eta_0,
\]
using Cauchy--Schwarz for the negative sign as in that lemma. Test the relative entropy of $\Pi$ with $t|w_1\cdot w_2|$. The discarded events have total probability at most $2K\E_{Q_1}[J]/H$ by the marginal assumption. Now $H\ge bu^2$ and $|g_i|\le3u$, proving the first assertion.

For the second assertion it suffices to consider $k>1$. Then $ua\le p^{1/q}/k$ and $R=A\beta p/u$. Substitution gives $\Lambda\ge c_\beta k^\alpha$, so $L\ge e^{c'_\beta k^\alpha}$. The reciprocal hazard and log moment estimates in Lemma~\ref{lem:pair_uniform_profile} with $\sup_x K_{\mu,q}(x)=a_0^q$ give $B_Z(l)\le C+(C a_0 l)^q$. Choose $t:=1+Vu^2 k^\eta$. Then $H\le C_{\beta,C_*}^q p k^{\eta q/2}$. In particular
\[
 \frac{a H^{1/\alpha}+\sqrt{jH}}{R}
 \le C_{\beta,C_*}^q(k^{-1+\eta q/(2\alpha)}+k^{-1+\eta q/4})
 \le 2C_{\beta,C_*}^q k^{-\eta},
\]
where the first step uses the bounds on $ua,j,H$ and the second uses $1-\eta q/(2\alpha)=\eta$ and $\alpha<2$. Since $\eta q/2\le1$ and $b/j\le2+k^2/C_*$, the terms $H/t$, $1/L$ and $b/(jL^3)$ are bounded by $C_{\beta,C_*}^q k^{-\eta}$. This proves the result.
\end{proof}

\begin{lemma}\label{lem:pair_displaced_hessian}
Use Lemma~\ref{lem:pair_projected_displacement}. Write $X_t:=Z+N_t$ for a Brownian motion started at $Z\sim\mu$, independent of $B$, and weight the joint law by $h^\#(B,X_v)$ to obtain $Q^\#$. Put $c:=R/u$ and, for $0<t<v$,
\[
 h_t(y):=\int h^\#(B,y+x)\d\gamma_{v-t}(x),\quad
 g_t:=\nabla\log h_t,\quad H_t:=Dg_t,\quad s_t:=\nabla\phi_t.
\]
With $g_t,H_t$ evaluated at $X_t$ put $F(t):=\E_{Q^\#}[B_t(X_t,-c g_t)]$. Then
\[
 2F'(t)=\frac{c^2}{t}\E_{Q^\#}[\tr[U_t(X_t-cg_t)H_t^2]]
       -\E_{Q^\#}[|s_t(X_t-cg_t)-s_t(X_t)|^2].
\]
In particular, for every $0<j<v$,
\[
 jF(j)+\frac{c^2}2\int_j^v\E_{Q^\#}[\tr[U_t(X_t-cg_t)H_t^2]]\d t\le C b^2u^2/L^2.
\]
Let $H_{t,0}$ denote $H_t$ with eigenvalues of absolute value larger than $1/b$ replaced by zero. Then
\[
 \int_{v-b/2}^v\E_{Q^\#}[\tr[U_t(X_t) H_{t,0}^2]]\d t\le C u^2/\sqrt L .
\]
\end{lemma}
\begin{proof}
Fix $B$ and write $w:=\rho_t h_t$, $g:=g_t$, $H:=H_t$, $s:=s_t$ and $J(y,z):=B_t(y,z)$. The forward and backward heat equations give
\begin{align*}
 \partial_t w&=-\operatorname{div}(w(s+g))/2,\qquad
 \partial_t g=-\Delta g/2-Hg,\\
 \partial_t J&=\Delta_y J/2-s\cdot\nabla_y J-|s(y+z)-s(y)|^2/2,
\end{align*}
where the equation for $J$ at fixed $z$ is the heat calculation of Lemma~\ref{lem:pair_relative_displacement}. Evaluate the partial derivatives of $J$ at $(y,-cg(y))$. Differentiating and integrating the divergence term by parts gives
\begin{align*}
 2\frac{\d}{\d t}\int w J(y,-cg(y))\d y
 &=\int w(\Delta_y J+(g-s)\cdot\nabla_y J)\d y\\
 &\quad+c\int w\nabla_z J\cdot(\Delta g+H(g-s))\d y\\
 &\quad-\int w|s(y-cg)-s(y)|^2\d y .
\end{align*}
Since $\nabla\log w=g-s$, the first integral equals $c\int w\tr[(D_z\nabla_y J)H]\d y$. The second term equals
\[
 -c\int w\tr[(D_y\nabla_z J)H]\d y+c^2\int w\tr[(D_z^2J)H^2]\d y
\]
by integration by parts in each component of $g$. The mixed terms cancel by symmetry of $H$. Use $D_z^2J=U_t(y-cg)/t$ and average over $B$ to prove the identity.

On compact subintervals of $(0,v)$, $|g|\le3u$ and the spatial derivatives of positive order of $h_t$ divided by $h_t$ are bounded in each fixed dimension by Gaussian differentiation. The scores $s_t$ have at most linear growth and their derivatives of positive order are bounded there by the posterior moment estimates. These bounds justify cutoffs and differentiation, first for fixed $B$ and then by integration since $\int\rho_t h_t\d y$ is constant in $t$ and has mean one. At $v$ the gradients of the convolutions converge almost everywhere to the gradient of $h^\#$ by local Lipschitz continuity and Gaussian approximation. The bound $B_t(y,-cg)\le9c^2u^2/(2t)$ and exponential integrability at fixed $B$ give continuity of $F$ at $v$ with $g_v:=W^\#$.

As in Lemma~\ref{lem:pair_relative_displacement}, $|s(y-cg)-s(y)|^2\le2J(y,-cg)/t$. Integrate the lower bound for $(tF(t))'$ and use $vF(v)\le C b^2u^2/L^2$ from Lemma~\ref{lem:pair_projected_displacement}. Also
\[
 \int_{v-b/2}^v\E_{Q^\#}[\|H_t\|_{\rm HS}^2]\d t\le9u^2,
\]
by the heat identity of Lemma~\ref{lem:heat_evolution_flatness} with the identity matrix and decreasing remaining noise variance. For $v-b/2\le t<v$ we have
\begin{align*}
 |\tr[(U_t(X_t)-U_t(X_t-cg_t))H_{t,0}^2]|
 &\le Ccu\|H_{t,0}^2\|_{\rm HS}/\sqrt t\\
 &\le Ccu\|H_t\|_{\rm HS}/(b\sqrt V),
\end{align*}
where the first step uses the Hilbert--Schmidt estimate in Lemma~\ref{lem:pair_return_displacement} at variance $t$ and the second uses the spectral cutoff and $t\ge V$. Integrate by Cauchy--Schwarz and use $H_{t,0}^2\preceq H_t^2$, $c=Ab$ and $V=bL$ to conclude.
\end{proof}

\begin{lemma}\label{lem:pair_prediction_bound}
Use $a_0,k,p,b,\beta$ of Lemma~\ref{lem:pair_finite_score_overlap}. Put
\[
 L:=(\log(e+k))^{1/10},\qquad V:=bL,\qquad K:=2k,\qquad m:=\lceil K^{16}\rceil .
\]
Use the interval of Lemma~\ref{lem:pair_block_entropy} for these parameters. There is $r\in[b/(4K^6),b/(2K^6)]$ for which the likelihood $h^\#$ and the law $Q^\#$ defined in Lemma~\ref{lem:pair_projected_displacement} satisfy the following estimates. Use $X_t,h_t$ of Lemma~\ref{lem:pair_displaced_hessian} with $v:=b-r+V$, and put $g:=W^\#(B,X_v)$. Then $|g|\le3u$ and
\[
 \E_{Q^\#}[B_v(X_v,-Rg/u)]\le C_\beta bu^2/k^3 .
\]
For $v-b\le t\le v$ and $h_v:=h^\#$,
\[
 \E_{B,N_t}[\operatorname{Ent}_Z(h_t(B,Z+N_t))]\ge D_*-Cbu^2(1+\delta mL),
\]
where the expectation uses the reference law, $h_t(B,y)$ denotes $h_t(y)$ at fixed $B$, and $\delta$ is from Lemma~\ref{lem:pair_path_entropy}. For $0\le\lambda\le b k^{1/8}$ adjoin $A_\lambda:=\sqrt\lambda g+N$ under $Q^\#$ with $N$ an independent standard Gaussian. For $b\le t\le V/4$,
\[
 \E_{Q^\#}[|\E_{Q^\#}[g\mid B,A_\lambda,X_t]|^2]\le C_\beta^q u^2 t/V .
\]
\end{lemma}
\begin{proof}
For $k>1$ we have $\Lambda\ge c_\beta k^\alpha$ by Lemma~\ref{lem:pair_finite_score_overlap}. Thus $\delta\le C_\beta K^{-50}$ for all $k\ge1$. In the proof of Lemma~\ref{lem:pair_projected_displacement} take $\ell:=b/(4K^6)$. Since $V\le bK$, its bounds for $e_0,d_*$ are at most $C_\beta bu^2 K^{-33}$ and $bu^2/(4K^{14})$, respectively. All the subsequent upper bounds in that proof use only $b\le V\le bK$, with $K$ in place of $L$ in the error bounds. In particular at the selected $r$,
\[
 \E_{Q^\#}[B_v(X_v,-Rg/u)]\le\E_{Q^\#}[B_{b-r}(X_{b-r},-Rg/u)]\le C_\beta bu^2/K^3 .
\]
The conditional derivative argument gives $|g|\le3u$.

Averaging out $N_r$ loses at most $ru^2/2$ in entropy as in Lemma~\ref{lem:pair_block_curvature}. Projection onto $(B,S')$ loses at most $d_*$ by the chain rule. To bound the entropy in $(B,N_v)$ repeat the comparison in Lemma~\ref{lem:pair_block_entropy} with $Y'$ as initial input, $Q_r,Q^\#$ in place of $Q,Q'$ and $S'$ in place of $S$. These laws agree on $(B,S')$ and the conditional posterior has variance parameter $v$. The marginal entropy is therefore at most
\[
 4\delta u^2mV+(b-r)u^2/2+3u\sqrt{2vd_*}.
\]
Here the path marginal is unchanged by averaging $N_r$, and the logarithm of the likelihood at fixed path is still $u$-Lipschitz in the initial position before projection. Removing a further Gaussian increment of variance $v-t$ loses at most $9u^2(v-t)/2$ in total entropy by Lemma~\ref{lem:strong_log_sobolev}. The marginal entropy in $B$ and the remaining noise cannot increase by conditional Jensen. This proves the second estimate.

For the last assertion take $j:=(b-r)/k^2$ and $T:=1+Vu^2 k^{1/4}$. Put
\[
 H_s:=1+bu^2+sT/V+B_Z(16\sqrt{T/V}).
\]
Let $J(B,x)$ be the translation cost of Lemma~\ref{lem:pair_finite_score_overlap} for the posterior at $j$. The preceding estimate at $b-r$ and the Gaussian part of the cost give
\[
 Q^\#(J>H_j)\le C_\beta(1/k+1/L).
\]
The directional estimate of that lemma applies at each fixed $B$, since its proof uses only the cost bound on the event. For $w:=\mathds{1}[J\le H_j]g/(3u)$ it gives
\[
 \sup_{|e|=1}\Pr_{\rho_v}[e\cdot w(B,X_v)>\eta_0]\le e^{-4T},\qquad
 \eta_0:=C(aH_j^{1/\alpha}+\sqrt{jH_j})/R .
\]
For $k>1$ we have $k\le C(2-\alpha)^{-1/q}$ by Lemma~\ref{lem:pair_uniform_profile}, so $k^{(q-2)/8}\le C^q$. Hence $B_Z(16\sqrt{T/V})\le C_\beta^q p k^{1/4}$ by the log moment bound of Lemma~\ref{lem:pair_finite_score_overlap}. This gives $\eta_0\le C_\beta^q k^{-3/4}$ and $H_t/T\le C_\beta^q t/V$ for $b\le t\le V/4$.

Now use a reference pair with common $B,X_t$ and independent final Gaussian increments of variance $v-t$. At fixed $B$ the exponential moment calculation of Lemma~\ref{lem:pair_finite_score_overlap} gives
\[
 \log\E[\exp(T|w_1\cdot w_2|)]\le C H_t+T\eta_0 .
\]
Indeed the directional bound still uses $j$, while the second moment estimate for the clipped Gaussian tests uses $t$ in place of $j$. Its log cutoff is at most $15T$ and $v-t\ge3V/4$, so $\sqrt{8(15T)/(v-t)}\le16\sqrt{T/V}$.

Under $Q^\#$ sample $(B,A_\lambda,X_t)$ and then two conditionally independent final observations. The entropy of this pair against the reference pair is at most $2D_*+\lambda\E_{Q^\#}[|g|^2]$. Indeed retain an independent standard Gaussian label in the reference experiment. The entropy of one labeled observation including the common variables is at most $D_*+\lambda\E_{Q^\#}[|g|^2]/2$ by the Gaussian shift formula. The common marginal entropy is counted only once by the chain rule. Moreover $D_*\le B_Z(2u)+2bu^2\le C_\beta^q p$ by Jensen's inequality and the second moment bound in Lemma~\ref{lem:pair_entropy}. The expected dot product of the two scores equals the expected squared conditional mean. By entropy duality and the two marginal bounds on $J$, this expectation divided by $9u^2$ is at most
\[
 C H_t/T+\eta_0+(2D_*+9\lambda u^2)/T+2Q^\#(J>H_j)\le C_\beta^q t/V,
\]
where $k^{-1/8}\le C/L$ and $b\le t$. For $k=1$ the assertion follows directly from $|g|\le3u$.
\end{proof}

\begin{lemma}\label{lem:pair_projected_score_curvature}
With the notation of Lemma~\ref{lem:pair_prediction_bound} put $g_t:=\nabla\log h_t(B,X_t)$. For every $v/4\le t\le v-b/2$,
\[
 \E_{Q^\#}[g_t^\top U_t(X_t)g_t]\le \frac{C_\beta^q u^2}{\log(eL)}.
\]
At some $t\in[v-b,v-b/2]$ we also have
\[
 \E_{Q^\#}[\|Dg_t\|_{\rm HS}^2]\le18u^2/b,\qquad
 \E_{Q^\#}[|g_t|^2]\ge\frac{(D_*-Cbu^2(1+\delta mL))_+}{\mathcal R_\mu(3u)}.
\]
\end{lemma}
\begin{proof}
All expectations below use $Q^\#$ including the independent noise in the label. Write $T:=v-b/2$ and $J_t:=Ds_t=U_t/t$. Since $|g_t|\le3u$ and $U_t\preceq I$, for the curvature estimate we may take $L\ge16$.

For the observation $A_\lambda$ of Lemma~\ref{lem:pair_prediction_bound}, put
\[
 m_t:=\E[g\mid B,A_\lambda,X_t],\quad C_t:=\operatorname{Cov}(g\mid B,A_\lambda,X_t),\quad G_t:=D m_t .
\]
The derivative is in $X_t$. We have $\partial_\lambda\E[|m_t|^2]=\E[\tr[C_t^2]]$. Indeed at fixed $B,X_t$ observe $y=\lambda g+W_\lambda$ for an independent Brownian motion $W$. The likelihood against Brownian law for each fixed $g$ is $\exp(g\cdot y-\lambda|g|^2/2)$ by multiplication of the Gaussian increment densities. Thus the conditional mean uses only $y$ and has spatial derivative $C_t$. It is a bounded martingale in the observation filtration. Its quadratic variation has trace rate $\tr[C_t^2]$, since the finite variation drift does not affect the quadratic variation of $y$. Taking second moments proves the identity. Integrating over $[b,T]$ and averaging in $\lambda$ against $\d\lambda/\lambda$ gives some $b\le\lambda\le b k^{1/8}$ such that
\[
 \lambda\int_b^T\E[\|C_t\|_{\rm HS}^2]\d t\le CVu^2/\log k .
\]

Fix this $\lambda$. Given $B,A_\lambda$, write $l_t$ for the conditional density of $X_t$ relative to $\rho_t$ and put $q_t:=\nabla\log l_t$, $H_t:=Dq_t$. Both $l_t$ and $l_t m_t$ solve the backward heat equation since the conditional weight depends only on the final point. In particular
\[
 (\partial_t+\Delta/2+q_t\cdot\nabla)m_t=0,\qquad
 (\partial_t+\Delta/2+q_t\cdot\nabla)q_t=0 .
\]
As $\rho_t l_t$ solves the forward equation with drift $q_t$, we obtain
\[
 \int_b^T\E[\|G_t\|_{\rm HS}^2]\d t\le9u^2,\qquad
 \int_b^T\E[\|H_t\|_{\rm HS}^2]\d t\le C_\beta^q u^2(1+\lambda/b).
\]
Indeed applying the two equations to squared norms gives the differences of the corresponding second moments. The first uses $|m_T|\le3u$. For the second, $q_T$ is the conditional mean of $X_v-X_T$ divided by $v-T$. The Gaussian mean bound and the entropy chain rule give
\[
 \E[|q_T|^2]\le 2(D_*+\lambda\E[|g|^2]/2)/(v-T).
\]
Here the reference increment is independent of $B,X_T$ and the reference label. At each fixed label the terminal weight is $h^\#$ times a positive factor bounded above and below by constants depending on the label and $\lambda$, since $|g|\le3u$. Thus on $[b,T]$ Gaussian differentiation gives bounded spatial derivatives of each fixed positive order divided by $l_t$ for both convolutions. These bounds justify spatial cutoffs at fixed label. Integrate the squared norm identities before averaging in the label.

For a singular value $\sigma_i$ of $G_t$ with unit left and right singular vectors $e_i,f_i$ we have
\[
 \sigma_i^2\le (e_i^\top C_t e_i)((v-t)^{-1}+f_i^\top H_t f_i).
\]
Indeed $G_t$ is the conditional cross covariance of $g$ and $X_v$ divided by $v-t$, while the conditional covariance of $X_v$ divided by $(v-t)^2$ is $H_t+I/(v-t)$. Apply Cauchy--Schwarz. There are at most $b^2\|G_t\|_{\rm HS}^2$ singular values larger than $1/b$. Hence
\begin{align*}
 \int_b^T\E[\sum_{\sigma_i>1/b}\sigma_i^2]\d t
 &\le C(\int_b^T\E[\|C_t\|_{\rm HS}^2]\d t)^{1/2}
 (\int_b^T\E[\|G_t\|_{\rm HS}^2+\|H_t\|_{\rm HS}^2]\d t)^{1/2}\\
 &\le C_\beta^q u^2\sqrt{L/\log k},
\end{align*}
where the first step uses Cauchy--Schwarz over the singular indices, probability space and time with $v-t\ge b/2$, and the second uses the three integrated bounds and $\lambda\ge b$.

For $0<d\le R/u$ put $F_d(t):=\E[B_t(X_t,-d m_t)]$. Then
\[
 2F_d'(t)=d^2\E[\tr[J_t(X_t-dm_t)G_tG_t^\top]]
       -\E[|s_t(X_t-dm_t)-s_t(X_t)|^2].
\]
Indeed in Lemma~\ref{lem:pair_displaced_hessian} use $\rho_t l_t$ at fixed label and the backward equation for $m_t$. The mixed terms cancel since the mixed partial derivatives are transposes of one another. In coordinates both contractions before subtraction are $d\sum_{i,j}(\partial_{y_i}\partial_{z_j}B_t)\partial_i(m_t)_j$. The bounds above justify integration and averaging on $[b,T]$.

Choose $d:=b/L^3$. By conditional Jensen and Lemma~\ref{lem:pair_relative_displacement},
\begin{align*}
 T F_d(T)&\le T\E[B_T(X_T,-d g)]\\
 &\le v\E[B_v(X_v,-d g)]\\
 &\le C_\beta v(d u/R)bu^2/k^3,
\end{align*}
where the first step conditions on $(B,A_\lambda,X_T)$, the second uses the unchanged Gaussian bridge given $(B,A_\lambda,X_v)$, and the third uses convexity in the displacement and Lemma~\ref{lem:pair_prediction_bound}. Since the squared score difference is at most $2B_t(X_t,-dm_t)/t$, integration of $(tF_d(t))'$ gives
\[
 \int_b^T\E[\tr[J_t(X_t-dm_t)G_tG_t^\top]]\d t
 \le 2TF_d(T)/(bd^2)\le C_\beta u^2 L^4/(b k^3).
\]
Write $G_{t,0}$ for the part with singular values at most $1/b$. The same bound holds with $G_{t,0}$ since $J_t$ is positive semidefinite. Replacing $J_t(X_t-dm_t)$ by $J_t(X_t)$ for this part costs at most
\[
 \frac{Cdu}{b}\int_b^T t^{-3/2}\E[\|G_t\|_{\rm HS}]\d t\le Cdu^2/b^2,
\]
where the first bound uses the Hilbert--Schmidt estimate of Lemma~\ref{lem:pair_return_displacement} and $\|G_{t,0}G_{t,0}^\top\|_{\rm HS}\le\|G_t\|_{\rm HS}/b$, and the second uses Cauchy--Schwarz. For the larger singular values use $J_t\preceq I/b$. Thus for $D(t):=\E[\tr[J_t(X_t)G_tG_t^\top]]$,
\[
 \int_b^T D(t)\d t\le \frac{C_\beta^q u^2}{b}(L^4/k^3+L^{-3}+\sqrt{L/\log k})\le C_\beta^q u^2/(vL^2).
\]

Finally put $P(t):=\E[m_t^\top J_t(X_t)m_t]$. Divide the identity for $2F_d'$ by $d^2$ in integral form and let $d$ decrease to zero. The bounds $J_t\preceq I/t$, $|m_t|\le3u$ and the integral bound on $\|G_t\|_{\rm HS}^2$ give dominated convergence. We obtain
\[
 P'(t)=D(t)-\E[|J_t(X_t)m_t|^2].
\]
On $[b,V/4]$ the subtracted term is at least $VP(t)^2/(C_\beta^q u^2t)$ by Cauchy--Schwarz and Lemma~\ref{lem:pair_prediction_bound}. Put $P_0(t):=P(t)-\int_b^t D(s)\d s$. This function is nonincreasing. If $P_0(V/4)>0$, integrate $(1/P_0)'\ge V/(C_\beta^q u^2t)$ from $b$ to $V/4$. In either case
\[
 \sup_{V/4\le t\le T} P(t)\le \frac{C_\beta^q u^2}{V\log(L/4)}+\int_b^T D(s)\d s .
\]
Since $\E[m_t\mid B,X_t]=g_t$ by differentiating the convolution at fixed $B$, conditional Jensen and $U_t=tJ_t$ give the first assertion.

For all $L$ apply the definition of $\mathcal R_\mu(3u)$ to $\log h_t(B,\cdot+N_t)$ at fixed $B,N_t$. Average and use the conditional entropy bound of Lemma~\ref{lem:pair_prediction_bound} to obtain the energy lower bound throughout $[v-b,T]$. The heat calculation of Lemma~\ref{lem:heat_evolution_flatness} gives $\int_{v-b}^T\E[\|Dg_t\|_{\rm HS}^2]\d t\le9u^2$. Average over this interval of length $b/2$.
\end{proof}

\begin{lemma}\label{lem:pair_integrated_score_curvature}
Use Lemma~\ref{lem:pair_projected_score_curvature} and put $T:=v-b/2$, $H_t:=Dg_t$. For $0<s\le T$,
\begin{align*}
 \E_{Q^\#}[g_s^\top U_s(X_s)g_s]
 +\int_s^T\E_{Q^\#}[\tr[U_t(X_t)H_t^2]]\d t
 &\le \frac{C_\beta^q u^2}{\log(eL)},\\
 \E_{Q^\#}[g_T^\top U_s(X_s)g_T]
 &\le \frac{C_\beta^q u^2}{\log(eL)}.
\end{align*}
Moreover,
\[
 \int_{v/4}^T\E_{Q^\#}[\|H_t\|_{\rm HS}^2]\d t
 \ge \frac{(D_*-Cbu^2(1+\delta mL))_+}{\mathcal R_\mu(3u)}-\frac{C_\beta^q u^2}{L}.
\]
\end{lemma}
\begin{proof}
Write $U_t:=U_t(X_t)$ in the calculation below. Apply the identity for $P'(t)$ in Lemma~\ref{lem:pair_projected_score_curvature} at $\lambda=0$. Then $m_t=g_t$ since the added Gaussian is independent, and multiplication by $t$ gives
\[
 \frac{\d}{\d t}\E_{Q^\#}[g_t^\top U_t g_t]
 =\E_{Q^\#}[\tr[U_t H_t^2]]+t^{-1}\E_{Q^\#}[g_t^\top(U_t-U_t^2)g_t].
\]
The differentiation is valid on every compact subinterval of $(0,v)$ by the same heat calculation. Integrate from $s$ to $T$ and use $U_t^2\preceq U_t$ and the estimate at $T$. For the second assertion condition on $B,X_T$. The earlier Gaussian bridge is unchanged by the tilt, so Eq.~\eqref{eqn:pair_back} gives $\E_{Q^\#}[U_s\mid B,X_T]\preceq U_T$.

At $t=v/4$, Gaussian differentiation gives $g_t=\E_{Q^\#}[X_v-X_t\mid B,X_t]/(v-t)$. The conditional Gaussian mean bound and the entropy chain rule give $\E_{Q^\#}[|g_t|^2]\le2D_* /(v-t)\le C_\beta^q u^2/L$. Finally
\[
 \int_{v/4}^T\E_{Q^\#}[\|H_t\|_{\rm HS}^2]\d t
 =\E_{Q^\#}[|g_T|^2]-\E_{Q^\#}[|g_{v/4}|^2]
\]
by the heat identity of Lemma~\ref{lem:heat_evolution_flatness}. Use the energy estimate at $T$ in the proof of Lemma~\ref{lem:pair_projected_score_curvature}.
\end{proof}